\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[mathscr]{eucal}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{125267}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Uniform polarization bounds for products of Jacobians and powers over the rationals}, pdfauthor={Ziqian Wang}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\rk}{\operatorname{rank}}

\allowdisplaybreaks[1]
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\R}{\mathbb R}
\title[Uniform polarization bounds for Jacobians]{Uniform polarization bounds for products of\\Jacobians and powers over the rationals}
\author{Ziqian Wang}
\date{December 29, 2026}
\begin{document}

\begin{abstract}
For every $g\ge4$ we construct principally polarized abelian
varieties over $\Q$ with full adelic Galois image such that
no positive power is geometrically isogenous to a product
of Jacobians. We prove a uniform estimate for subvarieties
of products of Jacobians. There is one collection of examples
in all dimensions such that the logarithm of the Euler
characteristic of the induced polarization is bounded below
by a positive absolute constant times the total dimension
contributed by these examples, counted with multiplicity.
The remaining factors of the subvariety may be of CM type.
There is no condition on its complement. The order of
growth is optimal. The examples can be taken on fixed
density-one subsets of rational pencils with full joint
symplectic image over the maximal solvable extension.
The first genus realizing a member of dimension $g$ over
a solvable extension is exactly $2g$. Over the complex numbers the genus
is at least $2g-3$. We also bound the
degree of the field needed to realize arbitrary mixtures
with small complementary dimension.
We use a finite obstruction for integral graph cohomology,
including graphs of unbounded excess genus. A family of
double covers branched twice realizes linearly many copies
of one four-dimensional period lattice while retaining full
symplectic monodromy.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Every abelian variety is a quotient of a Jacobian. How
expensive is it to realize a given isogeny type as a
subvariety of a product of Jacobians? We measure the cost
by the polarization induced on the subvariety. A lower
bound greater than one already excludes the possibility
that the subvariety is the whole product. We obtain an
exponential bound, uniform in the dimension and the
multiplicities, on a collection of abelian varieties over
the rational numbers. In particular this gives an
affirmative answer over $\Q$ to the existence question
of de Gaay Fortman and Schreieder \cite[Remark~1.6]{DGS}
over the algebraic numbers.

Write $J$ for any finite product of Jacobians of smooth
projective connected curves of positive genus, with its
product principal polarization $\lambda_J$. For a polarized
abelian variety $(Z,\nu)$ set
\[
        p(Z,\nu)=\sqrt{\deg(\nu:Z\longrightarrow Z^\vee)} .
\]
This is the product of the elementary divisors, equivalently
the Euler characteristic of an ample line bundle giving $\nu$.
We take natural logarithms. Isogenies denoted by $\sim$
are geometric and need not preserve polarizations.
The target curves, subvarieties and isogenies can all
be taken over $\C$. For an abelian variety $D/\overline\Q$
write $\mathcal B(D)$ for the rational primes $p$ at which
\emph{some} prolongation fails to have potentially good
reduction. In particular $\mathcal B(D)$ is empty for
a CM abelian variety, including the zero variety.

\begin{thm}\label{th:main}
There is an absolute constant $\kappa>0$ with the
following property. Let $g_i\ge4$ be any finite or
countable sequence of dimensions, with repetitions allowed.
Fix a finite set $S$ of rational primes and an integer
$w\ge0$. There are principally polarized abelian varieties
$A_i/\Q$ of dimensions $g_i$ such that:
\begin{enumerate}
\item The $A_i$ are geometrically simple, pairwise
geometrically nonisogenous, have geometric endomorphism
ring $\Z$ and Mumford--Tate group $\GSp_{2g_i}$.
\item Their joint image on the integral adelic Tate modules
over $\Q$ consists of \emph{all} tuples of symplectic
similitudes with common multiplier. Over the maximal
solvable extension $\Q^{\rm sol}$ the image is
$\prod_i\Sp_{2g_i}(\widehat\Z)$.
\item Suppose $Z\subset J$ is an abelian subvariety with
\[
   Z\sim D\times\prod_i A_i^{r_i},\qquad
   |\mathcal B(D)\setminus S|\le w,\qquad
              N=\sum_i g_i r_i>0 ,
\]
where the $r_i$ are nonnegative integers of finite support.
If $d=\dim J-\dim Z$, $\nu=\lambda_J|_Z$, and $m$ is the
largest elementary divisor of $\nu$, then
\begin{equation}\label{eq:main-bound}
              d\log m\ \ge\ \log p(Z,\nu)\ >\ \kappa N .
\end{equation}
There is no restriction on the complementary abelian
variety, even on further copies of the $A_i$ in it.
\end{enumerate}
\end{thm}

The choices are made before $D$, the multiplicities, the
target, and the isogeny are given. In particular one may
take $S=\varnothing$ and $w=0$ to obtain the following.
\begin{cor}\label{cor:main}
In every dimension at least four there are infinitely many
pairwise geometrically nonisogenous principally polarized
abelian varieties over $\Q$ with full adelic image such that
\[
                   A^r\times D\ \not\sim\ J
\]
for every $r\ge1$, every CM abelian variety $D$ and every
product $J$ of Jacobians. This holds also for all nonempty
finite mixed products of the chosen examples, in all
dimensions simultaneously.
\end{cor}
\begin{proof}
Apply \eqref{eq:main-bound} to $Z=J$. Its polarization
has $p=1$.
\end{proof}

The dimension threshold is sharp: every principally
polarized complex abelian variety of dimension at most
three is a product of Jacobians. The order in
\eqref{eq:main-bound} is sharp as well. Every member of our
construction is a Prym $A$ of a double cover
$\widetilde C\to C$ branched at two points. The natural
inclusion into $J(\widetilde C)$ restricts the polarization
to twice the principal one. Taking products of these
inclusions gives $d=N$, $m=2$ and $\log p=N\log2$.
Moreover
\[
                     A\times J(C)\sim J(\widetilde C) .
\]
Thus the assertion would be false with an unrestricted
factor \emph{inside} $Z$. The class of each example
modulo Jacobians in the isogeny Grothendieck group of
\cite[\S4]{Qiu} is zero. Our result concerns actual
products with nonnegative multiplicities.

\subsection{One set of rational parameters}
The examples admit a simultaneous quantitative form.
A rational pencil here means a family on a nonempty
open of a projective line over $\Q$, possibly after
a finite rational change of parameter. Heights refer
to the final source parameter:
$\operatorname{ht}([a:b])=\max(|a|,|b|)$ for primitive
integer coordinates.

\begin{thm}\label{th:array}
For the same data one can take a rational pencil for
each $i$ with a fixed subset $\mathcal T_i$ of its
rational parameters satisfying
\[
    \#\{x\in\mathbf P^1(\Q)\setminus\mathcal T_i:
             \operatorname{ht}(x)\le B\}\ll_i B^{1/50000}.
\]
All assertions of Theorem~\ref{th:main} hold for the
collection indexed by \emph{all} pairs $(i,x)$ with
$x\in\mathcal T_i$, with the same $\kappa$. The implied
constant is allowed to depend on each pencil.
\end{thm}

Density here is in specified rational families. The
conclusion is about a single collection, fixed before the
height cutoff. It is stronger than full image of a
density-one set on each pencil separately. In particular
the same Galois element can prescribe actions on every
factor subject only to the common multiplier. We give
a proof of Theorem~\ref{th:main} independent of this
quantitative refinement. Corollaries~\ref{cor:one-set}
and~\ref{cor:zd} allow \emph{one} set $\mathcal T$ for
all the pencils, containing any prescribed finite list of
parameters. Repeating a parameter space infinitely often
even gives Zariski density in it at each fixed
$x\in\mathcal T$.

\subsection{Earlier results}
For one copy Chai and Oort \cite{CO} studied the
number-field question of Katz and Oort via special points,
and Tsimerman \cite{Tsi} established existence. Further
results are due to Masser and Zannier \cite{MZ} and Shankar
and Tsimerman \cite{ST}. Tsimerman \cite{Low} studied lower
bounds for the genus when the variety need only be a quotient
of a Jacobian. Chen, Lu and Zuo \cite{CLZ} studied powers
with arithmetic restrictions.

De Gaay Fortman and Schreieder \cite[Theorem~1.2]{DGS}
obtained the all-powers exclusion for a very general complex
principally polarized variety in each dimension at least four,
and for the intermediate Jacobian of a very general cubic
threefold. De Gaay Fortman and Shankar
\cite[Theorems~1.1 and~1.2]{Fn} proved existence over
$\overline{\Q(t)}$ in dimensions $2^d$ with $d\ge4$,
and a Hodge generic version there for prescribed finite
ranges of exponents. A countable union of proper closed
sets may contain all algebraic points. Even density one
for every fixed exponent would not justify passing to the
intersection over all exponents.

For full adelic image alone, rational examples in all
dimensions under consideration already follow from the
work of Landesman, Swaminathan, Tao and Xu \cite{birLSTX}
on rational families, including families of Jacobians.
For products of hyperelliptic Jacobians see
Garnek \cite{Gar}. Here the problem is to retain the
image while imposing the simultaneous obstructions from
induced polarizations.

\subsection{How the estimates fit together}
A Jacobian has an integral lattice of flows on a metric
graph at each finite place after extension. A rational form
alone gives no obstruction, since every rational positive
form can be diagonalized rationally. An unknown isogeny
changes the integral lattice and a power permits an arbitrary
positive definite form on the multiplicity space.
Integral graph structures also play a role in the integral
Hodge problem for abelian varieties \cite{Mat}.

Section~\ref{sec:graph} gives the precise obstruction.
A finite list of four-dimensional metrics in any open
set suffices. One must test integral changes of marking.
For subvarieties the graph can have arbitrary extra genus,
and the obstruction allows a loss of index exponential
in the rank. Section~\ref{sec:transfer} explains why the
loss is bounded by $p(Z,\nu)$, and why one lattice can
be used at all finite places, keeping the last integral
Tate quotient even at the residue characteristic.

Sections~\ref{sec:boundary}--\ref{sec:tr-tail} supply a
test of rank four in every dimension. Such a test by
itself would give only a lower bound proportional to
the number of copies. Sections~\ref{sec:double}--\ref{sec:glue}
construct the higher-rank degeneration. Its salient
feature is the \emph{same} integral lattice repeated
$\lfloor g/1800\rfloor$ times, on a common open set of
metrics at primes that can be chosen independently of $g$.
We keep the number of branch points equal to two as the
number of copies grows. Invariant edges in the covering
graph remove the potential parity defects on the individual
summands. Section~\ref{sec:choose} combines the arithmetic
and geometric arguments.

Sections~\ref{sec:flags}--\ref{sec:ambientproof}
prove the graph obstruction. A periodic rounding function
compares graphs whose edge sets and markings are unrelated.
Fourier coefficients on subtori yield one graph carrying
the whole space of symmetric forms, up to errors small
relative to its rank. Exterior products of currents and
potentials control short circuits. The last step is a
strict rank gain over one quarter for a signed Laplacian
in the four-dimensional case. For a subvariety one must
also account for the finite index and remove the excess
directions without losing uniformity. Finally
Section~\ref{sec:mon-pencils} treats the simultaneous
density assertion by counting lifts on covers of the
parameter square. In Section~\ref{sec:small-comp} we
combine the two bounds for the same points. In particular
a complement smaller than the smallest selected factor
costs a field degree exponential in the ratio of the total
selected dimension to the complementary dimension, once
the selected dimension exceeds an absolute constant.
Section~\ref{sec:separate} proves a geometric variant.
After dropping the largest $\lfloor(g-4)/r\rfloor$
elementary divisors, a positive cost remains on each
pencil of dimension $g$ and maximum multiplicity $r$.

\setcounter{tocdepth}{1}
\tableofcontents

\section{An integral test for graph cohomology}\label{sec:graph}
Write $\operatorname{Sym}_s^+(\R)$ for the open cone of
positive definite real symmetric $s$-by-$s$ matrices and use
the analogous notation for its rational points. A form on a
full lattice in a real vector space is specified by the matrix
of its squared norm.

For a finite graph $G$ with oriented edges of lengths $\ell_e>0$
the \emph{flow lattice} is $H_1(G,\Z)$, the kernel of the integral
incidence matrix, with squared norm $\sum_e\ell_e x_e^2$.
We allow loops, repeated edges and disconnected graphs.
Its integral dual is the \emph{graph cohomology lattice}
\[
  H^1(G,\Z)=\Z^{E(G)}/d\Z^{V(G)},\qquad
  \|[z]\|_*^2=\min_{f:V(G)\to\R}\sum_e
                       (z_e+(df)_e)^2/\ell_e .
\]
Here $df$ is terminal minus initial value. The integral
description follows by eliminating the coordinates of a
spanning forest, and the norm by orthogonal projection.
The property of being isometric to such a lattice is unchanged
by scaling all squared norms by a positive scalar.

The rank is the first Betti number $n$. Contract bridges, omit isolated vertices
and suppress bivalent vertices by adding lengths, replacing an
isolated circuit by a loop. These operations preserve the flow
lattice and its metric. A connected component of rank at least
two now has at most three times its rank in edges, by summing
valencies. We may thus always take
\begin{equation}\label{eq:edges}
                         |E(G)|\le 3n .
\end{equation}
Denote the coordinate classes by $u_e$. Any $n$ independent such
classes form an integral basis. Indeed their complementary edges
then support no cycle and hence form a spanning forest, on which
we can eliminate integral coefficients by an integral potential.

For an integer $M\ge1$ write
$\Gamma_s(M)=\ker(\operatorname{SL}_s(\Z)\to
\operatorname{SL}_s(\Z/M\Z))$, taking the full group for
$M=1$. A triple consists of
\[
 r\ge1,\qquad
 \Lambda\subset\R^s\otimes\R^r\text{ a full lattice},\qquad
 P\in\operatorname{Sym}_r^+(\R).
\]
Call a test $B\in\operatorname{Sym}_s^+(\R)$ successful
for this triple at level $M$ if
\begin{equation}\label{eq:test}
 \big((\gamma\otimes I_r)\Lambda,\ B^{-1}\otimes P\big)
        \quad\text{is graph cohomology for every }\gamma\in\Gamma_s(M).
\end{equation}
The graph, its lengths and its marking may depend on $B$
and $\gamma$.

\begin{thm}[Finite obstruction]\label{th:coloured}
Suppose $s\ge4$. For any integers $M,q\ge1$ and any nonempty
open $\mathcal O\subset\operatorname{Sym}_s^+(\R)$ there is
a finite nonempty list of rational tests in $\mathcal O$ such
that no $q$ triples cover the list by their successful tests
at level $M$. The triples may have different multiplicities.
The assertion persists under sufficiently small independent
perturbations of the listed tests.
\end{thm}

We will prove the following single-triple assertion in
Sections~\ref{sec:flags}--\ref{sec:pivots}.

\begin{thm}[Open sets of tests]\label{th:small-tests}
Under the hypotheses of Theorem~\ref{th:coloured} there
are finitely many nonempty open boxes in $\mathcal O$ such
that for every single triple one of the boxes contains no
successful test at level $M$.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{th:coloured} from Theorem~\ref{th:small-tests}]
For $q=1$ choose one rational point in each box. Inductively
put a list for $q-1$ inside each of the boxes. For any $q$
triples there is one box entirely missed by the last triple,
and its list cannot be covered by the other $q-1$.
Use the same induction with the neighbourhoods of the
chosen points kept inside their boxes. No limiting choice of
a lattice is needed.
\end{proof}

The integral translates in \eqref{eq:test} are essential
to our argument. In particular, knowing a period form only
up to rational congruence gives no obstruction. Every rational
positive form becomes diagonal after a rational change of
basis, and diagonal forms are realized by disjoint unions
of loops. The proof of the theorem will use the entire
congruence orbit only to select a single well-placed lattice
common to the different metrics.

\begin{rem}\label{rem:finite-shears}
Neither an a priori finite list of translates nor a level
chosen after the rational tests would suffice. Indeed, for
any finite list of rational positive forms, including any
finitely many rational pullbacks, perform Gram--Schmidt in
the same order for each form. With leading coefficients one
the resulting vectors are
$f_{ji}=e_i+\sum_{k<i}a_{jik}e_k$ for form $j$.
Choose positive integers $d_i$ successively so that every
$d_i a_{jik}/d_k$ is integral. For each $j$ the orthogonal
vectors $d_i f_{ji}$ are then a basis of the same lattice
$\bigoplus_i\Z d_i e_i$. Orthogonal sums of rank-one
lattices are graph cohomology. Furthermore the entire
congruence subgroup at a common multiple of the $d_i$
preserves this lattice. This already gives the counterexamples
with multiplicity one.
\end{rem}

\subsection{The extra graph dimensions}
Let $V$ be a Euclidean space and let $L$ be a full lattice
in it. We allow a graph cohomology lattice $H$ in an orthogonal
sum $V\perp U$ with $V$ rational for $H$. Write $\pi_V$ for
orthogonal projection. For a real number $J_0\ge1$ consider
the condition
\begin{equation}\label{eq:polar-sandwich}
   H\cap V\ \subseteq\ \pi_V H\ \subseteq\ L,
                  \qquad [L:H\cap V]\le J_0 .
\end{equation}
Both $U$ and $H$ may change with every metric and marking.
Write $n=\dim V$.

\begin{thm}[Exponential graph test]\label{th:ambient}
In Theorem~\ref{th:coloured} one can choose the list and
a constant $\tau>0$ so that there is still no cover if
the graph condition in \eqref{eq:test} is replaced by
\eqref{eq:polar-sandwich} with $J_0=\exp(\tau n)$.
Here $L$ is the indicated translate of the lattice with its
specified metric, $n=sr$, and $U$ has arbitrary dimension.
The assertion persists on open neighbourhoods of the tests.
\end{thm}

It suffices to prove the corresponding version of
Theorem~\ref{th:small-tests}. Take the minimum of the
positive constants in the finitely many branches of the
induction on colours. The exponential estimate at a single
triple is proved in Section~\ref{sec:ambientproof}.

\section{Common lattices at several places}\label{sec:transfer}

\subsection{Period lattices and the last Tate quotient}
We fix conventions, especially at the prime of reduction. Work
over a finite extension of $\Q_p$, extending it whenever needed,
and normalize $v(p)=1$. By semistable reduction and Raynaud
uniformization, after finite extension an abelian variety $D$
has an analytic uniformization
\[
              D^{\rm an}=E_D^{\rm an}/Y_D .
\]
Here $E_D$ is an extension of an abelian variety with good
reduction by a split torus $T_D$, and $Y_D$ is a split
period lattice of rank $\dim T_D$. We call this rank the
toric rank, always after semistable reduction. It is additive
on products and invariant under isogeny by functoriality and
a quasi-inverse. The character group $X_D$ of the torus
identifies with the period group of the dual. Evaluation
of $X_D$ on the tropicalization of $Y_D$ gives the canonical
pairing of the two period groups. A polarization $\lambda$
induces $\phi_\lambda:Y_D\to X_D$ and the positive form
\[
       b_\lambda(y,z)=
       \langle\operatorname{trop}(y),\phi_\lambda(z)\rangle .
\]
In particular, for a homomorphism $f:D\to D'$ we have
\begin{equation}\label{eq:pull}
       b_{\widehat f\lambda' f}(y,z)
          =b_{\lambda'}(f_Yy,f_Yz).
\end{equation}
Here the left side can also be read for a pullback that
is only semipositive. These are the standard duality and
functoriality statements of \cite[\S6]{ArBL},
\cite[\S4]{ArBR}. Indeed the map on characters of the
lifted torus map is the period map of $\widehat f$, and
tropicalization commutes with the lift. Equivalently apply
the valuation to the functorial biextension trivializations
in the degeneration data
\cite[Corollaries 4.5.4.23 and 4.5.5.5]{ArLan}.
Explicitly the dual homomorphism maps $T_{(D')^\vee}$
to $T_{D^\vee}$, so pulling back characters gives the
covariant map $Y_D\to Y_{D'}$. Applying this to
$\widehat f$ gives $\widehat f_Y=f_T^*$. For compatibility
with tropicalization work over a common splitting
field $K$ finite over $\Q_p$. Subtract from a point of
$E_D(K)$ a torus point of the same tropicalization,
using the value-group description in \cite[\S4.2]{ArBR}.
The remainder lies in a compact group, the $K$-points
with zero tropicalization, an extension of the compact
group of points of the good part by torus units. Indeed
each point downstairs lifts by splitness and the lift
can be corrected as above, with local continuous sections
by smoothness and discreteness of the value group.
Every continuous homomorphism from the compact group
to a real vector group vanishes. Thus compatibility
reduces to split tori.

For a Jacobian with its canonical principal polarization the
period lattice is the flow lattice of a skeleton of the curve
with the edge length pairing \cite[Theorem 2.9]{ArBR}.
The identification on homology is given by an Abel--Jacobi
map, independent of the base point since translations act
trivially on homology \cite[Proposition 4.7]{ArBR}.
The length of a node with equation $uv=t$ is $v(t)$.
Subdividing an edge or suppressing a bivalent vertex with
the corresponding addition of lengths does not affect
the form. For a product take a disjoint union of graphs.

Use covariant Tate modules and write $\widehat\Z=\prod_\ell\Z_\ell$.
With compatible choices of roots of unity a principal
polarization identifies the Tate module with a standard
symplectic module. We use the dual symplectic form on rows.

\begin{lem}\label{lem:tate}
For every prime $\ell$ there is a functorial integral exact
sequence
\begin{equation}\label{eq:tate}
 0\longrightarrow T_\ell E_D\longrightarrow T_\ell D
            \xrightarrow{\ \pi_\ell\ }Y_D\otimes\Z_\ell
            \longrightarrow0 .
\end{equation}
If $D$ is principally polarized, the rows of $\pi_\ell$ in
an integral basis of $Y_D$ are an ordered basis of a primitive
isotropic summand. This includes $\ell=p$ and arbitrary
abelian part.
\end{lem}

\begin{proof}
Over the completed algebraic closure lift an $\ell^j$-torsion
point to $e\in E_D$. Its image is the class of $\ell^j e$
in $Y_D/\ell^jY_D$. Lifts differ by periods and multiplication
by $\ell^j$ on $E_D$ is surjective on algebraically closed
points, also for $\ell=p$ since the field has characteristic
zero. The kernel is exactly the image of $E_D[\ell^j]$.
The transition maps on the kernels are onto, giving
\eqref{eq:tate}. This argument takes place on the generic
fibre and commutes with the local Galois action.

Primitivity follows from surjectivity. After finite extension
the dual of the quotient is a trivial Galois module. On its
rational span the restriction of the inverse Weil pairing
has values in $\Q_\ell(-1)$, with no invariants, since the
local cyclotomic image is infinite. For $\ell\ne p$ use
Frobenius and for $\ell=p$ use the unbounded degrees of
$p$-power cyclotomic extensions. Hence the pairing vanishes
rationally and therefore integrally.
\end{proof}

Let $S_g=\Sp_{2g}(\widehat\Z)$ and denote by $S_g[m]$ the
kernel of reduction modulo $m$, with $S_g[1]=S_g$. A
surjection onto a free module of rank $s\le g$ with primitive
isotropic rows can be written $\pi_0 s'$ with $s'\in S_g$,
where $\pi_0$ is projection to the first $s$ coordinates in
the first half of a symplectic basis. Over each $\Z_\ell$
complete the rows to a symplectic basis. In detail, choose
partners with the prescribed unit pairing matrix by
primitivity and unimodularity. Adding combinations of the
original rows to the partners kills their mutual pairings
using the strict upper triangle, without division by two.
Split off these pairs and continue on the orthogonal
complement. Now take the product over all primes.

\subsection{The polarization and the index}

\begin{lem}\label{lem:polar-tate}
Let $Z$ be an abelian subvariety of a principally polarized
abelian variety $D$, with induced polarization $\nu$.
Split its rational Tate space orthogonally using the
polarization, with first summand $V_\ell Z$. Put
$K=T_\ell Z$ and let $K^\sharp$ be the dual for the induced
alternating pairing, with a choice of Tate twist generator.
Then the intersection of $T_\ell D$ with $V_\ell Z$ is $K$,
and its projection is $K^\sharp$. For any rational quotient
$\pi$ of $V_\ell Z$ for which
$(\ker\pi)^\perp$ is isotropic,
\[
             [\pi(K^\sharp):\pi(K)]\le
                      \ell^{v_\ell(p(Z,\nu))}.
\]
\end{lem}
\begin{proof}
Saturation follows from the abelian variety quotient by
$Z$. Every integral functional on $K$ extends to the ambient
Tate module, which is self-dual. This proves the projection
assertion. The finite group $K^\sharp/K$ has its perfect
alternating discriminant pairing with values in
$\Q_\ell/\Z_\ell$, and order $\ell^{v_\ell(\deg\nu)}$,
by Tate module duality for the map $\nu$.
Write $R=\ker\pi$. The annihilator of the image of
$K^\sharp\cap R$ in this group is the image of
$K^\sharp\cap R^\perp$. Indeed an element of $K^\sharp$
pairing integrally with $K^\sharp\cap R$ agrees on $R$
with an element of $K$ by extension of that integral
functional to $K^\sharp$. The annihilator is isotropic.
Its order is the index in the statement and is at most
the square root of the group order.
\end{proof}

\subsection{Additional factors}

For $D/\overline\Q$ let $\mathcal B(D)$ be the set of rational
primes $p$ at which some prolongation fails to have potentially
good reduction. This finite set is unchanged under Galois
conjugation and isogeny. It is empty for CM abelian varieties.
Indeed a simple CM factor of dimension $b$ with nonzero toric
rank $t$ would give a unital action of its degree-$2b$ CM field
on the rational cocharacters of the torus, a space of dimension
$0<t\le b$. To see the action, take a field of semistable
reduction and definition of the endomorphisms, and apply
functoriality on tori up to isogeny. The assertion follows
for all CM varieties by complete reducibility.

\subsection{A simultaneous integral comparison}\label{sec:newtransfer}
The following observation turns repeated isometric local
summands into an estimate proportional to their \emph{total}
rank. All the estimates will hold for the polarization
induced on the image variety itself.

For a nonempty open $\mathcal O$ in the space of positive
quaternary forms take the tests $B_i$ and the constant $\tau$
of Theorem~\ref{th:ambient} for $s=4$, $M=q=1$. Call the
chosen list a test list. Assign its members distinct rational
primes $p_i$. The assignment is part of the data.

\begin{prop}\label{pr:joint-transfer}
Let the $A_j/\Q$ be a finite nonempty collection of
principally polarized abelian varieties of dimensions
$g_j\ge4$ with full joint image over the cyclotomic field,
namely $\prod_j\Sp_{2g_j}(\widehat\Z)$. For integers
$k_j\ge1$ suppose that at $p_i$ the polarized period lattice
of $A_j$ in some integral coordinates is
\begin{equation}\label{eq:joint-tests}
       \big(\Z^4\otimes\Z^{k_j},\ c_i B_i\otimes I_{k_j}\big)
                        \qquad(c_i>0)
\end{equation}
for all $i,j$. The $c_i$ are independent of $j$.
Let $D/\overline\Q$ have potentially good reduction at all
prolongations of every $p_i$. Suppose $Z\subset J$ is an
abelian subvariety of a product of Jacobians with
\[
           Z\sim D\times\prod_j A_j^{r_j},\qquad r_j\ge1 .
\]
Then
\begin{equation}\label{eq:total-weight}
          \log p(Z,\lambda_J|_Z)>4\tau\sum_j k_j r_j .
\end{equation}
\end{prop}

\begin{proof}
Each $A_j$ has geometric endomorphism ring $\Z$ and full
Mumford--Tate group. For the first assertion an endomorphism
over a finite extension commutes with an open symplectic
subgroup on each rational Tate space. Powers of the
transvections show that it preserves every line, so it is
scalar. Faithfulness after tensoring the endomorphism ring
with $\Z_\ell$ gives rank one and integrality gives $\Z$.
For the second assertion the connected $\ell$-adic algebraic
monodromy group is $\GSp_{2g_j,\Q_\ell}$ by the multiplier.
It is contained in the Mumford--Tate group over $\Q_\ell$
by absolute Hodge cycles on powers of abelian varieties
\cite[Proposition 2.9 and Theorem 2.11]{ArDel}. Use the
polarization to express duals by twists and the K\"unneth
formula to realize the tensors on powers. The polarization
gives the reverse bound. The individual conclusions apply
also to any one factor with full symplectic image over the
cyclotomic field.

Distinct factors have no nonzero homomorphisms between
them: an open subgroup of the product acts independently
and has no fixed vector on either Tate space. There are
also no homomorphisms between them and $D$, since a
factor $A_j$ of $D$ would have toric rank zero at every
test. Fix any isogeny
\[
           a:D\times\prod_j A_j^{r_j}\longrightarrow Z .
\]
The pullback of $\nu=\lambda_J|_Z$ is orthogonal for the
displayed decomposition. On $A_j^{r_j}$ it is given by
the chosen principal polarization and a positive integral
symmetric matrix $P_j$ of size $r_j$, since Rosati acts
by transpose. Positivity follows on rational columns by
restriction and the matrix is nonsingular. These matrices
are unchanged by Galois conjugation.

Put $K=(V_{\widehat\Z} a)^{-1}T_{\widehat\Z} Z$, using $V$
for rational Tate spaces over the finite adeles and $T$
for integral modules. Let $K^\sharp$ be its dual for
the pullback of $\nu$. Fix one global symplectic basis
for each factor and put
\[
       \mathcal K=\operatorname{pr}_{\prod A_j^{r_j}} K,
           \qquad
       \pi_*=\bigoplus_j \pi_{0,j}\otimes I_{r_j}.
\]
Here $\pi_{0,j}$ is the first $4k_j$ rows of the first half
of the chosen basis. The lattice $\mathcal K$ is compact
open, between two common denominator bounds by a
quasi-inverse to $a$. Set $r=\sum_j k_j r_j$ and fix the
rational lattice $L_*$ in $\Q^4\otimes\Q^r$ by
\begin{equation}\label{eq:joint-adel}
                 L_*\otimes\widehat\Z=\pi_*\mathcal K ,
\end{equation}
in the evident order of the factors. Existence and uniqueness
follow by reduction between two integer denominator bounds
and the Chinese remainder theorem. Under conjugation by
$\sigma$ the lattice $\mathcal K$ transforms by the direct
sum of $\rho_j(\sigma)\otimes I_{r_j}$. Projection removes
the transport on $D$, even for a nonsplit lattice $K$.

Fix a test $i$, an embedding into the completed algebraic
closure at $p_i$, and $\gamma\in\operatorname{SL}_4(\Z)$.
The period rows $\pi_{ij}$ of $A_j$ in the coordinates
of \eqref{eq:joint-tests} are primitive isotropic by
Lemma~\ref{lem:tate}, so are
$(\gamma^{-\mathsf T}\otimes I_{k_j})\pi_{0,j}$.
By symplectic completion and the joint image there is
\emph{one} element $\sigma$ over the cyclotomic field with
\[
            \pi_{ij}\rho_j(\sigma)
                     =(\gamma^{-\mathsf T}\otimes I_{k_j})\pi_{0,j}
                         \quad\text{for every }j
\]
at every Tate prime simultaneously. Use the conjugate
of $a$, and suppress $\sigma$ on all the data in the
rest of this paragraph. With $\pi$ the period quotient
of its source we have
\[
          \pi(K)=((\gamma^{-\mathsf T}\otimes I_r)L_*)
                                              \otimes\widehat\Z ,
\]
since the additional factor has zero periods at this
place even after conjugation. The first factor in the
orthogonal rational splitting of the periods of $J$
into those of $Z$ and of its polarization complement is
identified through the isogeny with this rational period
space. Its metric is
\[
        c_i B_i\otimes P_0,\qquad
        P_0=\bigoplus_j I_{k_j}\otimes P_j ,
\]
by \eqref{eq:pull}. Orthogonality follows by applying
the same formula to the addition isogeny.

Write $Y$ for the integral flow lattice of $J$ and $V$
for the real first summand. We have
\[
   \pi(K)\ \subseteq\ (Y\cap V)\otimes\widehat\Z
       \ \subseteq\ (\pi_V Y)\otimes\widehat\Z
                   = \pi(K^\sharp) .
\]
The first inclusion uses the integral last Tate quotient.
For equality apply it to the rational projection
$\nu^{-1}i_Z^\vee\lambda_J$ for $i_Z:Z\hookrightarrow J$,
whose image on the ambient integral Tate module is the
dual lattice by Lemma~\ref{lem:polar-tate}. The quotient
$\pi$ has isotropic dual rows for the pullback pairing:
on a given factor one isotropic system is repeated
with a positive multiplicity form, and there are no rows
on $D$. Thus Lemma~\ref{lem:polar-tate} bounds the outer
index by $p(Z,\nu)$, including its primary part at $p_i$.

Dualize the real splitting and its lattices. The integral
dual of a projected lattice is the intersection of the
dual with the summand, and the dual of the intersection
is the projection of the dual, by primitivity. With
$H=Y^*$ we get \eqref{eq:polar-sandwich} on the dual
first summand for
\[
                 L=(\gamma\otimes I_r)L_*^*
\]
and index at most $p(Z,\nu)$. Rescale all lengths by a
common scalar to remove $c_i$. The triple
$(r,L_*^*,P_0^{-1})$ was fixed before choosing $i,\gamma$.
Only the conjugating element and the ambient graph are
allowed to depend on those choices. Hence if
$p(Z,\nu)\le\exp(4\tau r)$ we contradict
Theorem~\ref{th:ambient}, proving \eqref{eq:total-weight}.
\end{proof}

\begin{rem}\label{rem:upper}
For a subvariety of any principally polarized $J$, if
$d=\dim J-\dim Z$ and $m$ is the largest elementary divisor
of the induced polarization then $p(Z,\nu)\le m^d$.
Indeed the kernel on the polarization complement is
isomorphic to that on $Z$. At every prime the quotient
of the self-dual lattice by the sum of the two summand
lattices projects isomorphically to each discriminant
group as in Lemma~\ref{lem:polar-tate}. Thus the common
kernel has order at most $m^{2d}$.
\end{rem}

\section{Boundary data in families of curves}\label{sec:boundary}

A prime divisor over a variety will mean a prime divisor on a
normal birational model. We only need neighbourhoods of generic
points of such divisors.

\begin{defn}\label{def:metric}
Let $\mathcal A$ be a principally polarized abelian scheme on
a smooth geometrically integral space $U/\Q$.
Say $B\in\operatorname{Sym}_s^+(\Q)$ is \emph{realized on a divisor}
with bound $N$ if the following data exist after a number field
extension. On a birational model there is a geometrically integral
divisor $E$ with a dense open in the smooth loci of both $E$ and
the model. After spreading out, outside finitely many primes,
the following holds for every trait over the ring of integers of
a finite extension of a corresponding local field, with centre in
this open and generic point in a fixed common dense open of $U$
and the model disjoint from $E$. After finite local extension
the fibre has split semistable reduction of toric rank $s$ and
its polarized period lattice has rational coordinates in which
it has the form
\[
        (Y,c B),\qquad N\Z^s\subset Y\subset N^{-1}\Z^s,\quad c>0 .
\]
The opens and excluded primes can depend on $B$.
An open set of metrics is realized if all its rational points
are realized with the same bound.
\end{defn}

The model may be taken projective by compactifying an affine
neighbourhood and normalizing. All uses of spreading out involve
only finitely many objects at a time. The field extension is
for the geometric description of a boundary component. The
family itself will be over $\Q$.

\begin{lem}\label{lem:divisor}
The following operations are valid in Definition~\ref{def:metric}.
\begin{enumerate}
\item One may verify the condition on a generically finite
dominant cover after extension of constants. One may also
lift a divisor through a dominant generically finite map to a
parameter space where it was constructed.
\item On a smooth chart with \'etale coordinates $t_1,\ldots,t_n$
vanishing at a rational point, prescribe positive rational
weights $h_i$, allowing weight zero on additional free
coordinates. One can use a divisor on which the orders of
the $t_i$ are proportional to the weights. On a dense open
of the divisor the same proportions hold for every trait of
the above kind, including in mixed characteristic. For positive
weights the order of any prescribed nonzero regular function
is given, with the same scaling, by the least weight of a
nonzero Taylor monomial.
\end{enumerate}
\end{lem}

\begin{proof}
In a finite extension of function fields both extension and
restriction of a divisorial valuation are divisorial. For
extension take the normalization. For restriction the residue
field still has transcendence degree $n-1$ since the residue
extension is finite. Lift a residue transcendence basis and
adjoin an element of least positive value in the smaller field.
These $n$ elements are algebraically independent by their
residues and values. Normalize a model of their rational
function field in the smaller field. The centre over the
coordinate divisor has height one by finiteness. Enlarge
constants as necessary to work with geometric components.

For descent to the smaller field normalize the lower model
in the larger field. A neighbourhood at the chosen divisor
agrees, after shrinking, with the original model upstairs
since the discrete valuation rings are the same. The finite
map is flat near the generic point of the lower divisor, by
torsion freeness over a discrete valuation ring. Remove the
image of the closed complement of the chosen good open in the
upper divisor. After spreading out, every geometric point of
the remaining open downstairs has a good preimage upstairs.
A trait through such a point lifts through a chosen geometric
preimage after finite extension. Indeed the base change is
finite flat, so the preimage is on a component dominating
the trait, and one can normalize that component. Arrange
the common generic open so all lifts lie in the required
generic open upstairs, by finiteness. This proves descent.
For ascent take an open of an upper divisor over the given
good open. The lengths are unchanged on extension with
$v(p)=1$. With integral uniformizer normalization they are
all multiplied by the same ramification index, which also
has no effect on the assertion.

For the second assertion scale to a primitive integral weight
column $w$ and complete it by columns $b_2,\ldots,b_n$ to a
unimodular matrix. Make the substitution
\[
          t_i=z^{w_i}\prod_{j=2}^n u_j^{(b_j)_i},
                  \qquad u_j\ne0 .
\]
This map is birational on the tori. Pull it back by the
\'etale chart. Along $z=0$ take a component above the
stratum of the positive-weight coordinates through the
given point. Such a component exists by smoothness and
the dominance of the map on the free coordinates. The
pullback is \'etale over the monomial chart and its
generic open is an open of the original chart. With positive
weights the lowest-weight terms stay distinct Laurent
monomials by unimodularity. One may compute modulo a
sufficiently high power of the maximal ideal, so only a
finite Taylor polynomial is needed. After dividing by the
indicated powers of $z$, remove the zeros and poles of the
remaining units. These identities persist after inverting
finitely many primes, proving the trait assertion.
\end{proof}

\subsection{Smoothing a signed curve}
We use pointed stable curves over a number field, enlarging
the field to split components, nodes and marked points. On
an \'etale scheme chart of the moduli stack there is one
independent smoothing coordinate $t_e$ per node, with local
equation $uv=t_e$ \'etale locally up to a unit. These functions
extend to \'etale coordinates on the smooth chart. This is
the normal crossings description of pointed stable curves
\cite[\S7.1]{ACP}. The map to the local smoothing spaces is
smooth by the local-to-global deformation sequence, since
the tangent sheaf with marked zeros on the curve has no
second cohomology and each node has one unobstructed local
parameter. We use the chart before taking invariants under
automorphisms.

A prescribed finite \'etale double cover of the central
curve extends on an \'etale neighbourhood. Indeed the curve
is proper over the henselization, so restriction gives an
equivalence on finite \'etale covers
\cite[Lemma 58.9.1]{Stacks}. The cover and its involution
descend to a neighbourhood by finite presentation. Its
anti-invariant summand gives a line bundle $\eta$ with
$\eta^2\simeq\mathcal O$, in multiplicative notation.
Geometric connectedness of the cover persists on shrinking
by semicontinuity of $h^0(\mathcal O)$ for the proper flat
family. We use two copies of each normalized component,
with a sign on each node specifying whether the two sheets
are interchanged there. These data give an \'etale cover
since each lift of a node has the same two branches as
the original. A negative product around one circuit gives
connectedness. The chart, the node equations and this
description on the central fibre can all be spread out
outside finitely many primes. For a trait reducing to that
fibre the lengths in its skeleton are $v(t_e)$.

\subsection{A four-dimensional period space}\label{sec:signed}
For tropical Prym lattices and the Abel--Prym map see
\cite{LenZ}. Here we compute directly on the covering graph.
The following graph will be used twice, with two different
completions at the ends. Start with the graph on vertices
$0,\ldots,5$ having the eight edges in order
\begin{equation}\label{eq:core}
                      02,\ 03,\ 12,\ 13,\ 04,\ 14,\ 25,\ 35 .
\end{equation}
Orient from smaller to larger label. Only $13$ is negative.
Attach edges $46$ and $57$ and use one of the following rules.
\begin{enumerate}
\item[(i)] At each of $6,7$ put two vertices upstairs as at the
other vertices, and add a negative loop downstairs at each of
$6,7$. All nonloop edges added to the core are positive.
\item[(ii)] At each of $6,7$ put a single vertex upstairs,
fixed by the involution. The two lifts of the attaching edge
both end there. There are no loops.
\end{enumerate}
The second rule describes the graph when a connected double
cover lies over each tail. We use lengths $h_i$ on the lifts
of the eight core edges. In (ii) use lengths $a,b$ on the
lifts of the two attachments. In (i) let $a$ and $b$ be the
attachment lengths plus one quarter of the respective loop
lengths. All lengths are positive.

\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(288,86)
\linethickness{.62pt}
\put(26,43){\line(1,0){47}}
\put(73,43){\line(1,1){32}}
\put(73,43){\line(1,-1){32}}
\put(105,75){\line(1,0){78}}
\qbezier(105,75)(144,43)(183,11)
\qbezier(105,11)(124.5,27)(140,40)
\qbezier(148,46)(164,59)(183,75)
{\color{inklink}\linethickness{1.6pt}
\put(105,11){\line(1,0){78}}}
\put(183,75){\line(1,-1){32}}
\put(183,11){\line(1,1){32}}
\put(215,43){\line(1,0){47}}
\def\knot#1#2#3{\put(#1,#2){{\color{white}\circle*{17}}}%
\put(#1,#2){\circle{17}}\put(#1,#2){\makebox(0,0){\small #3}}}
\knot{26}{43}{6}\knot{73}{43}{4}\knot{105}{75}{0}\knot{105}{11}{1}
\knot{183}{75}{2}\knot{183}{11}{3}\knot{215}{43}{5}\knot{262}{43}{7}
\put(144,68){\makebox(0,0){\small$x$}}
\put(122,51){\makebox(0,0){\small$y$}}
\put(165,51){\makebox(0,0){\small$z$}}
\put(144,19){\makebox(0,0){\small$w$}}
\put(144,4){\makebox(0,0){\small$\boldsymbol{-}$}}
\end{picture}
\endgroup
\caption{The signed core with its two attachments. The crossing
is not a vertex. The heavy edge changes sheets. In case (i)
one further negative loop is understood at each end.}
\label{fig:core}
\end{figure}

Put
\begin{align*}
 (\ell_1,\ldots,\ell_8)&=(x,y,z,w,-x-y,-z-w,x+z,y-w),\\
 (\ell_9,\ell_{10})&=(-x-y-z-w,x+y+z-w),\\
 B(h,a,b)&=\sum_{i=1}^8h_i\ell_i^2+a\ell_9^2+b\ell_{10}^2 .
\end{align*}

\begin{lem}\label{lem:signed}
The parameter map to $B(h,a,b)$ is an invertible rational
linear map onto the space of quaternary quadratic forms,
taking strictly positive parameters to positive forms. The
anti-invariant integral cycles upstairs have form $2B(h,a,b)$
on the lattice
\[
 L^-=
 \begin{cases}
 \{(x,y,z,w)\in\Z^4:x+y+z+w\equiv0\pmod2\}&\text{in (i)},\\
 \Z^4&\text{in (ii)} .
 \end{cases}
\]
For the Prym with the restricted Jacobian polarization the
period lattice in these coordinates lies between $2L^-$ and
$L^-$. Halving this polarization when it is twice a principal
polarization, or passing to a principally polarized quotient
by a subgroup killed by two whose polarization pulls back to
the restricted one, gives a metric proportional to $B(h,a,b)$
with bound $N=4$.
\end{lem}

\begin{proof}
Assign $x,y,z,w$ to the lifts starting on the positive
sheet of the first four edges. The other lifts have opposite
currents. Conservation on the positive sheets of $0,1,2,3$
forces $\ell_5,\ldots,\ell_8$, with the minus sign at the
head of $13$. At $4,5$ it forces $\ell_9,\ell_{10}$. Equations
on negative sheets are redundant. In (ii) the two incoming
currents at either fixed vertex cancel. In (i) the signed
loop contributes twice its current to outgoing divergence,
so its current is half the corresponding incoming one.
Integrality gives just the displayed parity condition.
Both lifts of every edge contribute, proving the form formula.
After the four squares, the next four forms recover
$xy,zw,xz,yw$. The last two recover $xw+yz$ and $-xw+yz$
up to already known terms and a nonzero factor. This proves
invertibility, and the first four terms imply positivity.

Let $J$ be the covering Jacobian with involution $\iota$ and
$P_0=(1-\iota)J$. Use the integral period functor of
Section~\ref{sec:transfer}. The inclusion $j:P_0\to J$
and $p:J\to P_0$ induced by $1-\iota$ satisfy
$pj=[2]$, $jp=1-\iota$. Thus $j_Y$ embeds the period
lattice in the anti-invariant one and the image contains
twice that lattice. The graph identification is equivariant
for the involution by naturality of the Abel--Jacobi map
up to translation. The metric pulls back under $j$.
Halving changes only a scalar. For a quotient by a subgroup
killed by two, $[2]$ factors through the quotient. Its period
lattice therefore lies between the Prym lattice and half
of it under rational identification. These inclusions give
the asserted uniform bound.
\end{proof}

\subsection{The integral difference lattice}
\label{sec:g-difference}
For comparison, the index for tropical double covers occurs in
R\"ohrle and Zakharov, \emph{The tropical $n$-gonal construction},
Algebraic Combinatorics \textbf{8} (2025), 319--378,
\href{https://doi.org/10.5802/alco.410}{doi:10.5802/alco.410}.
See Proposition~4.18 of
\href{https://arxiv.org/abs/2210.02267}{arXiv:2210.02267}.
Here is a direct chain argument that records the obstruction
on each component of the fixed subgraph.

\begin{lem}\label{lem:g-difference}
Let $\Gamma$ be a finite connected graph with an involution
$\sigma$ acting without edge inversions. Suppose its fixed
subgraph $F$ is nonempty. There is an exact sequence
\[
 0\longrightarrow (1-\sigma)H_1(\Gamma,\Z)
 \longrightarrow H_1(\Gamma,\Z)^-
 \xrightarrow{\ \delta\ }\widetilde H_0(F,\F_2)
 \longrightarrow 0 .
\]
Given an anti-invariant cycle $z=(1-\sigma)c$ for an integral
chain $c$, the coordinate of $\delta z$ at a component of
$F$ is the sum over its vertices of the coefficients of
$\partial c$, reduced modulo two.
\end{lem}

\begin{proof}
Orient edges equivariantly. An anti-invariant cycle is zero
on all fixed edges and has opposite coefficients in every
exchanged pair, so the required chain $c$ exists. Its boundary
is invariant. The sum of the fixed-component coordinates
is even, since the full boundary sums to zero and nonfixed
vertices contribute in equal pairs. An invariant chain is
a sum of fixed edges and orbit sums of exchanged edges.
The former contribute zero to each component sum and the
latter contribute even integers. This proves well-definedness,
and differences of cycles have zero obstruction.

If the obstruction vanishes, fix a vertex $v$ in $F$.
At a nonfixed pair of vertices add a multiple of the sum
of a path to $v$ and its conjugate to cancel their common
boundary coefficient. This changes no other nonfixed
vertex. Repeat until the boundary is supported on $F$.
For each component of $F$ away from $v$ its remaining
sum is even. Transfer this sum to $v$ by a multiple of
a path and its conjugate, now starting at a fixed vertex
of that component. Each component now has sum zero.
Use a spanning tree within each component to cancel the
boundary integrally. All additions were invariant, so
the corrected chain is a cycle with difference $z$.
Finally a path between fixed vertices of two distinct
components has difference an anti-invariant cycle, whose
obstruction is the sum of the two component vectors.
These sums span reduced homology.
\end{proof}

In particular an invariant edge joining two fixed vertices
can remove a parity condition although its own anti-invariant
current is always zero. This is the distinction between two
isolated fixed ends and a connected fixed subgraph.

\section{A rational family with full symplectic monodromy}
\label{sec:tr-fam}

For an integer $g\ge4$ we use a simply branched triple
cover $h:C\to T=\mathbf P^1$ of genus $g$ together with
a double cover $f:\widetilde C\to C$ branched at two
points $p,q$ in distinct unramified fibres of $h$.
The target is coordinatized with $h(p)=0$, $h(q)=\infty$.
We call these the marked triple-cover data. Over the
complex numbers we may keep the class of the double cover
instead of a choice of its equation. Its deck involution
will account for a possible common sign on homology.

\begin{prop}\label{pr:tr-full}
There is a nonempty open $U_g$ in affine space of
dimension $2g+16$ over $\Q$ carrying such data and a
principally polarized Prym of dimension $g$. The geometric
adelic image on the Prym is $\Sp_{2g}(\widehat\Z)$, and
the arithmetic image is $\GSp_{2g}(\widehat\Z)$. Over
$\C$ the family dominates the space of marked triple-cover
data with geometrically irreducible generic fibre, for
the fixed coordinatized target and the isomorphism class
of the double cover.
\end{prop}

\subsection{The parameter spaces of covers}
The trigonal construction with two branch points was studied
by Lange and Ortega \cite[Theorem~1.1 and Proposition~5.2]{trLO}.
We describe the part needed here directly, using the
degree-four cover with its map to the target. We do not
need a statement about a map obtained by forgetting that
map or about the isomorphism of the two Pryms.

We recall the Hurwitz-space convention we use. For a fixed
target, covers of a fixed branching type at distinct values
are locally parametrized by the branch values, with the
branch cycles in a fibre giving a finite set up to relabelling.
Indeed, off the branch sections one has a finite covering,
and the local fillings at ramification points are given by
$z\mapsto z^e$ in disc coordinates. This gives the usual
smooth Hurwitz charts, before quotient by any automorphisms.
Equivalently one may use the smooth-target locus in the
admissible-cover charts of \cite[\S4.2.2]{trCMR}.
All simply branched triple covers here have group
$\mathfrak S_3$ and hence trivial automorphism group over
the target. We regard the double-cover classes as the
square roots of $\mathcal O_C(p+q)$ in $\operatorname{Pic}^1(C)$.
This removes the deck automorphism from the parameter space.

The simply branched triple-cover space is connected. To
recall the elementary braid argument, the transpositions in
a branch tuple have product one and generate $\mathfrak S_3$.
A braid replaces a consecutive pair $(A,B)$ by $(B,BAB)$.
Among any three consecutive letters we can make a repeated
pair. If they are distinct move the first two, and for
$(A,B,A)$ move the last two. Move a repeated pair to the
end and continue, including the final two letters of product
one. A pair $(A,A)$ can be moved past a single $B$ with
the pair conjugated by $B$, or, by the inverse slides, with
the pair unchanged. Thus adjacent pairs can be permuted,
and one pair can be conjugated by the other while keeping
the other fixed. Retain two different pairs. Using them,
all further pairs can be made equal to the first, since
two distinct transpositions generate $\mathfrak S_3$.
Simultaneous relabelling now gives one orbit.

Allow $p,q$ first to move in the indicated open of $C^2$.
For fixed $h$ the square-root choices form a connected
cover of this open. Moving $p$ with $q$ fixed around loops
avoiding finitely many points induces all of
$H_1(C,\Z/2)$ on the square-root torsor by the Abel map.
In particular the enlarged parameter space is connected,
and projects onto the fundamental group of the triple-cover
space. For the latter assertion, a loop of covers admits
local lifts by moving the points and the root in smooth
charts, and the lifts can be joined in the connected
fibres. Equivalently use smoothness and connected geometric
fibres for the assertion on finite monodromy. Normalizing the
two ordered images to $0,\infty$ retains connectedness.
Indeed the space before normalization is the associated
bundle for the transitive $\operatorname{PGL}_2$-action on
ordered distinct target points with connected stabilizer.
Moreover a path of normalizing coordinates along a loop can
be closed using this stabilizer. This gives the same
monodromy on the cohomology of the source, projectively
when a choice of double-cover equation is involved.
The resulting space $\mathcal H$ of marked data is smooth,
irreducible, and has dimension $2g+4$.

\begin{lem}\label{le:tr-four}
Over $\C$, $\mathcal H$ identifies with the Hurwitz space
of primitive connected degree-four covers $X\to T$ with profile
$(2,2)$ at $0,\infty$ and simple branching at $2g+4$
other distinct values. Such a cover has genus $g+1$.
\end{lem}
\begin{proof}
Work first over the complement of all the branch values.
A fibre of the tower over a point consists of three pairs.
The group of signed permutations of these pairs is
\[
             (\Z/2)^3\rtimes\mathfrak S_3
                      \simeq \mathfrak S_4\times\{\pm1\}.
\]
The permutation action on the four choices of one member
of each pair, modulo simultaneous reversal, gives the first
factor. Its kernel is the central simultaneous reversal.
The second character is the product of the three signs,
which is nontrivial on that kernel. The ordinary three-sheet
quotient corresponds to the three partitions of the four
letters into pairs. At a simple branch of $h$ the inertia
interchanges two pairs with the same sign and fixes the
two members of the remaining pair, so its four-letter
action is a transposition. At $0,\infty$ precisely one
pair flips, giving a double transposition. The second
character gives the fixed quadratic cover with equation
$z^2=t$ on $T$, since it ramifies just at $0,\infty$.
The four-letter image is all $\mathfrak S_4$ since it
surjects onto the three-letter quotient and contains a
nonidentity element of the normal Klein four, hence all
three such elements by conjugation.

Conversely, a primitive four-letter cover has no invariant
partition, so the three-letter image is transitive. This
image is generated by transpositions and is therefore full.
The preceding normal subgroup argument applies.
Take its three partitions, and
over each take the two parts of the partition. The sign
product for this six-letter action is trivial, as can be
checked on transpositions of the four letters. Twist all
three pairs by the fixed cover $z^2=t$. A simple inertia
is then unramified in the upper double cover and at each
of $0,\infty$ the double transposition, which exchanged
the parts in two of the three partitions, now flips just
one pair. The upper cover is connected because the base
triple cover is connected and there is branching upstairs.
These inverse constructions on finite covers of the open
target commute with relabelling and with motion of the
branch points. Filling in its punctures gives the asserted
identification on the primitive locus. Riemann--Hurwitz
gives the genus.
\end{proof}

\subsection{Two relative conics with imposed fibres}
Put $d=g+4$ and take split bundles on $T$
\[
 E=\bigoplus_{i=1}^3\mathcal O(e_i),\qquad
 F=\bigoplus_{k=1}^2\mathcal O(f_k)
\]
both of degree $d$, with summand degrees nondecreasing
and differing by at most one in each bundle. On the
projective bundle $\pi:\mathbf P(E)\to T$ use the
convention $\pi_*\mathcal O(1)=E$. A map
$F\to\operatorname{Sym}^2 E$ gives an ordered pair of
relative conics. The coefficient of $x_i x_j$ in conic
$k$ has degree $e_i+e_j-f_k$. All are nonnegative for
$d\ge8$. The space of pairs has dimension $2d+12$.

\begin{lem}\label{le:tr-conics}
There is a rational parameter space over $\Q$ of dimension
$2d+8$ of such pairs defining primitive covers as in
Lemma~\ref{le:tr-four}. It maps dominantly with
geometrically irreducible generic fibre to their
fixed-target Hurwitz space.
\end{lem}
\begin{proof}
In a distinguished fibre we ask for two conics $R,S$ with
$R$ smooth and
\begin{equation}\label{eq:tr-line}
                    S=aR+bL^2,\qquad b\ne0 ,
\end{equation}
where the line $L$ is transverse to $R$ and normalized by
making the coefficient of $x_1$ equal to one. This gives
two points of length two in the intersection. Conversely,
if the intersection on a smooth $R$ consists of two
double points, the line joining them has square with the
same divisor on $R$ as $S$, proving the representation on
this chart. The parameters in \eqref{eq:tr-line} are
unique since a pencil containing a smooth conic cannot
contain two distinct double lines. They can be recovered
rationally on this open, for example by the unique common
root of the two-rowed minors of $S-aR$ and the normalized
first row. Thus the condition costs two dimensions per
fibre when all entries of $S$ have positive degree.

Use as $S$ the conic of highest coefficient degrees
when $d=9,11$, and that of lowest coefficient degrees
otherwise, with either choice in a tie. Then $R$ is the
other one. For $d\ne8$ let $R$ be free and general. The
entries of $S$ have degree at least one, hence can match
\eqref{eq:tr-line} independently at both ends by linear
interpolation. For $d=8$ the only constant coefficients
are those of $x_1^2$ in $R,S$. Keep them both free with
$R_{11}\ne0$ and solve
$S_{11}=aR_{11}+b$ for $a$ at each end. The other
coefficients interpolate just as before. In either case
this gives a rational irreducible parameter space of
dimension $2d+8$. All endpoint open conditions are
nonempty, taking $R$ smooth at both ends with $R_{11}\ne0$
and taking general lines.

We verify that a general pair in this space gives the
required cover, including the small degrees in which
several coefficients are linked. The entries of $S$ of
degree at most one are as follows, using $ij$ for
$x_i x_j$.
\[
\begin{array}{c|c|c}
 d &\text{degree zero}&\text{degree one}\\ \hline
 8&11&12,13\\
 10,13&\text{none}&11,12,22\\
 11,14,17&\text{none}&11\\
 \text{other}&\text{none}&\text{none}
\end{array}
\]
On a nonempty open, the coefficients of degree one at
each end vary submersively for fixed $R$ and fixed
constant entries. For $d=8$ vary the last two coefficients
of $L$. For a lone entry $11$ vary $b$. For $10,13$
the binary quadratic on $x_3=0$ is the sum of a multiple
of $R$ and a nonzero binary square up to scale. Its
differential spans all binary quadratics whenever the
restriction of $R$ is not divisible by the restricted
line. Indeed variations of the square span all multiples
of that line. These are open conditions at the two ends,
imposed once. Each higher degree coefficient can be varied
arbitrarily at any third point while fixing its endpoint
values. Therefore evaluation of the two conics at any
$t\ne0,\infty$ is a submersion on this open. In this
argument all coefficients of $R$ are free, and in degree
eight the common value $S_{11}$ is free as well.

In the affine space of ordinary pairs of conics, outside
codimension at least two the intersection is reduced or
has just one double point and two simple points. Indeed the
locus on which both conics are singular has codimension
two. On a smooth conic, restriction of the other is the
full system of binary quartics. Its zero section, the
triple-root locus and the locus of two double roots
all have codimension at least two, and the discriminant
is smooth at a single ordinary double root. By the
submersion just established and the one-dimensionality
of the varying base, a general pair avoids the higher
codimension loci away from the two ends. It meets the
smooth discriminant transversely there, by generic
smoothness applied to its inverse image in parameter
space times the punctured target. At a simple tangency
the critical value on the smooth conic is a local
discriminant parameter. Its nonzero derivative makes the
total intersection smooth, with simple ramification.

At an end, vary the first derivative of an entry of $S$
of degree at least two while fixing both endpoint values.
This changes the critical value derivative at any double
point where its monomial does not vanish. Such an entry
exists at each of the two points for general endpoint
data. In the case $d=8$ these points avoid $(1:0:0)$,
and for $d=10,13$ they avoid $x_3=0$. The same check is
immediate for the other rows of the table. The finitely
many nonvanishing derivative conditions therefore hold
on a dense open. Thus $X=(R=S=0)$ is smooth and finite
flat of degree four over $T$.

Write $k:X\to T$ for the projection. Its Koszul resolution
on $\mathbf P(E)$ has terms
\[
 \mathcal O(-4)\otimes\pi^*\det F,\qquad
 \mathcal O(-2)\otimes\pi^*F,\qquad \mathcal O .
\]
By relative duality and $\det E\simeq\det F$ it gives
$k_*\mathcal O_X/\mathcal O_T\simeq E^\vee$.
In particular $H^0(X,\mathcal O_X)$ consists of the
constants and $X$ has genus $d-3=g+1$. It is primitive.
Otherwise it factors through a double cover of $T$.
A simple inertia cannot permute its two blocks, so this
intermediate cover could branch only at $0,\infty$.
It would then contribute $\mathcal O(-1)$ to
$k_*\mathcal O_X/\mathcal O_T$ by pullback, impossible
since every $e_i\ge2$.
There are exactly $2g+4$ simple branch values.

It remains to check the generic fibre. By adjunction
$\omega_{X/T}\simeq\mathcal O_X(1)$. The image of
$E\to k_*\omega_{X/T}$ is the kernel of evaluation on
the unit of $k_*\mathcal O_X$ under relative duality.
Indeed the composite to $\mathcal O_T$ vanishes by
positivity, the fibres span the plane generically by
the complete intersection, and the two rank-three
bundles have equal degree. Hence the relative embedding
is determined by the cover up to a bundle automorphism
of $E$. The bundle of quadratic relations is $F$, again
by the Koszul resolution. Thus two pairs defining the
same cover over an algebraically closed field are in
one orbit of $\operatorname{Aut}(E)\times\operatorname{Aut}(F)$.
The parameter restrictions only take an open of this orbit,
by the converse to \eqref{eq:tr-line} and the open
conditions above. Both automorphism groups are connected
opens of vector spaces, of dimensions nine and four by
balance. The scalars $(cI,c^2I)$ stabilize the equations,
so the fibres have dimension at most twelve and are
geometrically irreducible. The image has dimension at least
$2d+8-12=2g+4$. Lemma~\ref{le:tr-four} and irreducibility
prove dominance.
\end{proof}

All the constructions from the relative conics to the tower
can be performed over $\Q$. At the generic point, take the
partitions and their parts as finite \'etale schemes on
the unbranched open of the target, twist the parts by
$z^2=t$, and normalize the target in the resulting covers.
Geometric connectedness and the required branching follow
from the preceding argument. Spreading out gives the
tower on a rational open, including the unique branch
marks over $0,\infty$. A choice of quadratic twist does
not affect the projective monodromy.

\subsection{Homology of the tower}
Let $P=(1-\iota)J(\widetilde C)$ for the involution of
$f$. At a complex base point take a disc in $C$ containing
$p,q$ and choose the double cover trivial on its complement.
This choice exists by gluing the double cover of a disc
branched twice to two copies of the complement. Consequently
$\widetilde C$ is obtained by joining two once-bordered
genus-$g$ surfaces by an annulus. Integral first homology
is the sum of the homologies of the two surfaces. The
Prym lattice is the anti-diagonal since it is saturated
with that rational span. Its induced alternating form is
twice a unimodular one. The same assertion holds everywhere
by connectedness. Hence half the restricted Jacobian
polarization is a principal polarization. It descends
over the parameter field by uniqueness. More explicitly,
the restriction kills $P[2]$ as checked on complex
homology, so factors uniquely through $[2]$, and the
resulting homomorphism is a polarization by positivity.

In these coordinates the image of pullback from $J(C)[2]$
is the diagonal on two-torsion, equal to the two-torsion
of the anti-diagonal. The half pairing is the original
pairing in either factor. This gives an equivariant
symplectic identification
\begin{equation}\label{eq:tr-modtwo}
                        P[2]\simeq J(C)[2]
\end{equation}
throughout the family, since pullback is functorial.

\begin{lem}\label{le:tr-modtwo}
The action on \eqref{eq:tr-modtwo} over the space of
marked triple-cover data is $\Sp_{2g}(\F_2)$.
\end{lem}
\begin{proof}
By the connected-fibre argument it suffices to use simply
branched triple covers. For background on trigonal
monodromy see \cite{trBL}. We include a mod-two proof.
Use a disc containing $2g+2$ branch values all with
transposition $(12)$, and the two outside with
transposition $(23)$. The surface over the inner disc on
sheets one and two has two boundary circles and genus $g$.
Its complement caps these circles by discs. Indeed the
outer disc contributes a disc on sheet one and an annulus
on sheets two and three, with the latter capped on sheet
three by the remaining inner disc.

Order the inner values along a line. The inverse images
on sheets one and two of the $2g+1$ consecutive arcs have
mod-two pairings one between consecutive arcs and zero
otherwise. This chain matrix has rank $2g$, as follows
from the recurrence for its kernel. These classes
therefore span homology and are identified isometrically
with the adjacent pairs in the space of even subsets of
$2g+2$ letters modulo the full set, with pairing the parity
of intersection. Half twists of consecutive values have
equal branch cycles and lift to loops of covers. They
act by transvections along these classes, as one sees
by joining the two branch points in the local double
cover and applying the ordinary nodal twist. Thus all
permutations of the inner letters act.

There is also a transvection in a four-letter direction.
Join the two outside values by an arc making a detour on
sheet two around four consecutive inner values. More
precisely take a reference arc in the outside disc, then
push its middle into the inner disc so that together the
arcs bound a disc containing precisely those four inner
points. The detour in the inner disc transports the labels
trivially because $(12)^4=1$. Therefore the transported
outside branch cycles agree and the half twist again lifts.
The vanishing circle consists of the lifts of the new arc
on sheets two and three. The third sheet in the inner
disc is a disc. Modulo the two capping discs the class is
the lift on one sheet of a contour surrounding the four
points. For clarity, its pairing with a consecutive
arc-lift counts one if the arc crosses the contour once
and zero for the other arcs. These pairings identify
the class with the four-letter subset. Permuting gives
all four-letter directions. Adding a four-letter subset
overlapping a given even subset in one letter increases
its size by two. Such a sum of directions with pairing
one is again a transvection direction by conjugation.
Using permutations and complements gives every nonzero
direction, and symplectic transvections generate the group.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:tr-full}]
First consider projective integral monodromy over
$\mathcal H$, with only the simultaneous sign factored
out. Fix the triple cover and the double cover trivial off
the disc as above. For each primitive homology class $v$
of $C$ choose a simple arc from $p$ to $q$ whose portion
outside the disc represents $v$ after closing in the disc.
Indeed this is immediate for one standard handle and follows
for all primitive vectors by changes of symplectic basis
realized by homeomorphisms supported on the bordered
surface. Perturb the arc to miss the finitely many forbidden
points. Take a full twist of the two ordered marks along
the arc. This is a loop of the square-root data, since
the two tracks are null-homologous in the surface.
Equivalently one point may circle the other by going out
and returning near the arc. A representative can avoid
critical fibres and the locus of equal target images by
a small homotopy in the configuration space. We are
computing the action of the double-cover family, which
extends over those additional forbidden loci as long as
the two marks remain distinct. Target coordinates can be
normalized along the loop as above.

The lift of the joining arc is the vanishing circle.
On the two copies of the bordered surface its homology
class is $(v,-v)$. A half twist acts on the covering
surface by a single Dehn twist in that circle, up to the
deck transformation. This follows by the local model
$y^2=x^2-t$. A full twist gives its square. Restriction
to the anti-diagonal doubles the transvection parameter
again because the restricted pairing is twice the Prym
pairing. Thus projective monodromy contains the class
of $T_v(4)$ for every primitive $v$, where
$T_v(a)x=x+a\langle v,x\rangle v$.

For a dominant map of normal irreducible varieties with
geometrically irreducible generic fibre, any connected
finite \'etale cover of the target stays connected on
pullback. Indeed its generic field stays a field after
base change by the corresponding regular extension.
Apply this on the open charts of Lemma~\ref{le:tr-conics}
to the finite projective torsion actions. Local equations
of the double cover differ by at most a deck action after
identification of the fibres. This proves that the actual
geometric adelic image $G$ over $U_g$ contains the indicated
elements up to common sign, and its reduction modulo two is
full. For the assertion on signs one can also take nested
preimages at factorial levels and use compactness.

Powers and closure now give the full odd factors,
independently. Indeed squaring removes the sign, and the
adelic parameters in $8\widehat\Z$ can be supported at a
single odd prime. The transvections in primitive integral
directions suffice, by reduction and successive lifting.
For this last assertion the matrices $vv^{\mathsf t}$
span the symmetric matrices modulo any prime by using
coordinate vectors and their pair sums. At positive
congruence depth, dividing by the prime power and removing
the symplectic matrix gives a symmetric matrix modulo
the prime. Correcting this matrix by transvection powers
at each successive depth proves generation, since ordinary
transvections generate over the residue field.

At two we use the lifting theorem
\cite[Theorem~1]{penLift}, valid in particular for
$g\ge4$. A closed subgroup of $\Sp_{2g}(\Z_2)$ with
full reduction is the full group. It applies to the
projection of $G$ by Lemma~\ref{le:tr-modtwo}. Since
all odd factors are already present independently,
$G=\Sp_{2g}(\widehat\Z)$. The group over $\Q$ is the
full group of symplectic similitudes by surjectivity
of the cyclotomic character. This proves the proposition.
\end{proof}

\section{A rank-four test in the full-image family}
\label{sec:tr-tail}
We now verify the local assertion independently of any
higher-rank construction. We use the graph and the form
$B(h,a,b)$ in Lemma~\ref{lem:signed}, case (ii).
A useful feature of a cover branched at just two points
is that one of its connected ends may be carried by a
rational component with two marks.

\begin{prop}\label{pr:tr-metric}
For every $g\ge4$ the family in
Proposition~\ref{pr:tr-full} realizes a nonempty open
of positive quaternary forms on divisors. One may take
$N=2$. In the coordinates of Lemma~\ref{lem:signed} the
lattice is precisely
\[
               L=\{(x,y,z,w)\in\Z^4:x+y+z+w\equiv0
                                                 \pmod2\}
\]
with form a positive multiple of $B(h,a,b)$. All the
rational metrics in the open can thus be referred to one
integral basis, for instance the columns of
$(e_1-e_4,e_2-e_4,e_3-e_4,2e_4)$. For each fixed finite list and every
sufficiently large prime splitting completely in a
suitable finite number field one can impose any one
of these tests on a nonempty $p$-adic open of parameters.
\end{prop}

\subsection{Precision in a two-stage degeneration}
We state the valuation detail that will allow us to
move the pointed core before smoothing its two attachments.
The distinction between an open at the generic point of the
core family and an open extending to its deepest boundary
is important here.

\begin{lem}\label{le:tr-precision}
Work over an algebraically closed field $k$ of
characteristic zero. Suppose a chart $Z$ has functions
$t_1,\ldots,t_r,z_1,\ldots,z_e,u,v$. Write $t,z$ for
the first two lists. It contains an integral boundary
locus $B_0$ with $u=v=0$, smooth and \'etale over
$\mathbf A^{r+e}_{t,z}$ near the generic point of a
component $C_0$ cut out on $B_0$ by $t=0$.
We take $B_0$ to be the closure of its indicated open.
Suppose an integral variety $Y$ maps to $Z$ near the
generic point of a subvariety $Y_0$ generically finite
and dominant over $B_0$, and the composite
\[
                  Y\longrightarrow\mathbf A^{r+e+2}_{t,z,u,v}
\]
is \'etale at the generic point of $Y_0$.
For some $M$ and every rational
\[
                       1<h_i<2,\qquad a,b>M,
\]
there exists a divisorial valuation of $k(Y)$, centred
on $Z$ at the generic point of $C_0$, with
$\operatorname{ord}(t_i),\operatorname{ord}(u),\operatorname{ord}(v)$
proportional to $h_i,a,b$ respectively.
\end{lem}
\begin{proof}
Use the monomial valuation on $k(z)(t)$ with values
$h_i$. Lift it to $k(B_0)$ with centre the indicated
generic point, using the \'etale chart there, and then to
$k(Y_0)$. The first lift exists also by Hensel lifting
over a complete extension with the required residue
field. In fact the open of $t=0$ in the chart maps
\'etale to an open of the $z$-space. For any fixed
finite list of nonzero elements algebraic over $k(z)(t)$,
the absolute values of their valuations on all these
extensions are bounded uniformly in $h$. To see this,
write polynomial equations with nonzero constant and
leading coefficients. Each nonzero coefficient has
bounded valuation, since the monomial orders of fixed
polynomials in $t$ are bounded. At least two terms in
each equation must attain the least value.

Give $u,v$ the additional monomial values $a,b$ on the
rational function field $k(z)(t,u,v)$. Use an algebraic
closure of its completion with the indicated lift on
$k(Y_0)$, possible by extension of the chosen embedding
over the completion of $k(z)(t)$. Work in a standard
\'etale presentation near the generic point of $Y_0$
with primitive variable $w$ and equation
$F(t,z,u,v,w)=0$, clearing denominators nonzero there.
At $u=v=0$ the chosen branch has a simple root $w_0$
in $k(Y_0)$. Take an affine neighbourhood in $Z$ of
the generic point of $C_0$ and express its finitely
many generators on this presentation by rational
functions with denominators nonzero at the generic
point of $Y_0$.

For precision, the nonzero coefficients of
$F(t,z,u,v,w_0+X)$ considered in $u,v,X$, and those
of the analogous numerators and denominators of the
generators, belong to one fixed finite list over
$k(z)(t)$. The preceding bound gives an absolute bound
$C$ on their valuations. The constant term in $X$ of
$F$ therefore has valuation at least $\min(a,b)-C$.
Its linear coefficient has valuation at most $C$ once
$\min(a,b)>2C$. Multiplication by a scalar of bounded
valuation makes the polynomial integral in $X$. Hensel's
lemma now gives a root with
\[
                 \operatorname{ord}(w-w_0)\ge\min(a,b)-O(C+1).
\]
For $\min(a,b)$ sufficiently large, the evaluations of
the generators differ from their old values by quantities
of positive valuation, also when an old numerator vanishes.
The denominators remain nonzero and their valuations
unchanged. We can include the finitely many denominators
defining the standard \'etale open in this calculation.
The root gives an embedding of $k(Y)$ since the base
variables are algebraically independent and the chart is
integral and generically finite over them. This proves
the centre assertion. The original monomial valuation is
divisorial, by clearing the rational weights and completing
a primitive integer vector to a basis. The extension to
a finite field extension is again divisorial.
\end{proof}

\subsection{The pointed curves and their maps}
Work first over $\overline\Q$. Start with a smooth
genus-three curve $C_*$ with two general marks $P,Q$
and a nontrivial unramified double cover determined by
$\eta_*$. At $P$ attach a rational curve $V$ carrying
two ordered smooth marks $p,q$. At $Q$ attach a smooth
hyperelliptic curve $H$ of genus $h=g-3$, marked at
a branch point of its degree-two map. For $h=1$ use an
elliptic curve with the maps from twice its mark.
The double cover on $V$ is branched at $p,q$. On $H$
choose a connected unramified double cover. These
three covers glue at the attachments, \'etale over both
nodes. They are described by a square root of
$\mathcal O(p+q)$ with its squaring isomorphism.

We use a chart $Z$ of stable two-pointed genus-$g$
curves with this square root, near the curve where $C_*$
is replaced by the six lines of \eqref{eq:core}, $P,Q$
on components $4,5$, and $\eta_*$ by the given signed
cover on that core. The root presents no deformation
condition on the underlying chart. Indeed an invertible
sheaf on a nodal curve extends through square-zero
thickenings since its obstruction lies in degree two.
The remaining difference of its square from the required
bundle can be corrected uniquely on the infinitesimal
Picard group since multiplication by two there is an
isomorphism. The same operation on units lifts the
squaring isomorphism, with no infinitesimal stabilizer.
Thus the stack of such roots is \'etale in deformation
coordinates, with possible automorphisms of order two.
This uses the usual algebraic Picard stack of line bundles
on a proper flat family of curves, locally of finite
presentation. In particular one can take an \'etale
scheme chart carrying the actual root. For the chosen root $\mathcal L$
the cover is $\operatorname{Spec}_C(\mathcal O_C\oplus\mathcal L^{-1})$
with multiplication on the second summand given by
$\mathcal L^{-2}\simeq\mathcal O_C(-p-q)\hookrightarrow\mathcal O_C$.
Here and below independent smoothing coordinates are
taken before passage to any coarse quotient.

In $Z$ let $u,v$ be parameters smoothing the attachments
at $P,Q$ and $t_1,\ldots,t_8$ the core nodes. On the
stratum with the two attachments retained, restrict
the last pointed component to the hyperelliptic locus
with marked branch point. These pointed components vary
in dimension $2h-1$, including dimension one when
$h=1$. Indeed the $2h+2$ branch values on a line
determine the curve with its marked branch point up to
finitely many label choices and coordinate changes.
At a general such curve the locus is smooth in the
chart, using its reduced structure in characteristic zero.
Take one component of this stratum through the indicated
signed core as $B_0$, with the core itself free to smooth.
It has dimension $8+2h-1$. The locus $C_0$ where the
core retains all eight nodes is cut out on $B_0$ by
$t=0$, since every core component has three special
points. Choose $2h-1$ additional regular functions $z$
giving coordinates on $C_0$ at its generic point.
The restriction of $(t,z)$ to $B_0$ is \'etale there
by the product description of the nodal stratum.

We exhibit $Y,Y_0$ as in Lemma~\ref{le:tr-precision}.
At a general point of $B_0$ the smooth core is a plane
quartic. Its tangent at $Q$ cuts it in $2Q+R+R'$
with distinct residual points. Projection from $R$
gives a base-point-free triple cover $h_*$ with simple
ramification at $Q$, unramified fibre at $P$, and all
branch values simple. To check generality, on any smooth
plane quartic the flexes and bitangents are finite in
characteristic zero. This follows also from generic
tangency of order two at a unique point on the dual
curve by biduality. For a general tangent the residual
points move, since the tangents through each fixed
point form a finite set. Avoid the finitely many residual
points on flex lines and use a general $P$. A branch
of order three in the projection would require such a
flex line, including a hyperflex in case the ramification
point were $R$ itself.

Use a target consisting of the core target and two rational
tails attached at the images of $P,Q$. Above the first
tail place three copies mapping by degree one, one of them
$V$ with the two ordered marks. Above the second place
$H$ mapping by degree two and another degree-one copy.
Glue along the three points over $h_*(P)$ and along the
fibre of type $(2,1)$ over $h_*(Q)$, respectively.
Mark all simple branch values and the images of $p,q$ on
the target. This is an admissible degree-three cover.
There are nine simple branch values left on the core
target and $2h+1$ on the last tail, a total of $2g+4$.
After retaining just the two marks on the source and
stabilizing, the three unmarked degree-one leaves disappear.
The curve and the two specified attachments are precisely
the ones used above.

To apply \cite[\S4.2.2]{trCMR} with trivial automorphisms,
label the target marks and all the points in their fibres.
Also mark an auxiliary unramified value on the last tail
and label its three inverse images individually. The
marked target is rigid. The triple cover of its central
component has trivial deck group by its $\mathfrak S_3$
monodromy. All degree-one leaves are distinguished by
their attaching points. On $H$ the nonidentity deck
transformation fixes the ramification marks but exchanges
two of the new labels, so it too is excluded.
The auxiliary target value can be taken on an
\'etale-local section through it in the smooth locus of
the universal target over the original marked target chart.
Equivalently one first lets it move and then pulls back
by this section, eliminating its one extra smooth
coordinate. Labelling its preimages is finite \'etale
and does not alter the node equations. All extra labels
are forgotten on stabilizing the two-pointed source.

The local calculation of admissible covers
\cite[\S4.2.2]{trCMR} gives one smoothing variable for
each target node equal to the $e$-th power of each
corresponding source smoothing variable of index $e$,
with local units absorbed in parameters. The other
parameters are the positions of the marks on the
normalized target components modulo projectivities.
In this example the first equations just identify three
parameters of index one. At the second node they are
$\xi=\xi_1=\xi_2^2$. In particular the source index-two
variable $\xi_2$ itself is a smooth parameter on the
covering chart. The two retained attachment parameters
on the stabilized source pull back, up to units, to the
common first variable and $\xi_2$. No additional length
is added at them, since the leaves being contracted meet
the other components away from these two nodes.

Take a scheme chart of this admissible-cover space and
pull back the chosen root chart along stabilization of the
marked source. Denote a resulting component by $Y$ and
its stratum with both attachments by $Y_0$. One can
take $Y_0$ generically finite and dominant over $B_0$.
In fact the construction just given applies at a general
point of $B_0$ with its chosen root. Projection uses only
the finite choice of a residual point and label choices,
and the degree-two map on $H$ is fixed up to target
coordinates. The target component supporting $V$ has
three special points. The dimension on the stratum
is $(9+2-3)+(2h+1+1-3)=2h+7$, as required.
Thus the map on these strata is generically \'etale by
characteristic zero. The two independent source smoothing
parameters then give precisely the \'etaleness in
Lemma~\ref{le:tr-precision}. The generic point of $Y$
has smooth source and target. Its ordered marks have
distinct unramified images and the branch values of the
triple cover are simple. The dimension of $Y$ is
$2g+3$, the dimension of the marked triple-cover data
modulo the one remaining target scaling. Forgetting
labels and charts loses only finite data on the smooth
locus. Consequently $Y$ dominates that space up to
target coordinates, by its irreducibility as shown in
Section~\ref{sec:tr-fam}.

\subsection{Integral periods and arithmetic realization}
\begin{proof}[Proof of Proposition~\ref{pr:tr-metric}]
Apply Lemma~\ref{le:tr-precision}. In particular the
$h_i$ range freely in $(1,2)$, and $a,b$ range freely
above a common threshold for this dimension. The image
of this open in the form space is open by
Lemma~\ref{lem:signed}, with rational inverse. For each
rational choice we have obtained one divisorial valuation
on the covering chart, centred at the desired signed
curve in $Z$. This procedure allows the projection of
the plane quartic to have bad behaviour as the core itself
degenerates. It only uses that projection at the generic
point of the stratum, with the attachment parameters
chosen sufficiently deep.

Here are details passing to the rational space. Add a free
target scaling at the generic point of $Y$. After choosing
coordinates on the smooth target sending the two images
to $0,\infty$, this makes a generically finite dominant
map to $\mathcal H$. The smooth genus-zero target has
a rational point from either marked image. Compare
with $U_g$ over $\mathcal H$ using
Lemma~\ref{le:tr-conics}. A component of their generic
fibre product dominates both factors and is generically
finite over $U_g$. One may take a further finite extension
to identify the double covers, since their geometric
classes agree. Lift the valuation from $Y$ by assigning
value zero and algebraically independent residues to
a transcendence basis, then lifting through the remaining
finite extension. It is still divisorial by the residue
transcendence degree. Restrict to the function field of
$U_g$, again a finite-extension step.

On a model upstairs representing the valuation the map
to $Z$ is regular at the generic point of its divisor.
Each smoothing coordinate is a power of a local equation
of that divisor times a unit, with the powers in the
ratios just prescribed. Shrink the divisor open to keep
all the units, the incidence of the special fibre and
the connected double cover of the last component.
After spreading out, for all traits through this open
the covering curve has the signed skeleton of
Lemma~\ref{lem:signed}(ii), with lengths proportional
to $(h_i,a,b)$. In fact the two lifts of each core node
and attachment have the original thickness because the
double cover is \'etale there. The double cover of $V$
is rational, branched at the two marks. Its bivalent
vertex may be retained. The last component has a
connected unramified cover. These assertions require
only finitely many open conditions and inversion of
finitely many primes. Passing down from the model upstairs
uses exactly the finite flat lifting of traits in
Lemma~\ref{lem:divisor}.

For the integral lattice let $j:P\to J(\widetilde C)$
be inclusion and let $a_0:J(\widetilde C)\to P$ be given
by $1-\iota$. Its kernel is connected. Indeed the addition
map from $f^*J(C)\times P$ is surjective, $a_0$ kills
$f^*J(C)$ and acts by two on $P$. Now use
\eqref{eq:tr-modtwo}. Thus $a_0$ is surjective on
integral Tate modules and hence on integral periods, by
functoriality and surjectivity of the last Tate quotients
at every prime. Since $a_0 j=[2]$, the periods of $P$
are identified by $j$ with the image of $1-\iota$ on the
integral flows of the covering graph.

This image consists of the anti-invariant flows whose
currents on the two attachments are even. Necessity follows
from divergence zero at a fixed end with just two incident
lifts. For sufficiency choose an integral edge vector $c$
with $c-\iota c$ the given anti-invariant flow, taking the
given current on one lift and zero on the other. Its
divergence is invariant, and is even at the two fixed
vertices. Add to $c$ an invariant edge vector to cancel
the divergence. Downstairs the required divergences are
the negatives of the common values at the split pairs
and half the negatives at the fixed vertices. Their sum
is zero and the graph is connected, so this is soluble
integrally on a spanning tree. Evenness of both currents
is the single condition $x+y+z+w\equiv0\bmod 2$.
Halving the induced polarization gives the asserted
metric on $L$. This computation is uniform on every
chosen open of traits.

Finally choose a point of the good divisor open over a
number field and work near it on a smooth model with a
local equation for the divisor. At sufficiently large
split primes Hensel lifting gives a residue disc with
the local equation of valuation one, and the generic
point may be chosen in the common open where the model
and parameter space agree. Indeed a proper algebraic
closed subset cannot contain a nonempty local open in
smooth coordinates. The resulting conditions are open
on the rational parameter space. Taking the compositum
of finitely many fields proves the last assertion.
\end{proof}

\section{A rational family of double covers with two branch points}
\label{sec:double}
We first give the construction used in large dimension.
It has two features which are useful in different parts of the proof.
Its two branch points kill the invariant part of the vanishing-cycle
argument on the covering surface. Ordinary nodes imposed in the
parameter space supply a relation between three transvection directions
modulo two.

We recall the following integral conventions. Let $D\to C$ be a
double cover of smooth complex curves ramified at precisely two
points. Write $\iota$ for the deck transformation and $P=(1-\iota)JD$.
Then
\begin{equation}\label{eq:two-top}
 H_1(P,\Z)=(1-\iota)H_1(D,\Z)=H_1(D,\Z)^- ,
 \qquad \lambda_D|_P=2\lambda_P
\end{equation}
with $\lambda_P$ principal. To see this directly, choose a cut
between the branch points trivializing the cover off a disc about
the cut. Such a cut exists: moving one branch point around loops
changes the character of the punctured curve by the mod-two
intersection character of those loops. This realizes all changes,
by Poincar\'e duality, starting with a cut in a disc. Equivalently
one transports that disc back by the point-pushing homeomorphism.
The cover consists of two once-punctured surfaces joined along an
annulus. The differences of corresponding handles form a basis of
the minus lattice, with intersection matrix twice the standard
symplectic matrix. Its saturation identifies it with integral
homology of the abelian subvariety. This proves \eqref{eq:two-top}
by the Riemann form criterion. There is also a canonical identification
\begin{equation}\label{eq:two-mod}
                H_1(C,\F_2)\ \simeq\ H_1(P,\F_2).
\end{equation}
The map is induced by sending the pushforward of a cycle $a$ to
$(1-\iota)a$ modulo two. In the cut description the pushforward
is onto and its kernel is the minus lattice. Thus this rule is
well defined and symplectic. In particular it commutes with
transport. The principal polarization, defined by halving a
homomorphism in a torsion-free Hom group, descends uniquely over
the field of definition in characteristic zero. One may check this
on geometric fibres by embedding the finitely generated field of
definition into $\C$, using invariance of Hom under extension of
algebraically closed fields. It spreads over an open in a family.
We do not require a rational theta divisor.

Let $N$ be odd, $d=(N-1)/2$, and suppose
\begin{equation}\label{eq:tworoom}
                    b\ge1,\qquad N\ge 2b+9 .
\end{equation}
Use homogeneous binary forms on the $x$-line and an affine
coordinate $y$ on a second projective line. Consider
\begin{equation}\label{eq:twomodel}
 F(x,y)=L_0(x) f(x)^2+\sum_{j=1}^3 A_j(x)y^j
                      +L_4(x) h(x)^2 y^4=0,
\end{equation}
where $L_i$ are linear, $f,h$ have degree $d$, and $A_j$ have
degree $N$. The equation is homogenized in $y$. Impose $b$
ordinary double points away from $y=0,\infty$ at distinct finite
$x$-coordinates. Parametrize their reduced unordered set by a
monic squarefree polynomial of degree $b$ and a unit $y$ modulo it.
The equations $F=F_x=F_y=0$ on this set are independent affine
linear conditions on the three middle coefficients, for every
choice of the end coefficients. Indeed their values and first
derivatives in $x$ can be interpolated simultaneously, and at
$y\ne0,\infty$ the value and two $y$-derivatives on the span of
$y,y^2,y^3$ are independent. This gives a rational irreducible
parameter space over $\Q$, with a vector-bundle chart by Hermite
interpolation. Denote by $C$ the normalization of $F=0$ and by
$D$ the normalization of $F(x,z^2)=0$.

\begin{prop}\label{prop:twogalois}
On a nonempty open of this rational space, $C$ is geometrically
connected of genus $g=3(N-1)-b$, and $D\to C$ is branched at
just two points. The associated principally polarized $P$ has
geometric adelic image $\Sp_{2g}(\widehat\Z)$.
\end{prop}

\subsection{The affine system upstairs}
\label{sec:upstairs}
Work over $\C$. For the monodromy calculation fix the prescribed
nodes $(x_i,y_i)$ and $f,h$ with simple disjoint zero sets avoiding
the $x_i$ and infinity. Use as base $B$ the full affine space of
remaining coefficients satisfying the double point equations,
\emph{including} both linear forms as variables. In the
$(x,z)$-surface blow up the two points above each prescribed node,
the points $(r,0)$ for $f(r)=0$, and $(r,\infty)$ for $h(r)=0$.
Use the relative divisor with twice each exceptional curve
subtracted. Write $\mathcal X$ for its incidence over $B$.

\begin{lem}\label{lem:twoaff}
The total space $\mathcal X$ is smooth and simply connected.
The only divisorial degenerations, at their general points in
$B$, are the following.
\begin{enumerate}
\item One pair of ordinary nodes interchanged by $\iota$, with
one common transverse smoothing parameter. This locus is irreducible.
\item One ordinary node at an isolated fixed point of the lifted
involution, with transverse smoothing parameter and invariant
vanishing circle.
\end{enumerate}
There is a section on removing a subset of complex codimension
at least two from $B$.
\end{lem}
\begin{proof}
We give the incidence details. Even with the four coefficients
of the two linear forms specified, one may prescribe arbitrary
second jets of each middle coefficient at two further $x$-values
by \eqref{eq:tworoom}. At an imposed $x_i$ one may prescribe
arbitrary second $x$-jets subject to the three node equations.
The assertion follows by interpolation including at infinity.
On the torus in $z$, at $x$ different from the $x_i$, the
constant and linear terms of the local equation can therefore
be varied independently, as can its quadratic terms. At $x_i$
the freedom on that fibre with fixed end terms is the line
spanned by $y(y-y_i)^2$. It has nonzero value off the imposed
point on the $y$-torus. At the exceptional curves over $y_i$,
all quadratic terms are free, by the same jet calculation.
At $z=0$ away from the roots of $f$, variation of $L_0$ gives
the value. At a root $r$ use the chart $x-r=uz$ and divide by
$z^2$. The equation becomes
\[
      L_0(x) f_r(x)^2 u^2+A_1(x)+z^2 A_2(x)
                        +z^4 A_3(x)+z^6 L_4(x)h(x)^2=0,
             \qquad f_r=f/(x-r).
\]
At $z=0$ one can vary $A_1(r)$, and on the other chart at
$z/(x-r)=0$ one can vary $L_0(r)$. The check at infinity
uses $A_3,h,L_4$. In particular at every surface point
evaluation of the transformed equation is a nonzero linear
functional on $B$. Thus $\mathcal X$ is a vector bundle over
a blowup of a product of two projective lines, proving the
topological assertions. The strict transform of $z=0$ meets
each member at the root of $L_0$ if $L_0\ne0$, providing the
section. Its existence includes a collision with a root of $f$.

Here is a verification that the list of codimension-one strata
is exhaustive. At an ordinary point on the $z$-torus off the
exceptional fibres, singularity imposes three independent
conditions at a point of a two-dimensional space. The incidence
in the $(x,y)$-surface is irreducible, and the free quadratic
terms impose one more condition for a degenerate Hessian.
Distinct $x$-values impose independent conditions. For two
distinct torus points at the same $x$, if $f(x)h(x)\ne0$ all
five coefficients of the quartic there can vary. Two double
roots and the two $x$-derivatives impose six conditions with
only three point coordinates. At a root of $f$ or $h$ or at
a fixed $x_i$ away from the exceptional curves we need only
exclude one singularity in codimension one. The first kind
has $x$ fixed and three conditions. At $x_i$ the fibre is
$(y-y_i)^2$ times an arbitrary quadratic, since both linear
forms vary. Away from $y_i$ the value, $y$-derivative and
$x$-derivative are independent. Here too $x$ is fixed.

At a blown-up imposed node a singular point on the exceptional
curve requires a double tangent direction and zero cubic value
in that direction. At a fixed direction these are three
conditions. For a direction with nonzero $x$ component one can
use third $x$-jets for the last condition. In the vertical
direction use the freedom of the quadratic after factoring
$(y-y_i)^2$ on the fibre. At the exceptional over $(r,0)$
the two coefficients of $u^2$ and $1$ on $z=0$ are independent.
At finite nonzero $u$ they must both vanish for singularity.
At $u=0$, just $A_1(r)=0$ is needed, with nondegenerate
quadratic part generically by varying $A_2(r)$ and $L_0(r)$.
The involution is $(-u,-z)$, preserving the orientation of the
vanishing circle. At the other end of the exceptional and
elsewhere on the strict transform of $z=0$, singularity requires
$L_0$ identically zero. The same argument applies at $z=\infty$.
The distinct exceptional conditions on $A_1(r),A_3(r')$ are
independent of each other and of a free singularity away from
these fibres. The zero equation itself occurs only in higher
codimension. These counts prove the assertion, since the value
at each indicated ordinary node varies transversally. They also
show the predicted free discriminant is a divisor: its general
incidence point has nondegenerate Hessian, hence is isolated in
the fibre of the incidence map.
\end{proof}

For a general member downstairs the imposed singularities are
ordinary nodes and there are no others. This follows off the
boundary by the preceding calculation, and on the boundary by
the end coefficients and nonvanishing of $A_1,A_3$ at the
respective multiple roots. No vertical fibre is contained, by
the coprime end coefficients. Two complementary unions of
components would meet at least $N$ times, by their bidegrees,
contrary to $b<N$. Thus $C$ has the stated genus. The orders
of $y$ are odd precisely at the roots of $L_0,L_4$ on the two
sections. Thus $D$ is connected. Its strict transform in
Lemma~\ref{lem:twoaff} is its normalization. These constructions
can all be done over the original parameter field using the
finite sets of centres, and on a smooth open give actual curves.

\subsection{Integral generators and a relation at two}
\label{sec:twoPL}
Let $\Lambda=H_1(P,\Z)$ with the principal pairing.
We claim that the directions
\[
                   v=(1-\iota)\delta
\]
from the first type in Lemma~\ref{lem:twoaff}, transported
along all paths to one base point, span $\Lambda$ over $\Z$.
Here $\delta$ is a vanishing cycle at one of the two nodes.
Their monodromies are the transvections $T_v$ up to inversion.
Indeed on the minus lattice the two disjoint twists add
$\langle x,\delta\rangle_D(\delta-\iota\delta)$, and
$\langle x,v\rangle_P=\langle x,\delta\rangle_D$ by
\eqref{eq:two-top}. The second type contributes zero on the
minus lattice.

For the spanning assertion we include the topological argument.
Delete from $B$ the exceptional sets of codimension at least
two in the lemma, intersections and singular loci of discriminant
divisors, the zero equation and the locus where the section is
undefined. Neither $B$ nor $\mathcal X$ acquires a fundamental
group: in $\mathcal X$ the inverse image has codimension at
least two by the fibre dimensions (the zero equation itself
has codimension at least three downstairs). Use transversality
to a smooth stratification. The section misses all vanishing
nodes. Over the complement of the remaining divisors the
fundamental group of the total space is the semidirect product
of the fibre group and the base group, by the section and the
fibration sequence. The base group is normally generated by
meridians of the divisors, by filling loops with transverse
discs. Hence any quotient of integral fibre homology killing
the transported vanishing circles has trivial monodromy, by
the twist formula. It defines a homomorphism on this semidirect
product, zero on the section. This homomorphism factors through
the total space. In fact the kernel on filling in the singular
fibres is normally generated by small meridians at their smooth
points, again by transverse discs, since the critical loci
have codimension two. Such a meridian can be moved along the
component to a nearby local section. Compare it with the given section on a small
transverse disc. Off disjoint neck neighbourhoods the
family of compact surfaces with boundary is a proper
submersion, also on the boundary. Trivialize it over
the disc relative to small discs around both sections
and to the boundary parametrizations from the nodal
model. One may do this by extending horizontal lifts
from the prescribed collars and sections by a partition
of unity. Thus the comparison path can be taken fixed
off the necks up to the nodal twists. A path in the nearby connected
smooth fibre joining their base points, followed back after
monodromy, differs in homology by a sum of the vanishing circles:
on each annulus the twist adds its core once for every signed
crossing. This proves the factorization also for reducible
singular fibres. Since the total space is simply connected the
quotient is zero. Applying $1-\iota$ and \eqref{eq:two-top}
proves the claim. The directions are a single orbit up to sign
since the free discriminant is irreducible and all other
meridians act trivially on $\Lambda$.

We verify that modulo two three distinct nonzero mutually
orthogonal directions occur whose sum is zero. Choose one
imposed node $(x_i,y_i)$ and specialize both linear forms
to have root $x_i$. Make $F$ contain the vertical line
$x=x_i$. The residual equation $F/(x-x_i)$ now has two
nonzero scalar end factors times $f^2,h^2$ and must pass
through $(x_i,y_i)$, with the other $b-1$ nodes still
imposed. It can be chosen irreducible and smooth apart from
these nodes, meeting the line transversally at $y_i$ and
three further distinct nonzero finite points. Indeed the
quartic on this line is general through $y_i$ as both
scalars are free. Interpolation as above gives simple
intersections, ordinary prescribed nodes and smoothness off
the special fibres. On other imposed fibres the quadratic
left after removing the forced double root can be chosen
separable and nonzero there, using its middle coefficient.
At the boundary roots use the first or third middle
coefficient. The same intersection bound gives irreducibility.
At $y_i$ the vertical and residual components are separated
by the blowup. At the other three points the smoothing
parameters are independent: on that fibre the variations are
$(y-y_i)^2$ times arbitrary quadratics. Thus each node
gives a free meridian by smoothing the other two. On the
base normalization of the imposed nodes the three necks
bound a sphere with three holes on the vertical component.
Any two necks can be crossed by a cycle through the
connected residual component. Their classes are nonzero,
distinct, mutually orthogonal and sum to zero modulo two.
The identification \eqref{eq:two-mod} carries these classes
to the three claimed directions.

\begin{lem}\label{lem:two-sp}
Let a subgroup of an integral symplectic group be generated by
transvections in a single orbit of directions up to sign.
Assume the directions span the unimodular lattice over $\Z$,
and modulo two they contain $u,v,u+v$ with $u,v$ independent
and orthogonal. Then the adelic closure is the full symplectic
group.
\end{lem}
\begin{proof}
Fix a prime $p$. All reduced directions are nonzero by
transitivity and spanning. Close them under nonzero scalar
multiplication and denote the resulting set by $\mathscr D$.
Whenever two directions pair nontrivially, all nonzero
vectors of their plane are in $\mathscr D$, by transvection
powers. The graph joining nonorthogonal elements is connected,
since a generator either fixes a line or moves it to an
adjacent line and there are no isolated lines. We may use the
full symplectic group on a nondegenerate subspace all of whose
nonzero vectors are in $\mathscr D$. Indeed transvections in
all directions generate that group over a field: a vector
can be sent to another by a transvection in the difference
if they pair nontrivially, and otherwise by way of a common
nonorthogonal vector. Having fixed a first vector, its partner
can be adjusted in the same way with differences orthogonal to
that vector, inserting a multiple of the first vector in the
intermediate partner if needed. Induct on the orthogonal
complement.

For odd $p$ start with a nondegenerate plane. At two we first
obtain a four-space. On a shortest path from $u$ to $v$ the
sum of the internal vertices belongs to $\mathscr D$, by
successive adjacent additions, and pairs to one with both
endpoints. Call it $z$. All seven nonzero vectors of
$\langle u,v,z\rangle$ now occur. The radical is generated by
$r=u+v$. Take $w\in\mathscr D$ pairing to one with $r$.
For a nonzero $x$ in the three-space with $w\perp x$,
$w+x=(w+r)+(x+r)$ is an adjacent sum. The other sums are
immediate. This proves the four-space assertion.

Suppose $U$ is the current nondegenerate subspace and is proper.
Connectivity and spanning give $a+e\in\mathscr D$ with $0\ne a\in U$,
$0\ne e\in U^\perp$, and some $b+f\in\mathscr D$ with $b\in U$,
$f\in U^\perp$, $\langle e,f\rangle=1$ after scaling. The
$U$-part of a direction with nonzero $U$-part can be prescribed
arbitrarily nonzero by the group on $U$. If $b=0$, first add
$f$ to $a+e$, then subtract $a'+e$ with $a'$ nonzero, distinct
from $a$ and orthogonal to it. This gives a direction over $f$
with nonzero $U$-part. Use opposite $U$-parts to get $e+f$,
and orthogonal noncanceling nonzero parts to get $e+f+c$
with $c\ne0$ in $U$. These choices are possible even in
dimension two at odd $p$, and in dimension at least four
at two. Subtracting the directions over $e$ and $f$ with
the same $c$ gives $f$ and $e$. The groups on $U$ and on
$\langle e,f\rangle$ now give all nonzero directions on the
orthogonal sum by acting on $a+e$. This proves the result
over every prime field.

The closure contains all parameters in $\widehat\Z$ for
each integral transvection, by taking powers. In particular
we can support a transvection at a single prime. There its
subgroup surjects modulo $p$ by the preceding proof, and on
each layer from $p^j$ to $p^{j+1}$, $j\ge1$, the $p^j$-th
powers and their conjugates supply all rank-one symmetric
matrices after the symplectic identification. These span all
symmetric matrices, also at two by expanding squares of sums
of coordinate vectors. Every kernel element has leading
coefficient in this space by the symplectic equation.
Induction and compactness prove the assertion at this prime.
The finite-support subgroups together are dense in the product.
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{prop:twogalois}]
Apply Lemma~\ref{lem:two-sp} to the integral representation
of the affine system. Removing further proper closed subsets
of its smooth open does not shrink its fundamental group image,
by perturbing loops. The calculation is inside the family with
moving unordered nodes and end coefficients, at general fixed
values of the indicated data. Comparison of topological and
finite \'etale covers over $\C$ gives the claimed geometric image.
\end{proof}

\subsection{A uniform finite-field interpolation lemma}
\label{sec:g-trunk}
The prime in this lemma can be chosen before the number of
marked fibres or the genus is specified. We randomize a single
coefficient. The derivative in the other coordinate then has
at most four roots on every unmarked fibre.

\begin{lem}\label{lem:g-trunk}
Let $p\ge67$ be prime, $k,\delta\ge0$, and
\[
             n\ge4k+6\delta+1,\qquad n\equiv k+1\pmod 2.
\]
On $\mathbb P^1_{\F_p}$ choose disjoint reduced divisors
$R,D$ of degrees $k,\delta$ and distinct rational points
$p_0,q_0$ outside their union. Use a coordinate $x$ with
$p_0=\infty$, and denote the monic affine equations also by
$R,D$, with equation $1$ for the empty divisor.
Let $L_t$ denote a homogeneous linear equation of $t$.
Fix $\alpha,\beta\in\F_p^\times$. For $k>0$ also fix three
units $u,c,\gamma$ modulo $R$.

There exists a geometrically integral curve $T$ of bidegree
$(n,4)$ in $\mathbb P^1_x\times\mathbb P^1_y$ defined over
$\F_p$, with affine equation
$T(x,y)=\sum_{i=0}^4 A_i(x)y^i$. Its constant and leading
coefficients, regarded as homogeneous sections, are
\[
             A_0=\alpha L_{p_0} R f^2,\qquad
             A_4=\beta L_{q_0} R h^2 ,
\]
where $f,h$ are distinct monic irreducible polynomials of
degree $m=(n-k-1)/2$, homogenized here, with the convention
$f=h=1$ if $m=0$. At every geometric
root $\xi$ of $R$ one has
\[
   T(\xi,y)=u(\xi)y(y-c(\xi))^2,\qquad
   T_x(\xi,c(\xi))=\gamma(\xi).
\]
The homogeneous fibre has simple points at $0,\infty$ and
one double point at $c(\xi)$. The only singularities of $T$
are split ordinary nodes $(a,1)$ at the roots of $D$, with
tangents $y-1=\pm(x-a)$.

The normalization has genus $b=3(n-1)-\delta$. Its cover
obtained by adjoining $\sqrt y$ is geometrically connected of
genus $2b+k$. The branch divisor consists of the two simple
points above each root of $R$ and the points
$(p_0,0),(q_0,\infty)$.
\end{lem}

\begin{proof}
We have $m\ge\lceil 3k/2\rceil+3\delta$. Thus for
$k+\delta>0$ we have $m>\max(k,\delta,1)$, including
$(k,\delta)=(1,0)$ where parity forces $n\ge6$.
For $m\ge2$ there are at least two monic
irreducibles of degree $m$, since in $\F_{p^m}$ the proper
subfields together contain at most
$\sum_{i=1}^{\lfloor m/2\rfloor}p^i<p^m-2m$ elements.
For $m=1$ we have $k=\delta=0$ and take two distinct
monic linear polynomials avoiding $q_0$. For $m=0$
we again have $k=\delta=0$ and use the stated convention.
Choose $f,h$ and fix $A_0,A_4$ accordingly. They have no
common zeros away from $R$. Put
\[
              M=R^2D^3,\qquad e=2k+3\delta,\qquad
              N=n-e>n/2 .
\]

\smallskip\noindent\emph{Jets at the prescribed fibres.}
At a root $\xi$ of $R$, prescribe the three middle
coefficients by the desired fibre. Their first derivatives
are free, and the derivative of $A_1$ enters the required
value of $T_x$ with nonzero coefficient $c(\xi)$.
At a root $a$ of $D$, prescribe the fibre
\[
          (y-1)^2\big(A_4(a)y^2+\mu y+A_0(a)\big)
\]
with the quadratic separable and nonvanishing at $1$.
Both end coefficients are nonzero. At most three values
of $\mu$ are forbidden in the residue field. Prescribe
$T_x(a,1)=T_{xy}(a,1)=0$ by the first derivatives of
$A_1,A_2$, whose coefficient matrix has rows $(1,1)$
and $(1,2)$. Set $T_{xx}(a,1)=-T_{yy}(a,1)$ by the second
derivative of $A_1$. These prescriptions give precisely the
stated tangent cone. Choose jets over the residue fields,
using their conjugates at conjugate points. The Chinese
remainder theorem realizes them modulo $M$. In addition
require $A_3\equiv1\bmod h$, possible since $e+m\le n$.
Fix $A_2,A_3$ of degree at most $n$ and a representative
$A_1^0$ of degree below $e$, taking zero when $e=0$. Let
\[
             A_1=A_1^0+M U
\]
for a uniform random polynomial $U$ of degree at most $N$.

\smallskip\noindent\emph{Boundary and low-degree fibres.}
At $y=0$ all zeros of $A_0$ other than the zeros of $f$
are simple. At the latter, smoothness follows if
$A_1\not\equiv0\bmod f$, which fails with probability
$p^{-m}$ since $N\ge m$ when $m>0$. For $m=0$ there
are no such zeros and the failure probability is zero.
At $y=\infty$ the condition on
$A_3$ handles $h$ and all other zeros of $A_4$ are simple.
The prescribed fibres have already been checked.

On $y\ne0,\infty$ use the local equation $F=T/y$. Then
\[
             Q=y^2 F_y=-A_0+A_2y^2+2A_3y^3+3A_4y^4
\]
is independent of $U$ and is nonzero as a polynomial on
each remaining fibre. At a closed point of degree $d$
with $2d\le N+1$, the value and first derivative of $A_1$
in a local trivialization are independent uniform residue
field elements. Indeed reduction modulo the square of the
point is surjective in degree $N$ by polynomial division,
and multiplication by $M$ is a unit there. At $\infty$
the same assertion uses the two leading coefficients and
the degree-$n$ trivialization. For each of at most four
geometric roots of $Q$ over a representative of this point,
the equations $F=F_x=0$ prescribe at most one pair of those
elements, even when the root is defined over an extension.
At infinity use the local parameter $1/x$. Thus the total
probability of a singularity in these fibres is at most
\[
       \sum_{d\ge1}4(p^d+1)p^{-2d}\le\frac8{p-1}.
\]

\smallskip\noindent\emph{High-degree fibres.}
Use the same uniform distribution by writing
\[
         U=U_0+x V^p+W^p ,
\]
with independent uniform polynomials of degrees at most
$N,\lfloor(N-1)/p\rfloor,\lfloor N/p\rfloor$, respectively.
On the affine open $M y\ne0$ put $H=F/M$. With $U_0$ fixed,
$H_x$ is independent of $W$, and its dependence on $V$ is
the summand $V^p$. Over $\overline{\F_p(x)}$ the polynomial
$Q$ has at most four distinct roots, all finite and nonzero.
At any such root $H_x$ vanishes identically in the function
field for at most one choice of $V$, by injectivity of
Frobenius. The probability that this happens is at most
$4/p$.

For every other choice the two polynomials
\[
                 Q,\qquad J=yM^2 H_x=M T_x-M' T
\]
are coprime over $\F_p(x)$ and independent of $W$.
Their $y$-degrees are at most four, and their $x$-degrees
at most $n,n+e-1$, respectively. Homogenize on the
product of lines, removing common vertical components,
which are supported off the open since $Q$ is nonzero
on every fibre there. There is no common horizontal
component, including at $y=\infty$, by coprimality and
the nonzero generic leading coefficient of $Q$.
The intersection number is bounded above by
$4n+4(n+e-1)\le12n$. This bounds the total number of
geometric intersection points on the open. Each Frobenius
orbit of such points above an $x$ of high degree has at
least $d>(N+1)/2>n/4$ points. Consequently there are at
most $48$ candidate orbits, counting the $y$-coordinates
as well. For one representative of each orbit the
remaining equation $H=0$ holds for at most one $W$,
since $\lfloor N/p\rfloor<d$. This adds at most $48/p$
to the failure probability. The sum of all bounds is
at most $53/p+8/(p-1)<1$. No independence between
failures at different points is required.

\smallskip\noindent\emph{Geometry.}
There is no vertical component, by the fibre equations.
The singularity conditions imply geometric reducedness.
If there were two nonempty complementary unions of
geometric components, their bidegrees $(a,i),(n-a,4-i)$
would have $1\le i\le3$. Their intersection number
$a(4-i)+(n-a)i\ge n$ exceeds $\delta$, while every
intersection must be a transverse node. Thus $T$ is
geometrically integral. Adjunction and normalization give
$b=3(n-1)-\delta$. On the normalization the orders of
$y$ on the two boundary divisors are read from $A_0,A_4$,
since the boundary is smooth on $T$. More explicitly, the
intersection length with $y=0$ is the order of the zero
of $A_0$, and likewise at infinity for $A_4$. At both
branches of each node $y$ is a unit. Hence the odd orders
are precisely the $2k+2$ stated simple points. They give
geometric connectedness and the asserted genus by
Riemann--Hurwitz.
\end{proof}

For any $k,\delta\ge0$ one may take each nonempty divisor
to be a single closed point of its specified degree. When
the degrees agree, use two different points. In particular
when $k=0$ this gives any $\delta$ without prescribing a
single fibre of the special type over $R$. If $R$ is empty
or a single closed point, $0\le\delta\le5$ also
allows all the nodes to have rational $x$-coordinates.
For a general prescribed Frobenius-stable set $R$, the
availability of the additional rational points is an
explicit condition. A set containing all rational points
would preclude the two required extra fibres.

\section{Simultaneous copies of the period test}
\label{sec:mc}
We give the large-dimension local construction. The coefficients
of \eqref{eq:twomodel} are sections on the $x$-line, including
when a component coordinate is changed. Use $v(p)=1$ throughout.

\begin{prop}\label{prop:repeat}
For $g\ge1800$ there is a choice of $N,b$ in
Proposition~\ref{prop:twogalois} with the following property.
Put $k=\lfloor g/1800\rfloor$. There is a nonempty open cone
of quaternary forms, independent of $g$, such that for each
rational form $B$ in the cone there are an integer $H>0$ and
a number field $K$, independent of $g$, for which at every
sufficiently large rational prime splitting completely in $K$
a nonempty open of parameters over $\Q_p$ has period lattice
\[
              \big(\Z^{4k},\, H B\otimes I_k\big)
\]
after finite extension. The lower bound for $p$ is independent
of $g$. At every prime $p\ge67$ there is also a nonempty open
of good reduction.
\end{prop}

\subsection{Numerical choices and components}
Choose $0\le t\le5$ so that $g+76k+t\equiv0\bmod 6$, and set
\begin{equation}\label{eq:mc-budget}
 b=76k+t,\qquad N=(g+3+b)/3,\qquad n=N-27k .
\end{equation}
Then $N$ is odd, $3(N-1)-b=g$, $N\ge6b+9$,
$n\ge4k+6t+1$, and $n\equiv k+1\bmod2$.
We use the curve of Lemma~\ref{lem:g-trunk} of bidegree
$(n,4)$ with $\delta=t$ as a central component, denoted by $T$.
Take instead $k=0$, $R=1$, $(n,\delta)=(N,b)$ and a
closed point of degree $b$ disjoint from $0,\infty$ in
that interpolation lemma. This proves the good reduction assertion of
Proposition~\ref{prop:repeat}. Indeed lift the simple roots,
the end data and the nodes, lifting the linear equations
by interpolation. The split ordinary nodes resolve after one
blowup. At a zero or pole of order two the two local branches
of the covering curve separate after one blowup, since the
boundary roots are disjoint and $p\ne2$. The Prym has good
reduction by the good reduction criterion on a prime-to-$p$
Tate module.

For the first assertion take the $k$ marked geometric fibres of
$T$ over one closed point of degree $k$ in the reduction.
At each append a middle component $V$ of bidegree $(3,4)$
and a terminal component $U$ of bidegree $(24,4)$. The equations
live over a tree of projective lines with the same $y$-coordinate.
Write $X$ for the coordinate supporting $V$ and $w$ for the
one supporting $U$. The joins are
\[
 (x=\xi)\ \longleftrightarrow\ (X=\infty),\qquad
 (X=0)\ \longleftrightarrow\ (w=\infty).
\]
At the first join the common quartic is proportional to
$y(y-c)^2$, with the fourth root at infinity, and at the second
to $(y-1)^2(y-2)^2$. Here $c\ne0,1,2$ is fixed. A persistent
node is separated by normalization on the generic curve.
The count per copy is
\[
\begin{array}{c|r|r}
 & \text{coefficient degree} &\text{persistent nodes}\\ \hline
 U&24&66\\
 V&3&7\\
 \text{double contacts}&0&3\\ \hline
 \text{total}&27&76 .
\end{array}
\]

\subsection{The two smaller equations}\label{sec:leaf}
Take the twice-pointed trivalent core of
Section~\ref{sec:signed} without its two attachments and the
unramified cover with the indicated negative sign. On an
\'etale neighbourhood with node coordinates $t_i$, $1\le i\le8$,
extend this cover as in Section~\ref{sec:boundary}. Write
$C_*,P,Q,\eta$ for the generic smooth curve, marks and nonzero
two-torsion class. Work geometrically over the function field
of the chart. The curve and marks are general since this is a
full deformation chart. The complete system $|2P+2Q|$ is a
base point free pencil. Both assertions hold already for
$P=Q$ a non-Weierstrass point, since $3P$ has only the constants
and $4P$ has two sections. The map $w$ has fibre $2P+2Q$ at
infinity.

Choose a line bundle of degree 12 and general sections of it
and of its twist by $\eta$. Use as $y$ the quotient of their
squares, prescribing their nonzero values in local frames so
that $y(P)=1$ and $y(Q)=2$. The cover given by $\sqrt y$ is
the chosen one because its half divisor has class $\eta$.
The zeros and poles are double, with simple disjoint supports.
The map $(w,y)$ has a nodal image $U$ of bidegree $(24,4)$
with normalization $C_*$. Its 66 nodes have $y\ne0,\infty$
and distinct finite $w$-coordinates disjoint from the projections
of all zeros and poles. Indeed each section can be interpolated
on schemes of length at most seven, including both assigned
points, by duality. Zeros of either section avoid ramification
of $w$ and all coincidences of their projections, by varying a
fibre in one dimension and imposing two conditions. At the
finitely many ramification fibres avoid identifications and
take nonzero $y$-derivative at the ramification points,
including $P,Q$. Elsewhere coincidence of two nonzero finite
values costs one condition. A further identification or
equality of slopes costs another, by evaluation of values or
first jets. This proves generic injectivity, immersion and
ordinary transverse intersections only. Adjunction gives
$3(24-1)-3=66$. Both end coefficients of $U$ are nonzero
constants times squares of degree 12 forms. In the integral
smooth coordinates $z_P,z_Q$ of the pointed model write
\begin{equation}\label{eq:mc-contact}
  1/w=c_P z_P^2+\cdots,\qquad 1/w=c_Q z_Q^2+\cdots ,
                      \qquad c_P c_Q\ne0 .
\end{equation}

The middle equation $V$ is the union of the following two
rational curves, for general nonzero rational constants $a_0,a_1,a_2$:
\[
  V_1:\ X=a_0(y-1)^2/y,\qquad
  V_2:\ X=s^2,\quad y=2\big((1+a_1s)/(1+a_2s)\big)^2 .
\]
Here $c=2(a_1/a_2)^2$. The second has one node, from
$s^2=1/(a_1a_2)$, and is immersive everywhere, by the displayed
formulas. The curves meet at six transverse points away from
the boundaries, the node and the ramification fibres of their
projections. Indeed solve for $a_0$ as a rational function of
$s$ of degree six. Coinciding $X$-values would require
$y(s)=y(-s)$ or $y(s)y(-s)=1$ at distinct arguments, only
finitely many possibilities to avoid. The seven node projections
can also be kept away from the projections of the finite zeros
and poles. Both end coefficients have a double zero at a finite
point and a simple zero at infinity. The two finite points are
distinct. The normalization after adjoining $\sqrt y$ is
connected over $V_1$ and split over $V_2$. In particular the
branch of $V_1$ over each of $0,\infty$ in the $y$-line will
behave differently from the double contact at $c$.
All the asserted properties of $V$ persist modulo all sufficiently
large primes.

\section{Keeping a terminal curve at fixed precision}
\label{sec:fixedaff}
We give details of the uniformity needed in the construction.
Increasing the number of components must not force a decrease
in the open set of allowable metrics. In particular an appeal
to continuity separately in every dimension would not suffice.

We use the description of semistable vertex sets by open discs
and annuli \cite[Theorems~4.6 and 4.11]{BPR}. Work over a
completed algebraic closure for these descriptions. Coordinates
and models may be split after finite extension. We measure
supremum or Gauss norms in powers of $p$, using maximum norms
on products. A bound $p^{O(H)}$ means $p^{CH}$ with $C$
independent of the number of copies, the prime and the chosen
orders below. Constants in successive bounds may depend on
previously fixed constants. In particular a disc radius fixed
as $p^{D H}$ is treated with $D$ fixed \emph{before} choosing
the joining depths.

\begin{lem}[Terminal data]\label{lem:terminal}
Fix rational $1<h_i<2$. After choosing $H$ sufficiently divisible
and taking sufficiently large primes split in a finite extension
depending on these data, one can take the terminal equation over
$\Q_p$ with the following properties.
\begin{enumerate}
\item Its normalized cover has the signed pointed core with
edge lengths $Hh_i$ and split marks, with the two points on
the base denoted by $P,Q$. The coefficients $c_P,c_Q$ in
\eqref{eq:mc-contact} have valuations $O(H)$ in absolute value.
\item Any fixed finite list of nonzero algebraic quantities
in the generic construction, including additions to the
list made before the depths are chosen, can be kept nonzero
with valuations bounded in absolute value by $O(H)$. This
includes the coefficients used to describe the normalized
affine curves and the inverses of nonsingular minors. One
may arrange that specified square roots of such quantities
are in $\Q_p$. The orders divided by $H$ can be fixed before
the choice of $p$.
\item For sufficiently large fixed $D_0$, the inverse image
of $v(1/w)>D_0 H$ consists on the base of discs at $P,Q$
and on the double cover of two copies of each. On these discs
the parameter $1/w$ is $c_L z_L^2$ times a unit congruent to
one, for $L=P,Q$. The same description holds on a collar
extending to slightly smaller depths.
\end{enumerate}
\end{lem}
\begin{proof}
We work with a finite presentation of the chart. Use the monomial substitution
$t_i=u_i T^{Hh_i}$ in the node coordinates, with $Hh_i$
integral and the $u_i$ general nonzero algebraic units
at the places under consideration.
Fix the entire finite list on the generic pointed chart before specializing the weights. Include the coefficients of the module maps and their splittings below, a nonzero coefficient of each determinant to be inverted on its image, the data of a separating fibre, the evaluations of the denominators at the marks, and the required contact roots. Spread these data over a finite cover of a dense open of the chart. Shrink the open so that this cover is finite étale and all the identities and nonvanishing conditions hold. We specialize this finite presentation along the lift of the monomial arc through the prescribed chart point. To keep its generic point in the open it suffices to avoid the initial forms of finitely many nonzero polynomials in the node parameters, using norms to the parameter field. In particular the substitution need only be defined on this finite presentation. If the coefficients of an annihilating polynomial for a nonzero entry have total parameter degree at most $d$, their nonzero orders lie in $[0,2dH]$ for general units. Comparing two terms of least order bounds the absolute order of that entry by $2dH$, uniformly for $1<h_i<2$. A further substitution $T\mapsto T^m$ multiplies all orders and $H$ by the same integer.
The prescribed point of the chart lifts by \'etaleness.
Apply the order estimate also to the inverses of every
nonzero denominator used below.
Use a finite extension of the Laurent series field for the
remaining data. After a finite extension of constants and
a power substitution in $T$ we obtain ordinary Laurent
series, by the structure of finite extensions of a complete
discretely valued field in residue characteristic zero.
This rescales $H$. For algebraic series only finitely many
primes must be excluded to specialize at $T=p$. Indeed for
a simple algebraic root subtract a sufficiently long
Laurent truncation, rescale the remaining variable by a power
of $T$ of order greater than the derivative order after
clearing denominators, and divide the equation by its
linear coefficient's initial power. The resulting integral
power series recursion uses only division by a fixed nonzero
leading constant. Starting with polynomials this puts all
coefficients in a fixed ring of algebraic integers with
finitely many denominators inverted. The series converge
with their indicated orders and satisfy the defining identities.
Apply this also to any required finite roots. Spreading the
pointed family and its \'etale cover gives the first assertion.

For the last assertion, at each smooth mark the chosen
coordinate gives a formal disc over the valuation ring.
The Taylor coefficients of $1/w$ have valuation bounded
below by $-C(j+1)H$ in degree $j$. Indeed represent it as
a quotient of regular functions near the generic mark,
with denominator nonzero there. After clearing a base
denominator the numerator and denominator are regular in
the formal disc. The constant denominator has order
$O(H)$ by the second assertion. Expansion of the reciprocal
gives the bound. The same argument applies to $y-y(L)$,
whose linear coefficient is nonzero. Taking $D_0$ large,
the two leading squares account for the entire degree four
over that disc. The cover splits there by the nonzero values
of $y$ and Hensel's lemma. This proves the assertion.
\end{proof}

Here is the stability fact we shall use on a terminal disc.
We include its proof because the degree of the perturbing
equation in the base coordinate can grow without bound.

\begin{lem}[Stability on a closed disc]\label{lem:aff-stable}
Write $G(w,z)=U(w,z^2)$, homogeneous in the second variable.
Fix $D>D_0+1$ large enough that the projections of all its
affine nodes are inside $|w|\le p^{(D-1)H}$. There is $C$
depending only on the fixed algebraic data and $D$ such
that the following holds on $|w|\le p^{DH}$. Replace the
coefficients of $G$ by analytic functions differing in
Gauss norm by at most $p^{-CH}$. Suppose each node persists
at a point within $p^{-CH}$ in local coordinates, and the
involution $z\mapsto-z$ is preserved. Then the normalized
affinoid curves are equivariantly isomorphic, with the four
boundary collars identified up to arbitrarily small change
in their coordinates by increasing $C$. The assertion also
applies with the radii enlarged by a fixed factor $p^H$,
after increasing $C$. No horizontal degree occurs in the bound.
\end{lem}

\begin{proof}
Let $Z$ be the normalization over the affine $w$-line and
$E$ the reduced divisor above the nodes. These include the
nodes over double zeros and double poles of $y$. They are
ordinary by construction. Write $\mathcal L$ for the pullback
of $\mathcal O(8)$ from the $z$-line. On $Z$ vary $w$ by a
function and the projective coordinate by a matrix $I+M$
whose four entries are functions. The derivative of the
equation in these five variables maps
\[
      \mathcal O_Z^5\longrightarrow\mathcal L(-E)
\]
surjectively. Projective vector fields span the tangent line
everywhere. At a node the gradient vanishes to precisely
first order on either normalized branch by the invertible
Hessian. Tensor by $\mathcal O_Z(-E)$ and split the resulting
surjection onto $\mathcal L(-2E)$ on this affine curve.
Also split evaluation of the five variables at $E$ as
a map of vector spaces on sections, using interpolation.
Average the splittings under the involution.

Here are details on the norms in these operations. The
coordinate ring of $Z$ and the modules of sections of the
fixed invertible sheaves are finite free over the polynomial
ring in $w$, by finiteness, torsion freeness and the
principal ideal property. Choose bases over the generic
field, enlarging it to split the nodes. All matrices for
fixed module maps, including multiplication tables, are
polynomial matrices. The bases, identities and normalized
model spread out on a nonempty open of the chart cover.
For example use the blowups of the separated nodal
sections, where the transforms are smooth and finite over
the affine line, and spread the basis maps and their inverses.
Complete the free modules in the maximum of the coefficient
Gauss norms on the disc. This gives the sections on the
inverse image disc by finite base change. Each fixed map
costs at most $p^{O(H)}$ by Lemma~\ref{lem:terminal}, as
does evaluation at the marked points. For the inclusion
of a twist by $-2E$ into the untwisted module, passage
back on its image also costs at most $p^{O(H)}$.
Use the adjugate and multiplicativity of the Gauss norm
for the nonzero determinant. Membership in the image is
exactly vanishing to order two at $E$, by the quotient
supported there. The same facts apply to $-E$.

Take the disc radii in the value group of the complete ground field $K_v$ and write $A=K_v\langle w/R\rangle$ for the closed disc algebra, $R=p^{DH}$. Let $\mathcal B$ denote the old normalized algebra over this disc, with its coefficient norm in the chosen free basis. For $b\in\mathcal B$, the multiplication table gives $\|m_b\|\le p^{cH}\|b\|$ for a fixed $c$. At every analytic point the value of $b$ is bounded by this same quantity, by the characteristic polynomial of the specialized multiplication matrix. If $p^{cH}\|u\|<R$, the operator on coefficient tuples sending $(a_i)$ to the coordinates of $\sum_i a_i(w+u)e_i$ differs from the identity by norm at most $p^{cH}\|u\|/R$. Indeed the $j$-th summand in the Taylor difference is obtained by applying $m_u^j$ to the tuple of divided derivatives. The estimate also controls the displacement in the surface charts. The image of the bounded right inverse of the linearization is complete, being the image of a bounded idempotent.

The new singular points are unique in the indicated small
neighbourhoods by the invertible old Hessians and Hensel
lifting of the two derivatives. In particular their positions
are equivariant. First move the two preimages of each node to the indicated
new node in the surface, by the evaluation splitting. In
the projective factor this only requires a matrix varying
one affine coordinate in a chart about the old point.
The five variables so chosen have norm at most
$p^{-CH+O(H)}$. Further corrections are required to vanish
at $E$. The value of the new equation on these maps is
always a section of $\mathcal L(-2E)$, since the new
nodes are singular points. Evaluate homogeneous forms on
the two sections of the pullback of $\mathcal O(1)$
after applying the matrix. For an analytic coefficient
in the new $w$-coordinate use its Taylor expansion in
the displacement. Its $j$-th divided derivative has
Gauss norm at most the original norm times $p^{-DHj}$,
by the integral binomial coefficients. Thus on a ball
of radius $p^{-C_1 H}$, with $C_1$ a sufficiently large
fixed constant, the residual equation has constant term
of norm at most $p^{-CH+O(H)}$, linear term differing
from the split derivative by that same bound, and higher
coefficients bounded by $p^{O((j+1)H)}$ in degree $j$.
The constants use only the fixed multiplication tables,
the polynomial part and the inclusion just discussed.
In particular they are independent of the series being
substituted. Subtracting the fixed right inverse applied
to the residual equation gives a strict contraction on
the image of that inverse in this ball, first choosing
$C_1$ and then $C$. This constructs an equivariant map
to the perturbed equation. The matrix is invertible by
the same norm bounds.

We check that the map realizes the normalization. Writing
$w'=w+u$ for the corrected coordinate, the same module
basis for functions on $Z$ still gives a free basis over
the disc algebra in $w'$. Indeed the linear map replacing
the coefficients $a(w)$ by $a(w+u)$ in that basis differs
from the identity by norm less than one by the preceding
Taylor estimate, so has a Neumann inverse. The rank is
eight. The perturbed homogeneous equation has no vertical
fibre: a polynomial B\'ezout identity for the coefficients
of $G$ over the affine line remains a unit identity on
the disc after a small perturbation. In fact, over the disc algebra $A$ the homogeneous
equation defines a finite scheme on $\mathbf P^1_A$, by
properness and quasi-finiteness. The exact sequence with
ideal $\mathcal O(-8)$ gives a free $A$-algebra of rank
eight as a module, by the cohomology of the projective line.
The corresponding finite analytic space uses the same
algebra, as can also be seen in the standard affine charts.
To verify separation choose a regular fibre of
the old map over a fixed general algebraic value of $w$,
with distinct finite $z$-values. Include its coordinates,
inverse differences and inverse derivatives among the
finite data of Lemma~\ref{lem:terminal}. On small discs
at its eight points $w$ is a coordinate by simple-root
lifting in $G$, with radii at least $p^{-O(H)}$.
The corrected map still meets that fibre at eight distinct
points: on a smaller such disc solve $w+u=w_{\rm fixed}$
by contraction, using the Gauss bound on $u$ and choosing
$C_1$ large. The corrected $z$-values stay separated.
Let $\mathcal B'$ be the algebra of the perturbed finite scheme. Its relative analytification is the stated analytic zero locus, and the finite analytic space has algebra $\mathcal B'$ by relative analytification for affine and projective schemes over an affinoid base \cite[Corollary~2.2.8 and Examples~2.2.9, 2.2.11, 2.3.11]{UConrad}. For the new $A$-structure on $\mathcal B$ both algebras are free of rank eight. The separated fibre makes the determinant of $\mathcal B'\to\mathcal B$ nonzero. Thus the map is injective and the two algebras agree over $\operatorname{Frac}(A)$. Both are torsion free over $A$, so every minimal component survives this localization. The common generic algebra is a product of fields since $\mathcal B$ is normal. Consequently $\mathcal B'$ is reduced and the finite normal algebra $\mathcal B$ is its integral closure in its total ring of fractions. The isomorphism of normalized affinoids allows the horizontal coordinate to move from $w$ to $w+u$.
On the boundary collars the $w$-coordinate
has unchanged norm and the values of $z$ stay in the
corresponding distinct residue discs over $1,2$ after
taking square roots. More precisely the relative change
of a local parameter can be made arbitrarily small on
a fixed closed collar by enlarging $C_1$, using
\eqref{eq:mc-contact} and the analogous linear expansion
of $y-y(L)$ there. This proves the lemma.
\end{proof}

\section{Smoothing all the joins over one local field}
\label{sec:glue}

We now prove Proposition~\ref{prop:repeat}. The joining parameters
will be $\epsilon^2,\rho^2$, with
$v(\epsilon),v(\rho)$ both greater than a sufficiently large
fixed multiple of $H$. The two parameters have independent
depths. The letter $H$ here is the integer of
Lemma~\ref{lem:terminal}. A constant implicit in $O(H)$ will
never depend on $k$. All estimates use the nonarchimedean
maximum norm.

\subsection{Matching the end coefficients}
Use the choice of $T$ from Section~\ref{sec:mc} with $p_0=\infty$,
$q_0=0$ and $\alpha=\beta=1$, using the affine forms $1,x$.
Choose the closed point of degree $k$ to have a coordinate
which is a nonzero square in $\F_{p^k}$. This is possible by
counting squares and bounding all proper subfields by
$\sum_{i\le k/2}p^i$, and directly for $k=1$. Leave $t$
additional distinct nonzero rational coordinates for the nodes.
Lift the closed point to conjugate integral points $\xi_j$ of
the unramified extension, $1\le j\le k$, and denote the lifted
polynomial by $R$. The pairwise differences are units.
Lift the two end coefficients as
\[
     T_0=R f_0^2,\qquad T_4=x R f_4^2,
\]
using arbitrary monic lifts of the auxiliary irreducibles.
Write $a_{ij}=T_i'(\xi_j)$ for $i=0,4$. These are units
with $a_{4j}/a_{0j}$ a square.

Give the middle equation at $j$ a scalar so that its two
end coefficients, of degree two as affine polynomials,
are
\begin{equation}\label{eq:endsV}
             V_{ij}(X)=a_{ij}(u_{ij}X+v_{ij})^2
                          \qquad(i=0,4).
\end{equation}
Both constants and slopes are units. This is possible since
the quotient of the leading constants of the original two
squares is a fixed rational number and we may split its
square root. For example multiply a fixed $V$ by $a_{0j}$
divided by the leading coefficient of its constant term.
The scalar is a unit. Scale $U_j$ to match $V_j(0,y)$
in its leading quartic. Its two end coefficients then read
\[
                U_{ij}(w)=a_{ij} Z_{ij}(w)^2,
                  \qquad [w^{12}] Z_{ij}=v_{ij}.
\]
The top coefficient specifies the sign. Choose the fibre of
$T$ at $\xi_j$ to match the top quartic of $V_j$. Prescribe
\begin{equation}\label{eq:matchslope}
             T_x(\xi_j,c)=[X^2]V_j(X,c)\ne0 ,
\end{equation}
a unit since $c$ is a simple ramification contact of the
horizontal map. These are exactly the prescriptions allowed
in Lemma~\ref{lem:g-trunk}. In the proof of the finite-field interpolation lemma the two auxiliary irreducibles can be chosen before prescribing $u,c,\gamma$. We use this order here. On each arm the ratio determining each inner contact root is independent of the arm scalar. Choose the roots and all fixed terminal data over the split ground field. The interpolation on one arm can then be transported to the other arms by the unramified conjugations.
The prescriptions use only the residues of
$f_0,f_4$ and the chosen constants. Lift the middle coefficients
of $T$ by interpolation with these exact prescriptions and
the exact $t$ ordinary nodes at the lifts of the auxiliary
coordinates. Its normalization and the normalization after
adjoining $\sqrt y$ have good reduction with all contacts
separated. The latter assertion follows from the description
of the branch points in Lemma~\ref{lem:g-trunk}, using the
unit test at the double zeros and poles as before.
All choices on the $k$ arms are made compatibly with unramified
conjugation.

Here is an explicit equation on the smoothed line. Near $\xi_j$
write
\[
       s_j=x-\xi_j,\qquad X=s_j/\epsilon^2,\qquad w=X/\rho^2.
\]
Use for each end coefficient $i=0,4$ the polynomial
\begin{equation}\label{eq:gl-end}
 F_i=L_i f_i^2\prod_j S_{ij}(s_j)^2,\qquad
 S_{ij}(s)=s^{14}+\epsilon^{27}
           \left(u_{ij}X^{13}+\rho^{24}Z_{ij}(w)\right),
\end{equation}
where $L_0=1,L_4=x$ in this affine coordinate.
Here $f_i$ is from $T_i$, so the full squared polynomial has
degree $(n-k-1)/2+14k=(N-1)/2$ before squaring.
The power 14 accounts for the odd contact on the central
component. Taking the product of the corresponding monic
polynomials gives an equation of the required shape over
$\Q_p$.

\subsection{The middle coefficients and their independent variations}
For each middle coefficient use arbitrary triples of sections
$T_i,V_{ij},U_{ij}$ of degrees $n,3,24$ satisfying only the
two matching equations at every join. Initially use the data
just obtained. Suppress $i$; write $R_j=R/s_j$,
$V_{j,l}=[X^l]V_j$ and $U_{j,l}=[w^l]U_j$. Define
\begin{equation}\label{eq:gl-middle}
 F=R^{27} T+\sum_j R_j^{27}\epsilon^{54}
       \left(\sum_{l=0}^2 V_{j,l} X^{24+l}
                     +\sum_{l=0}^{23} U_{j,l}\rho^{48} w^l\right),
\end{equation}
with the corresponding $X,w$ in each summand. In this formula
$V_{j,3}=T(\xi_j)$ and $U_{j,24}=V_{j,0}$. All terms are
polynomials of degree at most $N$. In the next paragraphs
$F$ again denotes the entire bihomogeneous equation.
The three expressions for it in the central, middle and
terminal frames are
\begin{equation}\label{eq:gl-frames}
 \frac F{R^{27}},\qquad
 \frac F{R_j^{27}\epsilon^{54}X^{24}},\qquad
 \frac F{R_j^{27}\epsilon^{54}\rho^{48}},
\end{equation}
respectively. In the last frame $X=\rho^2w$.
They limit to $T,V_j,U_j$ on the complements of the joining
fibres. In particular in the middle frame
$S_{ij}/(\epsilon^{27}X^{12})$ equals
$\epsilon X^2+u_{ij} X+Z_{ij}(w)/w^{12}$. All factors from
other arms in the end coefficients are units tending to one
after removing the indicated scalar. In the terminal frame
the corresponding factor is
$\epsilon\rho^4 w^{14}+u_{ij}\rho^2 w^{13}+Z_{ij}(w)$.
The contribution to a middle coefficient from a different arm,
in the central frame, is divisible by $\epsilon^2$ and regular
near this arm. Passing to the middle frame multiplies it by
$X^3$, and passing further to the terminal frame by $w^{24}$.
These observations check the limits, including the end terms.

There are useful integral expressions also across the joins.
At the outer join of an arm take $s=s_j$, $r=1/X$ so
$sr=\epsilon^2$ and use the central frame. The contribution
of that arm to either end, after removing the factors from
$f_i,L_i$ and the other arms, is
\begin{equation}\label{eq:match-end}
 \frac{S_{ij}^2}{s^{27}}=s+2\epsilon W(r)+r W(r)^2,
 \qquad W(r)=u_{ij}+r Z_{ij}(w)/w^{12},
 \qquad 1/w=\rho^2 r .
\end{equation}
A middle coefficient has the form
\[
  T_i(\xi_j+s)+V_{j,2}r+V_{j,1}r^2+V_{j,0}r^3
  +r^3\sum_{l<24} U_{j,l}(\rho^2r)^{24-l}
  +\epsilon^2\,(\text{regular term}).
\]
At the inner join use the middle frame, $s=X$, $r=1/w$,
$sr=\rho^2$. For the ends use the square of the middle
expression just computed following \eqref{eq:gl-frames}, with
the other factors. For a middle coefficient one gets
\[
 s^3 T_i(\xi_j+\epsilon^2s)+\sum_{l=0}^2 V_{j,l}s^l+
          \sum_{l<24} U_{j,l} r^{24-l}
       +s^3\epsilon^2\,(\text{regular term}).
\]
In both displays regular terms have integral power series
apart from the bounded coefficients of the component data.
Indeed the only variable denominators on the central discs
come from differences with the other $\xi$'s and are units.
The two axes at a join carry the two component equations in
their respective trivializations when the two small parameters
are put equal to zero. In particular the derivatives along
the axes are the indicated component derivatives.

\subsection{Keeping the nodes}
We allow variations only in the matching triples of middle
coefficients. Their independent value data are as follows:
one value of the varied equation at each of the
$t+7k+66k$ component nodes, and one value at each of the
$3k$ double contacts. A contact value is common to both
sides of its join.
The linear map to these values has a right inverse of norm
$p^{O(H)}$, in the maximum of the coefficient norms.

Here is a verification. Divide a variation by $y$ on the
middle component. Forms of bidegree $(3,2)$ restrict onto
all degree-eight sections on $V_1$, since the kernel
sheaf is $\mathcal O(2,0)$ and its first cohomology vanishes.
First interpolate the six intersections. The equation of
$V_1$ times a binary quadratic in $X$ then adjusts the
self-intersection value on $V_2$. A multiple of the equation
of $V_2$ by a form of bidegree $(1,0)$ adjusts the value at
$(0,1)$. A multiple of the equation of $V_1$ by a quadratic
vanishing at the projection of the self-intersection adjusts
the values at $(0,2)$ and $(\infty,c)$ independently.
All evaluations here use $y$ nonzero and finite. This
works integrally outside a fixed finite set of primes.
Pass the two resulting full matching polynomials to the
central and terminal components.

On $T$ one can interpolate the full middle data at the
$\xi_j$ and the node values at the $t$ other coordinates
by integral interpolation, since all differences are units.
On each $U$ extend the matching polynomial by the top
coefficient. To adjust the node values it suffices to add
$y$ times forms of bidegree $(22,2)$ in the affine $w$
trivialization. They do not affect the matching polynomial.
The kernel of evaluation at the nodes has dimension three:
by adjunction the forms vanishing at the nodes restrict to
regular differentials on the normalization. Indeed the
residue on the two branches of a node has at most simple
poles, whose residues vanish exactly for a zero of the
form there. Restriction to the dualizing sheaf is an
isomorphism on sections by the cohomology of
$\mathcal O(-2,-2)$. Hence the evaluation has rank
$23\cdot3-3=66$. The inverse of one nonsingular minor
has the asserted bound by Lemma~\ref{lem:terminal}.
All these splittings can be made on a representative arm
and conjugated. The central interpolation commutes with this
conjugation. In particular there is no averaging by an
integer depending on $k$.

For clarity we spell out the simultaneous implicit equations.
An interior component node is given two position variables
in its own frame, with the three equations consisting of
the value and the two first derivatives. At a double
contact write $d$ for the common $y$-value, $\mu=\epsilon$
or $\rho$ as appropriate, and put
\[
       s=\mu q,\qquad r=\mu/q.
\]
In the joining frame of the preceding displays denote
the resulting expression by $\Phi(q,y)$. The equations are
\begin{equation}\label{eq:gl-crit}
          \Phi=0,\qquad \Phi_y=0,\qquad
                          \mu^{-1}\Phi_q=0 .
\end{equation}
The last function is regular at $\mu=0$, because every
term depending on $q$ contains $\mu$. At the original
data and zero joining parameters the last equation at $d$
is
\[
                  A-B/q^2=0 ,
\]
where $A,B$ are the derivatives at $d$ in the respective
$s,r$-directions on the two components. At the outer
contact they are equal units by \eqref{eq:matchslope}.
At an inner contact $A$ is a unit and $B$ is nonzero of
valuation $O(H)$. The matching scalar cancels in $B/A$;
include the necessary square roots among the terminal data.
Choose the two signs at the inner join to give distinct
$q$'s, with difference of valuation at most $O(H)$. This
is possible since the larger norm of the sum and difference
of two roots is the larger root norm at an odd prime.
All these choices and the contact centres are compatible
with unramified conjugation.

At zero joining parameters the first equation in each group
has zero position derivative. Taken together their coefficient
derivatives are exactly the evaluations just split. The last
two derivatives in the position variables are invertible:
at the interior nodes by the Hessians, and at the contacts
by triangularity with diagonal $\Phi_{yy}$ and $2B/q^3$
in the order $y,q$. The inverses have norm $p^{O(H)}$.
Restrict the coefficient variables to the image of our
right inverse. We have obtained a square invertible linear
system, whose inverse has the same kind of bound.
The central interpolation uses only inverses of unit differences. In maximum norms the inverse of the simultaneous linearization has the block form $\left(\begin{smallmatrix} I&0\\-J^{-1}L&J^{-1}\end{smallmatrix}\right)$, with $J$ the direct sum of the position blocks. Its bound involves a fixed number of operator norms even when the residue characteristic divides the number of arms.

In these assertions the entire Taylor series of the
simultaneous system has degree-$m$ coefficients bounded
by $p^{C(m+1)H}$ for a fixed $C$, including the two
joining parameters as variables. To see this expand
on discs of radius $p^{-C' H}$ in the positions and
parameters. At a central node the other root differences
are units. At interior points of the middle component
the coordinate is a unit. At terminal nodes $w$ has
size at most $p^{O(H)}$ and the factors
$\epsilon^2\rho^2 w$ lie in the unit disc. At the
contacts $q$ and $q^{-1}$ have size at most $p^{O(H)}$.
The explicit joining formulas give bounded coefficients
on these discs, increasing $C'$ first. Products over
other arms are products of units with integral expansions
there: in $S_{ij}(s)/s^{14}$ at a unit $s$, all terms
after the constant are small, each carrying a positive
power of $\epsilon$. Powers of integral arguments, of
any degree, have integral binomial coefficients. Finally
the interpolation maps only cost $p^{O(H)}$.
This proves the Taylor estimate by rescaling the discs,
including after the indicated division in \eqref{eq:gl-crit}.

Consequently, given any fixed $C_2$ sufficiently large,
there is a fixed $C_3$ such that
\[
           v(\epsilon),v(\rho)>C_3H
\]
suffices to solve all equations with all corrections bounded
by $p^{-C_2 H}$. Indeed on that ball subtract the initial
inverse times the equations. The constant displacement is
at most $p^{-C_3H+O(H)}$, and the linear error and all
nonlinear Lipschitz constants are less than one by the
Taylor bound. The unique fixed point in these variables is
Galois compatible. All contact solutions for nonzero parameters
are ordinary nodes: the Hessian determinant in $y,q$ is
$\mu$ times the determinant of the two position rows of
the last equations, which stays nonzero. All prescribed
nodes have distinct finite horizontal coordinates by the
disjoint scales and the choice of signs. Their $y$-values
are nonzero and finite.

The terminal equations in the last frame are as close to
$U_j$ on $|w|\le p^{(D+1)H}$ as required in
Lemma~\ref{lem:aff-stable}: after fixing $D$ first increase
$C_2$ and then $C_3$. The extra nodes upstairs over the
double zeros and poles there persist. Indeed on this disc
the end formula is a unit times the square of a perturbation
of $Z_{ij}$, with the indicated simple roots continuing
by Hensel's lemma. The derivative of the equation with
respect to the local boundary coordinate on the $y$-line
stays nonzero there. The same unit test works on the smooth
parts of $T,V$ off the joining discs.

These constructions give points in the rational incidence
chart of \eqref{eq:twomodel}. If necessary make an
arbitrarily small perturbation \emph{in that chart} to
belong to any required dense open, including the ordinary
locus of Proposition~\ref{prop:twogalois}. This is possible
because the distinct node coordinates parametrize the
unordered set by interpolation. The conditions used below
are open at fixed nonzero scales. More explicitly, retain
the positions of the nodes in the indicated small balls
and the same coefficient precision in the three frames
and on the overlaps. For \eqref{eq:match-end} retain the
end coefficient as a unit times a square divided by
$s^{27}$ on the punctured disc. The unit factors are
unchanged modulo the maximal ideal. For each fixed $g$
and fixed scales all these conditions follow by continuity:
a changed polynomial divided by a fixed power of $s$ on
$|\mu|^2\le |s|<1$ is bounded by the coefficient change
times a finite constant. Equivalently distribute each
Laurent polynomial into the $s$ and $r$ terms using
$sr=\mu^2$. The power series denominators from the other
arms have integral expansions of norm one for $|s|<1$. The precision in this final open may
depend on $g$.

We record the topology used for this last perturbation. Fix the nonzero scales and the component centres. In each joining frame a coefficient change is a Laurent series in $s$ with a bounded pole order, multiplied by power series with integral coefficients coming from the other centres. Replace each $d_{-m}s^{-m}$ by $d_{-m}\mu^{-2m}r^m$. At the inner join also put $r=p^{D'H}r'$. The resulting series on the open bidisc has coefficient sup norm bounded by a finite constant times the original change. This constant may depend on the dimension and the fixed scales. Thus the final ball in the incidence chart can enforce any prescribed coefficient precision in both axes simultaneously, including the precision on the two linear terms used below. No further increase of the joining depths is involved.

\subsection{The annuli in the normalization}
We describe the inverse images of the standard decomposition
of the horizontal line. For an outer join the open annulus
is $sr=\mu^2$, $v(s),v(r)>0$. For an inner join take
$v(s)>0$, $v(r)>DH$. Work over the completed algebraic
closure. Annuli are measured in valuation units. We record
the local calculation, as replacing a normalized double
contact by two parallel edges would give a different lattice.

At an outer join the three residue classes of points on the
$y$-line are $0,\infty,c$. At an inner join they are $1,2$.
On the indicated annuli the classes separate and their degrees
are respectively $(1,1,2)$ and $(2,2)$. Indeed away from the
terminal equation all data are integral and the residual
factors at the joins are relatively prime. On an inner join
the coefficients coming from $U$ after the common constant
have size at most $p^{O(H)}|r|$. Take $D$ sufficiently large.
One can use ordinary monic factor lifting on every closed
subannulus, with a projective coordinate keeping all the
roots finite. The factors agree by uniqueness.

At $0$ the simple branch is a graph over the annulus.
Its value of $y$ is the end coefficient times an analytic
unit with constant nonzero reduction. This follows by
solving the equation for its constant coefficient, since
the linear coefficient in $y$ is a unit on this branch.
By \eqref{eq:gl-end} in the central frame this is $s^{-27}$
times a square times such a unit. The identical assertion
holds for $1/y$ at $\infty$. Units with constant nonzero
reduction have analytic square roots here. Thus the
normalized cover on each of these two branches is obtained
by adjoining $\sqrt{s}$, including across any zeros of
the square. It is a single invariant annulus. Its ends
are not interchanged.

Consider a double class $d$. In the monic quadratic for
this class complete the square, writing the local equation
as $z_0^2=\Delta(s)$, with $z_0$ a translated coordinate
on the $y$-line. In the joining charts its linear terms
on the two axes at zero smoothing parameters are the same
nonzero unit multiple of $A s$ and $B r$ from
\eqref{eq:gl-crit}. This follows by evaluation at the
double point: the constant of the quadratic, with a
minus sign, gives the linear part of the discriminant
divided by four. After solving the equations we have on
the annulus a convergent Laurent expansion
\begin{equation}\label{eq:gl-disc}
   \Delta(s)=D_0+D_1s+D_{-1}r+
                   \sum_{i\ge2}(D_i s^i+D_{-i}r^i).
\end{equation}
We use $D_i$ only locally in this calculation.
The linear coefficients have norms $|A|,|B|$.
For $i\ge2$ the higher terms are strictly smaller in
Gauss norm than the linear terms on their corresponding
sides at every interior radius, also after applying
$s\,d/ds$.

We justify the bounds including near the ends. At an outer
join the coefficients before lifting the coprime factors
are integral in both disc coordinates. The contributions
of $U$ away from its top coefficient carry powers of
$\rho^2$. The selected factor lift is a power series in
the coefficient perturbations with integral coefficients,
by the unit resultant. Thus all the positive and negative
axis coefficients are integral, and the two linear
coefficients are units. At an inner join replace $r$ by
$p^{D' H}r'$ for a fixed $D'$ large enough that all
perturbations from $U$ in positive powers of $r'$ have
integral, even small, coefficients. The same argument gives
integral coefficients in $s,r'$. Replacing mixed monomials
by pure ones uses $s r'=\rho^2/p^{D'H}$, as small as needed.
In particular the linear coefficients before returning to
$r$ agree with their zero-scale values to any preassigned
precision $p^{-C H}$ by taking the corrections small and
the depths large. We have $|D_i|\le1$ and
$|D_{-i}|\le p^{D'iH}$ for $i\ge2$, whereas
$|D_{-1}|\ge p^{-C' H}$ for a fixed $C'$. Increasing $D$
beyond $2D'+C'+1$ proves the bounds. The choices are in
this order: $D',C'$ depend only on the component data,
then choose $D$, then the precision and joining depths.
Factor lifting may be carried out on open bidiscs using
formal series with the indicated integral coefficients,
or on smaller closed bidiscs and then by uniqueness.

Let $s_0=\mu q$ be the horizontal coordinate of the
persistent node. It lies in the annulus. Its double zero
in $\Delta$ implies
\[
             |D_1s_0|=|D_{-1}\mu^2/s_0|,\qquad
             |D_0|\le |D_1s_0| ,
\]
by taking first the logarithmic derivative and then
the value. More precisely, on the entire annulus
\begin{equation}\label{eq:gl-factor}
          \Delta(s)=D_1(s-s_0)^2/s\cdot(1+\theta),
                         \qquad |\theta|<1 .
\end{equation}
To verify this put $t=s/s_0$ and divide by $D_1s_0$.
At radius one the derivative equation makes the coefficient
of $t^{-1}$ congruent to one, and the value equation
makes the constant congruent to $-2$. Thus the difference
from $(t-1)^2/t$ has Gauss norm strictly less than one.
At every other radius the difference is strictly smaller
than the dominant term as well, by the bounds just proved.
It is divisible analytically by $(t-1)^2$ at $1$. Apply
multiplicativity of the Gauss norms after this division
to get \eqref{eq:gl-factor}. No assumption about the
relative sizes of the two joining parameters is used.

The normalization is therefore the connected annulus
given by adjoining $\sqrt{s}$, of half the horizontal
length. Indeed after dividing by the double zero and
extracting the unit square root we get this explicit
degree-two parametrization, finite and normal and
generically one-to-one onto the indicated quadratic.
Since $y$ has constant nonzero reduction here, adjoining
$\sqrt y$ gives two copies of this annulus.

\subsection{The metric and the integral lattice}
Set $e=v(\epsilon)$, $f_*=v(\rho)$. On the central
affinoid obtained by removing the residue discs of the
$\xi_j$, the central frame gives, after normalization,
smooth reduction given by the corresponding open of
the normalization of $T$. The same holds on adjoining
$\sqrt y$ and normalizing. On $|X|=1$ one gets the
normalized open pieces of $V_1,V_2$ and their normalized
covers. Indeed all local singularities of the reductions
away from the omitted fibres are the stated ordinary
nodes with horizontal singular sections. Blowing up
these sections separates the two branches with smooth
reduction, as is seen in the two usual charts by the
distinct tangent lines. At the boundary zeros and poles
upstairs use the square formula, or the identical blowup.
There are no other singularities on these opens by the
good component reductions. Each connected smooth
reduction here gives one vertex. The tubes of retained
smooth points are open discs, and the missing points
of the smooth compactification give precisely the ends
just computed. These are the usual residue-disc and
annulus descriptions of a semistable vertex set
\cite[\S\S3--4]{BPR}.

At the inner end use Lemma~\ref{lem:aff-stable} on the
enlarged terminal disc and overlap on the collars
$DH<v(1/w)<(D+1)H$. It preserves $|w|$ there and the
four labelled directions. Make the cut at $\tau$ strictly between
$DH$ and $(D+1)H$. The attachment on the
$L$-side of a terminal component, $L=P,Q$, has length
\[
     \frac{2f_*-\tau}{2}+\frac{\tau-v(c_L)}2
                           = f_*-\tfrac12 v(c_L).
\]
The second summand measures the path from the pointed
vertex to the cut in the disc $z_L$, by \eqref{eq:mc-contact}.
The first comes from the normalized annulus. One may
equally make the cut anywhere in the overlap.
The outer double contact contributes length $e$.
The two simple classes give invariant edges from the
central vertex to the vertex over $V_1$. This vertex
is fixed and the two vertices over $V_2$ are exchanged.
The latter are bivalent and may be suppressed. The
central vertex is fixed since the normalized covering
of $T$ is connected. In summary there are $k$ signed
cores, each with two attachments to fixed vertices and
with the following lengths:
\begin{equation}\label{eq:gl-len}
          Hh_i,\qquad
          f_*-\tfrac12v(c_P),\qquad
          f_*+e-\tfrac12v(c_Q).
\end{equation}
A sign on an edge ending at a fixed vertex is immaterial.
All fixed vertices are connected by invariant edges.
The listed pieces cover the full horizontal line and all
branches over it. As a genus check the central cover has
genus $2(3(n-1)-t)+k=2g-9k$. Each connected signed
lifted core has first Betti number five. Upon contracting
this core to a vertex the arm adds six edges and two
vertices, hence four further cycles. This gives exactly
the total genus $2g$.

By \eqref{eq:two-top} the map to the Prym induced by
$1-\iota$ is onto on integral homology and hence on all
Tate modules by comparison, using a finitely generated
field of definition. By Lemma~\ref{lem:tate} it is onto
on integral periods at every prime and hence integrally.
Thus the image of the Prym period lattice under inclusion
is $(1-\iota)$ of the integral flows. Here it equals
the full integral minus lattice. Indeed for any anti-invariant
flow choose a chain $c$ on one edge of each exchanged
pair, zero on the invariant edges, with $c-\iota c$
equal to that flow. Its divergence is invariant. By adding
invariant chains along pairs of lifted paths to a fixed
vertex, cancel the common divergence at each pair of
exchanged vertices. This is possible integrally, taking
one path and its conjugate. The remaining divergence,
of total sum zero, is supported on fixed vertices.
Cancel it on a spanning tree of the invariant edges.

Every anti-invariant flow is zero on the fixed edges,
and the paired currents cancel at every fixed vertex.
Thus the arms are independent. By Lemma~\ref{lem:signed}(ii)
and halving the polarization we get the exact metric in
Proposition~\ref{prop:repeat} if the last two lengths of
\eqref{eq:gl-len} equal $Ha,Hb'$ for the desired form
$B(h,a,b')$. Choose rational $1<h_i<2$ and $a,b'-a$
larger than a sufficiently large absolute constant. Set
\[
       f_*=Ha+v(c_P)/2,\qquad
       e=H(b'-a)+(v(c_Q)-v(c_P))/2 .
\]
Both exceed $C_3H$. They can be made integral by a further
power substitution as in Lemma~\ref{lem:terminal}. Use
$\rho=p^{f_*}$, $\epsilon=p^e$. These choices, the field
to be split and the lower bound on $p$ work for every $k$.
The positive hull under scalar multiplication of this open
set of forms is an open cone. All estimates used to select $D',D,C_2,C_3$ involve only the fixed algebraic list and the interval $1<h_i<2$. Write $|v(c_L)|\le c_*H$. We may impose $a,b'-a>C_3+c_*+1$ before taking the positive scalar hull. For a rational target $B=rB(h,a,b')$, the rational inverse parameter map and the strict inequalities allow $r$ to be positive rational. A final power substitution makes the two depths and $H/r$ integral. The multiplier in the proposition is then $H/r$. Only the final parameter neighbourhood and the auxiliary local splitting extension need vary with the number of arms.
This proves Proposition~\ref{prop:repeat}.

\section{Specialization over the rationals}
\label{sec:choose}

\subsection{Disjointness at all primes}
\begin{lem}\label{lem:mon-simple}
Let $g\ge4$ and let $\ell$ be a prime. The group
$\Sp_{2g}(\Z_\ell)$ is topologically perfect. Its only finite
simple quotient, with the map unique up to isomorphism, is
\[
              L_{g,\ell}=\operatorname{PSp}_{2g}(\F_\ell).
\]
These groups are pairwise nonisomorphic for distinct pairs
$(g,\ell)$ in this range.
\end{lem}
\begin{proof}
Primitive transvections $T_v(1)$ topologically generate.
Indeed powers supply each $\ell$-adic parameter, and over
the residue field transvections generate by symplectic
basis completion. One can take a vector to any vector
pairing nontrivially with it by a transvection in their
difference, using an intermediate vector for orthogonal
vectors. After fixing a vector the same operation on
its partners uses differences orthogonal to it. If
necessary use a translate of one partner by that fixed
vector as an intermediate partner. Continue on the
orthogonal complement. At any positive congruence depth
$j$, division of $U-1$ by $\ell^j$ and removal of the
symplectic matrix on the right gives a symmetric matrix
modulo $\ell$. The squares $vv^{\mathsf t}$ span all
such matrices by coordinate vectors and pair sums.
Transvection powers therefore correct the residue
successively at every depth. The $T_v(1)$ are conjugate,
and for three members $x,y,z$ of a Lagrangian basis
one has, suppressing the parameter one,
\[
        T_{x+y+z}T_xT_yT_z=T_{x+y}T_{x+z}T_{y+z}.
\]
Thus the common class satisfies $4c=3c$ in the topological
abelianization.

The congruence kernel is pro-$\ell$, and the scalar centre
of the finite symplectic group is abelian. Both die in a
nonabelian simple quotient. For completeness, the
projective symplectic action on lines is faithful and
primitive. The stabilizer of a line has two other orbits,
the other orthogonal lines and the nonorthogonal lines, by
extension of bases. Both orbital graphs are connected by
a common orthogonal or a common nonorthogonal line.
Consequently a block containing two distinct lines
contains all lines. A nontrivial normal subgroup must be
transitive. Transvections in one line form an abelian
normal subgroup of its stabilizer, and their conjugates
generate. By transitivity these conjugates all have the
same image modulo the normal subgroup. Thus the quotient
is abelian and hence trivial, proving simplicity.

For fixed $\ell$ the orders increase strictly with $g$,
by counting symplectic bases. For $\ell\ne q$ suppose
$L_{g,\ell}\simeq L_{h,q}$ with $g\ge h\ge4$. The Siegel
unipotent subgroup with symmetric upper block gives an
elementary abelian $\ell$-subgroup of rank $r=g(g+1)/2$
in the first group. Pull its image back to $\Sp_{2h}(\F_q)$.
Commutators of lifts give an alternating pairing with
values in the centre, of order at most two. This pairing
is trivial for odd $\ell$. In all cases there is a
subspace of rank at least $\lceil r/2\rceil$ with
commuting lifts. Those lifts are semisimple since their
orders divide $2\ell$ when $q$ is odd and $\ell$ when
$q=2$. Over an algebraic closure they lie in one
symplectic torus. Indeed pair the common character spaces
for inverse characters, using symplectic bases on the
self-inverse spaces. The image of this torus in the
projective group has dimension at most $h$, hence
elementary $\ell$-rank at most $h$. This contradicts
$\lceil g(g+1)/4\rceil>g\ge h$.
\end{proof}

Write $G_c=\Gal(\overline\Q/\Q(\mu_\infty))$ and let
$\Q^{\rm sol}$ denote the compositum of the finite
solvable Galois extensions of $\Q$.

\begin{lem}\label{lem:mon-product}
Consider any list of principally polarized abelian varieties
$A_i/\Q$ of dimensions $g_i\ge4$ with individual images
$\GSp_{2g_i}(\widehat\Z)$. Call distinct indices of the same
dimension \emph{linked at $\ell$} if the joint image of
$G_c$ on the two quotients $L_{g_i,\ell}$ is the graph of
an isomorphism. If there are no links, then
\[
 \rho_{(A_i)}(\Gal(\overline\Q/\Q^{\rm sol}))
       =\rho_{(A_i)}(G_c)
       =\prod_i\Sp_{2g_i}(\widehat\Z).
\]
Over $\Q$ the image is the full group of tuples of
similitudes with common multiplier.
\end{lem}
\begin{proof}
The image of $G_c$ on each individual adelic module is
the full symplectic group by the cyclotomic multiplier.
Consider its joint image as a closed subdirect product
over the pairs $(i,\ell)$. If it is proper, one finite
subproduct has proper projection. Choose a shortest one.
The product of all but its last factor and its last factor
have a common nontrivial profinite quotient on which their
maps agree. Indeed quotient each by its intersection with
the subdirect product, embedded on that side alone. These
intersections are closed and normal, and the subdirect
product identifies the two quotient groups. Pass to a
nontrivial finite quotient and then a simple quotient.
It is nonabelian by perfection, so the map from the
first side factors through a single coordinate, since
the coordinate images commute and are normal.
Lemma~\ref{lem:mon-simple} now gives a link. This proves
the equality for $G_c$.

Every closed derived group in the successive derived
series of the absolute Galois group maps onto a group
containing this perfect product. The intersection still
does so by compactness. This intersection is the common
kernel of all finite solvable quotients, since each
quotient by a term of the series is prosolvable.
Finally the cyclotomic multiplier is surjective over $\Q$.
\end{proof}

\begin{lem}\label{le:private}
Suppose $A/\Q$ has full adelic image in dimension at
least four and positive potential toric rank at a
prime $p$. There is a finite set of coefficient primes
depending just on $A,p$ such that $A$ cannot be linked
outside this set to any full-image variety of the same
dimension with good reduction at $p$.
\end{lem}
\begin{proof}
Pass locally to a finite extension with split semistable
reduction, with valuation giving a uniformizer value one.
On inertia for this extension and $\ell\ne p$ the
monodromy operator is the period pairing times the
$\ell$-component of the tame character. We recall the
integral argument to see the finite exceptional set.
Over the maximal unramified extension, the good abelian
part has $\ell$-divisible points and rational $\ell$-power
torsion by properness and finite \'etale multiplication
over the strictly henselian valuation ring. Its points lift
to the Raynaud extension since the torus is split. Their
lifts have integral tropicalization, by \cite[\S4]{ArBR}
over a finite unramified subextension. Correct it to zero
by uniformizer powers in the torus. A point of tropicalization
zero can now be divided by dividing its abelian component
and correcting the lift with torus units. The units are
$\ell$-divisible by Hensel's lemma. The same correction
applied to a lift of a torsion point produces a torsion
lift, so the whole $\ell$-power torsion of the extension
is unramified.

Each period differs from a torus point of uniformizer
powers by a point of tropicalization zero. Taking
division points in \eqref{eq:tate} thus gives
$1+t_\ell N_\ell$ on inertia. Here $t_\ell$ surjects
onto $\Z_\ell(1)$ by taking roots of a uniformizer,
$N_\ell^2=0$, and the map from the period quotient to
the torus Tate module is represented in dual bases by
the integral length matrix, using the principal
polarization. Both modules are primitive at the
respective ends of the filtration. A fixed entry of the
matrix is nonzero because there is positive toric rank.
Outside $p$ and the prime divisors of this entry the projective
residual image of inertia is therefore nontrivial.

If a link holds, conjugate its equality on $G_c$ by
any element of the absolute Galois group. The linking
isomorphism must intertwine the two conjugation actions
on the simple groups, by surjectivity on $G_c$.
The second action is trivial on inertia by good reduction,
whereas the first is nontrivial there, since a nonidentity
inner element has nontrivial conjugation action. This is
a contradiction.
\end{proof}

\subsection{Fixing the tests once for every dimension}
\label{sec:uniform}
Partition the dimensions into the singletons
$4,\ldots,1799$ and the range $g\ge1800$. In the latter
use Proposition~\ref{prop:repeat} and put
$k_g=\lfloor g/1800\rfloor$. In each singleton use
Proposition~\ref{pr:tr-metric} in a fixed integral basis
of its index-two lattice, and put $k_g=1$.
In particular
\begin{equation}\label{eq:kg}
                        k_g\ge g/3600
\end{equation}
in both cases. Changing a basis by a fixed rational
matrix with nonzero determinant takes the open of
quaternary forms to an open with rational inverse.
In each of the finitely many classes $a$ choose one
test list as in Proposition~\ref{pr:joint-transfer},
inside the open available in that class. Denote the
corresponding constant by $\tau_a$.

Fix also a nonnegative integer $w$ and a finite set $S$
of primes to be avoided. Use $w+1$ copies of each list
on pairwise disjoint sets of rational primes outside $S$.
They can be chosen before specifying any upper bound
on the dimensions. Indeed take sufficiently large primes
splitting completely in the compositum of the finitely
many required fields. For a test in one class prescribe
the corresponding local open in that class, and good
reduction on all other classes. There is a common prime
threshold for the latter condition: for the finite
singletons take any fixed rational smooth member of each
family and spread it out, and for the remaining range
use the last assertion of Proposition~\ref{prop:repeat}.
At primes in $S$ one can impose further nonempty local
opens on the parameter spaces.
In a singleton the positive scalar in \eqref{eq:joint-tests}
can be kept constant throughout its local open. For
instance take a local parameter at the chosen divisor
of valuation one as in Proposition~\ref{pr:tr-metric}.
On a finite lift, the order of the upper parameter is
then the reciprocal of the fixed ramification index.
This follows by removing the zeros and poles of the unit
in the pullback of the lower parameter. For the infinite
class the scalar is $H$ from Proposition~\ref{prop:repeat}
and is common to all its dimensions.

Suppose now we have any collection of rational members
satisfying these local conditions, with full joint
symplectic image on $G_c$. Fix a finite product of
positive powers and an additional factor $D$ for which
$|\mathcal B(D)\setminus S|\le w$. In each class $a$
represented in the product at least one copy of the
list misses all bad primes of $D$. All the other classes
have good reduction throughout that copy. Thus we can
include their factors temporarily in the additional
variety and apply Proposition~\ref{pr:joint-transfer}.
Writing $N_a$ for the sum of the dimensions with
multiplicity in class $a$, we obtain
\[
       \log p(Z,\lambda_J|_Z)>
                  4\tau_a N_a/3600\qquad(N_a>0).
\]
We have proved the required simultaneous estimate, for
example with
\begin{equation}\label{eq:kappa}
            \kappa=\frac{\min_a \tau_a}{900\cdot1797}.
\end{equation}
This number does not depend on $S,w$. The only
dependence on the distribution of bad primes is which
preassigned lists survive. The lattices used for one
class are common to the whole surviving list in that
class. The maximum over the nonempty classes suffices.

\subsection{A direct choice of a countable family}
\label{sec:direct}
We give first an argument requiring no uniformity in
specialization of a growing tuple. Use an open of
affine space on each rational parameter space. Each
family is non-isotrivial by its geometric image, and its
arithmetic adelic image is full by the cyclotomic
multiplier. By \cite[Theorem~1.1]{birLSTX} a set of
height density one of its rational parameters has full
adelic image. Indeed the index in that theorem is one
by perfection in Lemma~\ref{lem:mon-simple}. We use
the standard projective height of $[1:x_1:\cdots:x_m]$.
Finitely many prescribed nonempty local opens can be
replaced by smaller residue boxes of positive density.
For example count primitive integer representatives in
a fixed real box and fixed primitive residue classes by
M\"obius inversion. In dimension $m+1\ge2$ the series
for the main term converges and is positive, with the
error $O(B\log(2B))$ in dimension two and $O(B^m)$
in higher dimensions. Hence the same density-one
assertion holds relative to such boxes.

Choose the parameters successively, for any prescribed
sequence of dimensions. For each new member reserve a
fresh prime, sufficiently large for good reduction to
be possible in every dimension, and impose a further
positive toric rank test there. Require good reduction
at each previously reserved prime. These prescriptions
are again finite at every step and consistent with the
fixed lists. For every previously chosen member in
the same dimension, Lemma~\ref{le:private} rules out
a link except at finitely many coefficient primes,
determined by the earlier choices.

To remove the remaining possibilities take the product
$m$ of these finitely many coefficient primes. If there
are none the next finite condition can be omitted. Form the finite representation of
the family modulo $m$ together with the old constant
representations at this level. Its image contains
$\Sp_{2g}(\Z/m)\times1$ by geometric monodromy.
By Hilbert irreducibility this whole finite image is
attained outside a thin set, of height density zero
on rational affine space. Indeed failure gives a lift to
a coset cover for a maximal proper subgroup of the finite
image. Apply \cite[Theorem~3.4.4]{HIT} to the inverse image
of this thin set under projection of affine coordinates
to projective space: the additional scalar is a free
variable, so the degrees of the covers are preserved.
For the specialization, taking commutators gives the
same first-only subgroup on $G_c$, by perfection and
the abelian multiplier. Thus there is no link at the
remaining primes either. All conditions can be met
simultaneously on a set of relative density one in
the indicated boxes. Any proper closed set can also
be avoided.

Apply Lemma~\ref{lem:mon-product}. The resulting joint
image is full on every finite sublist and on the
countable product by compactness. The members are
pairwise geometrically nonisogenous by the independence
argument in Proposition~\ref{pr:joint-transfer}.
If desired, in each infinitely repeated dimension one
can arrange Zariski density in the parameter space by
enumerating the proper closed subsets over $\overline\Q$
and avoiding the first $n$ at step $n$. The comparison
of Section~\ref{sec:uniform} proves Theorem~\ref{th:main},
including the upper estimate by Remark~\ref{rem:upper}.
Over $\C$ spread the curves, inclusion, polarization
and isogeny out over a finitely generated
$\overline\Q$-algebra. On a nonempty open the isogeny
and the polarization kernel are finite \'etale of
constant type. Specialize at a closed point, keeping
the prescribed factors constant. This proves the
same estimate for complex targets.

\section{A filtration and the cost of changing the metric}\label{sec:flags}

Write $\Pi_U$ for orthogonal projection onto $U$ and
$\|\cdot\|_{\rm HS}$ for the Hilbert--Schmidt norm. All volumes
and orthogonal projections use the ambient Euclidean metric. We
work with an arbitrary full lattice $L$ in $\R^n$. We recall
the canonical filtration of a Euclidean lattice
\cite{Gr}, in a form convenient for metric changes. For a subspace
$U$ spanned by vectors of $L$ put
\[
 d_L(U)=\log\operatorname{covol}_U(L\cap U),\qquad
 f_{L,b}(U)=b\dim U-d_L(U),\qquad
 h_L(b)=\max_U f_{L,b}(U).
\]
The zero subspace has value zero. The maximum is attained and
has a largest maximizer $F_L(b)$ under inclusion. Indeed bounded
covolume in any fixed dimension gives finitely many possibilities
by exterior powers. Further,
\[
 d_L(U+V)+d_L(U\cap V)\le d_L(U)+d_L(V)
\]
by taking a lattice basis of the intersection, extending in each
space, and using orthogonal projection and saturation in the sum.
Thus $f_{L,b}$ is supermodular and maximizers are closed under
sums and intersections. The spaces $F_L(b)$ are increasing. Indeed
for $b<c$ the gain of adding $F_L(b)$ to $F_L(c)$ at $c$ is
at least the gain of adding it at $b$ to their intersection.
Write $k_L(b)=\dim F_L(b)$. This step function starts at zero
and ends at $n$. The slopes are the breakpoints counted with
the multiplicities of the jumps. Their sum is
$\log\operatorname{covol}(L)$, by comparing the two ends of
the piecewise linear function $h_L$. In particular, a vector
of $L$ of norm at most $e^b$ belongs to $F_L(b)$, by adjoining
the vector and using the definition of the largest maximizer.

\subsection{Comparison of two filtrations}
Suppose $T$ is a linear map with
$\|T\|,\|T^{-1}\|\le e^{B}$ for $B>0$. Denote by $D_T(U)$ the
logarithm of the volume expansion on $U$. For $U\subset V$,
\[
 |D_T(V)-D_T(U)|\le B(\dim V-\dim U)
\]
by passing to the quotient norms. Hence
\begin{equation}\label{eq:interleave}
 F_L(b-B)\ \subseteq\ T^{-1} F_{TL}(b)\
                  \subseteq\ F_L(b+B).
\end{equation}
For the first inclusion, set $U=F_L(b-B)$,
$V=T^{-1}F_{TL}(b)$. The gain at $b$ on $TL$ in passing from
$TV$ to $T(U+V)$ is at least the gain at $b-B$ on $L$ in
passing from $U\cap V$ to $U$. Thus it is nonnegative. Use
maximality and then apply the result to $T^{-1}$.

Let $F=F_L(b)$. The amount lost by using $TF$ instead of a
maximizer on $TL$ satisfies
\begin{equation}\label{eq:gap}
 0\le h_{TL}(b)-h_L(b)+D_T(F)
 \le 2B\{k_L(b+B)-k_L(b-B)\}.
\end{equation}
Indeed the left hand expression is
$f_{L,b}(V)-f_{L,b}(F)+D_T(F)-D_T(V)$. The first difference is
nonpositive. Compare both expansions to the expansion on the
common subspace $F_L(b-B)$, using \eqref{eq:interleave}.

\subsection{Selecting one translate}
Throughout the proof of Theorem~\ref{th:small-tests} we denote
the test size $s$ by $g$, the fixed congruence level $M$ by $m_0$,
and take $n=gr$. Thus in the application we need only $g=4$,
irrespective of the dimension of the abelian variety.
Let $\Gamma=\Gamma_g(m_0)$ act on $\R^g\otimes\R^r$ on the
first factor. For an orthogonal projection $P$ write $P_{ij}$
for its $r$-by-$r$ blocks and set
\[
 A_P=g^{-1}\sum_i P_{ii},\qquad
 \Delta(P)=\big\|P-I_g\otimes A_P\big\|_{\rm HS}^2 .
\]
The subtracted operator commutes with all first-factor matrices.

\begin{lem}\label{lem:orbit}
Every full lattice has a $\Gamma$-translate $L$ such that
\[
                 \int_{\R}\Delta(\Pi_{F_L(b)})\,db\ll_{g,m_0} n .
\]
\end{lem}
\begin{proof}
Choose a uniform unordered pair of distinct indices. On it
apply an integral shear
$\left(\begin{smallmatrix}1&\pm m_0\\0&1\end{smallmatrix}\right)$
or its transpose, with sign and direction independent and uniform.
Write $T$ for this translate, $U=T^{\mathsf t}T$ and
$B=\log(1+m_0)$. Then $\|T^{\pm1}\|\le e^B$ and
$\mathbb E\log U=0$. Indeed the sign cancels the off-diagonal
entries of the logarithm, while transposition interchanges the
two diagonal entries whose sum is zero.

For a fixed projection $P$, put
$R(P)=\mathbb E\|PU(I-P)\|_{\rm HS}^2$. Then
\[
                         \Delta(P)\ll_{g,m_0} R(P).
\]
To see this, suppress tensoring by $I_r$ on matrix units.
On a given pair the random part of $U$ is the sum of
independently signed multiples of $m_0(E_{ij}+E_{ji})$ and
$(m_0^2/2)(E_{ii}-E_{jj})$. Use
$\|[P,U]\|_{\rm HS}^2=2\|PU(I-P)\|_{\rm HS}^2$ and take
variances. The $(i,j)$ blocks of the two commutators with the
unsigned matrices are $m_0(P_{ii}-P_{jj})$ and $-m_0^2P_{ij}$,
respectively. Summing gives the claim.

The area
\[
 \Psi(L)=\int_\R\big(h_L(b)-\max(0,nb-\log\operatorname{covol}(L))\big)\,db
\]
is finite and nonnegative. Choose a translate $L$ within $n$
of its infimum on the orbit. The comparison function in the
maximum is unchanged by $T$, whence
$\int_\R(h_{TL}-h_L)\,db\ge -n$ for every such shear.
For $P=\Pi_{F_L(b)}$ and $F=F_L(b)$,
\[
   2D_T(F)-\operatorname{tr}(P\log U)
            \ge \tfrac12e^{-4B}\|PU(I-P)\|_{\rm HS}^2.
\]
In fact, diagonalize the compression of $U$ to $F$.
Apply concavity of $\log x+\tfrac12 e^{-4B}x^2$ on
$[e^{-2B},e^{2B}]$ to the spectral measure of each basis
vector. The sum of the variances is the squared norm displayed.
Average, use \eqref{eq:gap}, and integrate. Since
$\int(k_L(b+B)-k_L(b-B))\,db=2Bn$, we find
$\int R(\Pi_{F_L(b)})\,db\le4e^{4B}(4B^2+1)n$.
This proves the assertion.
\end{proof}

\subsection{Exact graph frames}
A marking of a graph cohomology lattice on $L$ gives vectors
$u_e\in L$ and $v_e=\sqrt{\ell_e}u_e$. If the marked squared
norm is $x^{\mathsf t}D x$, then
\begin{equation}\label{eq:frame}
                \sum_e v_e v_e^{\mathsf t}=D^{-1}.
\end{equation}
Indeed the graph norm is the minimum Euclidean norm of a
coefficient vector mapping to $x$ under the matrix with columns
$v_e$. In particular, if $D=I$ the vectors $v_e$ form a tight
frame and $\|v_e\|\le1$.

\begin{lem}\label{lem:frame}
Suppose the Euclidean lattice $L$ is graph cohomology, with at
most $3n$ edges, and write $s_e=-\tfrac12\log\ell_e$. Then
\[
 a_L(b)=\sum_{s_e\ge b}\|\Pi_{F_L(b)}v_e\|^2
       = k_L(b)-\sum_{s_e<b}\|v_e\|^2,\qquad
          \int_{\R}a_L(b)\,db\le 2n .
\]
\end{lem}
\begin{proof}
The early vectors have $\|u_e\|\le e^{s_e}$ and hence lie in
$F_L(b)$, proving the equality by \eqref{eq:frame}. By
Cauchy--Binet the squared determinants $q_I$ of the $n$-column
submatrices of the frame sum to one. Their inclusion probabilities
are $\sum_{I\ni e}q_I=\|v_e\|^2$, by differentiating the determinant
of $\sum_e t_e v_ev_e^{\mathsf t}$ at $t_e=1$. For every nonzero
minor the integral basis property gives
$q_I=\operatorname{covol}(L)^2\prod_{e\in I}\ell_e$.
Integration of the difference of the step functions, using the
sum of the slopes, gives
\[
 \int a_L=\sum_e\|v_e\|^2s_e-\log\operatorname{covol}(L)
          =-\tfrac12\sum_I q_I\log q_I\le\tfrac32 n\log 2 .
\]
Here $0\log0=0$ and we used the entropy bound by the logarithm
of the number of subsets.
\end{proof}

\section{From finitely many tests to a common graph}\label{sec:small}
\subsection{Plan of the proof}
Suppose that a successful test can be found near each point
of increasingly fine rational grids,
allowing the lattice and the multiplicity to vary with the grid.
We recover, up to errors on a vanishing proportion of dimensions,
a \emph{single} graph on which all the operators $X\otimes I_r$,
$X$ symmetric, are given by restricting diagonal forms on the
edge space to the flows. The graph is built from minors of one
of the successful graphs. We use a concave function of the
metric and Fourier coefficients on subtori to compare the
different markings. The choice of subtori matters when edge
lengths occur on widely separated scales.

For a rank-one projection $X$ the resulting operator must have
at most $n/g+o(n)$ singular values above any fixed positive
threshold, where $n=gr$. On the other hand the full space of
symmetric operators obstructs short circuits in this graph.
An exterior-product identity for currents and
potentials will rule out specific short configurations, even
for approximate representations on graphs with arbitrarily
separated edge scales. A large minor of a signed Laplacian
then gives, for some absolute $\delta>0$, a rank-one
projection for which at least $(1/4+\delta)n$ singular
values exceed a fixed positive threshold along a subsequence.
The projection may vary with the grid. For the strict gain
above $1/4$ we track the cycle rank of an auxiliary graph
modulo the span of its triangles.

Write $\mathcal S$ for the real symmetric $g$-by-$g$ matrices.
We suppress tensoring first-factor operators with $I_r$.
For a vector $w$ put $w^2=ww^{\mathsf t}$. We use the operator
norm $\|\cdot\|$, the Hilbert--Schmidt norm
$\|\cdot\|_{\rm HS}$ and the nuclear norm $\|\cdot\|_1$ (sum of
singular values). The notation $U\ominus V$ for $V\subset U$
means $U\cap V^\perp$. Unless otherwise specified, constants
may depend on $g$, $m_0$ and the chosen compact box in the positive cone
and are uniform in the grid, the lattice and the multiplicity.

\subsection{A periodic rounding cost}
Absorb $I_g\otimes P^{1/2}$ into the lattice. We will use a
translate $L$ given by Lemma~\ref{lem:orbit}, chosen before
selecting a metric from the grid. A successful test $B$ on $L$
has flow form $B$ on $L^*$, with a marking
\begin{equation}\label{eq:sm-mark}
 B=\sum_e\ell_e u_e^2,\qquad u_e\in L ,
\end{equation}
by \eqref{eq:frame}. The coedges $u_e$ evaluate the coordinates
of a flow. We can drop zero coedges and keep one representative
of each parallel class, up to sign, adding the corresponding
lengths. We recall the facts needed about this simplification.

\begin{lem}\label{lem:sm-minors}
Projecting the coedges along the span of a subset gives the
coedges of a graph in the quotient lattice. Taking a subset in
its own real span also gives coedges of a graph. Any independent
sublist extends to a lattice basis of coedges in the full list.
In a list of distinct nonzero coedges up to sign, every subset
of rank $d$ has size at most $3d$.
\end{lem}
\begin{proof}
The basis assertion follows from Section~\ref{sec:graph}.
It implies primitivity of each nonzero coedge and saturation of
the sublattice generated by any subset in its span. Passing to
the quotient amounts on the dual side to requiring the
corresponding coordinates of flows to vanish, hence to deleting
these edges. Keeping just a subset of coordinates on the flow
side amounts to contracting the omitted edges. Indeed a flow
on the contraction lifts to a flow, integrally for integral
data, by solving incidence equations on a spanning tree in each
collapsed component. In particular we may realize the above
simplification by contraction. Apply \eqref{eq:edges} to the
graph of the given subset. It has no bridge, and distinctness
up to sign excludes bivalent vertices apart from isolated
circuits consisting of a single loop.
\end{proof}

For any positive definite $B$ put
\[
 f_B(x)=\inf_{\mathbb E Y=x}\mathbb E
            \big((Y-x)^{\mathsf t}B(Y-x)\big),
\]
where $Y$ has finite support in $L^*$. The function is periodic
modulo $L^*$, nonnegative and concave in $B$ for fixed $x$.
As a function of $x$ it is continuous, since adding
$x^{\mathsf t}Bx$ gives a finite convex function by mixing
distributions and using coordinate rounding in a lattice
basis. Set $\phi(t)=\{t\}(1-\{t\})$ using fractional parts.
For a successful $B$,
\begin{equation}\label{eq:sm-round}
 f_B(x)=\sum_e \ell_e\phi(u_e^{\mathsf t}x).
\end{equation}
Indeed the right side is the sum of the coordinatewise lower
bounds for the variances of integral random variables of given
means. In fact for an integer-valued variable $Z$ with mean $t$,
take expectations of
$(Z-\lfloor t\rfloor)(Z-\lfloor t\rfloor-1)\ge0$.
Each real flow is in the convex hull of the integral
flows in its coordinatewise floor and ceiling box. To see this,
the fractional edges, if any, contain a circuit by conservation
at each vertex. Perturb in both directions along the circuit
to the first integral coordinate and use induction. This proves
simultaneous attainment.

For an $L$-rational subspace $G$ put $F_G(B)=6\int f_B$, using
Haar probability on $G^\perp/(L^*\cap G^\perp)$. At a successful
test this is the sum of lengths of the coedges outside $G$.
Indeed a nonzero character on a torus is uniform on the
circle under Haar probability, and $\int_0^1\phi=1/6$.
For $j\in\Z$ put
\[
 \lambda_j=e^{-2j},\qquad
 m_j(B)=\inf_G\big(F_G(B)+\lambda_j\dim G\big).
\]
The function $m_j$ is concave as an infimum of concave functions.
At a successful centre $A$ choose
the largest minimizing subspace $G_j(A)$. A minimizer must be
spanned by the coedges it contains, so only finitely many
subspaces are needed. The sum of the lengths of the contained
edges is supermodular in $G$ and dimension is modular. Thus
minimizers are closed under sums. The $G_j(A)$ increase with
$j$, by comparing the gain of going from the intersection of
two optimizers to the first with that of going from the second
to their sum, as in Section~\ref{sec:flags}.

Use Euclidean centre coordinates for cohomology, replacing $L$
by $L_A=A^{-1/2}L$ and the coedges in \eqref{eq:sm-mark} for
$A$ by $A^{-1/2}u_e$, again denoted $u_e$. The flow coordinates
change by $A^{1/2}$. Thus the centre frame has sum $I$, and
the form for any other test $B$ is $A^{-1/2}BA^{-1/2}$.
Write
\[
 G_j'=A^{-1/2}G_j(A),\quad K_j=(G_j')^\perp,\quad
 F_j^0=\operatorname{span}\{u_e:\ell_e\ge\lambda_j\},\quad
 R_j(A)=F_{G_j(A)}(A).
\]
All edges of length at least the penalty are included in the
largest minimizer, since adjoining their span cannot raise
the objective. Comparing with $F_j^0$ gives
\begin{equation}\label{eq:sm-mass}
 \begin{gathered}
 F_j^0\subseteq G_j',\\
 \sum_j\left(\dim G_j'-\dim F_j^0+
                      \lambda_j^{-1}R_j(A)\right)\ll n .
 \end{gathered}
\end{equation}
Indeed each summand is bounded by
$\sum_{\ell_e<\lambda_j}\ell_e/\lambda_j$. Sum the geometric
series for each of at most $3n$ edges.

\subsection{Choosing a centre}
Fix the standard rational coordinate basis $D_i$ of $\mathcal S$
using symmetric pairs off the diagonal. Choose a closed box with nonempty interior and dyadic endpoints
in $\mathcal O$, and a dyadic $s_0>0$ so that its translates by
$\pm sD_i$, $0\le s\le s_0$, are still in a compact subset of
$\mathcal O$. At level $N$ use as centre indices the grid
points of mesh $2^{-N}$ in this box. Include in the grid
also all their neighbours at steps $\pm sD_i$ for powers of
two $2^{-N}\le s\le s_0$. Take open boxes of operator norm
radius at most $\rho=2^{-4N}$ about all the indices.

Suppose Theorem~\ref{th:small-tests} fails. At each sufficiently
large $N$ there is a single triple having a successful test in
every box. Pick one such test per index, treating a repeated
index only once. Use the same translate $L$ as above for
every test, and fix one simplified marking per test, for all
scales at once. Use $A$ for the actual test at a centre index
and $A_{i,s}^{\pm}$ for the actual tests at the neighbouring
indices. Thus $A_{i,s}^\pm=A\pm sD_i+O(\rho)$.
Define
\[
 \begin{split}
 J_{j,i}(s)&=(2+C\rho)R_j(A)-F_{G_j(A)}(A_{i,s}^+)
                                  -F_{G_j(A)}(A_{i,s}^-),\\
 J_j(s)&=\sum_i J_{j,i}(s).
 \end{split}
\]
Fix $C$ large enough that $A_{i,s}^++A_{i,s}^-
\le(2+(C-1)\rho)A$. By concavity, positive homogeneity and
monotonicity in the form, pointwise
\begin{equation}\label{eq:grid-gap}
 H_s=6\big((2+C\rho)f_A-f_{A_{i,s}^+}-f_{A_{i,s}^-}\big)
                  \ge 6\rho f_A .
\end{equation}
In particular $J_{j,i}(s)\ge\rho R_j(A)$.

\begin{lem}\label{lem:sm-centre}
For each $N$ one can choose a centre so that, simultaneously
for all the indicated $s$,
\begin{equation}\label{eq:sm-jensen}
  \sum_j\lambda_j^{-1} J_j(s)\ll n s^2(1+|\log s|)^2 .
\end{equation}
At every centre, with $P_j=\Pi_{F_j^0}$,
\begin{equation}\label{eq:sm-projections}
  \sum_j\sup_{X\in\mathcal S,\ \|X\|\le1}
    \|(I-P_j)XP_j\|_{\rm HS}^2\ll n .
\end{equation}
\end{lem}
\begin{proof}
Using the centre's optimizing subspace at both neighbours,
we have
\[
 0\le J_{j,i}(s)\le 2m_j(A)-m_j(A_{i,s}^+)-m_j(A_{i,s}^-)
                                    +C\rho R_j(A).
\]
The last term costs $O(\rho n)$ summed with weights
$\lambda_j^{-1}$ by \eqref{eq:sm-mass}, and $\rho\le s^2$.
Work first on a finite interval of levels. After bounding
the sum use monotone convergence on the nonnegative gaps.
On summing along a line of centres in direction $D_i$ the
latter differences telescope. The result consists of differences
between indices distance $s$ apart in the coordinate,
thus between actual tests distance $O(s)$ apart, with
$O(s)$ times as many such differences as grid points on the
line. This follows by cancelling all interior first differences,
or summing separately on the progressions of step $s$.
For a pair $A',A''$ at this distance,
\[
 |m_j(A')-m_j(A'')|\ll s\big(R_j(A')+R_j(A'')\big).
\]
Use the optimizing flat of either endpoint at the other, since
comparability of the positive forms gives
$f_{A''}\le(1+Cs)f_{A'}$ and the reverse inequality with the
same factor. By \eqref{eq:sm-mass} the grid average of the
left side of \eqref{eq:sm-jensen} is $O(ns^2)$. Divide by
$ns^2(1+|\log s|)^2$ and sum over dyadic $s$ to obtain the
assertion at one centre.

For \eqref{eq:sm-projections}, first use the continuous
filtration of $L_A=TL$, where $T=A^{-1/2}$. On $TF_L(b)$
the supremum in \eqref{eq:sm-projections}, with its projection
in place of $P_j$, is bounded by
$C\Delta(\Pi_{F_L(b)})$. Indeed we can conjugate $X$ by $T$
at bounded cost, using the bounded restrictions of $T^{-1}$
to the subspace and of $T$ on the quotient. The commutant
subtracted in the definition of $\Delta$ commutes also with
$T^{-1}XT$. Moving the projection to $F_{L_A}(b)$ costs at
most a constant factor and a constant times a bounded-shift
dimension increment by \eqref{eq:interleave}. Here and below,
changing a projection from $P$ to $Q$ costs at most a constant
times $\|P-Q\|_{\rm HS}^2$ in addition to a constant factor,
by the triangle inequality before squaring. Integrating costs
$O(n)$ by Lemma~\ref{lem:orbit}. Sampling this increasing
filtration at integers also costs $O(n)$, by comparison with
each following unit interval.

Finally $F_j^0\subset F_{L_A}(j)$ by the frame bound on
$\|u_e\|$. The sum of the dimension differences is $O(n)$
by Lemma~\ref{lem:frame}. Indeed
$\dim F_j^0\ge\sum_{\ell_e>\lambda_j}\ell_e\|u_e\|^2$ by
the tight frame identity, and sampling the nonnegative
difference of step functions of that lemma adds at most
its total variation, at most $2n$. This proves
\eqref{eq:sm-projections}.
\end{proof}

Fix the selected centre in each example. Estimates below
hold as $N\to\infty$, and $o(n)$ denotes a quantity whose ratio
to that example's $n$ tends to zero, also when the multiplicities
stay bounded.

\subsection{Comparing the projected characters}
At scale $j$ the torus used in $F_{G_j(A)}$ has character
lattice $\Pi_{K_j}L_A$ in Euclidean centre coordinates.
The projected centre coedges, after simplification, form a
unimodular system $E$ of nonzero primitive characters by
Lemma~\ref{lem:sm-minors}. In Fourier sums below identify
opposite characters. By \eqref{eq:sm-round}, on this torus
$6f_A$ is a sum of functions $\psi(v^{\mathsf t}x)$, where
$\psi=6\phi$, with coefficients $l_v$ supported on $E$.
They are the summed lengths at the corresponding projected
coedges. Write $l_v^\pm(s)$ for the coefficients obtained
in the same way from $6 f_{A_{i,s}^\pm}$ for a fixed direction
$i$, taking missing coefficients to be zero. Projected
characters at the neighbours need not be primitive.
All these descriptions omit zero characters since $\psi(0)=0$.

\begin{lem}\label{lem:sm-fourier}
For dyadic steps $t\le s$ in the tests,
\begin{align}
 \sum_v |2l_v-l_v^+(s)-l_v^-(s)|&\ll J_{j,i}(s),
     \label{eq:sm-second}\\
 \sum_{v\in E}\left|
      \frac{l_v^+(t)-l_v}{t}-\frac{l_v^+(s)-l_v}{s}\right|
 &\ll J_{j,i}(t)/t+J_{j,i}(s)/s . \label{eq:sm-first}
\end{align}
\end{lem}
\begin{proof}
For a finite sum $H(x)=\sum_v h_v\psi(v^{\mathsf t}x)$ with
real coefficients, put $L_1=\sum_{v\in E}|h_v|$,
$L_2=\sum_{v\notin E}|h_v|$. A maximum weight independent
sublist $I$ in $E$ with weights $|h_v|$ has weight at least
$L_1/3$. In fact the greedy algorithm, considering weights
in decreasing order, takes a basis in every upper level set.
Integrate the ranks of these sets and use
Lemma~\ref{lem:sm-minors}.

Use the probability density with respect to Haar measure
\[
  \prod_{v\in I}\big(1+\theta\,\operatorname{sgn}(h_v)
                                  \cos(2\pi v^{\mathsf t}x)\big),
                  \qquad 0<\theta<1/4.
\]
Call the resulting measure $\nu$. The list $I$ extends to
a lattice basis. Thus every nonconstant Fourier character
of the product is primitive and arises from a unique signed
combination with coefficients in $\{0,\pm1\}$. Since
$\widehat\psi(0)=1$ and $\widehat\psi(m)=-3/(\pi^2m^2)$
for $m\ne0$ by integration by parts, we obtain
\[
 \int H\,d\nu=\sum_v h_v-\frac{3\theta}{\pi^2}
        \sum_{v\in I}|h_v|+O(\theta^2(L_1+L_2)).
\]
In particular no higher harmonic of a nonzero character
contributes. Fix $\theta$ sufficiently small. A frequency outside $\pm I$, if present, uses at least two
cosine factors in its unique representation. Its coefficient
has absolute value at most $(\theta/2)^2$. Counting both signs,
the absolute remainder is at most
$3\theta^2(L_1+L_2)/(2\pi^2)$. Thus for $H_s$, once
$L_2\le L_1$, we have
$J_{j,i}(s)\ge\theta(1-3\theta)L_1/\pi^2$ independently
of the dimension of the torus.

Apply the formula to
$H_s$ of \eqref{eq:grid-gap}. Its Haar mean is
$J_{j,i}(s)$. Outside $E$ the coefficients are nonpositive,
so $L_2\le L_1$. The nonnegativity of $\int H_s\,d\nu$
first gives \eqref{eq:sm-second} with $(2+C\rho)l_v$ in
place of $2l_v$. Replacing this by $2l_v$ costs at most
$C\rho R_j(A)\le C J_{j,i}(s)$. Also $\|H_s\|_\infty\ll
J_{j,i}(s)$ by boundedness of $\psi$. In particular the total
length at new characters on either side is $O(J_{j,i}(s))$.

For general $H$ the formula gives
$L_1\ll\|H\|_\infty+L_2$. Apply this to the expression in
the middle of the following comparison, using the actual
neighbours in the difference quotients. For the exact
neighbours (where no graph hypothesis is needed),
\[
 0\le 6\left(\frac{f_{A+tD_i}-f_A}{t}
              -\frac{f_{A+sD_i}-f_A}{s}\right)
                  \le 6(2f_A-f_{A+sD_i}-f_{A-sD_i})/s.
\]
Both bounds follow from concavity, using the slope from
$A-sD_i$ to $A$ for the upper bound. Replacing the neighbours
by the actual tests changes each rounding function by
$O(\rho) f_A$ pointwise by comparison of forms. On this
subtorus $\|6 f_A\|_\infty\le(3/2)R_j(A)$ by \eqref{eq:sm-round}.
Thus the difference of slopes using actual tests is bounded in
absolute value by $\|H_s\|_\infty/s+O(J_{j,i}(t)/t)$.
The new-character estimate applied
at both steps controls $L_2$, proving \eqref{eq:sm-first}.
\end{proof}

Order the original centre edges by decreasing length, breaking
ties once. Define integers $p_e$ by
$\lambda_{p_e+1}\le\ell_e<\lambda_{p_e}$. For each nonzero
unsigned class at scale $j$, use its first original edge as
representative. Write $E_j$ for the set of representatives.
Since the $G'_j$ are nested, an edge $e$ belongs to $E_j$
exactly for $j\le h_e$ for some integer $h_e\le p_e$. Indeed
once zero or identified with an earlier edge, it stays so,
and for $j$ sufficiently negative the flat is zero.

For a common step $t$, to be chosen later, attach to $e\in E_j$
the pair $c_{je}=(l_{je},d_{je})$, where, for the unsigned
character $v$ of $\Pi_{K_j}u_e$,
\[
 l_{je}=l_v,\qquad
 d_{je}(A^{-1/2}D_iA^{-1/2})=(l_v^+(t)-l_v)/t .
\]
The second coordinate is a linear functional on $\mathcal S$,
using the appropriate $i$ on the right. Use the sum norm on
these pairs, with the dual of the operator norm for the second
coordinate. The bases used in this definition and their inverses
are uniformly bounded.

\begin{lem}\label{lem:sm-coeff}
Put $a(t)=1+|\log t|$. For integers $D\ge0$ write
\[
 U(D)=\sum_j e^{2j}
       \sum_{\substack{e\in E_j\\p_e\ge j+D}}\|c_{je}\|.
\]
Then, for some fixed $C$,
\begin{align}
 U(D)&\ll n(1+D)^2e^{-D}
          &&(0\le D\le\log(1/t)-C), \label{eq:sm-tail}\\
 U(D)&\ll n(e^{-2D}/t+t a(t)^2)
          &&(D\ge0). \label{eq:sm-far}
\end{align}
If $b\le j$ and $f\in E_b$ write $f\mapsto_j e$ when it
projects to the nonzero class represented by $e\in E_j$. Then
\begin{equation}\label{eq:sm-cons}
 \sum_{e\in E_j}
 \left\|c_{je}-\sum_{\substack{f\in E_b\\f\mapsto_j e}}
                       c_{bf}\right\|\ll J_b(t)/t .
\end{equation}
\end{lem}
\begin{proof}
For the length component alone the bound in $U(D)$ is
$O(ne^{-2D})$. Indeed in each class the first representative
has greatest length. Each contributing original length
$\ell_f$ therefore has $p_f\ge j+D$, and we sum $e^{2j}\ell_f$
geometrically over these $j$. At step $s$ use
\[
 l_v^+(s)\le2l_v+|2l_v-l_v^+(s)-l_v^-(s)|
\]
and \eqref{eq:sm-second}. For $s=t$ we obtain \eqref{eq:sm-far}
by \eqref{eq:sm-jensen}. For \eqref{eq:sm-tail} take an available
$s\asymp e^{-D}$ with $s\ge t$, increasing $C$ if necessary,
and use \eqref{eq:sm-first}. The resulting bound is
$O(n(e^{-2D}/s+s a(s)^2+t a(t)^2))$, as required.

For \eqref{eq:sm-cons} the lengths are exactly compatible.
To compute a neighbouring coefficient at $j$, collect all
neighbouring characters at $b$ that project to the specified
character at $j$, up to sign. The only missing terms on using
$E_b$ come from new characters at $b$, of total length
$O(J_b(t))$ by \eqref{eq:sm-second}.
\end{proof}

\subsection{Decomposition by scale}
Pass to a subsequence on which, for each fixed integer $D\ge0$,
the number of edges with $p_e-h_e=D$, divided by $n$, has a
limit. These limiting numbers sum to at most three. Choose
integers $m\to\infty$ sufficiently slowly and set
\[
 W=m^3,\qquad M=m^2,\qquad t\asymp e^{-5W}
\]
with $t$ an available power of two. We take $m$ so slowly that
the sum of absolute differences of the proportions from their
limits for $0\le D\le W$ tends to zero. This is possible by
convergence for each finite range and $2^{-N}\to0$. In
particular
\begin{equation}\label{eq:sm-tight-gap}
 \lim_{D\to\infty}\limsup_{N\to\infty}
       \frac1n\#\{e:D<p_e-h_e\le W\}=0.
\end{equation}
For example, for each integer $h\ge1$ choose a tail of the
subsequence on which $N\log 2\ge5h^3+2$ and the sum of the
absolute discrepancies for $0\le D\le h^3$ is at most $1/h$.
Choose the starting indices of these tails strictly increasing
and take $m=h$ between successive starting indices. Only the
truncated range $p_e-h_e\le W$ will be needed below.
No tightness is assumed for the full set of differences.

Partition the integer levels into bands $[b,c)$ with $c=b+W$,
using a common shift modulo $W$. Divide each band into slices
$[j,j+m)$. Write
\[
 H_b^0=F_c^0\ominus F_b^0,\qquad
 D_j^0=F_{j+m}^0\ominus F_j^0
\]
for the corresponding orthogonal differences. Here $b$ ranges
over band starts, $j$ over slice starts. We make the following
four quantities $o(n)$ by one choice of shift.
\begin{enumerate}
\item the sum in \eqref{eq:sm-projections} at the band starts,
\item the sum of $\dim G'_j-\dim F_j^0$ at the slice starts,
\item the sum of $\dim D_j^0$ for slices in the final $M$
levels of their bands,
\item the number of original edges with $p_e$ in the first $m$
levels of their bands.
\end{enumerate}
Indeed by \eqref{eq:sm-mass}, \eqref{eq:sm-projections}, the
total dimension $n$ of the jumps and the bound of $3n$ on the
number of edges, the expected sum for a uniform shift is
$O(n/W+n/m+nM/W+nm/W)=o(n)$.

We use a bound on projections of \emph{unscaled} coedges.
It includes edges far beyond the slice in question.
\begin{lem}\label{lem:sm-project}
There are spaces $S_j\subset D_j^0\cap K_j$, zero on the
discarded final slices, with
$\sum_j(\dim D_j^0-\dim S_j)=o(n)$, such that, for every
original edge $f$ and every slice start $j$ in $[b,c)$,
\begin{equation}\label{eq:sm-raw}
 \|\Pi_{S_j}u_f\|\le
       \exp\big(j+3m+(p_f-c)_+/100\big).
\end{equation}
The projection is zero for $p_f<j$.
\end{lem}
\begin{proof}
Take the greedy basis of the centre coedges in the fixed order,
scaling its columns by $\sqrt{\ell_e}$. Its operator norm is
at most one. Its absolute determinant is at least $2^{-3n/2}$.
Indeed all unscaled basis determinants agree in absolute value
and the greedy basis maximizes the product of lengths, since
it takes a basis in each initial segment. The sum of squared
scaled basis determinants is one by Cauchy--Binet and the
tight frame identity. This basis matrix is block triangular
in the slice decomposition. Its diagonal blocks $B_j$ comprise
the greedy columns for $j\le p_e<j+m$ projected onto $D_j^0$.
The sum of the negative logarithms of their singular values
is $O(n)$. Discard their left singular directions of values
below $e^{-m}$ at total cost $O(n/m)$ dimensions.

In each slice consider the matrix
\[
 C_j=e^{-j-m}B_j^{\mathsf t}\Pi_{D_j^0}
       (u_f e^{-(p_f-c)_+/100})_{p_f\ge j}.
\]
Every minor is bounded in absolute value by the product of
its column damping factors $e^{-(p_f-c)_+/100}$. To see this,
project all coedges modulo $F_j^0$ and denote the projections
by $u'_i$, keeping repetitions and zeros. These form a
unimodular list with weighted frame operator the identity
on $(F_j^0)^\perp$. All minors of the matrix
$(\ell_i\langle u'_i,u'_f\rangle)_{if}$ have absolute value
at most one. Indeed, in lattice coordinates write $U$ for
the column matrix and $C=U\operatorname{diag}(\ell)U^{\mathsf t}$
of size $d$. Then the inner products are entries of
$U^{\mathsf t}C^{-1}U$. A minor with index sets $I,F$ of
size $a$, multiplied by $\det C$, is
\[
 \left(\prod_{i\in I}\ell_i\right)
 \sum_{|J|=d-a}
     \det(U_I,U_J)\det(U_F,U_J)\prod_{h\in J}\ell_h .
\]
For example compare the coefficient of the product of the
diagonal indeterminates of $Z$ in
$\det(C+U_F Z U_I^{\mathsf t})$ by the determinant lemma and
Cauchy--Binet, then include the row lengths. Every nonzero
summand in absolute value occurs in the expansion of $\det C$,
with no repetition for fixed $I$, by unimodularity.
The selected greedy vectors after projection modulo $F_j^0$
are in $D_j^0$, and the extra row factors
$e^{-j-m}/\sqrt{\ell_i}$ are at most one. This proves the
minor bound for $C_j$.

Put $d_j=\dim D_j^0$ and
$q_j=\sum_{p_f\ge j}e^{-(p_f-c)_+/50}$. Summing squares of
minors of order $a$ bounds the product of the largest $a$
singular values of $C_j$ by
\[
 \left(\binom{d_j}{a}\frac{q_j^a}{a!}\right)^{1/2}
                \le(e\sqrt{d_jq_j}/a)^a .
\]
Thus at most $e^{1-m}\sqrt{d_j q_j}$ singular values exceed
$e^m$. Their total number is $o(n)$ by Cauchy--Schwarz,
since $\sum_j d_j=n$ and $\sum_j q_j=O((1+W/m)n)$.
For the latter sum, count each edge in its own band and in
earlier bands, with geometric decay after the first preceding
one.

In recovering $\Pi_{D_j^0}u_f$ apply
$(B_j^{\mathsf t})^{-1}$ to the corresponding column of $C_j$
and restore the scalar factors. In addition to the directions
already discarded, project away the images under this inverse
of the left singular directions of $C_j$ with value above $e^m$.
After the first discards the projected inverse has norm at most
$e^m$. On the other left singular directions the contribution
of a column of $C_j$ has norm at most $e^m$ before applying
the inverse. This proves \eqref{eq:sm-raw}. Finally intersect
with $K_j$ and take zero on the last $M$ levels. The extra
dimension cost is $o(n)$ by the shift choice. Edges with
$p_f<j$ already lie in $F_j^0$.
\end{proof}

Write $S_b^0=\bigoplus_{j\in[b,c)}S_j$ (summing over slice
starts) and $S=\bigoplus_b S_b^0$. Then $S_b^0\subset K_b$
and $\operatorname{codim} S=o(n)$. For $X\in\mathcal S$,
$\|X\|\le1$, replacing $X$ by the direct sum of its
compressions to the $S_b^0$, extended by zero, costs
$o(n)$ in nuclear norm. In fact the sum of the squared
Hilbert--Schmidt norms of the off-diagonal blocks between
the $H_b^0$ is at most twice the sum in
\eqref{eq:sm-projections} at band starts. Each such block
crosses at least one boundary. Discarding $o(n)$ dimensions
costs $o(n)$ more in squared Hilbert--Schmidt norm, and
$\|\cdot\|_1\le\sqrt n\,\|\cdot\|_{\rm HS}$.

\section{Forms on one common graph}\label{sec:common}
In band $[b,c)$ use the subset
\[
 \mathcal E_b=\{e\in E_b:p_e<c\}
\]
of the projected centre system, considered in its own span.
Its rank is at most $\dim H_b^0$ since the original vectors
lie in $F_c^0$ and $F_b^0\subset G'_b$. It is a graph
coedge system by Lemma~\ref{lem:sm-minors}. A retained edge
occurs in just one band and satisfies
$b\le h_e\le p_e<c$. Take the disjoint union of these graphs
and put $w_e=\Pi_{S_b^0}u_e$ for $e\in\mathcal E_b$. These
vectors still satisfy the linear relations of the coedges,
since $S_b^0\subset K_b$.

\begin{lem}\label{lem:sm-common}
There are positive $a_e$ and linear functionals
$d_e:\mathcal S\to\R$, indexed by the retained edges, with
$d_e(I_g)=a_e$, such that uniformly for $\|X\|\le1$,
\begin{equation}\label{eq:sm-common}
 \left\|\Pi_S X|_S-\sum_e d_e(X) w_e^2\right\|_1=o(n).
\end{equation}
They satisfy
\begin{equation}\label{eq:sm-bounds}
 \begin{gathered}
 e^{2p_e}a_e\ge e^{-2},\\
 \lim_{T\to\infty}\limsup_{N\to\infty}
     \frac1n\#\{e:e^{2p_e}(a_e+\|d_e\|)>T\}=0.
 \end{gathered}
\end{equation}
\end{lem}
\begin{proof}
We first construct pairs $C_e=(a_e,d_e)$ approximating the
identity and $X$ separately, respectively. All estimates on
pairs below apply componentwise on the fixed number of
test directions, hence uniformly for $\|X\|\le1$.

\smallskip
\noindent\emph{Assignment of coefficients.}
Work in one band $[b,c)$. Start each retained edge $e$
with its own pair $c_{be}$.
For each $f\in E_b$ with $p_f\ge c$, project its character
successively to $K_{b+1},\ldots,K_c$. At the first step at
which it is zero or agrees up to sign with a retained character,
discard its pair if zero, and otherwise add $c_{bf}$ to the
first retained edge in this class, using the fixed order.
Discard also if neither occurs. Assignments are made with
respect to the original retained list, independently of the
other assignments.

We will use two features of this rule. For $b\le j\le c$,
if a character is zero or has met a retained character by
$j$, its squared form on $K_j$ equals that of its assignment,
using zero for a discard. Also, among any group having the
same nonzero projected character up to sign at $j$ and no
retained member in this projected class, all further
assignments agree. Both facts follow from nestedness of
the projections. They allow estimates on \emph{sums} of
coefficients even though different lifts on the original
torus may have large coefficients of either sign.

\smallskip
\noindent\emph{Truncation before assignment.}
On $S_b^0$ first approximate the identity and $X$ using
the pairs $c_{bf}$ on the squared projections of all
$f\in E_b$ with $p_f<c+10W$, before moving any pair.
We claim that the sum of the nuclear norm errors over the
bands is $o(n)$.

To see this, compress the two neighbouring frame identities
for $A_{i,t}^\pm$ to $S_b^0$. Their sum is $2I+O(\rho)$ in
operator norm on this space. Keep only the terms at the indicated centre
characters, which is legitimate since $S_b^0\subset K_b$.
The omitted operators are both positive semidefinite.
Subtract the two retained sums from the full neighbour
frames and take the trace. Add and subtract twice the centre
frame on the same subspace. The difference of full frames
costs $O(\rho\dim S_b^0)$, and the retained centre terms
pair with the retained neighbour terms in \eqref{eq:sm-second}.
Thus the combined trace of the omitted operators is bounded by $O(\rho\dim S_b^0)$ plus
\begin{equation}\label{eq:sm-omitted}
 2\sum_{\substack{f\in E_b\\p_f\ge c+10W}}
       l_{bf}\|\Pi_{S_b^0}u_f\|^2
 + C J_b(t)
     \max_{\substack{f\in E_b\\p_f<c+10W}}\|\Pi_{S_b^0}u_f\|^2 ,
\end{equation}
taking the empty maximum to be zero. This controls each
omitted operator without a norm bound on new characters.
The centre omission is controlled by the first sum alone.
To obtain the derivative error it suffices to add these
bounds and divide by $t$. More explicitly, if $D_i'=A^{-1/2}
D_iA^{-1/2}$ and $R_+,R_0$ denote the omitted operators for
the positive step and the centre, respectively, the compressed
difference satisfies
\[
 \Pi_{S_b^0}D_i'|_{S_b^0}
    -\sum_{\substack{f\in E_b\\p_f<c+10W}}
          d_{bf}(D_i')(\Pi_{S_b^0}u_f)^2
           =(R_+-R_0)/t + E_b/t ,
\]
where $\|E_b\|\ll\rho$. All these extra errors from moving the
tests cost $O(n\rho/t)=o(n)$ in total nuclear norm since the
$S_b^0$ are mutually orthogonal and $t\ge2^{-N}$.

By \eqref{eq:sm-raw} the maximum in \eqref{eq:sm-omitted}
is at most $W\exp(2b+11W/5+6m)$. For the first sum,
expand $l_{bf}$ into its original lengths. An original edge
with level $p\ge p_f\ge c+10W$ contributes at most
\[
 W\exp(2c+6m+(p-c)/50-2p)
       =W\exp(6m-99(p-c)/50).
\]
For each original edge sum geometrically over the eligible
bands. Thus the total over bands in \eqref{eq:sm-omitted},
divided by $t$, is
\[
 \ll nW e^{6m}\left(e^{-19W}/t+
                  e^{11W/5}t a(t)^2\right)=o(n)
\]
by \eqref{eq:sm-jensen} and $t\asymp e^{-5W}$. This proves
the claim. It also costs $o(n)$ to restore assignments of
the omitted pairs onto retained edges in the assigned forms.
Indeed \eqref{eq:sm-far} at $D=11W$ bounds their total norm
weighted by $e^{2b}$ by $O(n(e^{-22W}/t+t a(t)^2))$.
The retained squared projections have norm at most
$W\exp(2b+2W+6m)$.

\smallskip
\noindent\emph{Moving the other pairs.}
We compare the truncated forms before and after assignment on
a rectangular block between $S_j$ and $S_k$ with
$b\le j\le k<c-M$. Recall that these are slice starts.
The nuclear norm of a rectangular rank-one product is the
product of the vector norms. Group the unretained characters
from $E_b$ by their projection to $K_j$. Classes already zero
or merged with a retained one contribute no difference. In
any remaining group the representative $f\in E_j$ satisfies
$p_f\ge c$. Indeed it represents already at $b$, and otherwise
would itself be a retained member. Write
$M_{jk}(u)=(\Pi_{S_j}u)(\Pi_{S_k}u)^{\mathsf t}$.
For the common assignment write $v=u_e$ if the group goes
to a retained edge $e$, and $v=0$ for a discard. The
contribution of this group to the change, taken before minus
after assignment, is
\[
 \left(\sum_{\substack{h\in E_b,\ h\mapsto_j f\\p_h<c+10W}}
                 c_{bh}\right)\big(M_{jk}(u_f)-M_{jk}(v)\big)
\]
componentwise in the pair. Indeed $S_j,S_k\subset K_j$,
so equality up to a common sign at $j$ gives equality of the
rectangular products. The assignment is constant on this group.

If $p_f\ge c+10W$, the group has no term in the truncation.
For the other groups the sum of the coefficient pairs can be
replaced by $c_{jf}$ at a total cost in coefficient norm
at most
\[
 C J_b(t)/t+
 \sum_{\substack{h\in E_b\\p_h\ge c+10W}}\|c_{bh}\|,
\]
by \eqref{eq:sm-cons}. The norm of each rectangular difference
is at most $2\exp(2b+11W/5+6m)$ by \eqref{eq:sm-raw}, using
the first representative of the group for its common product.
Even summing over $O(W^2)$ choices of slice offsets these
errors cost $o(n)$ by \eqref{eq:sm-jensen} and
\eqref{eq:sm-far}, exactly as in the truncation.

For $p_f=c+d$, $0\le d<10W$, the sharper bound for a
rectangular difference, including a possible assignment to a
retained edge, is $2\exp(j+k+6m+d/50)$. Fix $d$ and the two
offsets $j-b,k-b$, and sum over all bands. With $D=c-j+d$
the total cost is at most
\[
 2\exp(k-j+6m+d/50)\,U(D).
\]
Here the exponent and $D$ depend only on the offsets and $d$.
For $D\le4W$ use \eqref{eq:sm-tail} to get at most
\[
 Cn(1+11W)^2\exp(k-c+6m-49d/50),
\]
where $k-c\le-M$. For $D>4W$ use $U(D)\le U(4W)$
and $k-j\le W$, $d/50\le W/5$. Since $M=m^2$ and $W=m^3$,
summing either bound over $O(W^3)$ choices still costs $o(n)$.
Summing block norms bounds the nuclear norm by the triangle
inequality, and the transposed blocks have identical costs.

Combining these estimates with the direct sum comparison
after Lemma~\ref{lem:sm-project} proves the desired
approximations to $I_S$ and $\Pi_S X|_S$. We have
$a_e\ge\ell_e\ge e^{-2p_e-2}$ by construction.

\smallskip
\noindent\emph{Size of the coefficients.}
Fix a large integer $D$. Call a retained edge bad if
$p_e-h_e>D$. Since every retained edge has
$p_e-h_e<W$, the limsup of the fraction of bad edges relative
to $n$ tends to zero as $D\to\infty$, by
\eqref{eq:sm-tight-gap}. For a good edge $e$ take $j=p_e-D$,
now using all integer levels. We may leave out $o(n)$ edges
with $j<b$ by the choice of shift, since $m>D$ eventually.
The edge still represents its class at $j$. Every other
retained edge in that class is bad. Indeed it is later in
the order, has level at least $p_e$, and ceased to represent
before $j$.

Leave out the good edges whose indicated class contains such
another edge. There are at most as many further omissions as
bad edges. To check this, if a bad edge were in the indicated
classes of two good edges, order those good edges by the fixed
order. At the testing level of the later edge, at least the
testing level of the earlier one, the two would agree up to
sign or both be zero. The later one could not represent there.

For a remaining good edge $e$, every pair from $E_b$
projecting to its class at $j$ has been assigned to $e$.
Assignment to any other retained member would put that member
in the same class at $j$. Additional pairs assigned to $e$
come from groups with no retained member at $j$, each with
a common further assignment. By \eqref{eq:sm-cons} we may
estimate these group totals as well as the first class by
the corresponding $c_{jf}$ and the indicated errors. For a
fixed $j$ all groups counted for different such $e$ are
disjoint. As $e^{2p_e}=e^{2D}e^{2j}$, we obtain
\[
 \sum_{\text{remaining }e} e^{2p_e}\|C_e\|
 \ll e^{2D}U(0)+W e^{2W}\sum_b e^{2b}J_b(t)/t
       =O_D(n)
\]
by \eqref{eq:sm-tail} and \eqref{eq:sm-jensen}. First choose
$D$ so the omitted proportion is small, then apply Markov's
inequality to this estimate. This proves \eqref{eq:sm-bounds}.

Finally replace $d_e(X)$ by
\[
 d_e\big(X-(\operatorname{tr} X/g)I_g\big)
                     +(\operatorname{tr} X/g)a_e ,
\]
with trace on the first factor. This enforces the prescribed
value at $I_g$ and preserves both estimates by the separate
approximation of the identity.
\end{proof}

\subsection{Short circuits and singular values}
Let $B_0$ be the incidence matrix of the graph constructed
above and $k'\le n$ its genus. Set
\[
 D_a=\operatorname{diag}(a_e),\qquad Y=D_a^{1/2}\ker B_0,\qquad
 T_X=\Pi_Y\operatorname{diag}(d_e(X)/a_e)|_Y .
\]
All flow spaces here are over $\R$. We count singular values
with multiplicities. We recall two consequences of the
min--max principle. Perturbing a matrix by rank $d$ changes
the count above any given threshold by at most $d$, by
intersecting a testing subspace with the perturbation's
kernel. A perturbation of nuclear norm $o(n)$ is the sum
of one of rank $o(n)$ and one of norm $o(1)$, by cutting at
a threshold tending to zero sufficiently slowly. We use
these observations also for rectangular matrices.

\begin{lem}\label{lem:sm-circuits}
We have $k'=n-o(n)$. Any family of pairwise edge-disjoint
circuits of length less than $g$ has size $o(n)$, counting
edges for the length. For every unit vector $z\in\R^g$ and
$X=zz^{\mathsf t}$ the number of singular values of $T_X$
above any fixed positive threshold is at most $n/g+o(n)$,
uniformly in $z$.
\end{lem}
\begin{proof}
Restrict $S$ by a further $o(n)$ dimensions so
\eqref{eq:sm-common} has error $o(1)$ in operator norm.
Indeed remove the large absolute eigenvalues as above on a
fixed basis of $\mathcal S$. Use the same notation for the
new subspace and the projections of $w_e$ to it. The map
\[
 J:S\longrightarrow Y,\qquad
 x\longmapsto(\sqrt{a_e}\langle w_e,x\rangle)_e
\]
takes values in $Y$ by the coedge relations. By the estimate
at $I_g$, $J^*J=I_S+o(1)$, so $k'\ge\dim S=n-o(n)$.
For the isometry $V=J(J^*J)^{-1/2}$, uniformly for $\|X\|\le1$,
\begin{equation}\label{eq:sm-compress}
 \|V^* T_X V-\Pi_S X|_S\|=o(1).
\end{equation}
The correction to an isometry acts on the already bounded
compression $J^* T_X J$, so does not require a norm bound
on $T_X$. When $X=zz^{\mathsf t}$ the ambient rank is
$r=n/g$. Since $VS$ has codimension $o(n)$ in $Y$,
\eqref{eq:sm-compress} proves the singular-value assertion.
Using all bands together here retains the ambient rank bound.

For edge-disjoint circuits $C_i$ of length less than $g$,
let $y_i\in Y$ be their flow vectors multiplied by $D_a^{1/2}$
and normalized. They are orthonormal. The map $X\mapsto T_X y_i$
has rank at most $|C_i|$, since the unprojected vectors are
supported on $C_i$. Put $x_i=V^*y_i$. Then
\[
 \sum_i x_i^2\le I_S,\qquad
 \sum_i(1-\|x_i\|^2)\le k'-\dim S=o(n).
\]
For a Hilbert--Schmidt orthonormal basis $X_j$ of $\mathcal S$
let $R_0\subset S$ be the sum of the images of $Y\ominus VS$
under $V^* T_{X_j}$. We have $\dim R_0=o(n)$. Denote by $Q$
the ambient projection onto $S\ominus R_0$. By
\eqref{eq:sm-compress},
\[
 \|QX_jx_i-QV^* T_{X_j}y_i\|=o(1).
\]
Also $\sum_{i,j}\|(I-Q)X_jx_i\|^2=o(n)$ by the frame
bound and the codimension of the range of $Q$.

For every $x$, the map $\mathcal S\to\R^{gr}$, $X\mapsto Xx$,
has $g$-th singular value at least $\|x\|/\sqrt{2g}$.
Indeed regard $x$ as a $g$-by-$r$ matrix and apply the output
on the right to a top unit right singular vector of $x$.
This contraction gives evaluation on a column of norm at least
$\|x\|/\sqrt g$, and evaluation on a unit column has $g$-th
singular value $1/\sqrt2$ by taking the first coordinate
column. Thus the squared Hilbert--Schmidt distance from
$X\mapsto Xx_i$ to the rank $<g$ map
$X\mapsto QV^*T_X y_i$ is at least $\|x_i\|^2/(2g)$.
The sum of the squared distances is $o(n)$ by the preceding
bounds since there are at most $n$ circuits. This proves
the assertion.
\end{proof}

\section{An exterior-product test for short circuits}
\label{net:section}

We give the argument for the weighted flow space independently
of the construction of the common graph. Here $g\ge4$ is fixed,
$n=gr$, and all asymptotic notation refers to the given sequence,
allowing bounded $r$. The graph has $O(n)$ edges, with incidence
matrix $B$ using head minus tail. Ignore isolated vertices.
In this section write
\[
 \omega_e=\sqrt{a_e}>0,\qquad W=\operatorname{diag}(\omega_e),
 \qquad Y=W\ker B,\qquad P=\Pi_Y .
\]
For $X\in\mathcal S=\operatorname{Sym}_g(\R)$ let
\[
 D_X=\operatorname{diag}(\Phi_e(X)),\qquad
 \Phi_e=d_e/a_e,\qquad T_X=P D_X|_Y .
\]
The $\Phi_e$ are linear and $\Phi_e(I_g)=1$. We use the two
hypotheses
\begin{equation}\label{net:tail}
 \lim_{M\to\infty}\limsup \frac1n\#\{e:\|\Phi_e\|>M\}=0
\end{equation}
and
\begin{equation}\label{net:compression}
 \begin{gathered}
 S\subset\mathcal H=\R^g\otimes\R^r,\qquad
 V:S\longrightarrow Y\ \text{an isometry},\\
 \operatorname{codim}_{\mathcal H}S+
                  \operatorname{codim}_Y VS=o(n),\qquad
 \|V^*T_XV-\Pi_S X|_S\|=o(1)
                       \quad(\|X\|\le1).
 \end{gathered}
\end{equation}
We suppress tensoring $X$ with the identity and extend $V$ by
zero on $S^\perp$ after the last display. In the application the
lower bound on $e^{2p_e}a_e$ and the upper tail estimate on
$e^{2p_e}\|d_e\|$ give \eqref{net:tail}. Use the common isometry
for all bands in \eqref{net:compression}.

\begin{prop}\label{net:circuits}
Consider pairwise edge-disjoint simple circuits of a fixed
length $k\in\{4,5,6\}$. Suppose on each of them that
\begin{equation}\label{net:comparable}
   \min_{e\in C}\frac{\omega_e}
      {(\sum_{f\in C}\omega_f^2)^{1/2}}\ge b>0,\qquad
   \max_{e\in C}\|\Phi_e\|\le M
\end{equation}
with fixed constants. The number of circuits is $o(n)$ unless
$g=4$ and $k=6$.

For $g=4$ and $k=6$ index the edges cyclically and put
$Q_j(z)=\Phi_{e_j}(zz^{\mathsf t})$. Outside $o(n)$ circuits
the polynomials $Q_1 Q_3 Q_5$ and $Q_2 Q_4 Q_6$ are uniformly
separated from proportionality. In other words, in any fixed
coefficient norm every linear combination with coefficient
vector of norm one has norm bounded below by a fixed positive
constant.

In this last case consider also an edge-disjoint family of
configurations consisting of two six-circuits sharing exactly
a path of two to five edges and no other edges, with
\eqref{net:comparable} on both circuits. The family has size
$o(n)$. This includes three internally disjoint paths of lengths
$2,4,4$ between two vertices.
\end{prop}

Here is the idea of the test. Suppose a vector-valued flow
$f$ has prescribed divergences at some terminals and two
vector potentials $p,q$ have increments parallel to $f_e$
on each edge $e$. Then $f_e\wedge p\wedge q$ has equal values
at the two ends. Summation gives
\[
             \sum_j (Bf)_j\wedge p(j)\wedge q(j)=0
\]
at the terminals. We will recover such a condition in the
limit at the vertices of a short circuit. The errors in
\eqref{net:compression} leave entire subspaces uncontrolled.
Also \eqref{net:comparable} permits arbitrarily different
scales on different circuits. We handle both issues by working
on all the circuits at once and interpolating a cubic identity.

\subsection{Circuit columns}
Orient the circuits cyclically. For circuit $C_i$ denote by
$I_i:\R^k\to\R^E$ insertion in its edge positions and put
\[
 \ell_i=\Big(\sum_{e\in C_i}\omega_e^2\Big)^{1/2},\qquad
 s_i=(\omega_e/\ell_i)_{e\in C_i},\qquad
 \Omega_i=\operatorname{diag}(s_i),\qquad D_{X,i}=I_i^*D_X I_i .
\]
Set
\[
 F_i=P I_i,\qquad G_i=F_i^*F_i,\qquad
 y_i=I_i s_i=F_i s_i,\qquad x_i=V^*y_i .
\]
Thus $G_i s_i=s_i$, the $y_i$ are orthonormal and
$\sum_i x_i x_i^{\mathsf t}\le I_{\mathcal H}$.

After discarding $o(n)$ indices we have, uniformly on the rest,
\begin{equation}\label{net:action}
 \|x_i\|=1+o(1),\qquad T_X y_i=V Xx_i+o(1),\qquad
 (I-\Pi_S)Xx_i=o(1)\quad(\|X\|\le1).
\end{equation}
Indeed $\sum_i(1-\|x_i\|^2)=o(n)$ by codimension. The last
estimate holds in squared sum with bound $o(n)$ on a fixed
basis by the frame bound for $x_i$. The column matrix
$(T_X y_i)_i$ has bounded norm by disjointness and
\eqref{net:comparable}. Its part orthogonal to $VS$ therefore
has squared Hilbert--Schmidt norm $o(n)$. For the part in $VS$
consider $V^*T_X y_i$. Project off the sum of the images
$V^*T_{X_j}(Y\ominus VS)$ for a fixed basis $X_j$ of
$\mathcal S$. The sum has dimension $o(n)$. On its orthogonal
complement use \eqref{net:compression} on $x_i$, since
$y_i-Vx_i\in Y\ominus VS$. On the sum use the bounded column
matrices of $V^*T_Xy_i$ and $Xx_i$. This proves
\eqref{net:action} by choosing a threshold tending to zero
sufficiently slowly.

The map $X\mapsto T_Xy_i$ has rank at most $k$, by its
factorization through $D_{X,i}s_i$. Identify $x_i$ with a
$g$-by-$r$ matrix, retaining the Euclidean (Hilbert--Schmidt)
norm on this vector space. Evaluation $X\mapsto Xx_i$ on $\mathcal S$
with the Hilbert--Schmidt norm has $g$-th singular value
at least $\|x_i\|/\sqrt{2g}$, by evaluating the output on
a top right singular vector. Take missing singular values
to be zero. If $x_i$ has second singular
value at least $\delta>0$, evaluation has at least $2g-1$
singular values at least $\delta/\sqrt2$. Indeed contract onto
the top two right singular directions and use the first two
columns of a symmetric matrix in the corresponding left basis.
The last estimate in \eqref{net:action} shows that composing
evaluation with $V$ loses $o(1)$ in these bounds. Thus if
$k<g$ the assertion already follows. Otherwise $k<2g-1$ and
\[
 x_i=u_i\otimes v_i+o(1),\qquad \|u_i\|=\|v_i\|=1 ,
\]
using top left and right singular directions. Put $U_i b=b\otimes v_i$.
The concatenated matrix $(U_i)_i$ is bounded, since
$\sum_i v_i v_i^{\mathsf t}\le4g I_r$ by taking the partial
trace of the frame bound for $x_i$ and using top singular
values at least $1/2$.

Every unit vector is $Xu_i$ for a symmetric $X$ of bounded
norm. More precisely, for any unit $u$ use the linear map
\[
 J_u(b)=(u^{\mathsf t}b) I_g+b_\perp u^{\mathsf t}
                     +u b_\perp^{\mathsf t},\qquad
 b_\perp=b-(u^{\mathsf t}b)u .
\]
Then $J_u(b)u=b$ and $J_u(u)=I_g$. In particular
$(I-\Pi_S)U_i=o(1)$ and
\begin{equation}\label{net:circuit-action}
 F_i D_{X,i}s_i=V U_i Xu_i+o(1).
\end{equation}
Define the $k$-by-$g$ matrices
\[
 K_i b=D_{J_{u_i}(b),i}s_i,\qquad K_{X,i}=K_i X .
\]
They are bounded for bounded tests, and
\begin{equation}\label{net:local-relations}
 \begin{gathered}
 K_i u_i=s_i,\qquad F_i K_i=V U_i+o(1),\qquad
 K_i^{\mathsf t}G_i K_i=I_g+o(1),\\
                G_i(D_{X,i}s_i-K_i Xu_i)=o(1).
 \end{gathered}
\end{equation}

We need the following estimate for the Gram matrix of these
chosen columns over all the circuits.
\begin{equation}\label{net:gram}
 \big\|\big(K_i^{\mathsf t}F_i^*F_j K_j\big)_{ij}
                          -I\big\|_{\rm HS}=o(\sqrt n).
\end{equation}
For fixed $X$ the matrix $(\langle y_i,T_Xy_j\rangle)_{ij}$
is diagonal. By \eqref{net:action} its difference from
$((u_i^{\mathsf t}Xu_j)(v_i^{\mathsf t}v_j))_{ij}$ has
Hilbert--Schmidt norm $o(\sqrt n)$. Each columnwise $o(1)$
error in the replacement has this Hilbert--Schmidt bound,
and the other factors have bounded operator norms. Summing
over a Hilbert--Schmidt orthonormal basis of symmetric $X$,
the sum of $|u_i^{\mathsf t}Xu_j|^2$ is
$(1+(u_i^{\mathsf t}u_j)^2)/2$. Hence
$\sum_{i\ne j}|v_i^{\mathsf t}v_j|^2=o(n)$. Replace the
concatenated $F_iK_i$ by $VU_i$ in the Gram matrix at
Hilbert--Schmidt cost $o(\sqrt n)$, and then $V^*V$ by $I$
at the same cost by codimension. The last sum proves
\eqref{net:gram}. This controls the chosen $g$ columns
even when the circuit has more than $g$ edges.

\subsection{Local limits and the identity to be proved}
For any converging sequence of the bounded local data
$(s_i,G_i,u_i,D_{\cdot,i},K_i)$ write the limit as
$(s,G,u,D_{\cdot,C},K_C)$. Here the cyclic incidence matrix
$B_C$ has size $k$ and is kept fixed. With
$\Omega=\operatorname{diag}(s)$ and $H_C=G K_C$, we have
\begin{equation}\label{net:limit}
 \begin{gathered}
 Gs=s,\qquad K_C u=s,\qquad K_C^{\mathsf t}G K_C=I_g,\\
 D_{X,C}s-K_C Xu\in\ker G .
 \end{gathered}
\end{equation}
Define the local potential $U_X^0$ by
\begin{equation}\label{net:potential}
 B_C^{\mathsf t}U_X^0=\Omega(D_{X,C}H_C-K_C X)
\end{equation}
with last row zero. This is possible since the columns on
the right sum to zero. In fact
$s^{\mathsf t}D_{X,C}G K_C=(Xu)^{\mathsf t}
 =s^{\mathsf t}K_C X$ by \eqref{net:limit}. Identify
vector-valued rows with vectors and set
\[
                 q=B_C\Omega^{-1}H_C .
\]

\begin{lem}\label{net:wedge}
After discarding $o(n)$ circuits, every such local limit
satisfies
\begin{equation}\label{net:identity}
       \sum_{j=1}^k q_j\wedge U_X^0(j)\wedge U_Z^0(j)=0
                              \quad\text{in }\bigwedge^3\R^g
\end{equation}
for all symmetric $X,Z$.
\end{lem}

We prove the lemma in the next steps. Fix a pair $X,Z$ from
a symmetric basis. A finite union of the exceptional sets
will suffice. Let $m$ be the number of circuits under
consideration and put $L=\operatorname{diag}(\ell_i)$. Assemble
$K,K_J$ for $J=X,Z$ as maps from $\R^m$ to edge arrays of
$g$-vectors, inserting $c_i K_i$ and $c_i K_{J,i}$ on $C_i$
for an input $c$, and zero elsewhere. Put
\[
                             H=P K .
\]
Operators on edges act componentwise on such arrays. In
particular $W^{-1}Hc$ is a flow in every coordinate.
Here $H$ has $m$ vector-valued columns. Concatenating
the coordinate columns of the $F_i K_i$ gives $gm$
scalar columns. Passing from a scalar error space to
its $g$-vector version costs at most a factor $g$ in
rank, fixed throughout.
Call an error negligible if it is a sum of one matrix of
rank $o(n)$ and one of norm $o(1)$. A matrix of
Hilbert--Schmidt norm $o(\sqrt n)$ is negligible by
singular-value truncation.

For $J=X,Z$ the maps
\begin{equation}\label{net:small-maps}
     P(D_J H-K_J),\qquad
     (A_J c)_i=\sum_{e\in C_i}(Hc)_e\wedge K_{J,i}(e)
\end{equation}
are negligible. For the first, $T_J-VJV^*$ is negligible on
$Y$ by \eqref{net:compression}, since removing the blocks
meeting $Y\ominus VS$ costs rank at most twice its dimension.
Compose with the bounded $H$, and use
\[
 V J V^* F_i K_i=V U_i J+o(1)=F_i K_{J,i}+o(1)
\]
by \eqref{net:local-relations} and $(I-\Pi_S)U_i=o(1)$.
These block errors together have Hilbert--Schmidt norm
$o(\sqrt n)$. For $A_J$ the coefficient at $i,j$ is the
alternating part of the matrix
$K_j^{\mathsf t}F_j^*F_i K_i J$. The ideal diagonal block
$J$ is symmetric, so \eqref{net:gram} gives the required
Hilbert--Schmidt estimate. Also $A_J$ is bounded by its
definition, using the bounded local matrices and disjointness.

\subsection{A forest and determinant estimates}
Choose integers $t\to\infty$ so slowly that the maps in
\eqref{net:small-maps} have at most $o(n)$ singular values
above $e^{-3t}$. Clip the two diagonals $D_J$ off the selected
circuits to absolute value at most $t$. By \eqref{net:tail}
each change has rank $o(n)$. Keep the original notation for
the clipped matrices. The circuit entries have remained
unchanged.

Choose a minimum spanning forest $\mathscr T$ by adding edges
in increasing order of $\omega_e$ whenever this creates no
circuit. Every edge on the tree path of an edge $e$ has
weight at most $\omega_e$.
When an edge is rejected by the greedy algorithm, its endpoints
are already joined by edges of weight at most its own. This
path remains the unique forest path between the endpoints.
Only this bound on the largest weight along the path is used.
Give a vertex mass $1+\deg(v)$
using all graph edges. The total is $O(n)$. Mark $O(n/t)$
vertices such that every tree piece after removal of the
marked vertices has mass at most $t$. Indeed root the trees
and process them from the leaves, marking a vertex whenever
its mass plus the mass passed up from its children exceeds
$t$. Pass zero upward at a mark and the total upward otherwise.
The charged masses at different marks are disjoint. Reroot
each tree with marks at a marked vertex.

Identify all marked vertices within each connected component.
The resulting weighted flow projection $P^\#$ contains $Y$
in its range and $P^\#-P$ has rank at most the number of
marks, since only their vertex equations can be lost. Put
\[
 E_J=P^\#(D_J H-K_J),\qquad
 R_J=(I-P^\#)(D_J H-K_J)=D_J H-K_J-E_J .
\]
The changes by rank $o(n)$ leave at most $o(n)$ singular
values of $E_J$ above $e^{-3t}$. Also $\|E_J\|=O(1+t)$.
For each $c$ there is a vector potential $p_J(c)$ on the
original graph with
\begin{equation}\label{net:pinned}
        \Delta p_J(c)=W R_J c,\qquad
            p_J(c)=0\quad\text{at each root and mark}.
\end{equation}
Here $\Delta=B^{\mathsf t}$. Indeed $W R_J c$ is a gradient
on the identified graph, so pulls back with equal values at
the marks of a component. Let $T$ be the matrix of signed
sums along root-to-vertex paths, with zero columns off the
forest. Thus $p_J=T W R_J$. All flow identities for $H$
continue to use the original graph.

For a rectangular matrix $M$ define
\[
                      \mathcal D(M)=\log\det(I+M^*M).
\]
In dimensions $O(n)$ we have $\mathcal D(M)=O(n)$ if every
minor is bounded by one, by expansion into squared minors.
Sums, products, direct sums and vertical stacks of a fixed
number of matrices with $\mathcal D=O(n\log(2+t))$ still
have this bound. For sums and stacks use
$(M+N)^*(M+N)\le2M^*M+2N^*N$ and
$\det(I+A+B')\le\det(I+A)\det(I+B')$ for positive
semidefinite $A,B'$, the latter by factoring out $I+A$.
For products the product of the top $j$ singular values
is bounded by the corresponding products for the two factors,
by exterior powers. Maximizing over $j$ bounds the sum of
positive logarithms, which controls $\mathcal D$ up to an
additive $O(n)$ and a factor two. These arguments apply also
with the bound $o(nt)$.

We record the specific uses of these estimates.
\begin{enumerate}
\item For any weighted graph flow projection $P'$ on this
edge set with weights $W$, every minor of $W^\theta P'
W^{-\theta}$ has absolute value at most one for
$-1\le\theta\le1$. Indeed with $U$ the edge-by-cycle matrix
of an integral fundamental-cycle basis, put
$G'=U^{\mathsf t}W^2U$. Then $P'=WU(G')^{-1}U^{\mathsf t}W$.
At $\theta=1$ the minor on $I,F$ multiplied by $\det G'$ is
\[
 \Big(\prod_{i\in I}\omega_i^2\Big)
 \sum_{|J|=\rk U-|I|}
     \det U_{(I,J)}\det U_{(F,J)}\prod_{j\in J}\omega_j^2 .
\]
Compare the squarefree coefficient of top degree in diagonal
indeterminates $Z'$ in
$\det(G'+U_F^{\mathsf t} Z' U_I)$ by the determinant lemma
and Cauchy--Binet. All maximal minors of $U$ are zero or
$\pm1$, by the complementary spanning forest description of
coedge bases. Thus each nonzero absolute summand occurs once
in the positive expansion of $\det G'$ for fixed $I$.
At $\theta=-1$ transpose. Each intermediate minor has a single
diagonal scaling factor, giving the same bound. This applies
to both $P$ and $P^\#$.

\item The path matrix $T$ and the fundamental path matrix
$C=T^{\mathsf t}B$ have minors bounded by one. For $T$ use
inversion of reduced tree incidence and adjoining zero rows
and columns. For $C$ replace tree columns in the reduced
tree incidence matrix by the corresponding graph incidence
columns and use Cramer's rule for minors. Incidence matrices
are totally unimodular by expansion in a column with at most
one nonzero entry, or by row dependence when all columns
have both entries. A diagonally rescaled submatrix of $C$
still has this minor bound if the scaling factor of every
nonzero entry is at most one. In a nonzero minor take any
nonvanishing permutation term to bound the common row and
column factor. In particular this applies to $W C W^{-1}$
by the choice of forest.

\item For $M=H,K,K_J,E_J,R_J$ write
\[
                            M_\theta=W^\theta M L^{-\theta}.
\]
All these matrices have $\mathcal D=O(n\log(2+t))$ for
$0\le\theta\le1$. For $K,K_J$ this follows from
$\omega_e/\ell_i=s_{ie}$ on $C_i$. For the remaining
matrices use the projection estimates, multiplication and
the clipped diagonal norm. Finally
\begin{equation}\label{net:exp}
              \mathcal D(e^t E_J)+\mathcal D(e^t A_J)=o(nt),
\end{equation}
since before scaling at most $o(n)$ singular values exceed
$e^{-3t}$ and the operator norms are $O(1+t)$.
The clipping and the identification of marked vertices change
the relevant maps by rank $o(n)$, with at most a fixed factor
$g$ for vector-valued arrays. If $d_N=o(n)$ singular values of
$E_J$ exceed $e^{-3t}$, then
\[
 \mathcal D(e^tE_J)
 \le d_N\log(1+C(1+t)^2e^{2t})+O(ne^{-4t})=o(nt).
\]
The same estimate applies to $A_J$.
\end{enumerate}

\subsection{A cubic identity with error terms}
Use complexifications for the estimates, extending exterior
products complex multilinearly. Denote the tail and head of
$e$ by $a(e)$ and $b(e)$. For a vector $c\in\C^m$ put
$h=Hc$, $f=W^{-1}h$, and
\[
   b_{J,e}(c)=h_e\wedge(R_J c)_e
                         = f_e\wedge\Delta p_J(c)_e .
\]
Choose one distinguished edge $e_i^*$ on every circuit.
Define, on $e\in C_i$,
\[
  c^0_{J,e}(x,z)=-z_i(Hx)_e\wedge K_{J,i}(e)
                       +\one_{\{e=e_i^*\}}z_i(A_J x)_i ,
\]
and set it to zero elsewhere. Its sum on each selected circuit
is exactly zero. Since $D_J$ acts by a scalar at each edge,
\begin{equation}\label{net:residual}
 \begin{aligned}
 r_{J,e}(x)
   &:= b_{J,e}(x)-c^0_{J,e}(x,x)\\
   &=-(Hx)_e\wedge(E_J x)_e
                       -\one_{\{e=e_i^*\}}x_i(A_J x)_i ,
 \end{aligned}
\end{equation}
omitting the last term off the selected circuits.

The full flow $f$ has zero divergence. Apply the product rule
$\Delta(p\wedge q)_e=\Delta p_e\wedge q(b(e))
+p(a(e))\wedge\Delta q_e$ to get
\begin{equation}\label{net:product}
 0=\sum_e b_{X,e}(c)\wedge p_Z(c)_{b(e)}
          -\sum_e b_{Z,e}(c)\wedge p_X(c)_{a(e)} .
\end{equation}
For the $c^0$ terms subtract on each circuit the value of the
corresponding potential at its last vertex. Let $U_{J,i}(c)$
and $N_{J,i}(c)$ denote the local path sums from this vertex
of the respective increments
\[
   \Omega_i\big(D_{J,i}(Hc)|_{C_i}-K_{J,i}c_i\big),\qquad
                   -\Omega_i(E_J c)|_{C_i} .
\]
For each vertex choose once and for all a simple path to it from
the last vertex inside the cyclically labelled circuit. Use this
same path of at most $k-1$ edges for both sums, including when
the two increments separately are not exact.
By \eqref{net:pinned}
the true potential differences on this circuit are
$\ell_i(U_{J,i}(c)+N_{J,i}(c))$. Thus the leading cubic
in \eqref{net:product} is
\begin{equation}\label{net:cubic}
 \begin{aligned}
 \mathscr P(c)=\sum_i\ell_i\sum_{e\in C_i}
   \big[&c^0_{X,e}(c,c)\wedge U_{Z,i}(c)_{b(e)}\\
        &-c^0_{Z,e}(c,c)\wedge U_{X,i}(c)_{a(e)}\big].
 \end{aligned}
\end{equation}
The remaining terms are signed sums of the following expressions
at $x=z=c$, with $(J,J')=(X,Z)$ or $(Z,X)$, and $\sigma(e)$
always the head or always the tail.
\begin{equation}\label{net:errors}
 \begin{aligned}
 \mathcal R(x,z)
    &=\sum_e r_{J,e}(x)\wedge p_{J'}(z)_{\sigma(e)},\\
 \mathcal L(x,z)
    &=\sum_i\ell_i\sum_{e\in C_i}
          c^0_{J,e}(x,z)\wedge N_{J',i}(x)_{\sigma(e)} .
 \end{aligned}
\end{equation}
Here $x,z$ are circuit coefficient vectors. Each expression
uses $x$ twice and $z$ once. We will vary them at different
rates and return to the same vector in all three slots.

\subsection{Two bounds for the errors}
We give bounds for \eqref{net:errors} subject to a fixed number
of linear estimates, each with $\mathcal D=o(nt)$. Write
$\xi,\eta\in\C^m$ for vectors of norm at most one.

\smallskip
\noindent\emph{First bound.}
Put $x=\xi,\ z=L^{-1}\eta$ and require for $J=X,Z$ that
\begin{equation}\label{net:left}
 \|e^t E_J\xi\|,\ \|e^t A_J\xi\|,\ \|T W R_J L^{-1}\eta\|\le1 .
\end{equation}
The last matrix is $T(R_J)_1$. The determinant estimates
follow from the preceding bounds and \eqref{net:exp}.
By \eqref{net:residual}, Cauchy--Schwarz and boundedness of
$H$, we have $\sum_e\|r_{J,e}(\xi)\|\ll e^{-t}$.
Thus $\|\mathcal R\|\ll e^{-t}$. In $\mathcal L$ the factor
$\ell_i$ cancels that in $z_i$. The array $N_{J'}(\xi)$
has norm $O(e^{-t})$ by the fixed circuit size. Boundedness
of $H,K_{J,i}$ and the definition of $c^0$ give
$\|\mathcal L\|\ll e^{-t}$.

\smallskip
\noindent\emph{Second bound.}
Put $x=L^{-1/2}\xi,\ z=\eta$. Require the following arrays
to have norm at most one for $J=X,Z$.
\begin{equation}\label{net:right}
 H_{1/2}\xi,\quad (R_J)_{1/2}\xi,\quad (E_J)_{1/2}\xi,\quad
 R_J\eta,\quad (W C W^{-1})^{\mathsf t} R_J\eta .
\end{equation}
We specify one further linear condition below. All matrices
in \eqref{net:right} have the required determinant bound.
By \eqref{net:comparable} and the fixed circuit size,
\[
 \begin{aligned}
 \sqrt{\ell_i}\,\|c^0_{J,e}(x,\eta)\|
     &\ll |\eta_i|\big\|(H_{1/2}\xi)|_{C_i}\big\|,\qquad e\in C_i,\\
 \sqrt{\ell_i}\,\|N_{J',i}(x)\|
     &\ll \big\|((E_{J'})_{1/2}\xi)|_{C_i}\big\| .
 \end{aligned}
\]
These estimates give $\|\mathcal L\|\ll1$ by Cauchy--Schwarz.

In $\mathcal R$ first consider the $c^0$ part of $r$. The
charges $c^0_{J,e}(x,x)$ placed at $\sigma(e)$ have sum zero
on each circuit. Lift them to an array $a'$ of exterior
two-vectors supported on the selected edges, so $Ba'$ gives
the charges. Use a spanning tree of each circuit separately
and sum at shared vertices. As above,
\[
          \ell_i\|a'_e\|\ll |\xi_i|
                      \big\|(H_{1/2}\xi)|_{C_i}\big\|\quad(e\in C_i),
                    \qquad \|Wa'\|\ll1 .
\]
The pairing with $p_{J'}(\eta)=T W R_{J'}\eta$ is bounded
using $T^{\mathsf t}B=C$. Indeed the pairing is the sum
of the exterior products of the entries of $Wa'$ with the
corresponding entries of
$(W C W^{-1})^{\mathsf t}R_{J'}\eta$.

For the $b$ part put
\[
 \widehat h=H_{1/2}\xi,\quad \widehat r=(R_J)_{1/2}\xi,\quad
 p=p_J(x),\quad q'=p_{J'}(\eta),\quad k'=R_{J'}\eta .
\]
The flow $f=W^{-1}Hx$ satisfies
\[
 f_e=\omega_e^{-3/2}\widehat h_e,\qquad
 \Delta p_e=\sqrt{\omega_e}\,\widehat r_e,\qquad
 \Delta q'_e=\omega_e k'_e .
\]
Writing $\bar\sigma(e)$ for the endpoint opposite $\sigma(e)$,
the same product rule as in \eqref{net:product} gives
\begin{equation}\label{net:swap}
 \sum_e f_e\wedge\Delta p_e\wedge q'_{\sigma(e)}
      =-\sum_e f_e\wedge p_{\bar\sigma(e)}\wedge\Delta q'_e .
\end{equation}
Expand $\Delta q'_e$ along the tree path of $e$. For each
tree edge $j$ we have $\sum_e C_{je} f_e=0$ by conservation.
Thus the right side is
\begin{equation}\label{net:subtract}
 -\sum_{e,j} C_{je} f_e\wedge
           \big(p_{\bar\sigma(e)}-p_{a(j)}\big)\wedge\omega_j k'_j .
\end{equation}

Call an edge internal if its tree path has no mark, and
crossing otherwise. Loops have zero differences and can
be ignored. For an internal edge $e$ in a tree piece $D$
the path has length at most $t$, stays in $D$ and has weights
at most $\omega_e$. For $j$ on this path we have
\[
 \|p_{\bar\sigma(e)}-p_{a(j)}\|
        \le\sqrt{t\omega_e}\,\|\widehat r|_D\|,\qquad
 \sum_{j\text{ on the path}}\omega_j\|k'_j\|
        \le\omega_e\sqrt t\,\|k'|_D\| .
\]
The piece has at most $t$ internal edges by the degree mass.
Its contribution to \eqref{net:subtract} is at most
\[
            t^{3/2}\|\widehat h|_D\|\|\widehat r|_D\|\|k'|_D\|,
\]
using internal graph edges for the first restriction and
tree edges in the piece for the other two. The sum over
pieces is $O(t^{3/2})$.

For crossing edges split the two terms in \eqref{net:subtract}.
The term with $p_{\bar\sigma(e)}$ recombines to the expression
on the right of \eqref{net:swap} on those edges. A mark with
zero potential is within $t+1$ steps of $\bar\sigma(e)$
along the path, so
$\|p_{\bar\sigma(e)}\|\le\sqrt{(t+1)\omega_e}\|\widehat r\|$.
Cauchy--Schwarz on $\widehat h,k'$ bounds this term by
$O(\sqrt{t+1})$.

For the other term fix a tree edge $j$ used by crossing paths
and put
\[
          \rho_j=\min\{\omega_e:e\text{ crossing},\ C_{je}\ne0\}.
\]
On a minimizing path, $a(j)$ is within $t+1$ steps of a mark,
so $\|p_{a(j)}\|\le\sqrt{(t+1)\rho_j}\|\widehat r\|$.
Indeed, follow this minimizing path from $a(j)$ towards any mark
on it and stop at the first mark. All vertices before that mark
belong to a single unmarked tree piece of mass at most $t$,
and every edge traversed has weight at most $\rho_j$.
Define
\[
          M_{je}=C_{je}\omega_j\sqrt{\rho_j}/\omega_e^{3/2}
                                 \qquad(e\text{ crossing}),
\]
with zeros on unused rows and all other columns. Its minors
are bounded by one by the diagonal scaling observation for
$C$, since $\omega_j,\rho_j\le\omega_e$ on its support.
The promised extra linear condition is
\begin{equation}\label{net:cross}
                            \|M H_{1/2}\xi\|\le1 .
\end{equation}
Grouping by $j$ gives a bound
\[
 \sqrt{t+1}\|\widehat r\|\sum_j\|(M\widehat h)_j\|\|k'_j\|
                                      =O(\sqrt{t+1}).
\]
This proves $\|\mathcal R\|\ll(1+t)^{3/2}$ in the second
bound. The calculation uses no global bound on a potential
or on a ratio of weights.

\subsection{A common analytic multiplier}
We include the elementary bounded invertible case of matrix
spectral factorization used here. If $G_0$ is a measurable,
essentially bounded matrix on the circle with $G_0\ge I_m$,
there is an analytic contraction $A$ on the disk with
\begin{equation}\label{net:factor}
  A^*G_0 A=I_m\quad\text{a.e. on the circle},\qquad
  \log|\det A(0)|=-\tfrac12\int\log\det G_0\,d\mu ,
\end{equation}
where $\mu$ is normalized length. Indeed on vector-valued
$H^2$ take the equivalent norm given by $G_0$. Multiplication
by the coordinate $z$ is an isometry. Take as columns of $A$
an orthonormal basis for the orthogonal complement of $zH^2$
in this norm. The complement has dimension $m$, and the
nonnegative shifts of that basis form an orthonormal basis
of the weighted space by successive splitting, since
$\bigcap_{j\ge0} z^j H^2=0$. Orthogonality of the shifts
gives all the Fourier coefficients of $A^*G_0 A=I_m$ on
the circle. Thus $A$ has contractive boundary values and is
contractive in the disk. Multiplication by $A$ maps ordinary
$H^2$ unitarily onto the weighted space. Its inverse on
ordinary $H^2$ is bounded and commutes with the shift, so is
multiplication by a bounded analytic matrix. Indeed take
the images of the constant coordinate vectors as columns,
use commutation on polynomials and evaluate the adjoint on
reproducing kernels for the bound. Thus $A^{-1}$ is bounded
and analytic. The bounded harmonic function $\log|\det A|$
has value at the origin given by the mean of its boundary
values, proving \eqref{net:factor}.

Use the strip $0<\Re\zeta<1/2$, mapped conformally from the
disk with the origin sent to $1/3$. For a fixed vector $c$
of norm at most one we will set
\[
       x(\zeta)=L^{-\zeta} A(\zeta)c,\qquad
       z(\zeta)=L^{2\zeta-1} A(\zeta)c ,
\]
where $A$ now denotes a multiplier transferred to the strip.
On each boundary take the fixed list of linear maps $M_j$
required there in \eqref{net:left} or in
\eqref{net:right} and \eqref{net:cross}. With $\tau=\Im\zeta$,
the corresponding inputs are
\[
             \xi=L^{-i\tau}A(\zeta)c,\qquad
             \eta=L^{2i\tau}A(\zeta)c .
\]
In the disk boundary variable define
\[
                 G_0=I_m+\sum_j (M_j Q_j)^*M_j Q_j ,
\]
using $Q_j=L^{-i\tau}$ for maps on $\xi$ and $Q_j=L^{2i\tau}$
for maps on $\eta$. This is measurable and bounded for each
finite instance. Both phases are unitary. By the determinant
estimates, including \eqref{net:exp}, we have
$\log\det G_0=o(nt)$ uniformly along the boundary. Apply
\eqref{net:factor}. A single analytic contraction now gives
every required bound at almost every boundary point, for
all unit inputs. At the interior point $A_*=A(1/3)$,
\begin{equation}\label{net:det}
                       -\log|\det A_*|=o(nt).
\end{equation}

Apply the two bounds to each coordinate of \eqref{net:errors}
at these analytic inputs. These functions are bounded analytic
on the strip for each finite instance. All products in
\eqref{net:errors} are multilinear with no conjugation of
inputs. At $1/3$ the harmonic measures of the left and
right boundary lines are $1/3$ and $2/3$, by applying
the disk mean-value formula to $2\Re\zeta$. Each error is
therefore $O((1+t)e^{-t/3})$ there, by the bounded analytic
maximum principle after dividing by the exponential of the
affine interpolant of the two log bounds. Almost-everywhere
boundary bounds suffice. At this point $x=z=L^{-1/3}A_*c$,
so the same vector enters every slot in \eqref{net:product}.
It follows that
\begin{equation}\label{net:interpolated}
       \|\mathscr P(L^{-1/3}A_*c)\|
                  \ll(1+t)e^{-t/3}\qquad(\|c\|\le1).
\end{equation}

\subsection{Returning to individual circuits}
We control the influence of a circuit on the others by
the map $J_0$ into the selected edge blocks defined by
\[
                 (J_0 c)_i=\ell_i^{1/3}(H L^{-1/3}c)|_{C_i}.
\]
For $1\le j\le m$ we claim
\begin{equation}\label{net:weak}
                         \sigma_j(J_0)\ll (n/j)^{1/3}.
\end{equation}
Interpolate between $H$, of bounded norm, and
$H_1=W H L^{-1}$. For the latter the product of the top
$j$ singular values is at most $(C_0 n/j)^j$ for a fixed
$C_0$. Indeed $W P W^{-1}$ acts on $g$ coordinates with
all minors still bounded by one, since it is a direct sum.
Bound the norm of its $j$-th exterior power by the square
root of the sum of squared minors, and use the bounded norm
of $W K L^{-1}$. Apply the strip maximum principle to matrix
coefficients of $\bigwedge^j(W^\zeta H L^{-\zeta})$ between
arbitrary unit vectors, in $0<\Re\zeta<1$. Imaginary phases
are unitary. At $1/3$ take the $j$-th root of the product
bound, restrict to the selected edges and use the bounded
factors $s_{ie}^{-1/3}$ to get \eqref{net:weak}. In particular
\[
        \|J_0\|_{\rm HS}^2=O(n),\qquad
        \|J_0(I-Q)\|_{\rm HS}^2=o(n)
\]
for any orthogonal projection $Q$ of codimension $o(n)$,
by summing the first $o(n)$ squared singular values in
\eqref{net:weak}.

\begin{proof}[Conclusion of the proof of Lemma~\ref{net:wedge}]
For finite data evaluate the expression on the left of
\eqref{net:identity} with $H_C=G_i K_i$, using the same
local paths to define potentials even when the increments
alone are not exact. Suppose at least $\delta n$ circuits
have norm of this expression at least $\delta$, for some
fixed $\delta>0$ along a subsequence. By \eqref{net:det}
and contractivity all but $o(n)$ singular values of $A_*$
are at least $e^{-t/20}$. Let $Q$ project onto their left
singular space. Write $d_N=\operatorname{rank}(I-Q)$. Contractivity gives
$d_N\le-20\log|\det A_*|/t=o(n)$. By \eqref{net:weak},
\[
 \sum_i\|J_0(I-Q)e_i\|^2
 \le Cn^{2/3}\sum_{j=1}^{d_N}j^{-2/3}
 \le 3Cn^{2/3}d_N^{1/3}=o(n).
\]
Also $\sum_i\|(I-Q)e_i\|^2=d_N$. Among the at least
$\delta n$ exceptional indices, at least half have
$\|J_0e_i\|=O_\delta(1)$ since $\|J_0\|_{\rm HS}^2=O(n)$.
On these indices the average of the two squared errors tends
to zero. Using the left singular space ensures that $Qe_i$
has a preimage of norm at most $e^{t/20}$.
In particular we can choose an exceptional $i$ with
\[
       \|Q e_i-e_i\|+\|J_0(Qe_i-e_i)\|=o(1),\qquad
                          \|J_0 e_i\|=O_\delta(1).
\]

By \eqref{net:cubic}, $\mathscr P(L^{-1/3}c)$ is a sum of
local trilinear expressions in the two arrays $c,J_0c$,
with uniformly bounded coefficients. On each circuit the
three scale factors $\ell_i^{-1/3}$ cancel $\ell_i$.
On bounded sets of these arrays the sum is uniformly
Lipschitz by $\sum_i|a_i b_i d_i|\le\|a\|_2\|b\|_2\|d\|_2$.
Choose a preimage of $Qe_i$ under $A_*$ of norm at most
$e^{t/20}$. By homogeneity \eqref{net:interpolated} gives
$\mathscr P(L^{-1/3}Qe_i)=o(1)$ since $3/20<1/3$. Replacing
$Qe_i$ by $e_i$ changes this by $o(1)$, so
\[
                         \mathscr P(L^{-1/3}e_i)=o(1).
\]
Only block $i$ contributes by the scalar factor in $c^0$.
The value of $J_0e_i$ in this block is precisely $G_i K_i$.

Take a convergent subsequence of the local data on these
circuits. The correction $(A_J e_i)_i$ tends to zero by
\eqref{net:local-relations} and symmetry of $J$.
The path sums converge after the scale cancellation to
\eqref{net:potential}. To identify the limiting cubic, write
$h_e=H_C(e)/s_e$. Then
\[
      -H_C(e)\wedge(K_C J)(e)
                    =h_e\wedge\Delta U_J^0(e)
\]
by \eqref{net:potential}. The product rule on this single
circuit identifies the limit with
\[
   \sum_e h_e\wedge\Delta(U_X^0\wedge U_Z^0)(e)
                =\sum_j q_j\wedge U_X^0(j)\wedge U_Z^0(j).
\]
This contradicts the chosen lower bound. Take a threshold
decreasing to zero sufficiently slowly and use the fixed
finite basis of tests. This proves the lemma.
\end{proof}

\subsection{A partition of the circuit vertices}
Fix any local limit satisfying Lemma~\ref{net:wedge}. We
work in this finite system until the conclusion of the
proposition. There is a partition of the $k$ vertices into
$b_0$ nonempty blocks such that
\begin{equation}\label{net:partition}
 \begin{gathered}
 \ker G=\{\Omega^{-1}B_C^{\mathsf t}\phi:
                          \phi\text{ constant on each block}\},\\
                   b_0-1=\dim\ker G\le k-g .
 \end{gathered}
\end{equation}
Indeed the squared norm of the projection of a circuit edge
vector $y$ onto $Y$ is its squared distance from the weighted
gradients. Prescribing vertex potentials $\ell_i\phi$ on
the circuit gives
\[
 y^{\mathsf t}G_i y
   =\min_{\phi\in\R^k}\left(
       \|y-\Omega_i^{-1}B_C^{\mathsf t}\phi\|^2
       +\sum_{j<l} c_{jl}^{(i)}(\phi_j-\phi_l)^2\right)
\]
with $c_{jl}^{(i)}\ge0$. In the network outside the circuit
edges start with conductances $\ell_i^2/\omega_e^2$ and
eliminate one interior vertex at a time by minimizing its
energy. Incident conductances $c_j$ add $c_j c_l/\sum c_j$
between each pair of neighbours, ignoring isolated vertices
and loops. Pass to limits in $[0,+\infty]$ of these finitely
many effective conductances. Take the blocks to be the
connected components using pairs with positive limit, including
infinite limit. More explicitly, comparison with the zero potential gives
$\|B_C^{\mathsf t}\phi_i\|\le 2\|y\|$, since $\|\Omega_i\|\le1$.
The mean-zero minimizers are therefore bounded on the fixed
connected circuit. Along a subsequence of these minimizers,
vanishing energy forces the endpoint values to agree on every
pair of positive limiting conductance, including pairs of
infinite limiting conductance. Conversely, for a fixed
block-constant test potential every such pair contributes
exactly zero in each finite instance.
This proves the kernel description in \eqref{net:partition}.
The dimension bound follows from
\eqref{net:limit}.

Put $D=u^\perp$ of dimension $d=g-1\ge3$. Write
\[
    h_e=H_C(e)/s_e=u+\beta_e,\qquad
    K_C(e)/s_e=u+\kappa_e,\qquad \beta_e,\kappa_e\in D .
\]
These decompositions follow from $G s=s,\ K_C u=s$.
Using $K_C^{\mathsf t}G K_C=I_g$ and
$s^{\mathsf t}K_C=u^{\mathsf t}$ gives
\[
 \sum_e s_e^2\beta_e=\sum_e s_e^2\kappa_e=0,\qquad
               \sum_e s_e^2\beta_e\kappa_e^{\mathsf t}=I_D .
\]
Choose vectors $r_j\in D$ at the vertices with
$\Delta r_e=-s_e^2\kappa_e$, unique up to translation,
where $\Delta=B_C^{\mathsf t}$ locally. Then
\begin{equation}\label{net:moments}
 \begin{gathered}
 q=B_C(\beta_e)_e,\qquad
            \sum_{j\in B'}q_j=0\quad\text{for every block }B',\\
 M_{B'}=\sum_{j\in B'} q_j r_j^{\mathsf t},\qquad
 \rk M_{B'}\le |B'|-1,\qquad \sum_{B'} M_{B'}=-I_D .
 \end{gathered}
\end{equation}
The block sums vanish by \eqref{net:partition}, since the
columns of $H_C$ are orthogonal to $\ker G$. The last
equality is summation by parts on the circuit.

Regard $X\in\operatorname{Sym}(D)$ as killing $u$. By
\eqref{net:limit} and \eqref{net:partition} there is a
function $\phi_X$ constant on each block with
\[
                     (\Delta\phi_X)_e=s_e^2(D_{X,C})_{ee}.
\]
Let $\nu$ be the dimension of the image of $X\mapsto\phi_X$
modulo constants and $\mathcal N$ its kernel, so
$\nu\le b_0-1\le2$. Equation \eqref{net:potential} gives,
up to translation,
\begin{equation}\label{net:split}
 U_X^0(j)=u\,\phi_X(j)+Xr_j+t_{\phi_X}(j),\qquad
             \Delta t_\phi(e)=(\Delta\phi)_e\beta_e .
\end{equation}
The primitive on the right exists by \eqref{net:moments}.
Either potential in \eqref{net:identity} may be translated
without effect. Indeed $\sum q_j=0$ and
\[
      \sum_j q_j\wedge U_X^0(j)
          =\sum_e h_e\wedge\Delta U_X^0(e)=0
\]
by \eqref{net:potential} and symmetry of
$H_C^{\mathsf t}K_C X=X$.

For $Z\in\mathcal N$ take $U_Z^0=Zr$. The component of
\eqref{net:identity} in $u\wedge\bigwedge^2 D$ reads
$\sum_j\phi_X(j)q_j\wedge Zr_j=0$. Equivalently,
\begin{equation}\label{net:block-test}
       M_\phi Z\text{ is symmetric for each }Z\in\mathcal N,
       \qquad
       M_\phi=\sum_{B'}\phi(B')M_{B'},\qquad \phi=\phi_X .
\end{equation}
Adding a constant to $\phi$ changes $M_\phi$ by a scalar
matrix.

\subsection{Two linear algebra observations}
First, if $M Z$ is symmetric for all $Z$ in a subspace of
$\operatorname{Sym}(D)$ of codimension at most one, then
$M$ is scalar. Otherwise take $v$ with $Mv,v$ independent.
The alternating part of $Mvv^{\mathsf t}$ gives $Mv\wedge v$.
Taking $Z=v w^{\mathsf t}+w v^{\mathsf t}$ with $w$ outside
their plane gives $Mv\wedge w+Mw\wedge v$, independent of
the first wedge as seen modulo $v$. This gives rank at least
two on the full space, a contradiction.

Second, suppose on a set of $k_0$ vertices we have
$\sum q_j=0$, $\sum q_j r_j^{\mathsf t}=-I_D$, and
\begin{equation}\label{net:moment-test}
           \sum_j q_j\wedge Xr_j\wedge Zr_j=0
                         \quad(X,Z\in\operatorname{Sym}(D)).
\end{equation}
Then $k_0\ge2d$. To prove this put
\[
               F(v,w)=\sum_j q_j(v^{\mathsf t}r_j)(w^{\mathsf t}r_j).
\]
By substituting rank-one squares in \eqref{net:moment-test},
$F(v,w)$ lies in $\operatorname{span}(v,w)$ for independent
$v,w$. Let $w$ tend to $v$ along every two-plane through $v$.
Since $d\ge3$ we have $F(v,v)=\lambda(v)v$ with $\lambda$
linear. In fact each coordinate polynomial is divisible by
the corresponding coordinate of $v$, and the linear quotients
agree on an open set. Translating each $r_j$ by the vector
representing $\lambda/2$ makes $F$ zero, by the two sum
identities. For the translated vectors the matrix with rows
$r_j r_j^{\mathsf t}$ in symmetric coordinates has rank at
least $d$, since the $r_j$ span $D$ and the squares of
independent vectors are independent. The $d$ independent
coordinate columns of $(q_j)_j$ are orthogonal to its columns
by $F=0$. This proves the bound.

For $k_0=2d$ the points and charges have the form
\begin{equation}\label{net:antipodal}
                r_j=\pm v_l,\qquad q_j=\mp v_l^*/2
                                   \quad(1\le l\le d)
\end{equation}
after that translation, where the $v_l$ are a basis and the
$v_l^*$ its inner-product dual. Indeed the squares have rank
exactly $d$. Choose $d$ independent points as a basis. All
squares are diagonal after applying the corresponding change
of coordinates by congruence, so each nonzero point lies
on one of the basis lines. Writing the points on a line
as $c_j v$, we have $\sum c_j^2 q_j=0$ on the line, whereas
$\sum c_j q_j\ne0$ by the first moment matrix. Thus each
line contains exactly two nonzero points. The two charges on
each line are proportional and the $d$ resulting charge
directions are independent. The total charge is zero,
so the charges in each pair are opposite. The two $c_j$
then have equal absolute values and differ. Absorb the
absolute values into the basis and use the first moment
matrix to obtain \eqref{net:antipodal}.

\subsection{Eliminating nonconstant block potentials}
Call vertices in blocks of size at least two active in this
local argument. A singleton vertex has $q_j=0$. Whenever
$\phi_X$ has a common value on the active vertices, subtract
that value. The primitive $t_{\phi_X}$ has a common value on
the active vertices as well. Indeed along any segment with
only singleton internal vertices the $\beta_e$ are constant,
so the increments in \eqref{net:split} telescope. We may
then take $U_X^0=Xr$ on the active vertices.

We show that $\nu>0$ is impossible. If every $\phi_X$ has
a common value on all active vertices,
\eqref{net:moment-test} holds there by \eqref{net:identity}.
For $\nu>0$ in this situation there is a singleton, so there
are fewer than $2d$ active vertices, a contradiction.

Suppose first $\nu=1$. By \eqref{net:block-test} and the
first linear algebra observation, $M_\phi$ is scalar for
each $\phi_X$. If $k-b_0=d$, all the ranks in
\eqref{net:moments} are equalities and the images form
a direct sum. Since the sum of the matrices is $-I_D$,
the $-M_{B'}$ are the corresponding coordinate projections.
It follows that every $\phi_X$ has the same value on all
nonsingleton blocks, already excluded.

The only remaining possibility with $\nu=1$ is
$g=4,\ k=6,\ b_0=2$. Both block matrices are scalar, by
taking a nonconstant $\phi_X$ and using their sum. Sizes
$3,3$ are impossible by \eqref{net:moments}, and $1,5$
has only one nonsingleton block. For sizes $2,4$ write
$S'=\{s,s'\}$ and $T'$ for the smaller and larger blocks,
using $s,s'$ here as vertex names. Then $M_{S'}=0$ and
$M_{T'}=-I_D$. If $q_s=q_{s'}=0$, the same telescoping
as for singletons would give \eqref{net:moment-test}
on the four vertices of $T'$. Hence
\[
             q_s=-q_{s'}=d'\ne0,\qquad r_s=r_{s'}=r_0 ,
\]
the second assertion by $M_{S'}=0$.

Choose $X$ killing $u$ with $\phi_X$ the indicator of $S'$.
For $y\in D$ take the mixed test
$Z=uy^{\mathsf t}+yu^{\mathsf t}=J_u(y)$. By the definition
of $K_C$ and \eqref{net:potential},
\[
     (D_{Z,C})_{ee}=\kappa_e^{\mathsf t}y,\qquad
     \Delta U_Z^0(e)=-\beta_e(\Delta r_e)^{\mathsf t}y-s_e^2 y .
\]
The $u$-component cancels. The component in
$u\wedge\bigwedge^2 D$ of \eqref{net:identity} now gives
\[
                  d'\wedge(U_Z^0(s)-U_Z^0(s'))=0
                                      \qquad(y\in D).
\]
For each of the two arcs $P'$ between $s,s'$ in the cyclic
orientation put
\[
       \mu_{P'}=\sum_{e\in P'}s_e^2>0,\qquad
       M_{P'}=\sum_{j\in T'\cap P'}q_j(r_j-r_0)^{\mathsf t}.
\]
On the arc $\sum_{e\in P'}\beta_e(\Delta r_e)^{\mathsf t}
=M_{P'}$ by summation by parts since $r-r_0$ vanishes at
the endpoints. Thus
\[
                 \operatorname{im}(M_{P'}+\mu_{P'} I_D)
                                             \subseteq\R d' .
\]
Each $M_{P'}$ has rank at least two, so each arc contains
at least two vertices from $T'$. There are exactly two on
each, giving rank at most two as well. Each nonzero kernel
is contained in $\R d'$, so both kernels equal this line.
This contradicts $M_{P'_1}+M_{P'_2}=M_{T'}=-I_D$.

Finally if $\nu=2$, necessarily $g=4,\ k=6,\ b_0=3$.
As before the $-M_{B'}$ are complementary projections of
ranks $|B'|-1$. For block sizes $2,2,2$,
\eqref{net:block-test} applies separately to each projection
because the $\phi_X$ fill the block functions modulo constants.
Conjugate the projections to coordinate projections by $S_0$,
simultaneously transforming $Z$ by
$Z\mapsto S_0^{-1} Z S_0^{-\mathsf t}$. Then the transformed
$Z$ must be diagonal for every $Z\in\mathcal N$, contrary
to $\dim\mathcal N=4$. For sizes $1,2,3$ take $Z_0$ with
$\phi_{Z_0}$ the singleton indicator. We can take
$U_{Z_0}^0=Z_0 r$ on all active vertices. Consequently
the same component of \eqref{net:identity} proves
\eqref{net:block-test} also for $Z_0$. The scalar test on
$\mathcal N+\R Z_0$ contradicts the nonscalar projection
of the size-two block. Sizes $1,1,4$ have only one active
block. This completes the exclusion of $\nu>0$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{net:circuits}]
We have $\nu=0$. Thus \eqref{net:moment-test} holds on all
$k$ vertices, giving $k\ge2(g-1)$. In our range this leaves
only $g=4,\ k=6$, and \eqref{net:antipodal} holds. In
particular all six points are distinct and no three are
collinear. Consecutive increments $-s_e^2\kappa_e$ are
nonzero and never parallel.

Since $(D_{X,C})_{ee}=0$ when $Xu=0$, the definition of
$K_C$ via $J_u$ gives
\begin{equation}\label{net:factor-edge}
      (D_{X,C})_{ee}=(u+\kappa_e)^{\mathsf t}Xu,\qquad
           Q_e(z)=(u^{\mathsf t}z)((u+\kappa_e)^{\mathsf t}z).
\end{equation}
The last linear factors span dimension four by
$K_C^{\mathsf t}G K_C=I_g$. If the alternating products
were proportional, cancelling the common factor
$(u^{\mathsf t}z)^3$ and using unique factorization would
leave at most three proportionality classes. Each quadratic
has trace one and is nonzero. Compactness of the bounded
data gives the claimed uniform separation outside the
$o(n)$ discarded circuits. Otherwise a subsequence of the
remaining data and unit coefficients would give a linear
dependence in a limit.

For the last assertion take the two lists of circuits
separately. If a positive proportion of configurations survived,
pass to simultaneous limits of the good data, orienting both
circuits in the same direction on the common path. This can be
done before applying the argument since each list is edge-disjoint
and the only shared edges within a configuration form that path.
Denote the limiting first factors by $u,u'$. If they are
independent, every common-edge quadratic is divisible by the
two distinct forms $u^{\mathsf t}z,(u')^{\mathsf t}z$. These
quadratics all have trace one, so are equal. By
\eqref{net:factor-edge} the $\kappa_e$ in the first circuit
are then constant along the path, contradicting the assertion
about consecutive increments.

If $u'=\pm u$, write $y,y'$ for the two normalized circuit
flows in the sequence. Equation \eqref{net:action} gives
\[
       \langle y,T_X y'\rangle
          =\langle y,y'\rangle\, u^{\mathsf t}Xu+o(1) .
\]
Indeed $V^*y,V^*y'$ are within $o(1)$ of pure tensors whose
first factors converge to $u,\pm u$. Their inner product differs
by $o(1)$ from that of $y,y'$ by \eqref{net:action}.
Both inner products in the display are supported on the
shared path when computed by the edge diagonal and Euclidean
metric respectively. There the products of the normalized
coordinates are $(\ell/\ell')s_e^2$ in the notation of the
first circuit, where $\ell,\ell'$ are the two circuit scales.
By \eqref{net:comparable}, on any common edge $e$ the ratio of scales is
$\ell/\ell'=s'_e/s_e\in[b,1/b]$. We may thus divide the
finite-instance equality, including its $o(1)$ error, by this
ratio before passing to the local limit. The only common
coordinates are those of the shared path, oriented alike.
Consequently on the common
path $P'$ in the limit we have
\[
        \sum_{e\in P'}s_e^2(D_{X,C})_{ee}
                     =\Big(\sum_{e\in P'}s_e^2\Big)u^{\mathsf t}Xu .
\]
Take $X=uy_0^{\mathsf t}+y_0u^{\mathsf t}$ for arbitrary
$y_0\in D$. By \eqref{net:factor-edge} this implies
$\sum_{e\in P'}s_e^2\kappa_e=0$, so the endpoints of the
proper path have the same $r$-value. This again contradicts
\eqref{net:antipodal}.
\end{proof}

\begin{cor}\label{net:tests}
Fix $\epsilon>0$. Suppose a subgraph of the graph above
has the following property. Off $O(\epsilon n)$ exceptional
edges, \eqref{net:comparable} holds on every circuit of length
four to six avoiding the exceptions, with constants allowed to
depend on $\epsilon$. Then we may delete $O(\epsilon n)+o(n)$
edges so that there are no four-circuits, five-circuits or
configurations of three internally disjoint paths of lengths
$2,4,4$ between two vertices. The original flow space and
edge coefficients are used throughout.

In each instance first prescribe a pairwise edge-disjoint list of
six-circuits in the remaining graph and numbers
$\lambda_e\in[\lambda_-,\lambda_+]$ on their edges, with
$0<\lambda_-\le\lambda_+<\infty$ fixed along the sequence.
There exist a number $c_\epsilon>0$ independent of the instance
and a unit vector $z$ in each instance such that, on all but
$O(\epsilon n)+o(n)$ of the prescribed circuits, both signs satisfy
\[
 \left|\prod_{j\ {\rm odd}}\lambda_{e_j}Q_j(z)
       \ \pm\prod_{j\ {\rm even}}\lambda_{e_j}Q_j(z)\right|
 \ge c_\epsilon .
\]
The same $z$ satisfies $|\Phi_e(zz^{\mathsf t})|\ge c_\epsilon$
on all but $O(\epsilon n)$ edges. The threshold may depend on
the fixed bounds and the sequence under consideration.
\end{cor}
\begin{proof}
First remove the exceptional edges. Successively delete all
edges of maximal edge-disjoint families of the forbidden
configurations. Each family has size $o(n)$ by
Proposition~\ref{net:circuits}, applied to the original flow
space. If $g>4$ the six-circuits also have this bound.
For $g=4$ the uniform polynomial separation persists under
the indicated compact multipliers by the coefficient-vector
bound. Each nonzero homogeneous polynomial has a spherical
zero set of measure zero. By compactness the probability of
a test failure at a uniform $z$ can thus be made at most
$\epsilon$ by a sufficiently small fixed threshold, off
$o(n)$ tests. For the edge tests first normalize each
quadratic to have Hilbert--Schmidt norm one and use the same
argument, since its original norm is at least $1/\sqrt g$
by trace one. Average the combined counts of failures.
Changing $O(\epsilon n)$ exceptional edge entries afterwards
affects only $O(\epsilon n)$ further tests by disjointness.
\end{proof}

In the application to a retained graph, if the incident
levels satisfy $0\le m_x-p_e\le D'$ at every retained
incidence, two edges in a circuit of length $k$ have levels
differing by at most $kD'$. Bounds above and away from zero
on $e^{2p_e}a_e$, together with upper bounds on
$e^{2p_e}\|d_e\|$ off the exceptional set, suffice for
\eqref{net:comparable}. This argument compares scales only
within the individual circuits.

\section{Eliminating vertices in batches}\label{sec:ord}
We prove a graph estimate separately. In this section let
$G'$ be a finite simple graph of girth at least six. Assume
it contains no theta with three internally disjoint paths of
lengths $2,4,4$ between the same two vertices. Write $v,c',h'$
for its number of vertices, number of connected components
and cycle rank, respectively. Include isolated vertices.
Let $f$ count vertices of degree less than three.

We construct a block triangular minor, using only
off-diagonal entries on edges in the diagonal blocks. The
matrix in question is symmetric, indexed by the vertices,
with nonzero off-diagonal pattern $G'$. In addition to
single entries we will use a three-by-three block on the
alternate vertices of a six-circuit. Such a block has two
terms in its determinant. The circuits on which this is
required will be pairwise edge-disjoint. We count pivots
assuming all required tests succeed. Each failed test will
cost only one pivot.

Work in one connected component at a time. Colour any one
root, at cost one. Subsequently colour batches of $k$
vertices. A batch of cost $u$ gives $k-u$ pivots. Columns
are chosen from this batch and rows from previously
coloured vertices which have no uncoloured neighbours after
the batch. Such a row has never been used, since each row
we use has a neighbour in the current batch. This makes
the minor block triangular.

The residual degree of a coloured vertex is its number of
uncoloured neighbours. A row is called large when this number
is at least three. On the uncoloured vertices form an auxiliary
graph. Each row of residual degree two contributes an edge
joining its two neighbours and a row of residual degree one
contributes a mark at its unique neighbour. Count marks with
multiplicity. There are no parallel auxiliary edges by the
girth hypothesis. Components of this graph with no edge and
no mark will be ignored when choosing a batch.

\begin{enumerate}
\item If a component has a mark or a triangle, take all its
vertices, at cost zero. On a marked component use the mark
and the rows on the edges of a spanning tree rooted there.
If there is no mark, use the rows and columns of a triangle,
then the rows of a forest growing from it. The triangle
gives the stated three-by-three block, on a six-circuit of
$G'$. The three involved rows each have only two entries
among all as yet uncoloured columns. If the test fails,
use just a spanning tree, at cost one. A rooted tree gives
one pivot per vertex other than the root by ordering outwards
and taking the incoming edge as row.
\item Otherwise, if there is an auxiliary edge, take a whole
component containing an edge, at cost one, using a spanning
tree. Give priority to components containing a cycle. Among
trees choose a largest one, preferring a path to a star at
order four. When there is just a matching of edges, choose
a pair meeting some large row if possible. Here meeting a
row means containing a neighbour of the row.
\item If neither rule applies and the original connected
component is unfinished, take all $k\ge3$ uncoloured
neighbours of any large row, using that row for one pivot,
at cost $k-1$.
\end{enumerate}
The first two rules are called component steps, the last a
large-row step. Choices among ties can be arbitrary. The tests
are fixed by these combinatorial choices alone, and each uses
only edges from earlier vertices into its batch. In particular
the stated disjointness holds.

For each nonroot batch let $m$ be the number of edges to
previously coloured vertices, $j$ the number of edges inside
the batch, and
\[
                          H=m+j-k .
\]
Then $H\ge0$ and the sum of the increments $H$ is $h'$.
For a new vertex $x$ put $r_x$ equal to the number of
neighbours in strictly later batches, $y_x=\deg_{G'}x-r_x$.
Put aside $(r_x-2)_+$ units of reserve. At a nonroot let
\[
 W_x=(\deg_{G'}x-3)_+-(r_x-2)_+\ge0 .
\]
At later steps the reserve is the positive part of the
residual degree minus two. For a nonroot batch write $R$
for the drop of the reserves of all earlier vertices.
A large row of residual degree $d$ losing $b$ neighbours
contributes $\min(b,d-2)$ to $R$.

For an auxiliary graph let $J$ be the dimension of its binary
cycle space modulo the span of its triangles, ignoring marks.
It is additive on components. Adding one edge increases it
by at most one. There is no increase if the edge joins
distinct components or completes a triangle. At the beginning
just after the root and at the end we have $J=0$. Define
the integer
\begin{equation}\label{eq:four-credit}
  \sigma=2(k-2u)+2\sum_{x\ {\rm new}}W_x+2R-H-\Delta J ,
\end{equation}
where $\Delta J$ is the change during the batch and $u$ is
the cost before failed tests.

\begin{prop}\label{pr:four-credit}
Every nonroot batch has $\sigma\ge0$. With an absolute
implied constant,
\[
                   h'\ll f+\sum_{\rm batches}\sigma .
\]
\end{prop}

The second assertion is important. Nonnegativity alone
would give the limiting fraction $1/4$ in the rank estimate,
which would not suffice in dimension four.

\subsection{The local estimate}
\begin{proof}[Proof of Proposition~\ref{pr:four-credit}, first part]
Use the following counts in a component step.
Write $a,M$ for the number of edges and marks of the chosen
auxiliary component, and $t$ for the incidences from old large
rows to this batch. Then
\[
 m=2a+M+t,\qquad
 2a+M+t+2j=3k-2L-Y+X ,
\]
where $L,Y$ count the new vertices with $y_x=1,2$,
respectively, and $X=\sum_x(y_x-3)_+$. Write
$\sum W_x=X+W$ with $W\ge0$. In fact $r_x\ge2$ gives
$W_x=y_x-1$. Of the new auxiliary edges let $F$ come
from new vertices with $y_x=1$, $U$ from the other new
vertices, and $T$ from old large rows. We have
\[
          F\le L,\qquad U\le W,\qquad
          \Delta J=-J_C+F+U+T-B,\qquad B\ge0 ,
\]
where $J_C$ is the contribution of the component removed.
The other auxiliary components are unchanged before these
additions. In any order of adding the edges, $B$ counts at
least all additions joining components or completing triangles.

We record the contributions from old large rows. For one
losing $b\ge1$ neighbours let $R_i=\min(b,d-2)$ and
$T_i=\mathbf1_{\{d-b=2\}}$. We have
\begin{equation}\label{eq:four-large}
 2R_i-T_i\ge 2b/3,\qquad
 2R_i-T_i\ge b\quad (b=1,2).
\end{equation}
Moreover $2R_i-T_i-b/2$ is at least $1/2$, with equality
possible only for $b=1$ with $T_i=1$, or $b=d=3$.
These statements follow directly from the two formulas.

If $u=0$, substitution in \eqref{eq:four-credit} gives
\begin{equation}\label{eq:four-zero}
 \sigma\ge X+W+L+Y+j+J_C+2t/3 .
\end{equation}
For $u=1$ there are no marks or triangles in $C$ and
$J_C=a-k+1$. Thus
\begin{align}
 \sigma&=2k-3-a-j-F+2X+2W-U+2R-t-T+B
                                     \label{eq:four-small}\\
 &\ge (k-6+Y+3X)/2+W+(L-F)+B
                 +\sum_i(2R_i-T_i-b_i/2) . \label{eq:four-size}
\end{align}
Here $i$ ranges over the old large rows meeting the batch.
This proves nonnegativity for $k\ge6$ and also for $k=5$
by integrality. In the latter case if $\sigma=0$, then
$X=W=L-F=B=0$. Either $t=0$ and $Y=1$, by parity, or
$Y=0$ and just one large row contributes, as in the equality
cases after \eqref{eq:four-large}. For $k=6$, equality
requires $X=W=L-F=B=Y=t=0$.

Consider $k=3,4$. Two adjacent auxiliary vertices cannot both
be met by an old large row, nor can vertices at auxiliary
distance one or two be adjacent in $G'$, by the girth
hypothesis. A path on three vertices has $a=2,j=0$, and
each $b_i\le2$. Thus $\sigma\ge1-F+B$. If $F>0$, insert
such an edge first. The remaining auxiliary graph consists
of trees of diameter at most two by priority, so $B\ge1$.
Since $F\le2$, this proves the estimate. Equality requires
$F=2$, $B=1$, $W=X=0$. The two leaves have $y_x=1$,
so only the middle vertex can be met by a large row and
$t\le1$. In the case $t=1$ that row must create an edge.

On four vertices a four-cycle has $a=4,j=0,F=0,b_i\le2$,
so $\sigma\ge1$. A path has $a=3$, $b_i\le2$, $j\le1$,
and if $j=1$ it joins the ends, giving $F=0$. Thus
$\sigma\ge2-j-F+B$, with equality at zero requiring
$j=B=0$ and $F=2$. On a star $a=3,j=0$, and if $b_i=3$
that row meets all three leaves. There are at least $w$
incidences at each leaf if $w$ rows do this. For $w>0$
we have $F=0$, $X\ge3(w-2)_+$ and the net loss
from $2R-t-T$ is at most $w$. For $w=2$ note also
that two rows meeting the same pair would give a four-cycle,
so in fact $w\le1$. Thus $\sigma>0$ in this case.
Otherwise $\sigma\ge 2-F+B$. The same diameter argument
as for three vertices applies by the tie rule. Equality at
zero requires $F=3,B=1,W=X=0,t=0$.

It remains to handle a matching and the large-row step.
Call the auxiliary state \emph{idle} when it has no marks
and is a matching, possibly empty. In an idle state a step
colours neighbours of a single row. Here $j=0$ and every
other row meets at most one of these neighbours. In both
cases write $t$ for the number of those other rows meeting
the batch, which are large. We have $H=t$ and
\begin{equation}\label{eq:four-idle}
                 \sigma=t+2\sum W_x-J_{\rm after}.
\end{equation}
Indeed the reserve released by the selected row is $k-2$
and every other meeting row releases one unit. The new
vertices give a matching of auxiliary edges, since no
two of them can have a common further neighbour. In the
large-row step this starts from an empty graph. In the
two-vertex step its union with the remaining old matching
is still a forest. Otherwise the two new edges and two old
edges form an alternating four-cycle. The two new rows
would be joined in $G'$ by the length-two path through the
chosen row and two internally disjoint length-four paths
through the rows of those old edges, a forbidden theta.
Thus we start the remaining additions from a forest.
There are at most $t$ further edges, so $\sigma\ge0$.
\end{proof}

\subsection{Counting the steps of zero surplus}
We continue the proof. Write $S_*=\sum\sigma$, put
$E_*=S_*+f$, and call a step exceptional if $\sigma>0$
or its batch contains a vertex of degree below three.
There are at most $E_*$ such steps. We shall bound the
total $H$ of the other steps as well. All constants in this
count are absolute.

First, in component steps we have
\[
                     \sum X\ll S_* .
\]
In an idle step $J_{\rm after}\le t$, so
$2X\le 2\sum W_x\le\sigma$, including the case of a
two-vertex component. For $u=0$ use \eqref{eq:four-zero}. For $u=1,k\ge5$
use \eqref{eq:four-size} and its equality description.
For $k=3,4$ use the displayed formula
\eqref{eq:four-small} and the cases just proved. For
example $F\le k$, the net term $2R-t-T$ is at least
$-1$, and equality at zero always has $X=0$.

In any idle step with $t>0$,
\[
                    t\ll 1+\sigma+X_{\rm later}
\]
with the following convention. Contract the trees of the
forest constructed just before the last $t$ possible edge
additions in the proof of \eqref{eq:four-idle}. Each tree
has at most six vertices. The number of actual added edges
is at least $t-\sigma$. In the contracted graph the number
of edges in a spanning forest is at most $\sigma$ by
\eqref{eq:four-idle}, since each joining of components
costs at least one unit. Thus at most $2\sigma$ contracted
vertices meet nonloop edges of the contracted graph. Loops
are possible only on a tree of order at least three in
the original forest, of which there are at most two.
The incident original vertices therefore number
$O(1+\sigma)$. Restrict charges to those of these vertices
whose auxiliary degree now exceeds three. The amounts above three
are bounded by the $X$ terms when
they are coloured, denoted by $X_{\rm later}$. Indeed
edges once created stay until their entire component is
taken. Thus the $X_{\rm later}$ charged in different idle
steps are disjoint for incidences in nonmatching components,
since such a component must be removed before returning to idle.
Vertices incident only to an isolated edge need no charge.
This proves that $\sum t\ll E_*$ over exceptional idle steps.

In a nonexceptional idle step with $t>0$, every one of
the $t$ additions must create a new cycle even modulo
triangles. This is impossible in a large-row step, whose
initial forest is a matching. In a two-vertex step at least
one new vertex has $y_x\ge2$, so by $W_x=0$ it gives no
auxiliary edge. The only possibility is a path on four
vertices consisting of two old edges joined by the one new
edge. The only addition increasing $J$ joins its ends.
Thus $t=1$, and the next state has a four-cycle and at most
one mark. It has no other nonmatching component except
possibly the component carrying that mark. The next step
is exceptional. Indeed an unmarked four-cycle has
$\sigma>0$. A cost-zero step with at most one mark also
has $\sigma>0$, as we now verify.

In any auxiliary component distinct triangles share no edge.
Two sharing an edge would give the forbidden theta after
subdividing the auxiliary edges by their rows. If it has
$k$ vertices and $a$ edges the number of triangles is
therefore at most $(k+X)/3$ when that component is taken,
since each vertex is in at most the integer part of half
its degree. Consequently
\[
                J_C\ge a-k+1-(k+X)/3 .
\]
Using $2a+M+t+2j=3k-2L-Y+X$ in this inequality and
\eqref{eq:four-zero} gives $k\ll \sigma+M$ for $u=0$.
If $\sigma=0$, then $M\ge k/3+2$ as asserted. Also a
cost-zero step with $\sigma=0$ creates neither edges nor
marks. All its new vertices have $y_x=3$, $W_x=0$ and
therefore no later neighbour. No old large row meets it.

It follows that all idle steps together contribute $O(E_*)$
to $h'$. For nonexceptional idle steps with $t=0$ the
new vertices have $y_x=1$ and $r_x\ge2$, leaving no marks.
More generally the total number of marks created in idle
steps is $O(E_*)$, since $y_x=1$ can give a mark only
at a vertex of degree below three, and other vertices
and affected large rows are counted by $t$. A mark from
an initial root also costs one such low-degree vertex.

For the rest of the count temporarily set aside the
cost-zero steps. Nonidle exceptional component steps of cost
one contribute $O(E_*)$ in total to $k+t+H$, by
\eqref{eq:four-size} for $k\ge5$. For $k=3,4$ the same
bound follows from \eqref{eq:four-size} with its bounded
additive loss. Hence the auxiliary edges and marks they
create also number $O(E_*)$. Cost-zero steps, even those
set aside, create only $O(S_*)$ edges and marks in all.
Indeed at most $L+Y$ new vertices with $y_x<3$ do so,
those with $y_x\ge3$ doing so use at least one unit of
$W$, and the old rows doing so are counted by $t$.
Use \eqref{eq:four-zero}. Thus it suffices to bound the
number of nonexceptional component steps of cost one and
order at least three. They have $k\le6$ and bounded $t$
and $H$. Once their number is bounded by $O(E_*)$,
the total number of marks created is $O(E_*)$. Then
$k\ll\sigma+M$ and \eqref{eq:four-zero} bound the total
$H$ of the cost-zero steps as well.

\begin{proof}[Completion of the proof of Proposition~\ref{pr:four-credit}]
We first show that only $O(E_*)$ idle steps can lead to
a nonidle state. The assertion already holds for exceptional
steps and for those with $t>0$. A remaining idle step has
$t=0$, and by the matching tie rule no endpoint of the
old matching met a large row. Only a two-vertex step can
leave a nonidle state. The at most two new auxiliary edges
form a matching. Together with the remaining old matching
they form paths on at most six vertices by the forest
argument above. There are no marks. Consider the next step, taking a longest
path of order $k\ge3$. We show that either it or the step
immediately following it is exceptional.

Suppose this path step is nonexceptional. If $k=3$, the
middle vertex is incident to an old matching edge and to a
new auxiliary edge. It met no old large row by the tie rule.
It cannot meet a newly large row either. The new auxiliary
edge comes from one vertex of the preceding pair, and the two
vertices of that pair already share the row that selected them.
A second common neighbour would give a four-cycle in $G'$.
The equality case for this path
requires that both leaves create edges. Its middle vertex
has $y_x=2,W_x=0$ and degree at least three. It therefore
creates exactly one mark. There is no other mark, and
the next step has positive surplus by the mark priority.
If $k=4$, equality requires that both ends create edges
and $B=0$. Outside this path there is at most one further
nonmatching path, of order at most four. Insert the two
edges from the ends first. Only the end-to-end edge on
a four-vertex path can increase $J$ at the first addition.
After that no second addition can increase it, a contradiction.

For $k=5,6$ the path uses both new edges, leaving only a
matching. Since $B=0$, no edges can be added, so $L=F=0$.
Number the path vertices consecutively from $0$. An internal
edge in $G'$ can join only vertices at path distance at least
three. For $k=5$ and $t=0$ the equality requirements give
$j=3$. This uses all three possible edges $03,04,14$.
But $03,04$ together with the two-edge route $3$ to $4$
make a four-cycle in $G'$. The case $t=1$ requires an
edge addition. In the remaining case $t=3$, the only
independent triple for the old large row is $0,2,4$.
Here $j=2$ and every $y_x=3$, so the internal edges are
$03,14$. The edge $03$, the auxiliary route $32$ and
the large row joining $2$ to $0$ make a five-cycle.
For $k=6$ we have $t=0$ and every $y_x=3$. Vertex $2$
must be joined to $5$, and $3$ to $0$. If $0$ is joined
also to $4$ we again obtain a four-cycle. Thus it is
joined to $5$, forcing $14$. But the two new edges of
the auxiliary path are $12,34$. Their rows have a common
earlier neighbour, the row used in the preceding two-vertex
step. Hence there is a length-four path from $1$ to $4$
through these three rows, contrary to the girth condition.
This proves the bound on departures from idle, since each
exceptional step was used at most twice. If a root starts
a nonidle state, it contributes to $f$.

It remains to bound the time spent away from idle. Put
\[
                D=\sum_C (|C|-2)_+
\]
on the auxiliary components, ignoring marks. Adding one
edge increases $D$ by at most two and does not increase
it when the endpoints are already connected. The total
positive increases from idle steps are $O(E_*)$. For an
idle step the forest built before the last $t$ additions
has $D\le4$, and only the departures just counted matter.
The positive increases from exceptional component steps
and from cost-zero steps are also $O(E_*)$, by the bounds
on their new edges.

Consider now the nonexceptional component steps of cost
one with $k\ge3$. If $B=0$, then $D$ drops by $k-2$,
since no addition can join components. Otherwise we are
on the three-vertex path or the four-vertex star, and
$B=1$. At most one addition joins components. Thus $D$
increases by at most one. Before such a step the remaining
graph was a forest of diameter at most two in each component,
with no marks. After the step $J>0$ since at least two
edges have been added and $B=1$. There is at most one
new mark. Indeed on the star the three leaves all make
edges and the centre has no later neighbour. On the path
both leaves make edges and either the middle makes a mark
or the one large row meeting it makes an edge. Hence the
next step is exceptional or is a nonexceptional cyclic
component step of cost one, by priority and the mark
estimate. In the latter case $k\ge5$ there, since a
four-cycle has positive surplus. It decreases $D$ by at
least three. Pair the two steps in this case, for a net
drop of at least two. Those immediately preceding an
exceptional step number $O(E_*)$. Summing changes in the
nonnegative $D$ proves that all the steps in question
number $O(E_*)$. This completes the qualitative count.
\end{proof}

\begin{rem}[A constant for the counting argument]
Put $E_*=S_*+f$. In every nonidle component step of cost one, the local inequality and $2R_i-T_i-b_i/2\ge b_i/6$ give
\[
k+3X+t/3\le2\sigma+6,\quad k+t\le6\sigma+18,\quad H\le2k+X\le4\sigma+12.
\]
Here $k\ge3$, and the equality cases above give $X=0$ when $\sigma=0$. Hence $X\le2\sigma$ in these steps. This last bound also follows in idle and cost-zero steps directly from their local inequalities. In particular $\sum X\le2S_*$.

In an exceptional idle step let $T$ count the actual last additions from the other large rows. In the forest contraction at most $2\sigma$ contracted vertices meet nonloop edges, and at most two further trees can contain loops after contraction. Each tree has at most six vertices. Thus $2T\le36\sigma+36+X_{\rm later}$. Since $T\ge t-\sigma$, we have $t\le19\sigma+18+X_{\rm later}/2$. The disjointness of the later charges gives $\sum t\le38E_*$ over these steps. Each nonexceptional idle step with $t>0$ has $t=1$ and an exceptional successor. Thus $\sum_{\rm idle}H=\sum_{\rm idle}t\le39E_*$. Roots and idle steps create at most $f+2\sum_{\rm idle} t\le79E_*$ marks.

Exceptional nonidle steps of cost one contribute at most $16E_*$ to $\sum H$ and create at most $24E_*$ edges and marks altogether. All cost-zero steps together create at most $2E_*$ edges and marks, since at each such step their number is bounded by $L+Y+W+t\le2\sigma$. There are at most $4E_*$ departures from idle. This counts at most $E_*$ exceptional departures, at most $E_*$ nonexceptional ones with $t>0$, and at most $2E_*$ others by the two-step argument. The positive increments of $D$ at idle steps sum to at most $4\cdot4E_*+2\cdot39E_*=94E_*$. The corresponding bound for the exceptional nonidle cost-one steps and all cost-zero steps is $2(24+2)E_*=52E_*$.

In the remaining nonexceptional nonidle steps of cost one, at most $E_*$ steps with $B=1$ immediately precede an exceptional step and each adds at most one unit to $D$. Every other such step is paired with a distinct successor as above or is a single step with $B=0$. The decrease is at least one per step after pairing. Since $D$ starts at zero and is nonnegative, there are at most $(94+52+1+1)E_*=148E_*$ remaining steps, including the unpaired predecessors of exceptional steps.

The total number of marks used is at most $(79+24+2+18\cdot148)E_*=2769E_*$. In a cost-zero step $k\le6\sigma+3M$ and $H\le2k+X\le13\sigma+6M$. Consequently
\[
h'\le \big(39+16+12\cdot148+13+6\cdot2769\big)E_*=18458E_*\le20000E_*.
\]
Thus $C=20000$ is available for the combinatorial estimate.
No numerical value for the final lattice loss is needed.
\end{rem}

\section{The strict gain in dimension four}\label{sec:pivots}
We resume the proof of Theorem~\ref{th:small-tests}, using the
graph and forms from Section~\ref{sec:common}. The order of
choices will matter. All deletions and the list of required
six-circuit tests will be independent of the direction $z$.
All short-circuit conclusions use the coefficients before any
exceptional entries are changed.

Fix $\epsilon>0$ small. From now on, constants in the
dimension losses $O(\epsilon n)$ are independent of
$\epsilon$. Positive thresholds for singular values and
bounds on norms may depend on $\epsilon$ and on the
subsequence. We will choose a unit $z$, allowed to vary with
the example, for which $q_e=d_e(zz^{\mathsf t})$ satisfies
$|q_e|\ge c_\epsilon a_e$ except on at most $O(\epsilon n)$
edges. Indeed the symmetric matrix corresponding to $d_e/a_e$
has trace one. Uniformly over symmetric matrices of
Hilbert--Schmidt norm one the spherical measure of
$\{|z^{\mathsf t}Xz|<\delta\}$ tends to zero as
$\delta\downarrow0$. This follows by compactness and the
measure-zero property of the zero set of each nonzero
quadratic form on the sphere. Use the norm lower bound
$1/\sqrt g$ for trace one, and average over the sphere for
at most $3n$ edges. By \eqref{eq:sm-bounds}, outside a
further set of at most $\epsilon n$ edges,
\begin{equation}\label{eq:sm-definite}
 c_\epsilon\le e^{2p_e}a_e\le C_\epsilon,\qquad
 c_\epsilon\le e^{2p_e}|q_e|\le C_\epsilon
\end{equation}
after adjustment of constants. We may impose these bounds
everywhere by changing both entries to $e^{-2p_e}$ on
exceptional edges. We make these replacements only
after choosing the tests and then the direction. This
costs at most $O(\epsilon n)$ in the singular-value count. Indeed on the flows zero on those edges
both the reference inner product and the signed bilinear form
are unchanged, and the common subspace has codimension at
most $O(\epsilon n)$. Passing to either compression extended
by zero costs at most twice that codimension in rank.

\subsection{A signed Laplacian}
Remove loops and isolated vertices, losing $o(n)$ in genus
by Lemma~\ref{lem:sm-circuits}. Continue to write $B_0$ for
the incidence matrix. Every remaining component is at least
three-edge-connected. A bridge would give a zero coedge,
and a cut of size two would give two equal coedges up to sign.
Here distinctness up to sign and nonvanishing concern the
band graphs before the projection onto $S$.
Write $v,c$ for the numbers of vertices and components,
$d_x$ for the degrees, and put
\begin{equation}\label{eq:sm-excess}
 s=\sum_x(d_x-3),\qquad h=(v+s)/2+c=n-o(n)
\end{equation}
for the degree excess and the remaining genus, respectively.

We first explain why the normalization using $p_e$ leaves
sufficiently many entries of controlled size. At each vertex
$x$ put $m_x=\max_{e\ni x}p_e$. At all but $O(\epsilon n)$
vertices, at least three incident edges have
$m_x-p_e\le D_\epsilon$ for a fixed $D_\epsilon$. In fact
by \eqref{eq:sm-tight-gap} we may mark the endpoints of edges
with $p_e-h_e>D$, marking $O(\epsilon n)$ vertices for
sufficiently large fixed $D$. Here $p_e-h_e<W$ for every
retained edge. At an unmarked vertex the incident edges of
one band have a signed coedge relation in $K_b$, by flow
conservation in that graph. All incident edges belong to this
band. Write $p_1\ge p_2\ge p_3$ for the three largest levels
there. If $p_1-p_2>D+1$, projecting the relation onto
$K_{p_2+1}$ kills all but the first edge, which is still a
representative. If $p_1-p_3>2D+2$, the bound just proved on
$p_1-p_2$ implies the first two edges are still distinct
representatives at $p_3+1$. All others vanish there, again
contradicting the relation. This proves the assertion with
$D_\epsilon=2D+2$.

Normalize the incidence matrix and signed diagonal by
\[
 R=\operatorname{diag}(e^{-m_x}) B_0\operatorname{diag}(e^{p_e}),
 \qquad Q_0=\operatorname{diag}(e^{2p_e}q_e),\qquad
 L_q=R Q_0^{-1} R^{\mathsf t}.
\]
We have $\|R\|_{\rm HS}^2\le 2|E|=O(n)$, with $E$ now the
remaining edge set. An edge $e=xy$ contributes to the
off-diagonal entry of $L_q$ a term of absolute value
\[
 \frac{\exp(-(m_x-p_e)-(m_y-p_e))}{|e^{2p_e}q_e|}.
\]
Pass to a further subsequence so the proportions relative
to $n$ of edges of each fixed value of
$\delta_e=\max(m_x-p_e,m_y-p_e)$ converge. Choose
$D'\ge D_\epsilon$ such that the sum of the limiting
proportions at finite values above $D'$ is less than
$\epsilon$. Delete from the graph the $p$ edges with
$\delta_e>D'$, keeping all vertices. In the matrix retain
the original diagonal and only the off-diagonal contributions
of the remaining edges. Denote the resulting matrix by $L'$.
Then
\begin{equation}\label{eq:sm-delete}
 L_q-L'=E_1+E_2,\qquad
 \rk E_1=O(\epsilon n),\quad\|E_2\|_1=o(n).
\end{equation}
Indeed for $D''\to\infty$ sufficiently slowly, at most
$2\epsilon n$ edges have $D'<\delta_e\le D''$, by the
finite-range convergence. Their off-diagonal contributions
each have rank at most two. The sum of absolute values of
all other deleted entries is $o(n)$ by
\eqref{eq:sm-definite}. Moreover $\|L'\|_1=O_\epsilon(n)$
by summing the absolute entries, and each adjacency given
by a single remaining edge has magnitude bounded below by a
fixed positive constant, depending also on $D'$.

\subsection{Application to the signed Laplacian}
We return to the graph with $v,c,h$ in \eqref{eq:sm-excess}
and the matrix $L'$ of \eqref{eq:sm-delete}. Besides the
level deletions already made, remove the edges of a maximal
edge-disjoint family of circuits of length below four. Then
apply Corollary~\ref{net:tests} at fixed $\epsilon$, using
the original flow space and coefficients throughout the
short-circuit tests. Indeed off the upper-bound exceptions
in \eqref{eq:sm-bounds} the edge scales within each tested
configuration are comparable, since $|p_e-p_{e'}|\le D'$
for incident retained edges. This costs $O(\epsilon n)+o(n)$
further edges, by Lemma~\ref{lem:sm-circuits} and the
corollary. Keep all vertices and change only off-diagonal
entries of $L'$, preserving \eqref{eq:sm-delete}.

Let $p$ now denote the total number of deleted edges. The
resulting graph $G'$ satisfies the hypotheses of
Section~\ref{sec:ord}. With $c',h',f$ as there put
\[
                        b=h-h'=p-c'+c .
\]
Charge each deleted edge to one endpoint. For a level deletion
use an endpoint of maximum gap $m_x-p_e$. Write $l_x$ for
the number charged at $x$. The estimate before
\eqref{eq:sm-delete} gives
\[
             \sum_x\big(l_x-(d_x-3)\big)_+
                         =O(\epsilon n)+o(n) .
\]
Indeed all but $O(\epsilon n)$ vertices retain at least
three incidences against charges from the level deletion,
and a failure costs at most three per vertex. Also $f\le2p$.

Let $c_0$ count components which are proper parts of original
ones and have $l_x=d_x-\bar d_x$ at every vertex, where
$\bar d_x$ is the degree after deletion. Thus all their
deleted incidences are charged at their own endpoints.
Three-edge-connectivity gives
\begin{equation}\label{eq:four-cuts}
            c'-c\le2p/3,\qquad 3c_0\le p,\qquad p\le3b .
\end{equation}
Indeed each proper part has at least three crossing edges,
and for the components counted by $c_0$ all the crossing edges
are charged there. Moreover except for $O(\epsilon n)+o(n)$
of these components all vertices have retained degree at
least three. Such a component has positive genus and $f=0$
locally. Applying Proposition~\ref{pr:four-credit} separately
on it gives at least one unit of integer surplus. Hence
\begin{equation}\label{eq:four-c0}
                      c_0\le S_*+O(\epsilon n)+o(n).
\end{equation}

In each component start the ordering at a vertex with an
uncharged deleted incidence if possible. Denote by $K$ the
sum of costs, including one per root, before test failures.
If $r_+$ counts roots of retained degree at least three,
the exact accounting identity for the order is
\[
 \frac{h'+S_*}{2}
    =v-2K+c'+\sum_x(\deg_{G'}x-3)_++r_+.
\]
Indeed in the sum of \eqref{eq:four-credit} the $v-c'$
nonroots and $K-c'$ nonroot costs enter, and the initial
reserves release precisely $r_+$ more than the excesses
at the roots. The auxiliary cycle term vanishes at both ends.
We claim
\begin{equation}\label{eq:four-piv}
    2(h-K)\ \ge\ h'/2+S_*/2+b-c_0-O(\epsilon n)-o(n).
\end{equation}
In fact
$2(h-K)=v+\sum_x(d_x-3)+2c-2K$.
The roots contribute $-c'$ to $v-2K$. After setting aside
$p$ units of $\sum(d_x-3)$ for charges, we have at each
vertex at least $(\deg_{G'}x-3)_+$ remaining, up to the
stated total error. At a root of retained degree at least
three the reserve costs one more unit than this positive part.
An uncharged deleted incidence covers that unit. At a root
of lower degree the reserve is zero. Thus at most $c+c_0$
more units are needed. All reserves are eventually released.
Summing \eqref{eq:four-credit} now proves \eqref{eq:four-piv}
since $p+2c-c'-c-c_0=b-c_0$.

The choices of tests were made before choosing $z$. In each
required three-by-three determinant an off-diagonal entry at
an edge $e=xy$ is $-1/(b'_e q_e)$ with $b'_e=e^{m_x+m_y}$.
Here $1\le b'_e e^{-2p_e}\le e^{2D'}$. The determinant is
the sum up to signs of the two alternating products of
$b'_e q_e$ divided by their full product. Apply
Corollary~\ref{net:tests} with multipliers $b'_e a_e$,
together with the choice in \eqref{eq:sm-definite},
allowing $O(\epsilon n)+o(n)$ failures. A test using an
edge whose weight was modified after the choice of $z$
is also counted as a failure. The tests use disjoint edges
and upon failure we use the tree pivots. Together with the
bounds for single entries this yields a minor of order
$a_0=v-K-O(\epsilon n)-o(n)$ in $L'$ with absolute
determinant at least $\kappa^{a_0}$ for a fixed $\kappa>0$.
Only off-diagonal entries in its diagonal blocks are used.
In particular this minor has the same determinant when
all deleted contributions to the diagonal are removed too.

\subsection{Returning to flows}
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:small-tests}]
For some fixed positive threshold $L_q$ has at least
$a_0-O(\epsilon n)-o(n)$ singular values above that threshold.
In fact the product of the largest $a_0$ singular values of
$L'$ dominates the absolute determinant of the minor
just constructed, hence is at least $\kappa^{a_0}$
for a fixed $0<\kappa\le1$. The sum of the positive logarithms
of these singular values is bounded by $\|L'\|_1=O_\epsilon(n)$.
As $a_0=O(n)$, at most $\epsilon n$ of them can lie below a
sufficiently small fixed positive threshold. Now use
\eqref{eq:sm-delete}, decreasing the threshold if necessary.

Consider the compression of $Q_0$ to $\ker R$. It has at
most $v-a_0-c+O(\epsilon n)+o(n)$ singular values below some
fixed positive threshold. To prove this take the span of its
singular vectors of values at most $\delta$, with $\delta$
smaller than half the lower bound $\beta>0$ for the absolute
diagonal entries of $Q_0$ in \eqref{eq:sm-definite}.
For $y$ in this space write
\[
 Q_0y=R^{\mathsf t}u+e,\qquad u\perp\ker R^{\mathsf t},
 \qquad e\in\ker R,\qquad \|e\|\le\delta\|y\|.
\]
All assignments are linear and $L_qu=-RQ_0^{-1}e$.
Since $\|R\|_{\rm HS}^2=O(n)$, imposing at most
$O(\epsilon n)$ linear conditions we may ensure
\[
 \|R^{\mathsf t}u\|\le C_\epsilon\|u\|,\qquad
 \|R Q_0^{-1}e\|\le C_\epsilon\|e\|/\beta .
\]
Indeed exclude the large right singular directions of
$R^{\mathsf t}$ and $R Q_0^{-1}$ on $u$ and $e$,
respectively. Then
\[
 \|u\|\ge \beta\|y\|/(2C_\epsilon),\qquad
 \|L_qu\|\le 2C_\epsilon^2\delta\|u\|/\beta^2 .
\]
The map to $u$ is injective on the restricted space. Adjoin
the $c$-dimensional space $\ker R^{\mathsf t}$ to its image,
and apply the min--max principle with $\delta$ small enough,
using the preceding singular-value count for $L_q$. This
proves the claim without a lower bound on the singular values
of the normalized incidence matrix.

Multiplying the coordinates of $y\in\ker R$ by $e^{p_e}$
gives ordinary flows, taking the form $Q_0$ to the form with
coefficients $q_e$. The reference norm squared in $y$-coordinates
has coefficients $e^{2p_e}a_e$ uniformly bounded above and
below by \eqref{eq:sm-definite}. Changing to this norm on
$\ker R$ amounts to a congruence by a matrix with bounded
norm and inverse norm, so the conclusion transfers after a
fixed adjustment of the threshold. Restoring the exceptional
entries and loops costs $O(\epsilon n)+o(n)$ in the count.
Consequently  at some fixed positive
threshold the number of small singular values of
$T_{zz^{\mathsf t}}$ is at most
\[
 v-a_0-c+O(\epsilon n)+o(n).
\]

We also apply this argument on the subspace of flows supported
on the retained edges, keeping the original row factors.
The corresponding incidence and diagonal matrices $R',Q'_0$
are the restrictions to these edges. The new Laplacian
$R'(Q'_0)^{-1}(R')^{\mathsf t}$ has exactly the same
off-diagonal entries as $L'$, so the same minor and the
same determinant estimate apply. The Hilbert--Schmidt bound
for $R'$ and the nuclear norm bound for this Laplacian follow
from the original estimates, or directly from
$\|R'\|_{\rm HS}^2=O(n)$ and $\|(Q'_0)^{-1}\|=O_\epsilon(1)$.
Now $\dim\ker (R')^{\mathsf t}=c'$. In the original reference
metric this flow operator is an orthogonal compression of
the full one, by extending flows by zero. Its ordered singular
values cannot increase under compression. Thus at the smaller
of the two fixed thresholds the number $N_\tau$ of singular
values of $T_{zz^{\mathsf t}}$ exceeding that threshold
satisfies
\begin{align*}
 N_\tau&\ge\max\{h-K+c,h'-K+c'\}-O(\epsilon n)-o(n)\\
       &\ge h-K+(p-2b)_+-O(\epsilon n)-o(n).
\end{align*}
Combining \eqref{eq:four-piv} and \eqref{eq:four-c0} gives
\begin{align*}
  2N_\tau-h/2
    &\ge (S_*+b)/2-c_0+2(p-2b)_+-O(\epsilon n)-o(n)\\
    &\ge (S_*+b)/10-O(\epsilon n)-o(n).
\end{align*}
For the last step use $S_*\ge c_0$ up to the indicated error
and $p\ge3c_0$. Indeed $(2/5)b-(3/5)c_0$ is nonnegative
for $3c_0\le2b$, and otherwise its negative part is covered
by $2(p-2b)_+$.

Take $C\ge1$ with $h'\le C(f+S_*)$ as in
Proposition~\ref{pr:four-credit}. Since $f\le 2p\le6b$
by \eqref{eq:four-cuts}, we have
$h=h'+b\le(6C+1)(S_*+b)$. Since $h=n-o(n)$ we obtain
\[
        \frac1g\ \ge\ N_\tau/n-o(1)\
             \ge\ \frac14+\delta-O(\epsilon)-o(1)
\]
with $\delta=1/(20(6C+1))\ge1/2400020$, using
Lemma~\ref{lem:sm-circuits}. The coefficients in the
dimension losses are independent of $\epsilon$. Only
the positive thresholds and the starting point on the
subsequence may depend on it. Choosing $\epsilon$ sufficiently
small gives a contradiction for every $g\ge4$.
\end{proof}

\begin{cor}[Uniform distance from graph cohomology]\label{cor:uniform-distortion}
In Theorem~\ref{th:coloured} one may choose the list and its
neighbourhoods so that the conclusion holds even with the following
relaxed success condition, for some $\eta>0$ independent of all the
triples. For every $\gamma\in\Gamma_s(M)$ there must exist an
integral isomorphism $\iota$ from the translated lattice in
\eqref{eq:test} to a graph cohomology lattice satisfying
\[
 e^{-\eta}\|x\|_{B^{-1}\otimes P}
   \le \|\iota x\|_*\le e^\eta\|x\|_{B^{-1}\otimes P}
\]
on the real spans. The graph, lengths and isomorphism may depend
on the test and the translate.
\end{cor}
\begin{proof}
It suffices to prove Theorem~\ref{th:small-tests} for some such
$\eta$, since the finite induction in Section~\ref{sec:graph}
can take the minimum of the tolerances. Otherwise use the grids
of Section~\ref{sec:small} with $\eta=\rho=2^{-4N}$. Absorb
$P^{1/2}$ and choose the one translate of Lemma~\ref{lem:orbit}.
At each grid index $A$ use one realized inverse graph metric
$\widehat A$ on this lattice, for all scales. In operator norm
\[
 \widehat A=A\otimes I_r+O(\rho)
\]
by inversion of the two quadratic-form inequalities and the box
radius. These exact graph forms may be arbitrary $n$-dimensional
perturbations. The rounding, flat and grid estimates through
\eqref{eq:sm-jensen} use only comparability and the displacements
$\pm s(D_i\otimes I_r)+O(\rho)$. The same holds for
Lemma~\ref{lem:sm-fourier}, comparing slopes at
$\widehat A\pm s(D_i\otimes I_r)$.

For the centre coordinates write $T=A^{-1/2}\otimes I_r$ and
$\widehat T=UT$, where
$U=(T\widehat A T^{\mathsf t})^{-1/2}=I+O(\rho)$.
Use $\widehat T$ on coedges and $\widehat T^{-\mathsf t}$ on
flows. The centre frame is exact. For the projection estimate
one must avoid an error per filtration level. In an orthonormal
basis adapted to the entire flag $TF_L(b)$ factor $U=QR$ with
$Q$ orthogonal and $R$ upper triangular of positive diagonal.
Then
\[
 QT F_L(b)=\widehat T F_L(b)\quad\text{for all } b,\qquad
 \|Q-I\|_{\rm HS}\ll\rho\sqrt n .
\]
Indeed factor $I+u(U-I)=Q(u)R(u)$ for $0\le u\le1$.
The factors are smooth by Gram--Schmidt. The strictly lower
triangle of $Q(u)^{\mathsf t}(U-I)R(u)^{-1}$ equals that of
the skew matrix $Q(u)^{\mathsf t}Q'(u)$. Since
$\|R(u)^{-1}\|\le2$, integration proves the bound.

Use $\bar X=Q(X\otimes I_r)Q^{\mathsf t}$ in
\eqref{eq:sm-projections}. On $\widehat T F_L(b)$ this is the
original estimate for $X\otimes I_r$ on $TF_L(b)$, and
\eqref{eq:interleave} applies with $\widehat T$. Choose the
band shift with this estimate. In the direct sum comparison after
Lemma~\ref{lem:sm-project} return to $X\otimes I_r$ at cost
$O(\rho\sqrt n)$ in Hilbert--Schmidt norm, before and after block
compression, hence $o(n)$ in nuclear norm.

Keep the nominal basis $D_i'=A^{-1/2}D_iA^{-1/2}$ in the
coefficient pairs. The neighbouring frames in centre coordinates
are $I\pm s(D_i'\otimes I_r)+O(\rho)$, exactly the error allowed
in the truncation of Lemma~\ref{lem:sm-common}. Thus
\eqref{eq:sm-bounds} and \eqref{eq:sm-compress} hold for the
original tensor action. The circuit and pivot arguments through
Section~\ref{sec:pivots} now give the same contradiction.
\end{proof}

\section{The cost of extra graph dimensions}\label{sec:ambientproof}

\subsection{Two independent projections of the same edges}

We first count points in one cell of a flow lattice.
It is important that we can translate the unit box.

\begin{lem}\label{lem:exp-box}
If a finite graph has cycle rank $d$, some product of
closed intervals of length one contains at least
$(9/8)^d$ distinct integral flows.
\end{lem}
\begin{proof}
Take products over components. Remove bridges, suppress
vertices of valence two, and treat a component that is
a circuit separately, using its zero flow and one
orientation. Expand each vertex of higher valence into
a trivalent tree with the prescribed incident half-edges.
Contraction of the new tree edges is a bijection on
integral flows, since the tree coordinates are
determined by conservation, and takes unit boxes into
unit boxes. It suffices to consider a connected
trivalent graph. Loops and multiple edges are allowed.

Orient its edges independently and uniformly. With signs
$s_1,s_2,s_3$ recording the three half-edge orientations
at a vertex, the indicator that it is neither a source
nor a sink is
\[
             \tfrac34\left(1-\tfrac13
                 (s_1s_2+s_2s_3+s_3s_1)\right).
\]
In the expectation of the product, a term vanishes unless
each edge is used at both ends or at neither end. A surviving
term uses two half-edges at every selected vertex, so the
number of edges used equals the number of selected vertices.
Each used edge supplies one minus sign, cancelling all the
signs from expansion. Thus the probability is at least
$(3/4)^v$, where $v$ is the number of vertices.
The divergences are then all $\pm1$ and the last is
determined by the others. Some divergence vector occurs
at least
\[
             2^{3v/2}(3/4)^v 2^{1-v}
                  =2(9/8)^{v/2}\ge(9/8)^d
\]
times since $d=1+v/2$. Subtract one of the corresponding
sign vectors from all of them and divide by two.
The results are integral flows with coordinate ranges
of length at most one.
\end{proof}

\begin{lem}\label{lem:exp-mixed}
Let $H$ be a graph cohomology lattice in an orthogonal
sum $V\perp U$, with finite index
\[
                   b_1=[\pi_V H:H\cap V].
\]
Let $k$ be the largest size of a set of coedges independent
after projection to $V$ and also independent after projection
to $U$. Then $(9/8)^k\le b_1$. Moreover, the edges admit
a partition $E_0\sqcup E_1$ for which
\begin{equation}\label{eq:exp-parts}
 \dim\langle\pi_V u_e:e\in E_0\rangle
       +\dim\langle\pi_U u_e:e\in E_1\rangle=k ,
\end{equation}
where $u_e$ are the full coedges.
\end{lem}
\begin{proof}
Let $S$ be a maximizing set. The $2k$ projected vectors
of its coedges are jointly independent in the full space.
Complete them to a basis using a set $T$ of actual coedges.
On deleting $T$ and $S$ the remaining graph has rank $k$.
Indeed $u_s=\pi_V u_s+\pi_U u_s$, and, modulo the span of
$T$ and $S$, the $k$ classes of $\pi_V u_s$ form a basis.
Equivalently these functionals separate flows supported on
the remaining graph.

Colour each integral flow $f$ of the original graph by its
first projection in
$\pi_{V^*}H^*/(H^*\cap V^*)$. The group has order $b_1$
by lattice duality. If two flows in the box of
Lemma~\ref{lem:exp-box} on the remaining graph have the
same colour, their difference $y$ has both orthogonal
projections integral. At each edge the two integral
coordinates sum to $0,1$ or $-1$, so their product is
nonpositive. Orthogonality and positivity of the lengths
make every such product zero. Both projections thus vanish
off the support of $y$, in particular on $S$. It follows
that all $\pi_V u_s$ annihilate $y$, whence $y=0$.
The box therefore has distinct colours.

For clarity we recall the linear matroid intersection
argument for \eqref{eq:exp-parts}. Outside $S$, let the
sources be edges addable to $S$ in the first projection,
and the sinks those addable in the second. Draw an arrow
$s\to x$, for $s\in S$, $x\notin S$, if $S-s+x$ remains
independent in the first projection, and $x\to s$ for
independence in the second. A shortest source-to-sink
path $x_0,s_1,x_1,\ldots,s_l,x_l$ would allow replacing
the $s_i$ by all the $x_i$. In the first projection
$x_0$ is outside the span and the other $x_i$ have
coordinates on the $s_i$ forming a triangular matrix with
nonzero diagonal. An earlier nonzero coordinate would
shorten the path. In the second projection start from
$x_l$ and use the reverse order. This contradicts maximality,
also for $l=0$. Let $E_1$ be the reachable vertices, and
$E_0$ the rest. Every $x\in E_0\setminus S$ is spanned by
$S\cap E_0$ in the first projection, since it is not a source
and has no incoming arrow from $S\cap E_1$. Likewise every
$x\in E_1\setminus S$ is spanned by $S\cap E_1$ in the
second. The dimensions therefore sum to $k$.
\end{proof}

\subsection{Reduction of the ambient graphs}

We prove Theorem~\ref{th:ambient} in the remainder of this
section. Suppose the single-triple assertion fails. Use
the grids and open neighbourhoods of Section~\ref{sec:small}
with the same perturbation errors. For any fixed grid
we can have success throughout with
\[
         \max_B\log b_B\le \tau n,\qquad
            b_B=[L:H_B\cap V],
\]
for arbitrarily small $\tau>0$. Here and below $B$ indexes
the actual tests in the grid. We have already absorbed the
multiplicity metric and taken the \emph{one} translate of
Lemma~\ref{lem:orbit}. The lattice $L$ in $V$ is common to
the grid. The cohomology metric on $V$ is $B^{-1}$,
with tensoring by $I_r$ suppressed. At this stage there
is no requirement that the intersections $H_B\cap V$
be equal, or that there be any bound on the dimensions
of the complements $U_B$.

All precision choices will be made at a fixed grid before
decreasing $\tau$. Thus we can write $\log b_B=o(n)$
in the arguments at a fixed grid. The notation allows
bounded $n$, in which case the indices eventually equal
one. We will specify which errors are required to vanish
before passing to finer grids.

Take the original graph for each $B$ with coedges simplified
as in Lemma~\ref{lem:sm-minors}. Apply
Lemma~\ref{lem:exp-mixed}. Suppress $B$ for a moment.
Write $v_e=\pi_V u_e\in L$ and put
\[
  F=\langle v_e:e\in E_0\rangle,\quad
  h=\dim F,\quad k=\dim\langle\pi_U u_e:e\in E_1\rangle .
\]
We have $h+k\ll\log b_B$. The full coedges of $E_1$
lie in dimension at most $n+k$, so $|E_1|\le3(n+k)$.
The number of edges of $E_0$ will never be needed.

Delete $E_0$, retaining original lengths and allowing
newly repeated or zero coedges. The remaining graph
has rank at most $n+k$. The full real flows of the form
$(x,0)$ with $x\in F^\perp\subset V^*$ belong to its flow
space, since they vanish on the deleted edges. Every
integral flow on the deletion extends by zero to an
integral flow on the original graph. Its projection
to the \emph{original} $V^*$ belongs to
\[
 \Gamma_B=(H_B\cap V)^*,\qquad
 K=L^*,\qquad \Gamma^+=\sum_B\Gamma_B.
\]
The inclusion $\pi_VH_B\subset L$ gives
$K\subset H_B^*\cap V^*$, and $[\Gamma_B:K]=b_B$.
Addition maps $\prod_B(\Gamma_B/K)$ onto
$\mathcal Q=\Gamma^+/K$, so that
$\log|\mathcal Q|\le\sum_B\log b_B=o(n)$.
Here projection gives the whole dual of the intersection
on the original graph by extension of integral functionals.
We make no such assertion about indices in the deletion
graph.

In Euclidean coordinates for the test $B$, $v_e$ now denotes
$B^{-1/2}v_e$ and $L$ is written $L_B$. Put
$Q=\Pi_{F^\perp}$ in these coordinates and $\bar L=QL_B$.
Thus $F^\perp$ is a Euclidean space of dimension $n-h$,
identified with the indicated subspace of flows. We have
\begin{equation}\label{eq:exp-frame}
  \sum_e\ell_e v_e^2=I,\qquad z_e=Qv_e,\qquad
                  \sum_{e\in E_1}\ell_e z_e^2=I_{F^\perp}.
\end{equation}

\begin{lem}\label{lem:minor-count}
The maximal minors of the full list $v_e$ in $L_B$ and of
$z_e$, $e\in E_1$, in $\bar L$ have absolute value at most
$b_B$.
\end{lem}
\begin{proof}
Choose an integral basis of the full flow lattice, and
write $R$ for the matrix with the unprojected coedges as
rows in that basis. Its maximal minors are zero or signed
units. Put $D=\operatorname{diag}(\ell_e)$. Let $K_0$ have
as columns a basis of the integral flows in the complementary
summand and $M$ a basis of $L_B^*$ in the first summand.
Then $|\det(M,K_0)|=b_B$. Indeed the projection of the full
flow lattice to the first summand is $(H_B\cap V)^*$ with
kernel generated by $K_0$.

For any $n$ rows $R_I$ let
\[
               P=((RK_0)^{\mathsf t}D(RK_0))^{-1}
                                      (RK_0)^{\mathsf t}DR.
\]
The determinant of the matrix with rows $R_I$ followed by
$P$ has absolute value at most one. Multiply the bottom
block on the left by $(RK_0)^{\mathsf t}D(RK_0)$ and expand
by multilinearity. After dividing back by the determinant,
we have the weighted average of
\[
          \frac{\det\binom{R_I}{R_T}}{\det((RK_0)_T)}
      \quad\text{with weights}\quad
            \det((RK_0)_T)^2\prod_{e\in T}\ell_e
\]
over nonsingular row sets $T$ for $RK_0$, by Cauchy--Binet.
The zero determinants contribute zero before division.
This includes the empty complementary block. Since $PM=0$,
$PK_0=I$, right multiplication by $(M,K_0)$ gives the bound
on $\det(R_I M)$.

To treat the second list adjoin to the chosen columns
any $h$ independent members of $E_0$ after projection to
$V$. In a lattice basis adapted to $F$ the determinant is,
up to sign, the quotient determinant times a nonzero integer.
\end{proof}

\subsection{The flags on the quotient}

Take any of the tests as centre $A$, in its Euclidean
coordinates. Retain the notation $F,h,k,Q,\bar L$ for
this test. For $M'=|E_1|$, $s_e=-\tfrac12\log\ell_e$
and real $u$ put
\[
 D(u)=\langle z_e:e\in E_1,\ s_e\le u\rangle,\qquad
 Z(u)=\sum_{e\in E_1,\ s_e\le u}\ell_e z_e^2,\qquad
 C(u)=F_{\bar L}(u).
\]
Here $F_{\bar L}$ is the canonical filtration of
Section~\ref{sec:flags}. Then
$0\le Z(u)\le\Pi_{D(u)}\le\Pi_{C(u)}$ by the frame
identity and the norm bound for each column. We use
$D_j=D(j)$ in this and the comparison subsections.

\begin{lem}\label{lem:exp-delay}
We have
\begin{align}
 \int_{\R}\big(\dim C(u)-\operatorname{tr}Z(u)\big)\,du
     &\le (M'/2)\log 2+\log b_A,\label{eq:exp-trace}\\
 \int_{\R}\big(\dim(P\cap C(u))-\dim(P\cap D(u))\big)\,du
     &\le 2\log b_A+\tfrac12\log\binom{M'}l
           \label{eq:exp-delay}
\end{align}
for every real $l$-plane $P$ in $F^\perp$.
For $a>1$,
\begin{equation}\label{eq:exp-delay2}
 \sum_j\dim\big((C(j-a)+D_j)/D_j\big)
              \ll\log b_A+n\log(2+a)/a .
\end{equation}
\end{lem}
\begin{proof}
As in Lemma~\ref{lem:frame}, use the probabilities
$q_I=\det(\sqrt{\ell_e}z_e:e\in I)^2$ on bases in
orthonormal coordinates. Their marginals are
$\ell_e\|z_e\|^2$. With $\Delta_I$ the absolute determinant
in $\bar L$, the integral on the left of \eqref{eq:exp-trace}
is
\[
 \sum_{e\in E_1}s_e\ell_e\|z_e\|^2-\log\operatorname{covol}\bar L
      =\sum_{q_I>0}q_I(\log\Delta_I-\tfrac12\log q_I).
\]
Apply Lemma~\ref{lem:minor-count} and the entropy bound by
the logarithm of the number of choices.

For \eqref{eq:exp-delay} order the columns by increasing
$s_e$ and take the greedy basis. Mark the $l$ positions
where the intersection of the running span with $P$ gains
dimension, with times $t_i$ in increasing order, allowing
ties. The corresponding coordinate rows of the basis
restrict independently to $P$ by triangularity. Let $W$
be their span in the dual and $R$ their row matrix in
orthonormal coordinates. Then
\[
           \operatorname{vol}(R)
              \le b_A\binom{M'}l^{1/2}\exp(-\sum_i t_i).
\]
Indeed apply Cauchy--Binet to \eqref{eq:exp-frame}. In any
nonzero determinant term the column matched to each row
has time at least that of the row by the greedy order.
The unweighted minor is bounded by $b_A$ by completing
with the other basis columns and dividing by the absolute
basis determinant in $\bar L$.

Let $u_i$ be the successive times at which the restriction
of $W$ to $C(u)$ gains rank and $w_i$ those at which
$P\cap C(u)$ gains dimension. Then $u_i\le w_i\le t_i$.
We have
\[
       -\sum_i u_i\le\log\operatorname{covol}(W\cap\bar L^*)
                     \le\log b_A+\log\operatorname{vol}(R).
\]
For the right inequality the greedy basis spans a sublattice
of index at most $b_A$. Its dual contains $\bar L^*$ with
this index and all rows of $R$ belong to that larger dual.

For the left inequality, at a filtration jump at $u$ from
$C_-$ to $C_+$ the lattice on $C_+/C_-$ has log covolume
$u$ times its rank, and each saturated sublattice has log
covolume at least $u$ times its rank. Indeed both endpoints
optimize at that time, so compare to the inverse image of
the sublattice. Any rank-$p$ sublattice of the dual of
this layer thus has log covolume at least $-pu$, by
saturating and taking the dual of the quotient by its
annihilator. Filter $W\cap\bar L^*$ by vanishing on the
successive filtration spaces. On vectors annihilating
$C_-$ the restriction to $C_+/C_-$ is nonexpanding, even
with the quotient norm by its kernel. Its image lies in
the layer dual. Multiply the inequalities on these layers,
whose ranks are the jumps defining the $u_i$. This proves
the claim. Combining the bounds gives \eqref{eq:exp-delay}
since its integral equals $\sum_i(t_i-w_i)$.

For \eqref{eq:exp-delay2} take a simultaneous splitting
basis for the two flags $C,D$. This is obtained by lifting
bases of each intersection modulo the sum of the intersections
with the two preceding spaces, proceeding in increasing
order. The dimension formula and induction show the
vectors so far in each intersection form a basis of it.
On these lines the two entry times differ by nonnegative
delays of total $O(n)$ by \eqref{eq:exp-trace}.
Take $P$ to be the span of just the lines with delay
greater than $a$, so $l=O(n/a)$. Each line counted in
\eqref{eq:exp-delay2} belongs to this set and is counted
at most its delay plus one times. The sum of these delays
is bounded by \eqref{eq:exp-delay} applied once to $P$.
Use $\log\binom{M'}l\le l\log(eM'/l)$ for $l>0$.
\end{proof}

Sampling \eqref{eq:exp-trace} at integer times costs at
most $2n$ by total variation. In \eqref{eq:exp-delay}
sampling and advancing the first flag by any fixed $a_0\ge0$
cost at most $(2+a_0)l$. In particular
\begin{equation}\label{eq:exp-delay3}
   \sum_j\big(\dim(P\cap C(j+a_0))-\dim(P\cap D_j)\big)=o(n)
                         \qquad(l=o(n)).
\end{equation}

The orbit estimate survives in the following form:
\begin{equation}\label{eq:exp-orbit}
   \sum_j\sup_{X\in\mathcal S,\ \|X\|\le1}
          \|(Q-\Pi_{D_j})X\Pi_{D_j}\|_{\rm HS}^2\ll n .
\end{equation}
Indeed let $C_j^0=F_{L_A}(j)$ and $W_j=QC_j^0$. Then
$D_j\subset W_j\subset C(j)$. The first inclusion follows
from the norm bound on $v_e$. For the second, a nonexpanding
lattice map sends the canonical filtration into the target
filtration at the same time. To see this, quotient the
maximizing source space by its intersection with the
inverse image of the maximizing target space. By optimality
the quotient log covolume is at most the time times its
rank. Its image modulo the target space has no larger
covolume, even before saturation. Largest maximality in
the target forces rank zero.
Since $\sum_{e\in E_1,\ s_e\le j}\ell_e v_e^2\le\Pi_{C_j^0}$,
\[
 \|\Pi_{C_j^0}\Pi_{F\ominus(F\cap C_j^0)}\|_{\rm HS}^2
  =\dim W_j-\operatorname{tr}(Q\Pi_{C_j^0})
  \le\dim C(j)-\operatorname{tr}Z(j).
\]
The left side is half the squared Hilbert--Schmidt
distance between the projections to $W_j$ and
$C_j^0\ominus(C_j^0\cap F)$, by taking the trace of
their product. Also $\dim W_j-\dim D_j$ is bounded by
the same right side. In \eqref{eq:exp-orbit} replace
$D_j$ by $W_j$ on both sides and then $W_j$ on the right
by $C_j^0\ominus(C_j^0\cap F)$. The squared errors sum to
$O(n)$ by \eqref{eq:exp-trace}. Now $Q-\Pi_{W_j}$
kills $C_j^0$, so the result follows from the estimate
for $C_j^0$ in the proof of Lemma~\ref{lem:sm-centre}.
No translate of the quotient lattice was chosen.

\subsection{Resistance and rounding}

The proof of the comparison will use a random integral
flow of given mean. Besides near-optimal cost we need to
control how much a small amount of information can move
its conditional mean. We prepare two estimates on graphs,
starting with a variation of resistance clustering
\cite{expAAL} in which the cost of cutting an edge is
specified separately.

\begin{lem}\label{lem:exp-res}
Let the resistances satisfy $0<r_e\le1$, and let the cut
costs $w_e\ge1$ satisfy $r_ew_e\le1$. For $0<\eta\le1$
one can cut edges of total cost $O(\eta^{3/2}\sum_e r_ew_e^2)$,
leaving components of effective resistance diameter
$O(\eta^{-3/2})$.
\end{lem}
\begin{proof}
Give each vertex half the incident mass from
$m_e=r_ew_e^2$, counting a loop twice. Keep these vertex
masses fixed. In any current component, cut whenever a
bipartition has crossing cost less than $\eta v^{2/3}$,
where $v$ is the smaller side's mass. Separate disconnected
parts freely. A nonempty cut has $v>\eta^{-3/2}$. Charge
the cost proportionally to this smaller side, at rate
at most $\eta v^{-1/3}$ per unit. On successive charges
to one vertex the masses at least halve. Summing the
geometric series proves the cost bound.

In a remaining component use a unit electrical current
between two distinct vertices. Equivalently minimize
$\sum_e r_e I_e^2$ for the specified divergence. By the
normal equations $r_eI_e$ is a voltage difference and
the voltage drop between the terminals is the minimum
energy, by summation by parts. The maximum and minimum
occur at the terminals by the averaging property.
Interpolate voltage linearly along edges, spread each
remaining edge mass uniformly on its edge, and leave the
half-masses of cut edges on the vertices. Let $A(t)$ be
the mass below voltage $t$ and $M$ the total mass. At
a nonvertex level between the extrema put $C(t)$ equal
to the sum of the costs of crossing edges. The currents
across the level have absolute values summing to one by
conservation. Cauchy--Schwarz gives
\[
                A'(t)=\sum_{\rm crossing}w_e^2/|I_e|
                                   \ge C(t)^2.
\]
The discrete mass on each side differs from its continuous
counterpart by at most $C(t)$ since $m_e\le w_e$. With
$v(t)=\min(A(t),M-A(t))$, either $C(t)\ge v(t)/2$ or
$C(t)\ge\eta(v(t)/2)^{2/3}$ by the stopping rule.
Since $C(t)\ge1$ this gives
$A'(t)\gg\max(1,\eta^2 v(t)^{4/3})$. The voltage range
is thus
$O(\int_0^\infty\min(1,\eta^{-2}v^{-4/3})\,dv)
=O(\eta^{-3/2})$. Jumps of $A$ only omit mass intervals.
\end{proof}

Use the inner product with weights $r_e$ on edge vectors,
denoting its norm by $\|\cdot\|_r$. Recall
$\phi(t)=\{t\}(1-\{t\})$.

\begin{lem}\label{lem:exp-round}
Suppose $0<r_e\le1$ and every component has resistance
diameter at most $R\ge1$. Put $M=\sum r_e$. For a real
flow $x$ and $T\ge2$ there are coupled flows $Y,Z$ of
mean $x$, with $Y$ integral, such that for
$\epsilon=C\sqrt{R/T}$ and every $h$,
\begin{align*}
 \mathbb E\|Y-x\|_r^2 &\le\sum r_e\phi(x_e)+\epsilon M,\\
 \mathbb E\|Y-Z\|_r^2 &\le\epsilon M,\\
 \mathbb E\exp\langle h,Z-x\rangle_r &\le\exp(CT\|h\|_r^2).
\end{align*}
Here and below $C$ in estimates denotes an absolute constant
which may increase.
\end{lem}
\begin{proof}
Keep a martingale in the coordinate floor and ceiling box
about $x$, freezing integral coordinates. At each step
use an orthonormal basis of the flow space on the remaining
edges, of rank $p$, in the weighted inner product. Add
a random vector having independent coordinates $\pm a$
in this basis, equally likely. Take the largest $a$ keeping
every sign choice in the box, subject also to $a^2$ being
at most the unused part of a budget $T$. Spend $a^2$.
Stop at exhaustion or rank zero. When $p>0$ the step is
positive. Unless the budget ends, some sign choice freezes
at least one more coordinate. Thus for this finite graph
termination is almost sure by a geometric tail bound.

Write $X$ for the resulting position. For each step the
conditional squared increment has expectation $pa^2$,
and the conditional exponential moment in direction $h$
is at most $\exp(a^2\|h\|_r^2/2)$ by $\cosh u\le e^{u^2/2}$.
Multiplying with the exponential compensation up to a
bounded stopping time and then taking the limit gives
\[
 \mathbb E e^{\langle h,X-x\rangle_r}\le e^{T\|h\|_r^2/2},
 \qquad
 \mathbb E\sum pa^2=\mathbb E\|X-x\|_r^2\le M/4 .
\]
The variance bound uses the unit intervals. The rank can
only decrease, so its expected terminal value is at most
$M/(4T)$.

The fractional subgraph has no vertex of valence one by
conservation modulo one. Suppress vertices of valence two,
counting an isolated circuit as one path. There are at
most three times the terminal rank many paths, by the
degree sum. Split paths into segments by ending each
segment when its resistance reaches $T$, or at the end
of the path. Their resistances are at most $T+1$ and
their expected number is $O(M/T)$. After consistent
orientation the fractional parts agree along a segment.
Independently on different segments round these parts
jointly up or down, preserving their means. The integral
edge vector $V_0$ so obtained satisfies
\[
 \mathbb E[V_0\mid X]=X,\qquad
 \mathbb E\|V_0-x\|_r^2=\sum r_e\phi(x_e)
\]
since each coordinate is still in the original unit box.
For a linear functional the conditional increment is a sum
of independent centered terms with interval lengths whose
squares sum to at most $(T+1)\|h\|_r^2$ by Cauchy--Schwarz
on each segment. A centered variable in an interval of
length $l$ has exponential moment at $s$ at most
$e^{s^2l^2/8}$, since the second derivative of the log
moment is a tilted variance at most $l^2/4$. This proves
the moment bound for $V_0-x$, hence for $Z-x$, with $Z$
the orthogonal projection of $V_0$ onto the real flows.

The component perpendicular to the flows of a signed unit
segment is the minimum energy current with those endpoints.
Its squared norm is at most $R$, also when the segment closes
and that component vanishes. By conditional independence
and centering,
$\mathbb E\|V_0-Z\|_r^2=O(RM/T)$.
Round $Z$ to an integral flow $Y$ of conditional mean $Z$
in its floor and ceiling box by circuit splitting as in
\eqref{eq:sm-round}. The conditional variance is
$\sum r_e\phi(Z_e)\le\sum r_e|Z_e-(V_0)_e|$.
Cauchy--Schwarz bounds its expectation by $O(M\sqrt{R/T})$.
Variance decomposition and projection now give both
squared-norm bounds.
\end{proof}

For probability measures $\nu\ll\mu$ write
$D(\nu\Vert\mu)=\int\log(d\nu/d\mu)\,d\nu$. We use
\begin{equation}\label{eq:exp-KL}
      \int f\,d\nu\le D(\nu\Vert\mu)+\log\int e^f\,d\mu ,
\end{equation}
by Jensen applied to the density ratio on its positive
set. The mean relative entropy of the conditional law
of $X$ given $D$ from its original law is the mutual
information $I(X;D)$. The same convention applies given
a past. Taking logarithms of the factorization of joint
densities gives the chain rule
$I(X,Y;D)=I(X;D)+I(Y;D\mid X)$. For $D$ finite this
is also the decrease of its entropy on conditioning on
$(X,Y)$, and is at most the log of its number of values.
These statements use conditional laws on finite sets,
tori or Euclidean spaces. The rounding above may be
made measurable by fixing orders and bases in all
subgraphs.

In particular, at fixed input $x$ in Lemma~\ref{lem:exp-round},
for any finite information variable $D$,
\begin{equation}\label{eq:exp-shift}
 \mathbb E\big\|\mathbb E[Y-x\mid D]\big\|_r^2
            \ll T I((Y,Z);D)+\epsilon M .
\end{equation}
Indeed apply \eqref{eq:exp-KL} to the linear functional
on $Z-x$ in the direction of its conditional mean.
Optimize its multiplier using the moment bound and then
average. For $Y-Z$ use conditional Jensen. The estimate
also holds conditionally on an independent past.

\subsection{Common constraints for all the tests}

Return to the common $V$, writing $F_B$ for the span of
the omitted coedges after projection for test $B$.
A label is an occurrence of $v_e^B$ for $e\in E_1^B$.
At integer level $j$ use $\lambda_j=e^{-2j}$ and choose
large positive integers $D_0,b_0$, with $a=\exp(2D_0)$.
Labels are active if
\[
             e^{-2b_0}\lambda_j\le\ell_e^B<a\lambda_j.
\]
Heavier labels will be killed and shorter ones omitted
temporarily. For each test the summed shorter length
weighted at level $j$ by $\lambda_j^{-1}$ is $O(e^{-2b_0}n)$
by a geometric series. If $m'_j$ is the total number of
active occurrences, then
$\sum_jm'_j\ll_{\rm grid}(1+b_0+D_0)n$.

Let $T_j=F_L(j+b_0+C_0)$ for a fixed background metric
on $V$. With $C_0$ large enough for the compact box, it
contains all active and heavier labels by their norm bound.
Write $W_j$ for the span of all labels of length at least
$a\lambda_j$. For each graph delete $E_0^B$ and these
heavy edges. Apply Lemma~\ref{lem:exp-res} to the remaining
edges with
\[
           r_e=\ell_e^B/(a\lambda_j),\qquad
           w_e=1+\log(1/r_e).
\]
Write $J_j$ for the span of all cut labels from all tests
at this or any earlier level. A cut imposed at $j$ is
included in $W_{j+l}$ once
$l\ge\tfrac12\log(1/r_e)$. Since
$\sum_{j:r_e<1} r_e(1+\log(1/r_e))^2=O(1)$ for each edge,
\begin{equation}\label{eq:exp-cut}
       \sum_j j'_j\ll_{\rm grid}\eta^{3/2}n,\qquad
          j'_j=\dim((J_j+W_j)/W_j).
\end{equation}
Use the nested common constraints
\[
     \mathcal C_j=W_j+\sum_B ((F_B+J_j)\cap T_j)
                          \ \subseteq T_j .
\]
The intersection must follow the sum, since some very short
cut labels may be outside $T_j$.

Use each possible centre $A$ in turn, with $Q,D_j$ as
above, transporting subspaces into its Euclidean coordinates.
Then
\begin{equation}\label{eq:exp-price}
    \sum_j d_j^0\ll n\frac{\log(2+D_0)}{D_0}
                  +o(n)+O_{\rm grid}(\eta^{3/2}n),
    \qquad d_j^0=\dim((Q\mathcal C_j+D_j)/D_j).
\end{equation}
Indeed every generator of $QW_j$ belongs to $\bar L$ and
has norm at most $\exp(j-D_0+C_1)$ with $C_1$ uniform
over the box. Apply \eqref{eq:exp-delay2} to the whole
union. By \eqref{eq:interleave} and nonexpansion under
$Q$, the image of $F_B\cap T_j$ lies in
$QF_B\cap C(j+b_0+C_2)$. Use \eqref{eq:exp-delay3} for
each fixed $QF_B$, of dimension $o(n)$. Finally $J_j$
adds at most $j'_j$ directions per test modulo the
previous constraints since $W_j\subset T_j$. This proves
\eqref{eq:exp-price}.

For $L$-rational spaces $\mathcal C_j\subseteq G\subseteq T_j$
put
\begin{align*}
 R_{B,j}(G)&=\sum_{\substack{e\in E_1^B,\ \ell_e^B\ge e^{-2b_0}\lambda_j\\
                                    v_e^B\notin G}}\ell_e^B,\\
 m_j(B)&=\min_{\mathcal C_j\subseteq G\subseteq T_j}
                              (R_{B,j}(G)+\lambda_j\dim G).
\end{align*}
The largest minimizers $G^*_{A,j}$ are nested. Indeed the
list in the objective only grows, the rank penalty decreases
and both constraints grow. Compare two maximizers of the
weight captured minus rank cost to their intersection at
the earlier level and sum at the later one. The weight
gain is supermodular and increases for this comparison
on adding labels. At each level every minimizer is spanned by the common constraints and the centre labels from the objective that it contains. The largest minimizer $G^*_{A,j}$ contains every centre label of length at least $\lambda_j$. Indeed adjoining such a label preserves feasibility and cannot increase the objective, including in the case of equality.

All feasible spaces have $\dim QG=\dim G-\dim(F_A\cap T_j)$.
Comparing to the span of the constraints and the centre
labels of length at least $\lambda_j$ gives
\begin{equation}\label{eq:exp-mass}
 \sum_j\big(\dim QG^*_{A,j}-\dim D_j+
                  \lambda_j^{-1}R_{A,j}(G^*_{A,j})\big)\ll n .
\end{equation}
Here we used \eqref{eq:exp-price}, taking $\eta$ small
for the grid, and geometric summation over the $O(n)$
centre labels. In particular the implied constant can be
taken independent of the grid and cutoffs.

We shall enlarge the $G^*_{A,j}$ to nested feasible
spaces $G_j$, adding directions spanned by active labels
and propagating them to later levels. After at most
$b_0+D_0+2$ levels each such direction lies in $W_j$
automatically. Write $h_j'=\dim G_j-\dim G^*_{A,j}$.
The nonzero active centre classes in any subspace of rank
$q$ modulo $G_j$ have total length at most
$\lambda_j(q+h'_j)$ by comparison with the feasible
enlargement by $G_j$ and lifts of these classes.

For a comparison with upper test $B'$ we use the torus in
the annihilator of $G_j+F_{B'}+J_j$, with periods from $K$.
Its dimension may depend on $B'$. The definition of
$\mathcal C_j$ gives
\begin{equation}\label{eq:exp-inter}
           (G_j+F_{B'}+J_j)\cap T_j=G_j .
\end{equation}
Thus all relations among active characters, including
harmonic coincidences, are those in $T_j/G_j$, independently
of $B'$.

In centre coordinates let $\mathcal D_j=Q(G_j+J_j)$.
These nested spaces contain $D_j$. By \eqref{eq:exp-mass}
and \eqref{eq:exp-cut},
\begin{equation}\label{eq:exp-space}
 \sum_j(\dim\mathcal D_j-\dim D_j)\ll n+\sum_j h'_j .
\end{equation}
The coedges $\widehat v_e$ of the graph after deleting
$E_0^A$ project to $z_e$ by restriction to the included
flow space $F_A^\perp$. Its orthogonal complement $M_0$
in this graph space has dimension at most $h+k=o(n)$.
Set
\[
   \widetilde G_j=\langle \widehat v_e:z_e\in\mathcal D_j\rangle .
\]
Any set of distinct nonzero active centre characters up
to sign of rank $q$ has cardinality at most
\begin{equation}\label{eq:exp-defect}
  3(q+d'_j),\qquad
  d'_j=d_j^0+h'_j+j'_j+
       \dim(M_0\cap\widetilde G_{j+b_0+1})
                         -\dim(M_0\cap\widetilde G_j).
\end{equation}
Indeed every active lift is in $\widetilde G_{j+b_0+1}$.
In its quotient by $\widetilde G_j$ the kernel of the
map to the corresponding quotient of projections has
dimension equal to the last difference.
The projection of $\widetilde G_j$ contains $D_j$ and
all centre labels used with the constraints to generate
$G^*_{A,j}$. Thus enlarging that projection to
$\mathcal D_j$ costs at most $d_j^0+h'_j+j'_j$
dimensions. The distinct characters
have distinct nonzero lifts up to sign by
\eqref{eq:exp-inter}. Use Lemma~\ref{lem:sm-minors} on
the graph quotient by $\widetilde G_j$. This argument
includes even those killed coedges too short to be active.
The last differences sum to at most $(b_0+1)(h+k)$.
Thus $\sum_j d'_j$ will be arbitrarily small compared
with $n$ by \eqref{eq:exp-price}, \eqref{eq:exp-cut} and
the enlargement budget below.

\subsection{Charging a finite quotient once}

Consider any of a finite list of homogeneous comparisons
\begin{equation}\label{eq:exp-hom}
            c_0 B'\ \ge\ \sum_{\nu} c_\nu B_\nu,\qquad
                        c_0>0,\quad c_\nu\ge0 .
\end{equation}
The coefficients may depend on the fixed grid. On the
input torus for $B'$ take any probability law for $x_j$,
using bounded real representatives in its annihilating
space. Take only finitely many levels at first, with
independent choices. They can be any subset of the
levels with active labels. Round $(x_j,0)$ on the upper
graph of test $B'$, after deletion of $E_0^{B'}$, the
heavy edges and the resistance cuts made at this level.
This is a real flow on the remaining graph by construction.
Use Lemma~\ref{lem:exp-round}, with
$M_j=\sum_e\ell_e^{B'}/(a\lambda_j)$ on the remaining
edges. Thus $\sum_j M_j=O(n)$ by geometric summation.
The resistance bound is $R=O(\eta^{-3/2})$, increased
to at least one.

Project the resulting pair onto the original base,
calling it $Y_j,Z_j$. It still has conditional mean
$x_j$, with $Y_j\in\Gamma^+$. All random choices are
independent between levels. In base norm $B'$,
\[
   \mathbb E[\|Y_j-x_j\|_{B'}^2\mid x_j]\le
       \sum_{e\in E_1^{B'}}\ell_e^{B'}\phi(v_e^{B'}x_j)
                            +\epsilon a\lambda_j M_j.
\]
Here $v x$ denotes the pairing. This uses contraction of
the projection on the original graph and the change from
$r_e$ to $\ell_e$. Likewise \eqref{eq:exp-shift} applies
with its right side multiplied by $a\lambda_j$.

Split levels into progressions of spacing
$u>b_0+D_0+1$. On each progression record the one
variable
\[
             C_*=\sum_jY_j\bmod K\ \in\mathcal Q .
\]
Let $D_j^*$ record the input and both rounded flows before
projection, and $P_j$ the records at earlier levels of
this progression. The chain rule gives, summed over all
progressions,
\begin{equation}\label{eq:exp-info}
 \sum_j I(D_j^*;C_*\mid P_j)\le u\log|\mathcal Q|.
\end{equation}
This pays both for the information about $x_j$ in
$(C_*,P_j)$ and for the conditional information in
\eqref{eq:exp-shift} at fixed $x_j,P_j$, since the input
and rounding are independent of the past.
More explicitly, write $D_j^*=(x_j,U_j)$ and let $\mu_j$
be the prescribed input law. Independence from $P_j$ gives
\[
 \mathbb E D\big(\mathcal L(x_j\mid C_*,P_j)\Vert\mu_j\big)
 +I(U_j;C_*\mid x_j,P_j)=I(D_j^*;C_*\mid P_j).
\]
The first term will control the change of input law and
the second the change of rounding mean at fixed input and
past. Their sum over any one progression is at most
$\log|\mathcal Q|$. In particular there is no assumption
that $x_j$ is independent of $C_*$.

Set $V_j=Y_j+\sum_{l>j}(Y_l-x_l)$ in the same progression.
Each active label $v$ at $j$ annihilates $x_l$ for $l>j$
by the choice of $u$. Given $x_j,C_*,P_j$, the value
$vV_j$ therefore lies in the fixed residue class
\begin{equation}\label{eq:exp-phase}
            \alpha_v=v(C_*-\sum_{l<j}Y_l)\pmod1 ,
\end{equation}
using any lift of $C_*$. This shift can be different for
different original labels even if they coincide on the
torus. It is determined by $C_*,P_j$ alone. By the
one-dimensional variance bound of \eqref{eq:sm-round},
the conditional variance of $vV_j$ is at least
\[
   \phi(vx_j-\alpha_v+v\Delta_j),\qquad
          \Delta_j=\mathbb E[V_j-x_j\mid x_j,C_*,P_j].
\]

Use any fixed base norm comparable to the test norms.
By independence, centering and geometric summation,
\begin{align*}
 \sum_j\lambda_j^{-1}\mathbb E\|V_j-Y_j\|^2
       &\ll a e^{-2u}\sum_l M_l,\\
 \sum_j\lambda_j^{-1}\mathbb E\|\Delta_j\|^2
       &\ll aTu\log|\mathcal Q|+
                        a(\epsilon+e^{-2u})\sum_l M_l .
\end{align*}
Here take $T$ large enough that $\epsilon\le1$.
In the first inequality each $l$ contributes its variance
times a sum of earlier weights at most $O(e^{-2u}/\lambda_l)$.
The second follows from the first and
\eqref{eq:exp-shift}--\eqref{eq:exp-info}.

Write $\psi=6\phi$ so its Haar mean is one. For active
occurrences with nonzero character on the torus write $a_v$
for their weights $c_0\ell_e^{B'}$ on the upper side,
$b_v$ for $c_\nu\ell_e^{B_\nu}$ on the lower sides,
allowing separate occurrences. With only these occurrences
in the sums we have
\begin{equation}\label{eq:exp-ineq}
 \sum_j\lambda_j^{-1}\mathbb E\sum_v b_v\psi(vx_j-\alpha_v)
 \ \le\
 \sum_j\lambda_j^{-1}\mathbb E\sum_v a_v\psi(vx_j)
                                     +\mathrm{err}\cdot n .
\end{equation}
Indeed apply \eqref{eq:exp-hom} to the conditional variances
of the same $V_j$. Drop all other lower terms by positivity.
The shift $v\Delta_j$ costs, by the Lipschitz bound, the
lower frames and Cauchy--Schwarz, at most
\[
 C_{\rm grid}
    \left(\sum_j\lambda_j^{-1}\sum_v b_v\right)^{1/2}
    \left(\sum_j\lambda_j^{-1}\mathbb E\|\Delta_j\|^2\right)^{1/2}.
\]
The first sum is $O_{\rm grid}(an)$ by geometric summation.
On the upper side remove conditioning to bound the variance
by $\mathbb E\|V_j-x_j\|_{B'}^2$. The added future errors
are centered and independent, costing $O(a e^{-2u}n)$
in weighted sum. The rounding error costs $O(\epsilon an)$.
Cut and heavy coordinates of $x_j$ vanish. The shorter
upper tail costs $O(e^{-2b_0}n)$ before the multiplier.
Consequently $\mathrm{err}$ can be made arbitrarily
small at a fixed grid by first taking $b_0,D_0$ large,
then $\eta$ small for the cuts, then $T,u$ large, and
finally $\tau$ sufficiently small. This works uniformly
over all subsets of levels. We will write $o(n)$ for
errors attainable with arbitrary such precision, keeping
the principal constants uniform.

\subsection{Fourier comparison with a data-dependent shift}

We pass from \eqref{eq:exp-ineq} to a comparison of
coefficients. Treating the shifts there as independent
of the input would give an invalid argument. We give
the details controlling them. Use
\[
 \kappa=3/\pi^2,\qquad
 \widehat\psi(0)=1,\qquad
 \widehat\psi(l)=-\kappa/l^2\quad(l\ne0)
\]
by integrating twice. The series converges absolutely.
For a fixed centre and each level collect the active
nonzero labels into unsigned characters $z$ modulo $G_j$.
Write $a_z,b_z$ for the sums of their upper and lower
weights, $h_z=a_z-b_z$, and $H_j=\sum_z h_z$.
The lower \emph{phases} still belong to individual
occurrences. Let $E_j$ be the set of distinct nonzero
unsigned active centre characters, whether or not the
centre occurs in the comparison, and set
\[
              E=\sum_j\lambda_j^{-1}\sum_{z\notin E_j} a_z .
\]

\begin{lem}\label{lem:exp-Fourier}
The nested enlargements can be made with $\sum_j h'_j=o(n)$
so that, for each of our fixed comparisons,
\begin{align}
        \sum_j\lambda_j^{-1}(H_j)_-&=o(n),
                         \label{eq:exp-H}\\
   \sum_j\lambda_j^{-1}\sum_z |h_z|
      &\ll\sum_j\lambda_j^{-1}(H_j)_++ E+
        \sum_j\lambda_j^{-1}\!\!\!
                        \sum_{z\in\mathcal E_j} a_z+o(n).
                         \label{eq:exp-coeff}
\end{align}
Here $\mathcal E_j\subset E_j$ have total cardinality $o(n)$
and total centre length weighted by $\lambda_j^{-1}$ equal
to $o(n)$. The implied constant is absolute.
\end{lem}
\begin{proof}
\emph{Densities and independent lists.}
Work at one level with $m'=m'_j>0$. Throughout this proof
the labels used for densities, extraction and collisions
are the active occurrences at this level across the
tests. The original count $m'_j$ is kept fixed on every
restart, even when projections make labels zero or
identify them. First require that
every subspace of dimension $q$ contain at most $K_0 q$
nonzero label occurrences from all tests, for a large
integer $K_0$. Whenever this fails add the span of the
offending labels to $G_j$, and repeat after any further
quotient. This costs at most $m'/K_0$ dimensions since
each killed occurrence is charged only once.

We use the following elementary choice principle. If for
each element of a finite set there is a list of possible
vectors, and the combined lists of any $s$ elements span
at least $s$ dimensions, one can choose independent
representatives. Indeed for a nonempty proper subset with
equality solve first there and then in the quotient by
its span. If none exists, choose any nonzero vector for
one element and quotient by it. The other subsets had
one dimension to spare. This gives induction including
the single-element case.

Only nonzero active occurrences on the current quotient are partitioned into $K_0$ independent lists. Occurrences that have become zero contribute no character and remain counted only in the original budget $m'_j$. Distinct occurrences of the same nonzero character are kept separate for the entropy estimates.
Indeed one offers the copies in $K_0$ separate spaces.
For Haar inputs the phases on
each independent list are independent uniform variables.
For any fixed posterior value of $(C_*,P_j)$ the shifts
are fixed. Before conditioning, the centered sum of
the shifted terms with these fixed shifts on each list
has log moment generating function at $s$ bounded by
$C_{\rm aux} s^2\lambda_j^2 m'$ by the bounded-interval
estimate. The subscript allows constants depending on the
grid and all fixed auxiliary choices. Thus \eqref{eq:exp-KL}
bounds the change of the expectation by
$C_{\rm aux}\lambda_j\sqrt{m'D_*}$, optimizing $s$,
where $D_*$ is the relative entropy of the posterior input
law from the reference law, here Haar. After averaging
and summing with weights $\lambda_j^{-1}$ this costs
\[
    O_{\rm aux}\big((\sum_jm'_j)^{1/2}
                               (u\log|\mathcal Q|)^{1/2}\big)=o(n)
\]
by \eqref{eq:exp-info}. Apply \eqref{eq:exp-ineq} on
just the levels with $H_j<0$. This gives \eqref{eq:exp-H}
on the final tori.

For $E_j$ we need an absolute number of lists. By
\eqref{eq:exp-defect} use three independent lists with
at most $3d'_j$ exceptions. Offer three copies in separate
spaces and a shared set of extra basis vectors of size
$\max_{S\subset E_j}(|S|-3\operatorname{rank}S)_+$.
This rule works also at an intermediate stage, as it
uses no future enlargements. The bound by $3d'_j$
is needed only for the final lists.

\smallskip\noindent
\emph{Rows with many disjoint minors.}
For one independent list $I$, extend it by active labels
to a rational basis of the span of the nonzero active
labels. Call the basis vectors axes. Use the input law
of Haar density
\begin{equation}\label{eq:exp-bias}
            \prod_{v\in I'}(1+\theta\cos(2\pi vx)),
              \qquad I'\subset I,\qquad \theta=1/100 .
\end{equation}
It is normalized by independence, regardless of lattice
indices. The following preparations work for all subsets
$I'$ that will be chosen.

Take an integer $k_0\ge2$ and $\delta>0$ small. In the
matrix of all label rows in the axes, repeatedly remove a
group of $p=\lceil\delta m'\rceil$ rows admitting $k_0$
disjoint column sets, each giving a nonsingular minor of
order $p$. There are at most $1/\delta$ groups.
For any $l$ rows of such a group each column set still
contains $l$ columns of full rank on those rows.
Their $l$ phases under \eqref{eq:exp-bias} have a joint
density relative to uniform measure on the $l$-torus
with squared $L^2$ norm at most
\[
                    (1+2(\theta/2)^{2k_0})^l .
\]
Indeed a Fourier coefficient at $m\in\Z^l$ is zero unless
the row combination has coordinates $0,\pm1$ on the
biased axes and zero on the other axes. Each nonzero
coordinate then supplies $\theta/2$. This follows by
expanding the density as characters on the actual torus.
On each chosen full-rank column set the map from $m$ to
its coordinates there is injective. In summing squares
use H\"older with exponent $k_0$ on the disjoint sets,
ignoring factors of absolute value at most one. Each sum
of $2k_0$-th powers is bounded by the displayed expression.
This gives the claim by Parseval.

For these $l$ rows with fixed shifts, apply Cauchy--Schwarz
to the exponential moment of $\sum(1-\psi(vx-\alpha_v))$
under the input law. By the preceding bound and the
independent uniform estimate the log moment is at most
$Cl((\theta/2)^{2k_0}+s^2)$ at parameter $s$.
By \eqref{eq:exp-KL} the posterior expectation of this
sum is at most
\[
                  C(\theta/2)^{k_0} l+C\sqrt{lD_*},
\]
now with divergence from \eqref{eq:exp-bias}. Apply
this to all upper level sets of the lower weights and
integrate. The first term costs at most $C(\theta/2)^{k_0}$
times the total lower weight. The second uses the maximum
weight $O_{\rm aux}(\lambda_j)$ and sums to $o(n)$ as
in the Haar argument. Thus these rows can be estimated
by their Haar means up to arbitrarily small aggregate
errors, even after translation.

\smallskip\noindent
\emph{Rows with small supports modulo a subspace.}
Among the remaining rows take a maximum group with the
same disjoint-minor property, of size $p'<p$ (possibly
zero). The size bound follows by restriction. Let $W_0$
be spanned by these rows and their $k_0p'$ pivot axes,
so $\dim W_0\le(k_0+1)\delta m'$.
Every remaining row modulo $W_0$ is supported on fewer
than $k_0$ axes. To see this, clear its entries on each
pivot set in turn using the $p'$ rows, starting each time
from the original row. If every resulting residual has
at least $k_0$ nonzero entries outside the union of the
pivot sets, choose distinct such entries successively.
Appending one column per pivot set gives $k_0$ nonsingular
enlarged minors on the same $p'+1$ rows, a contradiction.

Choose one such representation per remaining row. Add
to $W_0$ the axes occurring more than $L_0$ times in these
supports, obtaining $W$ with
\[
        \dim W\le ((k_0+1)\delta+k_0/L_0)m'.
\]
Choose coordinate pivots for $W$ including all the added
axes. There are at most $(k_0+1)\delta m'$ other pivots.
Discard from the estimate the rows involving such other
pivots in their supports, at most $L_0(k_0+1)\delta m'$.
Each remaining row is a vector in $W$ plus a combination
of fewer than $k_0$ nonpivot axes, each such axis occurring
at most $L_0$ times.

One precaution is essential. Count the distinct unoriented
one-dimensional spans of \emph{all} labels. If passage
modulo $W$ reduces this number by more than $\beta m'$,
actually enlarge $G_j$ by $W$ and restart at this level,
including the density test. Do this if required by any
of the three lists. There are at most $1/\beta$ such
restarts, as the count only decreases. Otherwise at most
$2\beta m'$ old lines disappear or participate in a
collision. Discard the corresponding remaining rows for
this estimate, at most $2K_0\beta m'$ by the density test.
A surviving row on a single nonpivot axis modulo $W$
is now actually proportional to that axis, since every
axis was itself a label.

\smallskip\noindent
\emph{An absolute number of colours.}
Omit from the eligible axes in $I$ the pivots of $W$.
Consider each distinct centre character having a surviving
row from \emph{any} test whose support modulo $W$ uses
at least two axes, all eligible. Make its support a
hyperedge. In the quotient by $W$ the nonpivot axes
form a basis, so all surviving occurrences of the same
unsigned character have the same support there. A single
hyperedge suffices even if the shifts differ. In a subset
$J$ of the eligible axes there are at most
$3(|J|+\dim W+d'_j)$ contained hyperedges by
\eqref{eq:exp-defect}. Assign each to a member of its
support with capacity three per axis, leaving at most
$3(\dim W+d'_j)$ exceptions. This is the same choice
principle, with three slots per axis and a common set of
exception slots.

From the assigned vertex draw an arrow to a different
vertex of that hyperedge. The outdegree is at most three.
Every induced subgraph of the underlying simple graph
therefore has average degree at most six. By repeatedly
removing a vertex of degree at most six and colouring in
reverse order we have seven colours. No assigned hyperedge
is monochromatic. Repeat for all three lists. This partitions
the eligible centre axes into at most $21$ classes,
each usable in \eqref{eq:exp-bias} with \emph{any} subset
of the class. Put into $\mathcal E_j$ the original
exceptional centre characters, the omitted centre pivots,
and the hyperedge exceptions for all lists. We can
leave $\mathcal E_j$ out of the biased sets.

\smallskip\noindent
\emph{Conditional estimates for the small supports.}
Use coordinates given by a basis of $W$ and the nonpivot
axes, completed if needed. Pass to a finite torus cover
on which suitable common divisions of these rational
coordinates are independent circle coordinates. Indeed
divide them by an integer clearing the denominators of a
basis of the original character lattice in these coordinates.
The new lattice contains that character lattice with finite
index. This may be done separately for the input torus of
each upper test by \eqref{eq:exp-inter}.
Lift the reference density and the posterior uniformly over
each fibre, preserving relative entropy. Conditional on
the $W$ coordinates the reference law is a product on the
other circles with the indicated biases at the appropriate
integer frequencies. The weighted sum of shifted $\psi$'s
over surviving rows has bounded differences in these
coordinates. Each can affect at most $L_0$ terms of weight
$O_{\rm aux}(\lambda_j)$. Exposing the coordinates one at
a time and using the bounded-interval estimate for the
successive centered conditional expectations gives log
moment at most $C_{\rm aux}s^2\lambda_j^2m'$ for the
centered sum. Thus the posterior error is at most
$C_{\rm aux}\lambda_j\sqrt{m'D_{\rm cond}}$ given the
$W$ coordinates. The mean conditional divergence is at
most $D_*$ by the chain rule. This again sums to $o(n)$.
In this reasoning $(C_*,P_j)$ is held fixed, so no extra
independence of the shifts is involved.

For a surviving row $z$ with an unbiased nonpivot coordinate
the conditional reference mean is one. For at least two
biased coordinates it is at least $1-\theta^2/4$, since
each nonconstant harmonic involves at least two factors
$\theta/2$ and the absolute nonconstant Fourier sum of
$\psi$ is one. This case with no unbiased coordinate
can occur only off $E_j$ or on $\mathcal E_j$ by the
colouring. For a single biased coordinate $v$ the row
is genuinely proportional to $v$, and the loss is at most
$\kappa\theta/l^2$ if $lz=\pm v$ for some positive integer
$l$, and zero otherwise. On the upper side there is no
conditioning. All nonconstant contributions are nonpositive
and the indicated harmonic contributes precisely
$-\kappa\theta/l^2$.

\smallskip\noindent
\emph{Costs and order of choices.}
For each grid first choose $D_0,b_0$ large for
\eqref{eq:exp-price} and the short tails. Next take
$\eta$ sufficiently small, then $T,u$ and $k_0$ sufficiently
large. In processing levels in increasing order the total
enlargement rank, including propagation, is bounded by
\[
 (b_0+D_0+2)
 \left(K_0^{-1}+\frac{(k_0+1)\delta+k_0/L_0}{\beta}\right)
                                                 \sum_j m'_j .
\]
Discarded occurrences from pivots and collisions cost
$O((L_0(k_0+1)\delta+K_0\beta)\sum_jm'_j)$ in number,
and $O_{\rm grid}(a)$ per occurrence in normalized weight.
Choose $K_0$ large, $\beta$ small, $L_0$ large and finally
$\delta$ small, in that order. This makes both costs
arbitrarily small compared to $n$. There are finitely
many levels with active labels. Earlier additions are
propagated until they are redundant. By
\eqref{eq:exp-defect} the total cardinality of the
exceptional centre sets is bounded by
$O(\sum_j(d'_j+\sum_I\dim W_I))$, where $W_I$ is the
space $W$ for list $I$. For their centre weight use
the rank bound $\lambda_j(|\mathcal E_j|+h'_j)$ following
\eqref{eq:exp-mass}. In particular the first term in
\eqref{eq:exp-price} never needs multiplication by $a$.
At the end take $\tau$ sufficiently small to meet all
the remaining requirements including the information
bounds. All preparations are independent of signs of
coefficients in the comparisons.

\smallskip\noindent
\emph{Adding the comparisons.}
For each colour at each level select its eligible axes
with $h_v>0$ outside $\mathcal E_j$. Apply
\eqref{eq:exp-ineq} once per colour, using empty selections
where needed. Write $P_+,P_-$ for the total positive and
negative parts of the $h_z$, with weights $\lambda_j^{-1}$,
and $E'=E+\sum_j\lambda_j^{-1}\sum_{z\in\mathcal E_j}a_z$.
After division by $\kappa\theta$ we obtain
\[
 P_+\le
 \frac{21}{\kappa\theta}\sum_j\lambda_j^{-1}H_j
 +\left(\sum_{l\ge2}\frac1{l^2}+
                     \frac{21\theta}{4\kappa}\right)P_-
 +O(E')+o(n).
\]
Indeed the missed positive coefficients cost at most
$E'$. A selected fundamental term gains $a_v-b_v$.
A harmonic at $z=v/l$ gains at least
$(a_z-b_z)/l^2$. This remains valid up to the stated
errors for lower rows estimated by their means, as we
may also subtract the harmonic loss there. For any
given $z,l$ at most one selected unsigned $v$ occurs
across all the colours. For the terms with multiple
biased axes use $b_z\le a_z+(h_z)_-$ on the exceptional
and noncentre sets. This proves the displayed estimate.
The two Fourier signs are already included in $\kappa\theta$.
The coefficient of $P_-$ is
\[
      \frac{221\pi^2}{1200}-1
           <\frac{12041}{14700}<\frac{41}{50}
\]
by $\pi<22/7$. Since
$P_+-P_-=\sum_j\lambda_j^{-1}H_j$, the conclusion
\eqref{eq:exp-coeff} follows using \eqref{eq:exp-H}.
\end{proof}

\subsection{Second differences and slopes}

Keep the choices of Lemma~\ref{lem:exp-Fourier}, for each
possible centre. The constraints $\mathcal C_j,T_j$ and
the minima $m_j(B)$ are common to them all. In a comparison
at centre $A$ write $R_j(B)=R_{B,j}(G_j)$. We do not
assume concavity of the minima. If two actual tests $A,B$
are $O(s)$ apart, apply \eqref{eq:exp-H} to $(1+Cs)A\ge B$.
Use $G_j$ as a trial space at $B$. Its excess cost at $A$
is at most $\lambda_j h'_j$. Hence
\[
  \sum_j\lambda_j^{-1}
       (m_j(B)-m_j(A)-CsR_j(A))_+=o(n).
\]
Use \eqref{eq:exp-mass} and interchange the two centres
to get
\begin{equation}\label{eq:exp-lip}
   \sum_j\lambda_j^{-1}|m_j(B)-m_j(A)|\ll ns+o(n).
\end{equation}
The argument applies also to endpoints used only as
neighbours by preparing the same enlargements there.

At the actual neighbours $B_\pm=A_{i,s}^\pm$ put
\[
          J_{j,i}^*(s)=(2+C\rho)R_j(A)-R_j(B_+)-R_j(B_-).
\]
By \eqref{eq:exp-H} the negative parts sum with weights
$\lambda_j^{-1}$ to $o(n)$. By trial spaces
\[
 J_{j,i}^*(s)\le
       2m_j(A)-m_j(B_+)-m_j(B_-)
                        +C\rho R_j(A)+2\lambda_j h'_j .
\]
Fix the grid index $N$ and a target error $\xi>0$. The finite testing directions, step sizes, perturbation radius and all comparison multipliers are now fixed. Choose the cutoffs, resistance and rounding parameters, and the parameters of the list decompositions in the order above. Then choose the index exponent so small that every tunable error, including all prescribed finite-grid multiples of it, is at most $\xi n$. Such a choice is uniform in the multiplicity and in the dimensions of the complementary spaces. The intrinsic perturbation terms proportional to $\rho$ are handled separately. Apply this procedure with $\xi=\rho^2$ before extracting the lifetime subsequence, and only then let the band parameters grow slowly on that subsequence.
Telescope along
the grid lines as in Lemma~\ref{lem:sm-centre}. A proportion
$O(s)$ of boundary differences of size $O(ns)+o(n)$
by \eqref{eq:exp-lip} gives average $O(ns^2)$ for the
weighted sum of the absolute gaps. Sum after division by
$s^2 a(s)^2$ over all steps, with $a(s)=1+|\log s|$.
There is one centre with weighted absolute gap
$O(ns^2a(s)^2)$ at every step and in every direction.
On this centre use \eqref{eq:exp-coeff} with
$(2+C\rho)A\ge B_++B_-$. There is no exceptional
upper weight off the centre and the other exceptional
upper weight is $o(n)$ in weighted sum. Remove $C\rho$
using \eqref{eq:exp-mass}. Write $l,l_s,l_{-s}$ for
the vectors of active lengths at the centre and its two
neighbours, respectively, in the unsigned character list
with zeros inserted as necessary. Then
\begin{equation}\label{eq:exp-second}
         \sum_j\lambda_j^{-1}\|2l-l_s-l_{-s}\|_1
                              \ll ns^2a(s)^2 .
\end{equation}

For $t\le s$ use the upper test at positive step $t$.
The signed vector
\[
          h=(l_t-l)/t-(l_s-l)/s
\]
gives a comparison as in \eqref{eq:exp-hom} after adding
$C\rho l_t/t$, since the corresponding metrics agree
up to $O(\rho/t)$ and are uniformly positive.
This extra term costs $O(n\rho/t)+o(n)$ in weighted
total by \eqref{eq:exp-H} for $C'A\ge A_{i,t}^+$ and
\eqref{eq:exp-mass}. The scalar gap for the corrected
vector has negative part of weighted sum $o(n)$.
Its weighted sum is bounded above by
\[
       \sum_j\lambda_j^{-1}J_{j,i}^*(s)/s+O(n\rho/t)+o(n)
\]
by subtracting the gap of
$(1/t+1/s+C'\rho/t)A\ge A_{i,t}^+/t+A_{i,s}^-/s$
and applying \eqref{eq:exp-H}. For the exceptional terms
in \eqref{eq:exp-coeff} use the coordinatewise bound
$l_t\le2l+|2l-l_t-l_{-t}|$. Their weighted sum after
the upper multiplier is $O(nt a(t)^2)+o(n)$ by
\eqref{eq:exp-second} at $t$ and the exceptional centre
weight bound. We have proved
\begin{equation}\label{eq:exp-first}
  \sum_j\lambda_j^{-1}\|(l_t-l)/t-(l_s-l)/s\|_1
                 \ll n\big(t a(t)^2+s a(s)^2\big).
\end{equation}
In these comparisons the labels are always those obtained
with the fixed enlargements for the chosen centre. The
upper test alone varies.

Use from now on the nested annihilators of $G_j+F_A+J_j$,
that is, $K_j=\mathcal D_j^\perp$ inside $F_A^\perp$.
Restore the shorter labels from $E_1^B$ on these spaces
for all $B$. The other nonzero labels are exactly the
active ones with the same coincidences by
\eqref{eq:exp-inter}. The change in \eqref{eq:exp-second}
and \eqref{eq:exp-first} is negligible by the short-tail
bound, choosing $b_0$ in advance for the smallest grid
step. Take the individual nonnegative $J_j(s)$ now to
be the sum over directions of the absolute coefficient
differences in \eqref{eq:exp-second} at this level,
including the restored labels. This gives
\eqref{eq:sm-jensen}. On using the earliest representative
in the centre list $E_1^A$ of each nonzero unsigned class
on $K_j$, we get Lemma~\ref{lem:sm-coeff} in full. Indeed
the proof of \eqref{eq:sm-tail} needs the slope comparison
only in weighted sum, which is \eqref{eq:exp-first}.
For \eqref{eq:sm-cons} the new neighbouring characters at
the earlier level have total length bounded by its actual
$J_b(t)$. The lengths collect exactly under projection.
Some original edges may never represent a nonzero class,
owing to zeros or coincidences after projection to
$F_A^\perp$. All their lengths remain in the class sums
when nonzero. All other representatives have the same
lifetime description $j\le h_e\le p_e$ by nestedness.
Indeed at sufficiently negative levels no active or
heavy labels remain and all the extra constraint ranks
vanish.

\subsection{A bound for all the unscaled projections}

We give a replacement for Lemma~\ref{lem:sm-project}. Even a
single unscaled minor of the projected list can grow without
bound. A loss charged separately on every slice would not
suffice.

\begin{lem}\label{lem:exp-raw}
In a Euclidean space of dimension $d\le n$ let
$\sum_{f=1}^N\ell_f v_f^2=I$, with $N=O(n)$, $\ell_f>0$.
Suppose the ratio of any two nonzero absolute maximal minors
of the unscaled list is at most $\exp(O(n))$. Take
$s_f=-\tfrac12\log\ell_f$, $p_f=\lceil s_f\rceil-1$ and let
$U_j$ be the span of the columns with $p_f<j$. Partition
the integer levels into bands $[b,c)$ of length $W$, and
each band into slices $[j,j+m)$, where $m\mid W$,
$m\to\infty$ and $W/m^2\to0$.

For every slice start $j$ in $[b,c)$ there exists a space
$S_j\subset D_j=U_{j+m}\ominus U_j$ such that
\[
 \sum_j(\dim D_j-\dim S_j)=O(nW/m^2),\qquad
 \|\Pi_{S_j}v_f\|\le \exp(j+3m+(p_f-c)_+/100)
\]
for all $f$.
\end{lem}
\begin{proof}
Take the greedy basis $v_i$ in increasing order of $s_i$,
breaking ties consistently. Use orthogonal layer
coordinates $U_{a+1}\ominus U_a$, one layer for each
integer $a$, with an orthonormal basis inside each layer.
Write $P$ for the diagonal matrix acting by
$e^a$ on layer $a$, $B$ for the square matrix of the
unscaled greedy columns, and $V$ for the full unscaled list.
Write $T=\operatorname{diag}(e^{p_i})$ on the greedy indices,
$E=\operatorname{diag}(e^{s_f})$ on all indices, and
$Z=VE^{-1}$. Thus $ZZ^{\mathsf t}=I$. Every minor of
$A=B^{-1}V$ is at most $\exp(O(n))$ in absolute value, by
completing with identity columns. Hence the product of the
singular values above one is at most $\exp(O(n))$, by
summing squared minors of a fixed order and using $N=O(n)$.

We claim the same product bound for $R=P^{-1}V$.
First, $B^{-1}P=A E^{-1} Z^{\mathsf t} P$. The factor
$E^{-1}Z^{\mathsf t}P$ has bounded operator norm.
Its block of rows with $p_f=l$ and columns in layer $a$
vanishes for $l<a$ and has norm at most $e^{a-l}$ otherwise.
Sum along block diagonals. Thus the product bound holds
for $B^{-1}P$, using submultiplicativity on each exterior
power. Also $|\det(P^{-1}B)|=|\det(BT^{-1})|\le e^d$,
since the greedy basis uses exactly $\dim(U_{a+1}/U_a)$
columns of level $a$, and the columns of $BT^{-1}$ have
norm at most $e$ by contraction of $Z$.
By reciprocation of singular values the product bound
follows for $P^{-1}B$ and then for $R=(P^{-1}B)A$.

Put
\[
 L_x=\operatorname{diag}(\exp(-(p_f-x)_+/100)),\qquad
 \Phi(x)=\log\det(I+R L_x^2 R^{\mathsf t}).
\]
This function is increasing, with values between zero and
$O(n)$ by the product bound. On slice $D_j$ use the row
block $R_j=\Pi_{D_j} R$. Discard the left singular directions
of $R_j L_c$ with singular values greater than $e^m$,
say $a_j$ directions. We claim
\[
                     a_j m\ll \Phi(c)-\Phi(j-m).
\]
In fact the rows of this block vanish on columns with
$p_f<j$. On all other columns the multiplier in $L_{j-m}$
is at most $e^{-m/100}$ times that in $L_c$. For positive
matrices $X\ge Y>0$, the ratio $\det X/\det Y$ is at
least the corresponding ratio of the compressions to any
one subspace. Indeed the compressed ratio is the determinant
of the compression of $Y^{-1/2}XY^{-1/2}\ge I$ to the image
of the subspace under $Y^{1/2}$. Apply this to the discarded
subspace. Each selected singular value $\sigma>e^m$
contributes at least
\[
       \log\frac{1+\sigma^2}{1+e^{-2m/100}\sigma^2}\gg m
\]
to the log ratio, proving the claim. The intervals
$[j-m,c]$ have overlap $O(W/m)$. Summing the increments
of $\Phi$ proves the required bound on the loss of rank.

For the retained left singular subspace $S'_j$ of the
row block take $S_j=P^{-1}S'_j$ inside $D_j$. Then for
a unit vector $z\in S_j$, $Pz\in S'_j$ has norm at most
$e^{j+m}$. Pairing $Pz$ with the columns of $R_j L_c$
gives the desired bound, even with $2m$ in place of $3m$.
\end{proof}

\subsection{Recovering the common graph}

We now complete the proof of Theorem~\ref{th:ambient}.
For each grid all the preceding choices with errors of
specified precision have been made before passing to the
next grid. Include the requirement that
$(h+k)/n\to0$ for the chosen centres. Take the lifetime
subsequence of Section~\ref{sec:small}, counting only edges
which occur as representatives. Use the same slow diagonal
choice, this time with integer $l\to\infty$ and
\[
       m=l^4,\qquad M=l^5,\qquad W=l^6,\qquad
                    t\asymp e^{-5W}.
\]
We have $m\mid M\mid W$, $m=o(M)$, $M=o(W)$,
$W/m^2\to0$. The truncated convergence
\eqref{eq:sm-tight-gap} still holds by taking $l$ sufficiently
slowly. Use the flags $D_j=D(j)$ from
Lemma~\ref{lem:exp-delay} in place of $F_j^0$ and
$\mathcal D_j$ in place of $G'_j$. The four shift costs in
the decomposition by scale are still $o(n)$ by
\eqref{eq:exp-space}, \eqref{eq:exp-orbit},
$\sum_jh'_j=o(n)$, the total rank $n-h$, and the bound
$3(n+k)$ on the number of original surviving edges.

Apply Lemma~\ref{lem:exp-raw} to $z_e$, $e\in E_1^A$,
by \eqref{eq:exp-frame} and Lemma~\ref{lem:minor-count}.
Its $U_j$ is precisely $D(j)$ under our endpoint convention.
After taking the inverse scaling in that lemma, intersect
the spaces obtained with $K_j=\mathcal D_j^\perp$
in $F_A^\perp$, and take zero on the last $M$ levels of
each band. The intersection costs at most
$\dim\mathcal D_j-\dim D_j$ per slice start since the
space is already orthogonal to $D_j$. The shifts pay
these losses. This gives exactly the projection bound
\eqref{eq:sm-raw} on spaces $S_j$ of total dimension
$n-o(n)$. The sum of their band spaces $S_b^0$ gives
the direct sum approximation following that bound, by
\eqref{eq:exp-orbit} applied on $F_A^\perp$. Compressing
away the original $h$ dimensions costs $O(h)=o(n)$
in nuclear norm once.

For each band $[b,c)$ we now need genuine graph relations.
In the graph obtained by deleting $E_0^A$, take the
quotient by the span of the \emph{full} coedges
$\widehat v_e$ of length at least $\lambda_b$.
Use the subset of lifts of the representatives at $b$
with $p_e<c$, in its own span. This is a graph coedge
system by Lemma~\ref{lem:sm-minors}. Its elements are
nonzero and distinct up to sign even after projection to
the characters on $K_b$. Its rank is bounded by the rank
increment of the full coedges of the deletion graph
between $b$ and $c$. Thus the sum of the ranks is at most
$n+k=n+o(n)$. Every signed coedge relation in the band
graph holds on the whole of $K_b$ because the removed
coedges project into $D_b$. In particular it holds on
$S_b^0$ and all later $K_j$. We have not asserted that
an arbitrary projection of a graph lattice remains a graph
lattice.

Use the proof of Lemma~\ref{lem:sm-common} on these band
graphs. The exact linear collection of lengths and the
bounds of Lemma~\ref{lem:sm-coeff} were verified above.
There is one point about the neighbouring frame identities.
Compress the \emph{full} frames of both neighbours to
$S_b^0$. Keep the designated terms from their $E_1$ lists.
The omitted operators, now including every term from
their $E_0$ lists, are positive semidefinite. Their sum
is $2I+O(\rho)$ minus the two retained operators.
At the centre all $E_0^A$ terms vanish on $S_b^0$.
Thus the trace of the sum is bounded by precisely the
same centre tail and second differences in
\eqref{eq:sm-omitted}, plus $O(\rho\dim S_b^0)$.
This controls each omitted operator in nuclear norm
without counting any omitted $E_0$ labels. The remaining
rectangular estimates and the coefficient bounds use
only \eqref{eq:sm-raw}, the coefficient lemma, lifetimes
and the separations of scales. In particular the final
errors with a factor $e^{6m-M}$ still vanish after
multiplication by any fixed power of $W$.

This proves \eqref{eq:sm-common} and \eqref{eq:sm-bounds}
on genuine graphs with at most $3(n+k)$ edges and genus
at most $n+k$. In Lemma~\ref{lem:sm-circuits} the map
of $S$ into the flows is still asymptotically isometric,
so the genus is $n+o(n)$ and the orthogonal complement
of the image has dimension $o(n)$. The proof of that
lemma uses only these estimates and $O(n)$ edges. In
particular at most $n+k$ edge-disjoint circuits occur
and the edge count for averaging is at most $3(n+k)$.
The normalization remains $n=gr$. Hence
the signed Laplacian argument through
Section~\ref{sec:pivots} applies, with $n+o(n)$ in the
genus estimate \eqref{eq:sm-excess}. Indeed, for the
absolute constant $C\ge1$ in Proposition~\ref{pr:four-credit},
$h=h'+b\le(6C+1)(S_*+b)$ by $f\le2p\le6b$.
The estimate for $2N_\tau-h/2$ therefore gives
\[
   N_\tau/n\ge\frac14+\frac{1}{20(6C+1)}
                                    -O(\epsilon)-o(1)
\]
since $h/n\to1$. This yields the same contradiction and proves
Theorem~\ref{th:ambient}.

\section{Simultaneous full images on countably many rational pencils}
\label{sec:mon-pencils}

We give a quantitative specialization result that allows
repetitions of a dimension and distinct families in the same
dimension. The local conditions can be chosen separately
for each pencil. Use the multiplicative height
$\operatorname{ht}([u:v])=\max(|u|,|v|)$ for coprime
integer coordinates and put
\[
 D_g=|\Sp_{2g}(\F_2)|=2^{g^2}\prod_{r=1}^{g}(2^{2r}-1),
 \qquad \alpha_g=3\sqrt{2/D_g}+2/D_g.
\]

\begin{thm}\label{th:mon-pencils}
Let $i$ run through a finite or countable list.
For each $i$, let $V_i$ be a nonempty open in
$\mathbf P^{n_i}_{\Q}$ with $n_i\ge1$, carrying a
principally polarized abelian scheme of dimension $g_i\ge4$
with geometric adelic image $\Sp_{2g_i}(\widehat\Z)$.
At finitely many primes per index prescribe nonempty open
subsets $\Omega_{i,p}\subset V_i(\Q_p)$.

There are maps from rational projective lines into the
respective projective spaces, each a finite change of
parameter on a line, satisfying the following assertions.
\begin{enumerate}
\item Every rational label $x$ maps into $V_i$, and at
each prescribed prime even the entire local projective line
maps into $\Omega_{i,p}$. Every rational fibre has open
adelic image, geometric endomorphism ring $\Z$ and
Mumford--Tate group $\GSp_{2g_i}$. The number of labels
of height at most $B$ on the $i$th line without full
adelic image is $O_{i,\epsilon}(B^\epsilon)$ for every
$\epsilon>0$.
\item There are fixed sets $\mathcal T_i\subset\mathbf P^1(\Q)$
with
\begin{equation}\label{eq:mon-delete}
 \#\{x\notin\mathcal T_i:\operatorname{ht}(x)\le B\}
       \ll_{i,\epsilon} B^{\alpha_{g_i}+\epsilon}
             \qquad(\epsilon>0).
\end{equation}
On their disjoint union the fibres are pairwise
geometrically nonisogenous. Over $\Q^{\rm sol}$ the
joint image is the full product of the adelic symplectic
groups. Over $\Q$ it is the full group of tuples of
similitudes with common multiplier.
\end{enumerate}
In particular the exception in \eqref{eq:mon-delete} is
$O_i(B^{1/50000})$. All constants may depend on the chosen
families, maps and local conditions. The estimate is on
the source lines.
\end{thm}

We use the link criterion of Lemma~\ref{lem:mon-product}.
For context on independence of specializations by inertia
commutators see Templeton \cite{pairTem}. We count pairs
on two-dimensional parameter spaces. This also separates
the different lines of a countable list without requiring
any reduction condition comparing two lines.

\subsection{A line and a change of variable}
We work first with one index and suppress it. The arithmetic
image is $\GSp_{2g}(\widehat\Z)$ by the cyclotomic multiplier.
Choose a rational point of $V$ in the prescribed local opens,
by weak approximation, sufficiently general for the following
projection. A general rational line through it has the
same geometric and arithmetic images. For $n=1$ take the
whole line. Otherwise blow up the chosen point and project
to the space of directions. Over an open of this space the
boundary points on the lines vary in a finite \'etale cover.
Indeed use the reduced hypersurface boundary, avoiding the
remaining strata of codimension at least two, and generic
smoothness in characteristic zero. The inverse image of $V$
over this open is a locally trivial topological bundle over
$\C$, since the finitely many punctures move in disjoint
discs locally. It has a section in the exceptional divisor.
Its fundamental group maps onto that of $V(\C)$, since
one may move a loop off any proper complex algebraic
subset of $V$. The section contracts to the chosen point.
The homotopy sequence therefore gives surjectivity from
the punctured fibre alone. Use comparison on finite torsion
covers and the fundamental group sequence over $\Q$.

Write $U\subset\mathbf P^1$ for the resulting open, and
use the nonempty local opens it inherits. We shall take
a map $f:\mathbf P^1\to\mathbf P^1$ of degree $e\ge3$
unramified over the boundary of $U$. Its branch values
thus lie in $U$. For any geometrically connected finite
\'etale cover $Y\to U$ of degree $d$, the pullback is
geometrically connected. Over $\overline\Q$ the Galois
closures have disjoint branch loci, so a common subfield
would be unramified over the projective line. The assertion
also applies to covers over $\overline\Q$, giving the same
two generic images after pullback. The genus of the smooth
projective completion of the pullback is
\begin{equation}\label{eq:mon-genus}
                        e\,g(Y)+(d-1)(e-1).
\end{equation}
Indeed the map to the completion of $Y$ has $d$ copies of
the ramification of $f$.

At any fixed torsion level the specialized image equals
the generic one outside finitely many rational labels in
$f^{-1}U$. Take a connected component over $\Q$ of the
finite \'etale cover of ordered torsion frames and quotient
by maximal proper subgroups of its deck group. A proper
specialization fixes a coset and gives a rational point
on one of the pullbacks. A connected quotient which is
not geometrically connected has no rational point, as its
geometric components are disjoint and transitively permuted.
Otherwise apply \eqref{eq:mon-genus} with $d\ge2$, then
Faltings' theorem \cite{penFal}. This argument is for
one level at a time.

Take as an auxiliary map a power map followed by a
fractional linear transformation sending its two branch
values into $U(\Q)$. We obtain $u_*\in U(\Q)$ with full
image modulo five. For any such fibre, the closed
commutator maps onto $\Sp_{2g}(\F_5)$ by perfection.
The lifting theorem \cite[Theorem~1]{penLift} makes
its projection onto $\Sp_{2g}(\Z_5)$ surjective. This
gives geometric endomorphism ring $\Z$ by commuting
with powers of all primitive transvections, and full
Mumford--Tate group by the absolute Hodge inclusion
\cite[Proposition~2.9 and Theorem~2.11]{ArDel}.
Indeed the connected algebraic monodromy at five is
$\GSp_{2g,\Q_5}$. Adelic openness of the specialization
follows from Cadoret \cite[Theorem~1.2]{penCad}, since
the projection at five is open in the generic projection.

For each conjugacy class in the image at level five take
one new prime of good reduction of $u_*$ having this
Frobenius class by Chebotarev. Avoid five, the previously
prescribed primes, and finitely many exceptions for the
integral models of the family, the section and its finite
cover. Requiring the same reduction as $u_*$ preserves
these classes. This forces full image modulo five, since
a proper subgroup misses a conjugacy class by the fixed
point average on its cosets. Take one further good prime
$q$ such that the roots of the Frobenius polynomial at
$u_*$ generate a free abelian multiplicative group of
rank $g+1$. Such primes exist by \cite[Lemma~2.7]{penZyw},
using the rank of the algebraic group at five and primes
split in the connectedness field. Again impose the same
reduction as $u_*$.

For these enlarged local prescriptions choose a rational
$c$ in all the opens in the affine coordinate by weak
approximation. Choose $a\in\Q^\times$ of valuation one
at each listed prime. For sufficiently small nonzero
$\delta\in\Q$ at these primes,
\[
                         f(x)=c+\frac{\delta}{x^e-a}
\]
maps each entire local projective line into the indicated
open. Indeed $v_p(x^e-a)\le1$ for finite $x$, and the
image of infinity is $c$. The branch values $c,c-\delta/a$
lie in $U$. Even one local condition forces every rational
label to map into $U$. The prescribed inclusions persist
on small neighbourhoods of the coefficients by compactness
of the local projective lines. We may therefore meet any
further nonempty Zariski open conditions over $\Q$ on
the coefficients by weak approximation, keeping the degree
and unramifiedness over the boundary. We will need this
freedom below.

For labels of height at most $B$, the stable Faltings
height is $O(1+\log B)$ from above by
\cite[Lemma~9.2]{ArZyw} for the fixed pullback. The
unconditional bound \cite[Corollary~1.6]{penZyw} applies
with our single $q$ and geometric endomorphism ring $\Z$.
Thus all such fibres have full local image at every
\begin{equation}\label{eq:mon-cut}
                         \ell>C(\log(2B))^C
\end{equation}
for a fixed constant $C$.

\subsection{Counting on the one-dimensional covers}
For related weighted determinant estimates see
\cite[Lemma~4.5]{penBCSSV}. We supply the estimates
used here, including their dependence on auxiliary heights.

Write $h$ for absolute logarithmic projective height.

\begin{lem}\label{lem:mon-count}
Let $P(T,Y)\in\Q[T,Y]$ be absolutely irreducible of total
degree $D$ and $Y$-degree $d\ge2$. For $B\ge2$, $L\ge1$,
the number of $t\in\Q$ of multiplicative height at most $B$
admitting a rational $y$ with $P(t,y)=0$ and $h(y)\le L$
is at most
\[
              \big(D(L+\log(2B))\big)^{O(1)} B^{2/d}.
\]
The exponent in the polynomial factor is absolute.
\end{lem}

\begin{proof}
All polynomial bounds in this proof are in $D(L+\log(2B))$.
Take the primitive integral equation.
If there are at most $D^2$ parameters we are done.
Otherwise evaluate the monomials of total degree at most $D$
at $D^2+1$ pairs with distinct first coordinates.
By B\'ezout the kernel is one-dimensional.
Clearing denominators on each row gives integers of logarithmic
size at most $D(L+\log B)$. Maximal minors therefore give
a polynomial bound on the logarithmic coefficient height of $P$.

Discard the at most $D(D-1)$ pairs with $P_Y(t,y)=0$,
by B\'ezout. Write $t=u/v$, $y=a/b$ in lowest terms.
There is a list of polynomially many primes
\[
          100 B^{2/d}<p
             \le B^{2/d}\big(D(L+\log(2B))\big)^{O(1)}
\]
such that every remaining pair admits one of these primes
not dividing $vb$ or the numerator of $P_Y(t,y)$. Indeed
the logarithm of the absolute value of their nonzero product
is polynomial. Take more than the resulting bound for its
number of prime divisors, using the usual upper bound
$O(n\log(2n))$ for the $n$th prime.

For each such $p$ the eligible pairs fall into at most $dp$
classes modulo $p$, since the derivative condition excludes
a zero polynomial in the second coordinate. In one class
the simple root gives $y$ as a convergent integral power
series in $t-t_0$ on $t_0+p\Z_p$. Lift the first residue
to $t_0$, Hensel lift the root there and solve successively
for the coefficients using the unit derivative. Consider the
$N=d(W+1)$ monomials
\[
    T^iY^j,\qquad 0\le j<d,\quad 0\le i\le W,\qquad
                         W=\lceil4d(L+1)\rceil .
\]
On any $N$ pairs in the class the evaluation determinant
is divisible $p$-adically by $p^{N(N-1)/2}$. In the power
series expansion a nonzero term uses distinct exponents
and each $t-t_0$ is divisible by $p$.

Multiply each row by $v^W b^{d-1}$, a $p$-adic unit.
The resulting integer determinant has absolute value at most
$N!\exp(N(W\log B+(d-1)L))$, strictly less than
$p^{N(N-1)/2}$. Indeed
\[
 \frac{2(W\log B+(d-1)L)}{N-1}
    \le \frac{2\log B}{d}+\frac{2L}{W}
    \le \frac{2\log B}{d}+\frac14,\qquad
 \frac{2\log(N!)}{N(N-1)}\le2 .
\]
Thus it vanishes. In each class a nonzero polynomial of
degree at most $W+d-1$ and $Y$-degree less than $d$ vanishes
on all the pairs, also when there are fewer than $N$.
It has no common component with $P$. B\'ezout bounds the
number of pairs in the class by $(W+d-1)D$. Sum over the
classes and primes.
\end{proof}

\begin{lem}\label{lem:mon-frame}
For a fixed principally polarized abelian scheme of dimension
$g$ over a nonempty open $V\subset\mathbf P^1_{\Q}$,
let $W_\ell$ be a connected component over $\Q$ of the cover
of ordered frames of its $\ell$-torsion, for a prime $\ell$.
Let $G$ be its deck group, $J<G$, and $d=[G:J]\ge2$.
If $W_\ell/J$ is geometrically connected, the number of
rational parameters of height at most $B\ge2$ with a rational lift
to $W_\ell/J$ is
\[
                         \ll (\ell\log(2B))^{O(1)} B^{2/d}.
\]
The constants depend only on the fixed family.
\end{lem}

\begin{proof}
Work on a fixed affine open, losing only a bounded number
of parameters. Use a high power of a symmetric ample bundle,
obtained from the polarization and the Poincar\'e bundle,
to embed the family in a fixed projective space after
shrinking. Every geometric torsion point $P$ over $t$
satisfies
\begin{equation}\label{eq:mon-tor}
                       h(P)\ll 1+h(t).
\end{equation}
Indeed over the generic field we can use a projectively
normal embedding, so duplication is given by quartics, by
the symmetric bundle identity. They have no common zero
on the generic abelian variety. By the homogeneous
Nullstellensatz a power of each coordinate belongs to
their ideal modulo the defining equations. Spread out these
identities as well as the duplication formulas. All their
coefficients have height $O(1+h(t))$. The formulas and the
identities give the two bounds in
$|h(2P)-4h(P)|\ll 1+h(t)$ by taking local maxima, evaluating
the forms on homogeneous coordinates and summing. Iteration
gives \eqref{eq:mon-tor}, since the multiples of a fixed
torsion point form a finite set.

The frame cover is a torsor under a constant finite group.
The stabilizer of a connected component acts simply
transitively on each of its geometric fibres, so $W_\ell$
is a Galois cover and $|G|\le\ell^{4g^2}$. Use Segre
coordinates $z(w)\in\mathbf P^n$ for a frame $w$ of $2g$
points, with $n$ fixed. For a point of $W_\ell/J$ represented
by $w$ use the coefficient tuple $z'$ of
\[
                 \prod_{\gamma\in J}
                   \left(\sum_{i=0}^n z_i(\gamma w) Z_i\right).
\]
These projective coordinates descend and separate geometric
points over the same parameter by unique factorization.
Their number is $\ell^{O(1)}$, and their height is at most
$O(|J|(1+h(t)))$ by \eqref{eq:mon-tor} and the product
bound for polynomials.

For each coordinate $z'_j$ not identically zero, choose an
integral linear form $L_j$ with coefficients in $[0,d^2]$
so that $y_j=L_j(z')/z'_j$ separates the $d$ geometric
generic points. The denominator is nonzero on all these
points since the quotient is integral, and fewer than $d^2$
proper hyperplanes are forbidden. On the chart of this
ratio,
\[
                h(y_j)\le C_\ell(1+h(t)),
                   \qquad C_\ell\ll\ell^{O(1)} .
\]
On the smooth projective completion of $W_\ell/J$ the
degree of $y_j$ is at most $(\lceil C_\ell\rceil+1)d$.
Otherwise the divisor
$y_j^*(\infty)-(\lceil C_\ell\rceil+1)t^*(\infty)$
has positive degree, so its height is bounded below by
ampleness. This contradicts the last inequality on
geometric points with unbounded $h(t)$. The lower bound
for this individual divisor need not be uniform.

The image of $(t,y_j)$ is birational to the quotient curve
by separation of the generic points. Its irreducible plane
equation over $\Q$ is absolutely irreducible of $Y$-degree
$d$ and $T$-degree $\deg(y_j)$, by the two projections.
At every rational lift some denominator is nonzero.
Apply Lemma~\ref{lem:mon-count} to all these equations with
$L\ll\ell^{O(1)}\log(2B)$.
\end{proof}

Call a label \emph{regular} when its adelic image is full.
If every residual image is full then the label is regular.
Indeed the commutator surjects locally onto each residual
symplectic group. Use \cite[Theorem~1]{penLift} at each
prime, then the shortest-subproduct argument in
Lemma~\ref{lem:mon-product}, since the simple quotients
at different primes are nonisomorphic. The multiplier is
surjective.

It remains to count failures of surjectivity at primes below
the cutoff \eqref{eq:mon-cut}. For fixed $\epsilon>0$
the primes $\ell\le4/\epsilon$ contribute only finitely
many labels by the fixed-level argument. Otherwise place
a deficient residual image inside a maximal proper
subgroup $J<G=\GSp_{2g}(\F_\ell)$. It has full multiplier,
so $\Sp_{2g}(\F_\ell)$ acts transitively on $G/J$.
The corresponding frame quotient is geometrically
connected. Its degree $d=[G:J]$ is at least $\ell$,
since the transitive nontrivial action is generated by
images of elements of order $\ell$. Apply
Lemma~\ref{lem:mon-frame} to the fixed pullback to get
the factor $B^{2/d}\le B^{\epsilon/2}$. The total number
of subgroups to sum over is at most
$\exp(O_g((\log(2\ell))^2))$ per prime. Indeed $|G|\le
\ell^{4g^2}$ and at most $\log_2 |G|$ generators suffice
for any subgroup by doubling its order at every addition.
At \eqref{eq:mon-cut} even this bound is $B^{o(1)}$,
and all other factors are polylogarithmic. This proves
part~(1) of Theorem~\ref{th:mon-pencils}.

\subsection{The isomorphism covers}
The next estimate applies both to a single line and to
two distinct lines of the same dimension, including different
families. Attach subscripts $1,2$ to the notation $U,f,e$
when comparing two lines, using identical data when the
line is the same. In that case only distinct labels are
counted. Put $g=g_1=g_2$ and $k=D_g$. We will show
under open conditions on the maps that the number of
ordered pairs of labels of height at most $B$ which are
regular and linked at some prime is
\begin{equation}\label{eq:mon-pair-rate}
                     O(B^{\alpha_g}(\log(2B))^C).
\end{equation}
We count also all geometrically isogenous pairs within
the same bound, even without regularity. All implied
constants here may depend on the pair of lines.

By Lemma~\ref{lem:mon-simple} a link can only occur at
a common prime. At each $\ell$ consider the action on
$L=L_{g,\ell}$ by conjugation. The projective similitude
group acts faithfully. Indeed a matrix centralizing the
symplectic group projectively has scalar commutators
giving a character of that perfect group, so commutes
linearly. The transvections then force it to be scalar.
The geometric group on each line is the inner group
$L$. Its order is
\[
     \frac{\ell^{g^2}}{\gcd(2,\ell-1)}
                     \prod_{r=1}^{g}(\ell^{2r}-1)\ \ge\ k .
\]
The inequality follows directly also at the jump from
two to three.

If $\alpha$ gives a link on $G_c$, conjugate the linking
relation by an arbitrary element of the absolute Galois
group. Surjectivity on the simple quotient gives
\[
          \alpha a_x(\sigma)=a_y(\sigma)\alpha
             \qquad(\sigma\in\Gal(\overline\Q/\Q))
\]
for the conjugation actions $a_x,a_y$. When $\ell=2,3$
take the finite \'etale cover of $U_1\times U_2$ of
isomorphisms of the two local systems of abstract groups.
The link gives a rational lift over the given labels.
For $\ell\ge5$ every automorphism of $L$ is induced by a
similitude over the prime field \cite[Lemma~2.3(5)]{pairMay}.
By faithfulness, the two linear representations modulo
$\ell$ are conjugate up to a scalar character. The character
has square one by equality of the cyclotomic multipliers.
Take the cover of projective linear isomorphisms of the
two torsion spaces, allowing all linear isomorphisms
modulo scalars. Again there is a rational lift.
Either geometric group alone acts freely on the fibre
of the indicated cover. The two groups are independently
available on the product base, also after our base changes.
Thus each geometric component has degree at least $k$,
including on each slice with one parameter fixed.

For geometrically nonisogenous fibres the linking prime
is $\ll(\log(2B))^C$. It suffices to prove this for
$\ell\ge5$. After an extension of degree at most two
killing the character, the torsion isomorphism gives
a nonzero off-diagonal endomorphism of the product
torsion. There is no such geometric homomorphism between
the varieties, by their simplicity. Apply the
Masser--W\"ustholz theorem in \cite[Theorem~2.4]{penZyw}
to the product of these two fibres, using additivity of
stable Faltings height and the bound already obtained.
Only the degree of the extension enters this estimate.

For geometrically isogenous fibres use the single prime
five enforced on all the rational labels. The group of
geometric homomorphisms between the varieties is free
of rank one, since each geometric endomorphism algebra
is $\Q$. Its generator is preserved up to sign. The
kernel on five-torsion is stable and hence zero or
everything by irreducibility. The latter would imply
divisibility of the generator by five by descent through
multiplication by five. Thus its projective class gives
a rational lift on the fixed isomorphism cover at five.

\subsection{Choosing the maps on the successive lines}
Write $b=(k+1)^2$. For each line choose $e\ge4b$ and
let $T$ be the inverse image of the geometric boundary of
$U$ on its source projective line. Require all points of
$T$ to be finite in the source coordinate. On a single
line require that whenever $b$ ordered pairs from $T^2$
have all $2b$ entries distinct, no nonzero polynomial of
bidegree at most $(k,k)$ vanish on all the pairs.
On two different lines of the same dimension require
$T_1\cap T_2=\varnothing$ in the chosen coordinates and
the corresponding determinant condition for $b$ ordered
pairs from $T_1\times T_2$ with all their entries distinct.

These are nonempty open conditions even when a new map
is chosen after finitely many earlier ones. Use a target
coordinate with finite boundary values and independent
generic coefficients of numerator and denominator $P,Q$
of degree $e$. Any $r\le e$ distinct inverse roots
$\xi_j$ of boundary values $s_j$ are algebraically
independent over $\overline\Q$. Indeed the equations
$P(\xi_j)=s_jQ(\xi_j)$ recover the first $r$ coefficients
of $P$ from the roots and all remaining coefficients by
the Vandermonde determinant. The coefficient field has
transcendence degree $2(e+1)$, proving the assertion.

For one line the evaluation determinant of
$X^iY^j$, $0\le i,j\le k$, at the specified pairs is
therefore nonzero, since $2b\le e$ and the universal
determinant is nonzero on a rectangular grid.
For comparison with an earlier line, the entries on
that line are already fixed and distinct, and the $b$
entries on the new side are algebraically independent.
The determinant is still a nonzero polynomial in the
new entries. To see this, assign $k+1$ distinct constants
on that side, each on a separate group of $k+1$ rows.
A vanishing polynomial specializes to zero at $k+1$
distinct earlier entries in each group, hence vanishes
identically. There are only finitely many choices of
rows. Ordering the roots on a finite \'etale cover of
the separable locus and projecting the closed degeneracy
sets gives the required open, using also the conjugate
conditions. The local prescriptions and this open can
be met simultaneously by the coefficient choice above.
Induction works on the entire countable list.

\begin{lem}\label{lem:mon-corr}
Consider a geometrically integral curve
$Z\subset\mathbf P^1\times\mathbf P^1$ with both projection
degrees positive and at most $k$. When comparing a line
with itself exclude the diagonal. On the smooth open of
$Z$ in the pulled-back product base, every geometric
component of any indicated isomorphism cover has degree
at least $k$ over $Z$.
\end{lem}
\begin{proof}
Work over $\overline\Q$ and write $m,n$ for the projection
degrees, ordering the two sides so $m\ge n$. The genus of
the normalization is at most $(m-1)(n-1)$. Both projected
geometric images are the full group $L$. Otherwise there
would be a lift to the pullback of a proper subgroup
quotient of the corresponding geometric Galois cover.
This pullback is connected of genus at least $e_i-1$
by \eqref{eq:mon-genus}, impossible by Riemann--Hurwitz.

On the first target choose two geometric branch values
of the relevant finite Galois cover. These exist since
a cover of the projective line in characteristic zero
branched at most twice has cyclic monodromy. They give
$2e_1$ distinct points in $T_1$ with nontrivial inertia
after pullback. At most $2g(Z)-2+2m\le2k^2$ of these
values are critical for the first projection of the
normalization. Suppose every point over the remaining
values has second projection in $T_2$. There are at
least $m(2e_1-2k^2)$ such points. In the single-line
case discard the at most $m+n$ lying over the diagonal,
by intersection number. In the two-line case there
are none to discard because $T_1,T_2$ are disjoint.
Each entry occurs at most $m+n$ times in the remaining
pairs, counting both coordinates and all preimages on
the normalization. Greedily select a pair and discard
all pairs sharing an entry at cost at most $4m$ per step.
Since $2e_1-2k^2-2>4b$, we obtain at least $b$ pairs
with all entries distinct. The equation of $Z$ has
bidegree at most $(k,k)$, a contradiction.

Thus an unramified point of the first projection lies
over a branch value while the second projection is
outside $T_2$. Local geometric inertia acts nontrivially
on the first group and trivially on the second. The
first image of the kernel of the second projection is
nontrivial and normal, hence equals $L$. Its action
on the isomorphism cover is free, proving the bound.
\end{proof}

\subsection{Counting the rational lifts}

We give details of uniformity since the isomorphism covers
vary. In the rest of the proof call a quantity bounded by
a fixed power of $\log(2B)$, up to a constant, polylogarithmic.
The constants may depend on the fixed families and changes
of parameter. By the bound on the linking primes the number of covers,
their degrees and the total number of their components
are polylogarithmic. Use the ordinary affine coordinate
on each projective line or its reciprocal. In these
coordinates the degrees of the projections are unchanged.

\begin{lem}\label{lem:mon-det}
Let $P(X,Y,W)$ be absolutely irreducible over $\Q$ of
total degree $D$ and $W$-degree $d\ge2$. Let $L\ge1$,
with $L,D$ polylogarithmic. The pairs of rational numbers
$x,y$ of heights at most $B$ with a rational lift $w$
satisfying $P(x,y,w)=0$ and $h(w)\le L$ are contained in
\[
                     O(B^{3\sqrt2/\sqrt d}(\log(2B))^C)
\]
plane curves of polylogarithmic degree. Here $h$ is
logarithmic height, and all costs are independent of
the coefficients of $P$.
\end{lem}
\begin{proof}
Scale $P$ to primitive integral coefficients. Evaluate the
monomials of total degree at most $D$ on all eligible
triples. If the kernel contains a polynomial independent
of $P$, take its resultant with $P$ in $W$. This nonzero
polynomial has degree at most $2D^2$ and contains all
the projected points in its zero set. Indeed a multiple
of $P$ over $\Q(X,Y)$ would be a polynomial multiple by
primitivity, hence proportional by total degree. Otherwise
maximal minors bound the logarithmic coefficient height
of $P$ by a polylogarithmic quantity. Clear the three
denominators on each row to power $D$, giving logarithmic
size at most $D(2\log B+L)$, and use the determinant bound
on $O((D+1)^3)$ columns. The triples with $P_W=0$ also
project into one curve by taking a resultant.

As in Lemma~\ref{lem:mon-count}, choose a list of
polylogarithmically many primes
\[
          100 B^{c/\sqrt d}<p\ll B^{c/\sqrt d}(\log(2B))^C,
            \qquad c=3/\sqrt2,
\]
such that for each remaining triple one of the primes
avoids the three denominators and the numerator of
$P_W(x,y,w)$. The logarithmic size of this nonzero product
is polylogarithmic by the preceding bound. There are at
most $dp^2$ eligible residue classes per prime. Within a
class the third coordinate is a convergent power series
with integral $p$-adic coefficients in the displacements
of the first two coordinates from fixed lifts. Indeed
lift a simple root at the centre, solve by the unit
derivative and use uniqueness on the residue polydisc.

Take $A=\lceil100d(L+\log(2B))\rceil$ and the
$N=d(A+1)^2$ monomials
\[
           X^iY^jW^r,\qquad 0\le i,j\le A,\quad 0\le r<d .
\]
An evaluation determinant on $N$ triples in one class has
$p$-adic valuation at least
\[
             aN^{3/2}-2N,\qquad a=2\sqrt2/3.
\]
In a nonzero determinant term after expanding the columns
we must use distinct two-variable monomials. Their $j$-th
smallest total degree is at least $\sqrt{2j}-2$ by counting
monomials up to a given degree. Sum this inequality, first
truncating the series modulo any power of $p$.

Clear denominators on each row to powers $A,A,d-1$. They
are $p$-adic units, and the absolute value of the integer
determinant is bounded by
\[
           N!\exp\big(N(2A\log B+(d-1)L)\big)
                                      <p^{aN^{3/2}-2N}.
\]
Indeed $(d-1)L\le A/100$, $\log N\le\sqrt N$ and $ac=2$.
The lower bound for the difference of logarithms per row is
\[
 (a\log100-1)\sqrt N-2\log100-A/100
                        +2(1-c/\sqrt d)\log B>0 ,
\]
since the last term is at least $-\log B$ and
$A\ge100d\log(2B)$. Thus the determinant
vanishes. There is a nonzero polynomial in the indicated
space vanishing on the whole class, also when it contains
fewer than $N$ points. Its degree in $W$ is less than $d$,
so its resultant with $P$ is nonzero and of polylogarithmic
degree. Summation over classes and primes proves the lemma.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mon-pair-rate}]
On fixed affine product charts each isomorphism cover has
projective coordinates $z$ separating the geometric points
over each base point, with a polylogarithmic number of
coordinates and
\begin{equation}\label{eq:mon-height}
                     h(z)\le K(1+h(x)+h(y))
\end{equation}
on geometric points for a polylogarithmic $K$. For the
finitely many fixed covers take affine generators of their
finite algebras, using monic equations with regular coefficients
and the root height bound. Locally these coefficients are
ratios of fixed polynomials. For the varying covers use
pairs of ordered torsion frames divided by simultaneous
change of basis and scalar change on one side. Take the Segre
coordinates of a frame pair, then the coefficients of the
product of linear forms over its orbit as in
Lemma~\ref{lem:mon-frame}. Unique factorization gives
separation, and the orbit size is $\ell^{O_g(1)}$. The
dimension before taking the product of forms is fixed,
giving the stated coordinate count. Use \eqref{eq:mon-tor}
for the height. The same duplication proof works on a finite
open covering of the base. Indeed at each point choose
a sufficiently high power of the relative symmetric ample
bundle giving a projectively normal embedding there.
Locally the sections and the quartic expressions for
duplication extend by base change and surjectivity of
restriction of quartics, and one can shrink around the point
to ensure generation and the identities used there.
Quasi-compactness gives finitely many choices.

A connected component over $\Q$ of a finite \'etale cover
of a smooth geometrically integral base has no rational
points unless geometrically connected. Take a geometrically
connected component defined over $\Q$, of degree $d\ge k$.
On each nonempty coordinate chart $z_j\ne0$ choose
\[
                         w=\frac{\sum a_i z_i}{z_j},
                       \qquad 0\le a_i\le d^2
\]
with integral coefficients separating the $d$ geometric
generic points, as in Lemma~\ref{lem:mon-frame}. The
denominator is generically nonzero on all the conjugates.
We obtain an absolutely irreducible equation $P(X,Y,W)$
over $\Q$ of $W$-degree $d$ and the height estimate
\eqref{eq:mon-height} for $w$ with a new polylogarithmic
constant. In particular $h(w)$ is polylogarithmic at the
eligible rational points.

To bound the total degree slice by a general algebraic
value $y_0$ of $Y$. The degree in $X$ is preserved and
there is no factor depending only on $X$, since the common
zeros in the affine plane of the coefficients in $W$ are
finite by primitivity. Leading coefficient and discriminant
stay nonzero as polynomials in $X$. The birational
identification with the equation holds densely on each
component of this slice. Indeed the excluded closed subsets
of the surfaces have dimension at most one, and a general
slice meets them in dimension at most zero. On a normalized
component of degree $d_i$ over $X$, the degree of $w$ is
at most $(\lceil K\rceil+1)d_i$ by the height comparison
of Lemma~\ref{lem:mon-frame}. The added constant involving
$h(y_0)$ is harmless for that comparison. These projection
degrees sum to the degree in $X$, counting zero for
constant $w$, and $\sum d_i=d$. Interchange $X$ and $Y$
for the other bound. Thus $D$ is polylogarithmic.

Apply Lemma~\ref{lem:mon-det} and factor the projected
curves over $\Q$. Components irreducible but not geometrically
integral have only singular rational points. These, and
the singularities of the other components, cost only
polylogarithmically many points per equation by B\'ezout.
When the two labels are on the same line discard only
its intrinsic diagonal, which has equation $XY=1$ in a
chart with a reciprocal on one side alone. On two
different lines we discard no diagonal.

If either projection has degree at least $k+1$, use
Lemma~\ref{lem:mon-count} on the equation of that plane
curve with the high-degree projection as base. The other
coordinate has logarithmic height at most $\log B$, so
take $L=\max(1,\log B)$.
There are at most polylogarithmically many choices of it
above each base point. Thus each such curve costs at most
$O(B^{2/(k+1)}(\log(2B))^C)$ pairs.

On each remaining geometrically integral curve with both
projections nonconstant, restrict the original cover to
its smooth open. By Lemma~\ref{lem:mon-corr} each
geometric component has degree $d'\ge k$ over that curve.
Use components defined over $\Q$. If the projection degrees
of the curve are $m,n$, the component has degrees $md',nd'$
over the two coordinate lines. Adjoin $(1:y)$ to $z$ by
the Segre embedding to separate all points of a generic
fibre over $X$ alone. Use a new separating ratio as before,
of height bounded as in \eqref{eq:mon-height}. Its degree
on the normalization is at most
$(\lceil K\rceil+1)(m+n)d'$ with the new $K$, by subtracting
the corresponding multiples of both coordinate divisors
of poles in the ample height comparison. Thus the new
equation over $X$ has polylogarithmic total degree and
degree $md'$ in the auxiliary variable. Apply
Lemma~\ref{lem:mon-count} again, giving
$O(B^{2/(md')}(\log(2B))^C)$ first coordinates. Each has
at most $m$ possible second coordinates. For a horizontal
or vertical line the same argument with the variable
coordinate as base gives exponent $2/d'$, since the
one-sided degree bound holds on every such slice.

The numbers of charts, equations per component and factors
per projected equation are all polylogarithmic. Summing
over components and primes gives
\[
         O\big(B^{3\sqrt{2/k}+2/k}(\log(2B))^C\big)
\]
by $\max(2/(k+1),2/k)=2/k$, as asserted.
\end{proof}

\subsection{A fixed deletion on a countable set}
\begin{proof}[Conclusion of Theorem~\ref{th:mon-pencils}]
For each pair of comparable lines write $N_{ij}(B)$ for
the number of pairs counted in \eqref{eq:mon-pair-rate},
including the geometrically isogenous pairs. Enumerate
the lines by positive integers. Choose increasing real
weights $W_j\ge j$ so large that for all $i<j$ of the
same dimension,
\begin{equation}\label{eq:mon-weights}
     N_{ij}(B)\le 2^{-j} B^{\alpha_{g_i}+1/j}
               \qquad(B\ge W_j/W_i).
\end{equation}
This is possible at each step by the pair bound for
finitely many earlier comparisons. Order labels by
$W_i\operatorname{ht}(x)$, breaking ties permanently.
Every initial interval ending at a label is finite.
Delete all nonregular labels and the later endpoint of
every link between two distinct regular labels. There
are no links across dimensions by Lemma~\ref{lem:mon-simple}.

Fix $i$ and count deletions on this line up to height
$B$. Nonregular labels cost $O_{i,\epsilon}(B^\epsilon)$.
For links to any fixed $j$ of the same dimension the
other label has height at most $W_i B/W_j$ whenever the
label on line $i$ is deleted as the later one. For the
finitely many $j\le i$ or $j\le1/\epsilon$, the estimate
\eqref{eq:mon-pair-rate} at a fixed multiple of $B$
therefore suffices. For each remaining $j$ there is no
charge unless $B\ge W_j/W_i$, and the other label has
height at most $B$. Apply \eqref{eq:mon-weights} and sum
the geometric series. This proves \eqref{eq:mon-delete}
with sets fixed before $\epsilon$ and $B$ are chosen.
Since $D_4=47377612800$ and $D_g$ increases,
$\alpha_g\le\alpha_4<1/50000$.

Lemma~\ref{lem:mon-product} proves both joint image
assertions. A geometric homomorphism between distinct
fibres would intertwine an open subgroup of the product
of two local symplectic groups, because it is defined over
a finite extension. On one side an open symplectic group
acting alone has no nonzero invariant vectors or
coinvariants, as seen from primitive transvections.
Thus such homomorphisms vanish.
\end{proof}

\begin{cor}\label{cor:mon-sampling}
Fix finitely many of the chosen lines. On each line
draw $t_i$ labels independently and uniformly from
\emph{all} $N=N(B)$ rational labels of height at most
$B$, with replacement. Write $t=\sum_i t_i$ and let
$P$ be the probability of the joint image and nonisogeny
conclusions on the sampled positions. With
$\alpha=\max_i\alpha_{g_i}$ one has
\[
  0\le \prod_i\frac{(N)_{t_i}}{N^{t_i}}-P
    \ll_\epsilon t B^{-2+\epsilon}
          +t^2 B^{-4+\alpha}(\log(2B))^C
          \qquad(\epsilon>0),
\]
where $(N)_a$ is the falling factorial, zero when $a>N$.
For independent samples across lines drawn without
replacement within each line, $t_i\le N$, the same
upper bound holds for $1-P$. In this last model $P\to1$
even if $t=O(B^{2-1/100000})$.
\end{cor}
\begin{proof}
A repetition on the same line prevents success. Outside
repetitions, it suffices that each label be regular and
that no two be linked. Use the union bound with part~(1)
of Theorem~\ref{th:mon-pencils} and
\eqref{eq:mon-pair-rate}, since $N\asymp B^2$. Without
replacement use $N(N-1)$ in place of $N^2$ for two
positions on one line. The last assertion follows from
$\alpha<1/50000$.
\end{proof}

\subsection{A common set of source parameters}\label{sec:one-set}
We next change coordinates on the source lines. The
coordinate changes here all have degree one. The
exceptional sets can be made summable without losing
the leading power of the height in the bound.

\begin{lem}\label{le:sum}
For $0<\beta<1$ suppose $E\subset\mathbf P^1(\Q)$ has
\[
              \sum_{y\in E}\operatorname{ht}(y)^{-\beta}<\infty .
\]
For any $\delta>0$ there is $M\in\operatorname{PGL}_2(\Q)$
such that the same sum over $M^{-1}E$ is less than
$\delta$. One transformation works for any finite list
of such requirements, including different exponents.
\end{lem}
\begin{proof}
First make infinity good for all the sets by one
coordinate change. This is possible since their union
has convergent height sum for the largest exponent,
and a fixed projectivity changes the height by bounded
factors. Take a large prime $p$ and average over the
$p$ affine maps $t\mapsto pt+j$ for $0\le j<p$.
For $y=[a:b]$ primitive with $b\ne0$ the inverse image
is represented by
\[
                        [a-jb:pb].
\]
The common divisor is one or $p$. In the latter case
$p\nmid b$ and the residue $j$ is unique. Before division
the maximum norm is at least both $p$ and
$\operatorname{ht}(y)/2$. The average contribution
of $y$ is at most
\[
  \max(p,\operatorname{ht}(y)/2)^{-\beta}
       +2^\beta p^{\beta-1}\operatorname{ht}(y)^{-\beta}.
\]
The sum tends to zero by dominated convergence. Apply
this to the sum of the finitely many nonnegative costs
divided by their target bounds. A single $j$ realizes
all requirements.
\end{proof}

\begin{cor}\label{cor:one-set}
The pencils of Theorem~\ref{th:mon-pencils} can be chosen
with a single subset $\mathcal T$ for all $i$ such that
\[
 \#\{x\notin\mathcal T:\operatorname{ht}(x)\le B\}
                 \ll_\epsilon B^{\alpha_4+\epsilon}.
\]
One may prescribe any finite subset to lie in $\mathcal T$.
Moreover the number of parameters of height at most $B$
at which \emph{at least one} of the pencils has less than
full adelic image is $O_\epsilon(B^\epsilon)$.
All sets and maps are fixed before $\epsilon,B$ are chosen.
The constants may depend on the resulting sequence.
\end{cor}
\begin{proof}
Number the lines starting at $1$. Use the sets
$E_i=\mathbf P^1(\Q)\setminus\mathcal T_i$ of
Theorem~\ref{th:mon-pencils} and the sets $F_i\subset E_i$
of failures of individual full image. Let $H_0\ge1$ bound
the heights of the prescribed parameters. For each $i$
the height sums converge for the following sets and exponents
by dyadic summation:
\[
           (E_i,\ \alpha_4+1/(i+2)),\qquad
           (F_i,\ 1/(i+2)).
\]
Apply Lemma~\ref{le:sum} to both with
$\delta_i=2^{-i-1}/H_0$ and precompose the $i$th map
by the resulting $M_i$. Take
\[
      \mathcal T=\mathbf P^1(\Q)\setminus\bigcup_i M_i^{-1} E_i .
\]
It contains the prescribed set since any member of height
at most $H_0$ has weight at least $H_0^{-1}$.
For indices with $1/(i+2)\le\epsilon$ the counts up
to height $B$ are bounded by $\delta_i B^{\alpha_4+\epsilon}$
and $\delta_i B^\epsilon$ respectively. Sum over this tail.
For the finitely many remaining indices use the original
counts and the bounded height distortion of each fixed
projectivity. All the local projective-line conditions
are preserved. Any finite selection of retained pairs
comes from a selection of distinct original pairs.
\end{proof}

\begin{cor}\label{cor:zd}
Suppose a given family in Theorem~\ref{th:mon-pencils}
occurs infinitely often. For every $x\in\mathcal T$ the
parameters obtained at that same $x$ across these repetitions
can be required to be Zariski dense in its parameter space.
The same holds in the closure of its moduli image.
\end{cor}
\begin{proof}
Enumerate proper closed subsets over $\overline\Q$ in
the parameter space. For the $j$th occurrence shrink the
open by deleting the first $j$ such sets and their finitely
many conjugates. This leaves nonempty local opens at all
prescribed primes, by density of the complement of a proper
algebraic subset in each local chart. Restricting a connected
finite \'etale cover to the smaller open preserves geometric
connectedness if it was geometrically connected, so the
geometric image hypothesis persists. Every rational label
of each resulting line maps into the designated open, by
Theorem~\ref{th:mon-pencils}. The resulting points avoid
each fixed proper closed subset from some occurrence on.
Density persists after extension to $\C$ since the points
are algebraic, by expanding the coefficients of a putative
equation in a basis over $\overline\Q$. The moduli assertion
follows by taking inverse images.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:array}]
Use the families and the fixed local opens of
Section~\ref{sec:uniform} for each index in
Theorem~\ref{th:mon-pencils}. An affine chart is an open
of projective space. Each retained label meets all tests
assigned to its class and has good reduction at the assigned
primes of every other class. For any finite collection
of these labels the joint image supplies the independent
symplectic actions in Proposition~\ref{pr:joint-transfer}.
The very same comparison in Section~\ref{sec:uniform}
proves \eqref{eq:main-bound} with \eqref{eq:kappa}.
The sets of labels and the constants of that comparison
were fixed before choosing the finite collection.
\end{proof}

\section{Fields of definition of small complements}
\label{sec:small-comp}

The two inputs in Theorem~\ref{th:main}, the full joint image
and the index inequality, constrain the genus of a realizing
curve over a prescribed field. We give a version in which
all the multiplicities may grow. For a number field $k$ put
\[
           e(k)=[k\Q^{\rm sol}:\Q^{\rm sol}].
\]
Thus $e(k)=1$ for $k$ in the maximal solvable extension.
We use the entire collection of Theorem~\ref{th:main}
or Theorem~\ref{th:array}. Whenever we speak of $J/k$
we require the product polarization to be defined over
$k$. Products obtained by restriction of scalars are allowed.

\begin{thm}[The cost of a small complement]\label{th:sol}
There are absolute constants $c>0$, $N_0$ with the
following property. Take finitely many distinct members
$A_i$ of dimensions $g_i$ with positive multiplicities
$r_i$. Suppose $J/k$ is geometrically a product of
Jacobians with its product polarization and contains
$\prod_i A_i^{r_i}$ up to geometric isogeny. Put
\[
 R=\sum_i r_i,\qquad N=\sum_i g_i r_i,\qquad
 g_*=\min_i g_i,\qquad d=\dim J-N.
\]
If $d<g_*$ then $d>0$ and
\begin{equation}\label{eq:solfirst}
 \kappa N < d\left(8\log e(k)
               +8\sqrt{2R}\log(2R)\right).
\end{equation}
In particular
\[
      d\log(2e(k))\ge cN,\qquad
      d\log e(k)\ge cN\quad\text{if }N>N_0 .
\]
Consequently over any solvable extension a product
realizing this support must have dimension at least
$N+g_*$ if $N>N_0$. This additive bound holds without
any lower bound on $N$ if all $r_i=1$, or if the action
on the direct sum of the geometric rational Hom spaces
from the $A_i$ into $J$ has solvable image over $k$.
\end{thm}

\begin{proof}
Since $d<g_*$, the multiplicities are exact and the
geometric isotypic sum $Z$ belonging to the selected
classes is defined over $k$. Indeed its projector relative
to the polarization is characterized by the support and
is Galois invariant. Each geometric homomorphism between
abelian varieties over number fields is already defined
over a finite extension. Thus
\[
 D_i=\operatorname{Hom}_{\overline{\Q}}(A_i,J)\otimes\Q,
       \qquad \dim D_i=r_i
\]
give a finite representation on $D=\bigoplus_i D_i$.
Use $G'=\operatorname{Gal}(\overline{\Q}/k\Q^{\rm sol})$,
and denote its image on $D$ by $\Delta\subset\operatorname{GL}_R(\Q)$.
Let $m$
be the largest elementary divisor on $Z$. By
Theorem~\ref{th:main},
\begin{equation}\label{eq:sol-entry}
                       d\log m>\kappa N .
\end{equation}
In particular $d>0$. For each prime $\ell$ there is a
$G'$-equivariant identification by evaluation
\[
 V_\ell Z = \bigoplus_i V_\ell A_i\otimes (D_i\otimes\Q_\ell).
\]
There is no integral splitting assumption in this formula.

Put $L=T_\ell Z$ and let $L^\sharp$ be its dual under
the restricted polarization, trivializing the Tate twist.
Then $L^\sharp/L$ is the $\ell$-primary part of the
polarization kernel. It embeds in the torsion of the
complementary $d$-fold, so that it and every subgroup
of it can be generated by at most $2d$ elements.

Write $H_\ell$ for the image of $G'$ in
$P_\ell=\prod_i\Sp(T_\ell A_i)$, and $e_\ell$ for its
index. Full joint image gives $\prod_\ell e_\ell\le e(k)$.
Let
\[
 t_\ell=\lfloor\log_\ell e_\ell\rfloor,\qquad
 a_\ell=\max\{a\ge0:\varphi(\ell^a)\le R\}.
\]
The $\ell$-part of the order of every element of $\Delta$
is at most $\ell^{a_\ell}$, by the degree of a primitive
root of unity. In one block consider a transvection
$1+zN_v$, where $z\in\Z_\ell$ and
$N_v(x)=\langle x,v\rangle v$ for a primitive $v$.
Take the identity on the other blocks. This additive
one-parameter subgroup meets $H_\ell$ in index at most
$e_\ell$, thus contains the parameter $\ell^{t_\ell}$
in the intersection. Lift this element to $G'$ and
raise the lift to the order of its action on $D$.
Subtracting the identity and dividing by an $\ell$-adic
unit shows that
$\ell^{t_\ell+a_\ell}N_v$, extended by zero on the
other blocks and acting identically on the multiplicity
coordinate in the given block, preserves both lattices.

In a symplectic basis all matrix units on the given
block, scaled by $\ell^{b_\ell}$ with
$b_\ell=2(t_\ell+a_\ell)$, preserve both lattices. For each
basis vector $v$ choose $u$ pairing with it by a unit.
The products $N_vN_w$ give unit multiples of
$x\mapsto\langle x,w\rangle v$ whenever $w$ pairs by a
unit with $v$. If a basis vector $w$ pairs trivially
with $v$, take the difference of the resulting operators
for $w+u$ and $u$. This again gives the desired operator
$x\mapsto\langle x,w\rangle v$.

Take any $x\in L^\sharp$ and write one coordinate of
one block as $e_h\otimes y$ in this basis. Thus
$\ell^{b_\ell}e_j\otimes y$ belongs to $L^\sharp$ for
each $j$ in that block. The subgroup generated by their
images modulo $L$ admits $2d<2g_i$ generators. Reducing
this subgroup modulo $\ell$ times itself and lifting
a dependence gives a relation
\[
       \ell^{b_\ell}\sum_j c_j e_j\otimes y\in L
                       \quad\text{with some } c_j\in\Z_\ell^\times .
\]
Apply $\ell^{b_\ell}E_{hj}$ for that $j$ and sum over
the original coordinates. We obtain
\begin{equation}\label{eq:sol-local}
                v_\ell(m)\le 4(t_\ell+a_\ell).
\end{equation}
If the kernel of the action on $D$ already maps onto
$P_\ell$, this argument needs no scaling at all and
$\ell\nmid m$.

Consider first the primes $\ell\mid m$ for which
$H_\ell=P_\ell$. The image of the kernel on $D$ is
a proper normal subgroup of finite index. Hence
$\Delta$ has a quotient
$\operatorname{PSp}_{2g_i}(\F_\ell)$ for some $i$,
by Lemma~\ref{lem:mon-simple}. For distinct such
primes these nonabelian simple quotients are pairwise
nonisomorphic. By Goursat's lemma the maps are jointly
surjective. Lift a tuple of elements of orders $\ell$
to one element of $\Delta$. The sum of $\ell-1$
over the \emph{odd} primes in the list is at most $R$.
Indeed factor the minimal polynomial of this element
over $\Q$ into cyclotomic factors. For each factor
$\Phi_n$ its degree dominates the sum of $p-1$ over
odd primes dividing $n$, since the product of two
integers at least two dominates their sum.
Thus the
number $T$ of primes in this list, including $2$ if
present, satisfies $T(T+1)/2-1\le R$ and
$T\le\sqrt{2R}$ (check $T=1$ separately).
Since $\ell^{a_\ell}\le 2R$, their total contribution
to $\sum_{\ell\mid m}a_\ell\log\ell$ is at most
$\sqrt{2R}\log(2R)$.

For the primes with $H_\ell\ne P_\ell$ we have
$\ell\le e_\ell$. Indeed otherwise $H_\ell$ contains
all pro-$\ell$ transvection subgroups. These generate
the symplectic group over $\Z_\ell$, by symplectic row
reduction. Alternatively they generate modulo $\ell$
and their successive powers span each congruence
quotient, since the rank-one symmetric matrices span
the symmetric matrices also in characteristic two.
Hence one copy of $\log\ell$ at each such prime costs
at most $\log e(k)$ in total. Terms with $a_\ell\ge2$
require $\ell(\ell-1)\le R$ and hence $\ell\le\sqrt{2R}$.
The remaining cost is again at most $\sqrt{2R}\log(2R)$.
As $\sum_\ell t_\ell\log\ell\le\log e(k)$,
\eqref{eq:sol-entry} and \eqref{eq:sol-local} give
\eqref{eq:solfirst}.

Since $N/d>R$, for sufficiently large $R$ we can
absorb the error term into half of the left hand side.
For bounded $R$ it can be absorbed into a constant
multiple of $\log(2e(k))$, or of $\log e(k)$ if
$e(k)>1$. For $e(k)=1$ we must have a prime in the
first list since $m>1$. This is impossible for solvable
$\Delta$, in particular if all multiplicities are one.
In general, $R$ is bounded and so is $|\Delta|$. To
see this, preserve a lattice by summing its finitely
many translates and reduce modulo three, where the first
congruence kernel is torsion free by the $3$-adic
logarithm. The simple quotient just found bounds $g_*$
by the order formula for the symplectic group. Hence
$d$ is bounded and so is $N$ by \eqref{eq:solfirst}.
The assertion for infinite solvable extensions follows
by descending to a finite field of definition.
\end{proof}

\subsection{The exact threshold for one copy}
Tsimerman \cite[Theorems~1 and~7]{Low} proved a geometric
genus bound for other examples and used Galois orbits of
a unique simple summand. For our collection we bound the
field degree using all differences of the polarization
exponents.

\begin{lem}\label{lc:genus-index}
Let $T$ be a unimodular symplectic $\Z_\ell$-lattice of
rank $2g$, $g\ge4$, and let $L$ be a full lattice in
$T_{\Q_\ell}$. Write $a_1\le\cdots\le a_g$ for the
valuations of the alternating elementary divisors on $L$,
one per symplectic pair. If $a_1<a_g$, the index of the
stabilizer of $L$ in $\Sp(T)$ is at least
\[
      \max\left\{\frac{\ell^{2g}-1}{\ell-1},
                 \ \ell^{\,2\sum_{i<j}(a_j-a_i)}\right\}.
\]
\end{lem}
\begin{proof}
Scale $L$ into $T$ with nonzero image modulo $\ell$.
This adds a common constant to the valuations.
The image is a proper subspace since the valuations
are not all equal. If it has nonzero radical the stabilizer
preserves an isotropic space of dimension $b$ with
$1\le b\le g$. The number of these spaces, in one
orbit, is
\[
         \prod_{j=0}^{b-1}
                      \frac{\ell^{2(g-j)}-1}{\ell^{b-j}-1}.
\]
This follows by counting ordered bases in succession.
The ratio for passing from $b$ to $b+1$ is
$(\ell^{2(g-b)}-1)/(\ell^{b+1}-1)$, decreasing with
$b$. The smaller endpoint is the line count, since
$\prod_{j=1}^g(\ell^j+1)\ge(\ell^{2g}-1)/(\ell-1)$.
For a nondegenerate subspace of dimension $2b$ the orbit
size, by dividing the symplectic group orders, is
\[
  \ell^{2b(g-b)}
       \prod_{j=1}^b\frac{\ell^{2(g-b+j)}-1}{\ell^{2j}-1}
           >\ell^{4b(g-b)}.
\]
This is larger than the line count.

For the second bound we compare the volumes of the two
compact open stabilizers in the rational symplectic group.
Here are the details, including the prime $2$. In a basis
of $L$ the form has diagonal blocks $\ell^{b_i}J_i$ with
distinct $b_i$ in increasing order, $J_i$ unimodular
symplectic of size $2r_i$. Thus $b_i$ occurs $r_i$ times
in the list of $a$'s. Let $R$ be the order of matrices
whose $ij$ block is divisible by
$\ell^{\max(b_j-b_i,0)}$. It is closed under the adjoint
$*$ of the form. The full stabilizer $U$ of $L$ is
contained in $R$, since both a matrix in $U$ and its
adjoint are integral in this basis. Put
\[
 U_n=U\cap(1+\ell^n R),\qquad
 D=g(2g+1),\qquad c_r=\prod_{j=1}^r(1-\ell^{-2j}) .
\]
For $n\ge1$ we have
\begin{equation}\label{lc:genus-upper}
                         [U:U_n]\le \ell^{nD}\prod_i c_{r_i}.
\end{equation}
Indeed modulo $\ell$ in the ordinary matrix entries the
image is block lower triangular with symplectic diagonal
blocks, by the adjoint identity. These entries determine
the image even modulo $\ell R$. The missing upper blocks
divided by their prescribed powers of $\ell$ are determined
modulo $\ell$ by the ordinary lower blocks of the inverse,
since $u^{-1}=u^*$. Thus the first quotient has order at
most $\prod_i|\Sp_{2r_i}(\F_\ell)|$ times
$\ell^{\sum_{i<j}4r_i r_j}$. Each subsequent quotient
injects into the space $X+X^*=0$ in $R/\ell R$.
It has dimension $D$, since the diagonal blocks are
symplectic Lie algebras and the off-diagonal blocks
come in adjoint pairs. This proves \eqref{lc:genus-upper}.

On the rational symplectic Lie algebra normalize additive
volume by $\operatorname{vol}(\mathfrak{sp}(T))=1$.
For $R^-=\{X\in R:X^*=-X\}$ we claim
\[
      \operatorname{vol}(R^-)=\ell^{-w},\qquad
      w=2\sum_{i<j}r_i r_j(b_j-b_i).
\]
Identify a Lie element with its symmetric bilinear form
by multiplying by the alternating matrix on the left.
In the basis of $L$ the resulting symmetric blocks have
independent entries divisible by
$\ell^{\max(b_i,b_j)}$, with symmetry understood.
The change of basis from $T$ to $L$ has determinant of
valuation $\sum r_i b_i$ by comparing the alternating
forms. On symmetric matrices its congruence action has
determinant valuation $(2g+1)\sum r_i b_i$. Hence the
negative logarithm of the volume to base $\ell$ is
\[
 \sum_i r_i(2r_i+1)b_i+
    4\sum_{i<j} r_i r_j b_j-(2g+1)\sum_i r_i b_i=w .
\]

Normalize group volume by $\operatorname{vol}(\Sp(T))=1$.
For large $n$ logarithm identifies $U_n$ with
$\ell^n R^-$, so
$\operatorname{vol}(U_n)=\ell^{-nD-w}/c_g$.
To see the normalization, the depth-$j$ principal
congruence subgroup of $\Sp(T)$ has volume
$\ell^{-jD}/c_g$ by the symplectic group orders and
smoothness. Take $n$ large enough for $U_n$ to lie at
depth at least two in these coordinates, and then $j$
large enough that the depth-$j$ subgroup lies in $U_n$.
Logarithm and exponential preserve congruences modulo
$\ell^j$ at depth at least two, by their series, so the
index is exactly the additive lattice index. This also
justifies the computation for $\ell=2$. It now follows
from \eqref{lc:genus-upper} that
\[
    \operatorname{vol}(U)\le
             \ell^{-w}\frac{\prod_i c_{r_i}}{c_g}\le\ell^{-w}.
\]
Intersecting with $\Sp(T)$ proves the lemma.
\end{proof}

\begin{prop}\label{lc:genus-field}
Let $A$ be one of our members of dimension $g$. Suppose a product
of Jacobians $J/k$ of dimension $g+d<2g$ contains a
geometric factor isogenous to $A$. Then $d>0$ and
\[
             e(k)\ge 4^g-1,\qquad
             \log e(k)>2\kappa g(g-d).
\]
More precisely, if $m_1\mid\cdots\mid m_g$ are the
elementary divisors of the induced polarization on the
$A$-isotypic subvariety, then
\begin{equation}\label{lc:genus-type}
      e(k)\ \ge\ \prod_{i<j}(m_j/m_i)^2
                      \ \ge\ \left(\prod_i m_i\right)^{2(g-d)}.
\end{equation}
\end{prop}
\begin{proof}
The multiplicity is one. Let $Z$ be the corresponding
isotypic subvariety of $J$, defined over $k$ because the
class of $A$ is fixed by Galois. Write $B$ for its
polarization complement and $K$ for the kernel of the
induced polarization on $Z$. Then $K=Z\cap B$ as group
schemes. In fact $J\to Z^\vee$ obtained by the principal
polarization followed by the dual of inclusion has
connected kernel by duality for $0\to Z\to J\to J/Z\to0$.
By \eqref{eq:main-bound} we have
$\log\prod m_i=\tfrac12\log |K|>\kappa g$.
As $K\subset B$ we have $d>0$ and $m_1=\dots=m_{g-d}=1$.
Indeed a prime dividing $m_{g-d}$ would give more than
$2d$ independent torsion points of that prime order.

Fix a geometric isogeny identifying the rational Tate
spaces of $Z$ and $A$. Its Galois conjugates differ by
signs, since the rational geometric Hom space is a line
with finite Galois action. Transport $T_\ell Z$ to a
lattice $L$ in $V_\ell A$. The image of $\Gal(\overline{\Q}/k)$
on $A$ preserves $L$. The transported alternating form
of $Z$ is a scalar times the standard one by
$\operatorname{End}_{\overline{\Q}}(A)=\Z$. Thus the differences of alternating
elementary divisor valuations on $L$ are
$v_\ell(m_j)-v_\ell(m_i)$. The image over
$k\Q^{\rm sol}$ has index at most $e(k)$ in the full
product of the symplectic groups, and is contained in
all these lattice stabilizers simultaneously. Multiply
the indices of Lemma~\ref{lc:genus-index} for all
$\ell\mid m_g$. This gives the line bound and the first
inequality in \eqref{lc:genus-type}. Keeping just the
pairs with $i\le g-d<j$ gives the second one.
\end{proof}

\begin{cor}\label{cor:exactgen}
For each such $A$ the least genus of a curve over a
number field $k$ with $e(k)<4^g-1$ whose Jacobian
contains $A$ up to geometric isogeny is $2g$. The same
minimum holds for total genus of products. It is
attained by a single curve over $\Q$ even if one
requires the factor up to $\Q$-isogeny. This last
assertion holds also for any quadratic twist of $A$.
\end{cor}
\begin{proof}
The lower bound is Proposition~\ref{lc:genus-field}.
Both curves and the degree-two morphism in the Prym
construction are defined over $\Q$. In the four-sheeted
construction one takes the partitions and their parts
over the unbranched locus, twists the parts by $z^2=t$
and normalizes. In the other construction one normalizes
$F(x,y)=0$ and $F(x,z^2)=0$.
Let $\iota$ be the deck involution of the double cover
$f:\widetilde C\to C$. The identities
$\operatorname{Nm}_f f^*=[2]$ and
$f^*\operatorname{Nm}_f=1+\iota$ give an isogeny
$J(C)\times A\to J(\widetilde C)$ over $\Q$.
The two genera are $g,2g$. Twisting the covering curve
by $\iota$ and a quadratic character leaves the
pullback of the base fixed and twists $A$ by that
character. This proves the assertion over $\Q$.
\end{proof}

\section{Separate tests and the smaller elementary divisors}
\label{sec:separate}
We strengthen the construction in two steps. The first assigns
a finite set of primes to each pencil, even for a countable list.
The second uses the freedom in the \emph{initial} adelic symplectic
bases, before the local tests or changes of marking are compared.

\subsection{A prime selection lemma}
\begin{lem}\label{lem:private}
In Theorem~\ref{th:mon-pencils} suppose in addition that all
but finitely many primes admit a nonempty good reduction open
for each family, with a common finite exceptional set.
Suppose also that for each index $i$ one prescribes finitely
many new local conditions, each available on a nonempty
$p$-adic open for every sufficiently large prime splitting
completely in a fixed number field $F$, the threshold allowed
to depend on $i$. Then, outside any fixed finite set and the
common exceptional set, one can assign distinct primes to the
new conditions. At every assigned prime each \emph{other}
pencil has good reduction on its entire local projective line.
Here any original local conditions are taken at primes of
one fixed finite set, from which the new primes are excluded.
All conclusions, including the single source set in
Corollary~\ref{cor:one-set}, still hold.
\end{lem}
\begin{proof}
Replace $F$ by its normal closure. At each finite stage retain
a finite Galois extension $E/\Q$ containing $F$ and the fields
of definition of all inverse boundary points of the pencils
already chosen. Also retain $\sigma\in\Gal(E/F)$ fixing
\emph{none} of these points. Initially take $E=F$.
Outside a finite set of primes, a prime with Frobenius
conjugate to $\sigma$ splits completely in $F$, and every
local point of each old source has good reduction in the
old family. Indeed spread out the punctured lines, their
maps, the abelian schemes and the reduced inverse boundaries,
making the latter finite \'etale. None of the inverse
boundaries then has a rational residue point.

Choose all new primes for the next index in this Frobenius
set by Chebotarev. At the previously assigned primes impose
good reduction. These are only finitely many conditions.
Construct the line and the auxiliary finite list of local
conditions as in Section~\ref{sec:mon-pencils}. Before fixing
the change of parameter of degree $e$, choose one more large
prime $p_0$ in the same Frobenius set, outside this finite
list. At $p_0$ require that the reduction of the numerator and
denominator of the map have the form $(cQ,Q)$, where $c$ is
a finite residue point of the punctured target line and $Q$
is the homogenization of a monic irreducible polynomial of
degree $e$. Use a target coordinate with finite boundary,
spreading it out first. The pair is allowed to have common
zeros \emph{after reduction}. For each geometric boundary
value $s$ the inverse polynomial reduces to $(c-s)Q$.
Thus all inverse points are unramified there, and none
is fixed by arithmetic Frobenius. This follows by Hensel's
lemma over the maximal unramified extension, even though
different boundary values can have inverse points with equal
reductions. These local requirements on coefficients are open
and compatible by weak approximation with the other local
and Zariski open requirements in the construction of the map.
Enlarge $E$ by the splitting field of the new inverse
boundary. A Frobenius at $p_0$ provides the next $\sigma$.
The remaining estimates and the deletion of labels are
unchanged. Projective reparametrization over $\Q$ maps each
local projective line bijectively to itself.
\end{proof}

\begin{lem}\label{le:repeat-intermediate}
In Proposition~\ref{prop:repeat}, with $N,b$ and the
global family fixed, the number of active copies can be
any integer $h$ between one and $\lfloor g/1800\rfloor$.
One can keep the cone and the splitting field of the test.
\end{lem}
\begin{proof}
In the construction take $h$ arms and put
$n'=N-27h$, $t'=b-76h$. These satisfy
$n'\equiv h+1\bmod2$ and $n'\ge4h+6t'+1$, since
$N\ge6b+9$. Use Lemma~\ref{lem:g-trunk} with
$(n,k,\delta)=(n',h,t')$. The only extra issue in
matching the ends is that $t'$ may now exceed five.
Here we can take the prime
larger than $t'+67$, depending on this one index.
Choose all $t'$ coordinates rational and distinct away
from the marked fibres, zero and infinity. Interpolation
still uses only unit differences. The matching, the
simultaneous smoothing and the chase of the covering
graph now apply with $k,t,n$ replaced by $h,t',n'$.
The contact data for each arm have not changed, and the
central covering genus is $2(3(n'-1)-t')+h=2g-9h$.
\end{proof}

Apply Lemma~\ref{lem:private} to our families. Take
$F$ containing the finitely many fields in
Section~\ref{sec:uniform}. Exclude $S$ and all primes of
the original lists from every new assignment. For each pencil, in addition
to the original requirements, use $w+1$ private copies
of a complete list for \emph{each} value of $h$ in
Lemma~\ref{le:repeat-intermediate}, and for $h=1$ on
the small pencils. We can arrange that each of these
lists uses the forms and constant $\tau_a$ for the
class of the pencil. The set of allowable conditions
is finite at every step, however large the dimensions.
The common exceptional set for good reduction exists
by Section~\ref{sec:uniform}. We use this choice for
the rest of this section.

\subsection{Removing large divisors from the comparison}
\begin{lem}\label{lem:erase}
Use the setting of Proposition~\ref{pr:joint-transfer}.
Write $n=\dim Z$ and list the elementary divisors of
the induced polarization as $m_1\mid\cdots\mid m_n$.
Let $0\le b\le n$ be an integer such that
\[
                    b r_j+4k_j\le g_j
                      \quad\text{for every active }j .
\]
Then
\begin{equation}\label{eq:erase}
               \log\prod_{i=1}^{n-b}m_i
                        > 4\tau\sum_j k_j r_j .
\end{equation}
\end{lem}
\begin{proof}
Work at a Tate prime $\ell$ and use the pullback lattice
$K_\ell$ in the proof of Proposition~\ref{pr:joint-transfer}.
Diagonalize its alternating form into elementary planes.
Let $E_\ell$ be the rational span of the last $b$ planes.
Their discriminant module is an orthogonal direct summand
of $K_\ell^\sharp/K_\ell$, of order
$\ell^{2\sum_{i>n-b}v_\ell(m_i)}$.

Project $E_\ell$ to $V_\ell A_j\otimes\Q_\ell^{r_j}$.
The span $C_j$ of \emph{all} multiplicity coordinates of
this projection in $V_\ell A_j$ has dimension at most
$2br_j$. In $C_j^\perp$ we can choose an isotropic space
$W_j$ of dimension $4k_j$. Indeed this orthogonal space
has dimension at least $2(g_j-br_j)$, and every alternating
space, including a degenerate one, has an isotropic space
of dimension at least half its dimension. Saturate at
$T_\ell A_j$ and choose a symplectic basis in which a
basis of the saturated lattice gives the initial period
rows via the pairing. This is integral symplectic completion
of a primitive isotropic system. Make these choices once
at every Tate prime. They give one adelic basis per factor.
No rational basis simultaneously adapted to these spaces
is required.

Form $L_*$ with these initial rows. For every local test and
integral change of marking take the single conjugation of
Proposition~\ref{pr:joint-transfer}. Pulling the period rows
back to the original space just left multiplies the initial
rows by the prescribed invertible block matrix. They are
zero on the additional factor, and annihilate $E_\ell$
by construction. Thus the image of
$K_\ell^\sharp\cap\ker\pi$ in the discriminant module
contains the whole last summand. The isotropic annihilator
in Lemma~\ref{lem:polar-tate} is contained in the orthogonal
complement of that summand. Its order is at most
$\ell^{\sum_{i\le n-b}v_\ell(m_i)}$. This argument uses
the transported lattice and subspace together, so the
bound holds for all the tests with the same $L_*$.
Multiplying over $\ell$ bounds the index in
\eqref{eq:polar-sandwich} by $\prod_{i\le n-b}m_i$.
Theorem~\ref{th:ambient} gives \eqref{eq:erase}.
\end{proof}

\begin{thm}[Truncation of the polarization type]\label{th:trim}
Take the simultaneous collection of Theorem~\ref{th:array}
with the choices above. In the setting of
Theorem~\ref{th:main}(3), fix any represented pencil
of dimension $g$. Write $r$ for the largest multiplicity
of a member of that pencil and $R'$ for their total
multiplicity. For each $1\le h\le k_g$ one has
\begin{equation}\label{eq:trunc}
 \log\prod_{j=1}^{n-\lfloor(g-4h)/r\rfloor} m_j
                           >4\tau_a hR',\qquad n=\dim Z ,
\end{equation}
where $a$ denotes its class. In particular,
\begin{equation}\label{eq:geom-bound}
      d=\dim J-\dim Z
                  \ \ge\ 1+\left\lfloor\frac{g-4}{r}\right\rfloor
                  =\left\lceil\frac{g-3}{r}\right\rceil .
\end{equation}
These inequalities hold for every represented pencil
at once and over $\C$.
\end{thm}
\begin{proof}
Use a private list for the chosen $h$ avoiding all bad
primes of $D$. All other pencils have good reduction there.
Insert $k_j=h$ and $b=\lfloor(g-4h)/r\rfloor$ in
Lemma~\ref{lem:erase}, treating the other pencils as
additional factors. The first assertion follows. For $h=1$,
if $d\le b$, all but the last $b$ elementary divisors
are one by the kernel bound in Remark~\ref{rem:upper}.
This contradicts \eqref{eq:trunc}.
\end{proof}

\begin{cor}\label{cor:geom}
The least total genus of a product of Jacobians containing
a geometric factor isogenous to a given member of dimension
$g$ is between $2g-3$ and $2g$, inclusive. More generally
a product containing a squarefree list of members up to
isogeny needs at least the sum of their dimensions plus
the largest dimension minus three.
\end{cor}
\begin{proof}
Take as $Z$ the image of the selected factors under a
geometric isogeny and apply \eqref{eq:geom-bound}.
The upper bound for one member is the defining Prym
construction.
\end{proof}

\section*{Acknowledgment}
OpenAI's ChatGPT contributed to the development of the arguments,
the literature search, the drafting of the manuscript and the
review of the proofs.

\end{document}